\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX\usepackage[utf8]{inputenc}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,longtable,tabularx,calc,microtype,enumitem}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
 bookmarksnumbered=true,pdflang={en},
 pdftitle={Hausdorff moments, dominant singularities and coefficient signs for hypergeometric mirror maps},
  pdfauthor={Santiago Pineda Montoya},pdfkeywords={Mirror maps, Hausdorff moments, hypergeometric functions, singularity analysis, coefficient signs}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{definition}

\begin{document}

\title[Moments and signs for hypergeometric mirror maps]{Hausdorff moments, dominant singularities\\ and coefficient signs for hypergeometric mirror maps}
\author{Santiago Pineda Montoya}
\address{Independent Researcher, Medell\'in, Colombia}
\date{December 27, 2026}
\begin{abstract}
We determine the coefficient signs of the hypergeometric mirror
maps of Krattenthaler and Rivoal and the signs of all finite
differences of the scaled direct coefficients. The direct
coordinate divided by its argument, after scaling, generates
a Hausdorff moment sequence with strictly positive density.
For the inverse map in rank at least four, we identify the radius
of convergence and the unique dominant singularity, and compute
the leading coefficient asymptotic. A factor $(\log n)^{-2}$
occurs in rank four. These results address Conjectures~1.8--1.10
of Krattenthaler and Rivoal.
A convolution identity extends the moment theorem to finite
products of independent beta variables with parameters $a_i,b_i-a_i$,
where $0<a_i\le1\le b_i$ and $a_i<b_i$.
For a finite list of real parameters $\alpha_i\in(0,1)$, we
determine the sharp uniform thresholds in the total excess
$\sum_i(1-\alpha_i)$ for negativity of the inverse coefficients.
The threshold is $1+2\log 3$ for all nonlinear degrees and
$s_5\in(2.43857,2.43858)$ for degrees at least four.
The fifth coefficient determines $s_5$, and we characterize
the lists approaching equality.
For signed logarithmic mixtures we compute the exact radius
of mean-zero perturbations preserving the moment property.
The radius also admits a dual formula for arbitrary simultaneous
linear constraints, without separability of the parameter space.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
{\small\tableofcontents}

\section{Introduction}\label{sec:intro}

The canonical coordinate $q(z)$ and the inverse $Z(q)$ carry different coefficient information. A measure representing $q$ gives infinitely many inequalities between consecutive coefficients. To determine the signs of $Z$, one must instead control cancellation in the powers of an exponential. The difference can already be seen for the tuple $(2,2,2,2)$, for which
\begin{equation}\label{eq:quadintro}
 Z(q)=q-64q^2+1120q^3-38912q^4-1536464q^5+O(q^6).
\end{equation}
The positive coefficient at degree three is the last one. This exception occurs for every tuple of rank four. It disappears at rank five.

We use the numbering in the published version of Krattenthaler and Rivoal \cite{KR}. Their Conjecture 1.8 concerns the first singularities of the inverse series. Conjecture 1.9 asks for the signs in every degree, and Conjecture 1.10 concerns differences of the direct coefficients. We give the definitions, state our results and indicate where each range of coefficients is treated.

\subsection{Parameters and choice of scale}
Fix a tuple $\mathbf N=(N_1,\ldots,N_k)$ with $k\ge1$ and $N_i\ge2$. Let $\mathcal A$ be the multiset union, over its entries, of the reduced fractions $a/N_i$ in $(0,1)$. Put
\begin{equation}\label{eq:introdata}
 \Phi=\sum_{i=1}^k\varphi(N_i),\quad
 C=\prod_{i=1}^k\left(N_i^{\varphi(N_i)}
    \prod_{\substack{p\mid N_i\\p\ {\rm prime}}}p^{\varphi(N_i)/(p-1)}\right),
 \quad \ell=\log C,\quad
 D=\prod_{\alpha\in\mathcal A}\Gamma(\alpha)^{-1}.
\end{equation}
We call $\Phi$ the rank. The involution $\alpha\mapsto1-\alpha$ groups the parameters into complementary pairs, with one unpaired half when $\Phi$ is odd. In particular $\sum_\alpha\alpha=\Phi/2$. Products and sums always retain multiplicities.

Write $(\alpha)_j=\prod_{r=0}^{j-1}(\alpha+r)$, where the empty product is one. Set
\begin{align}
 a_j&=\prod_{\alpha\in\mathcal A}\frac{(\alpha)_j}{j!},
 & h_j&=\sum_{\alpha\in\mathcal A}\sum_{r=0}^{j-1}
       \left(\frac1{r+\alpha}-\frac1{r+1}\right),\label{eq:coeffinit}\\
 F(x)&=\sum_{j\ge0}a_jx^j,
 &G(x)&=\sum_{j\ge0}a_jh_jx^j,\qquad U(x)=G(x)/F(x).\label{eq:seriesinit}
\end{align}
Thus $a_0=1$ and $h_0=0$. We work in $x=Cz$. In the notation of \cite{KR} the two series in \eqref{eq:seriesinit} are $F_{\mathbf N}(x/C)$ and $G_{\mathbf N}(x/C)$. In particular
\begin{equation}\label{eq:scalenorm}
 Q(x)=q_{\mathbf N}(x/C)=\frac{x}{C}\exp U(x),\qquad
 Z(q)=z_{\mathbf N}(q)=\frac{Q^{-1}(q)}C=\sum_{n\ge1}b_nq^n.
\end{equation}
Here $Q^{-1}$ is the compositional inverse at zero. Since $Q'(0)=1/C$, the linear coefficient is $b_1=1$. The distinction between the two scales is important in both the asymptotic formula and the finite computations.

By the gamma ratio estimate $\Gamma(j+\alpha)/\Gamma(j+1)=j^{\alpha-1}(1+O(j^{-1}))$,
\[
 a_j=Dj^{-\Phi/2}(1+O(j^{-1})).
\]
Also $0=h_0<h_1<\cdots\uparrow\ell$, as proved in Section~\ref{sec:pick}. Consequently, when $\Phi\ge4$,
\begin{equation}\label{eq:criticaldata}
 F_*=F(1),\qquad h=U(1),\qquad \rho=Q(1)=e^h/C,\qquad
 c=\frac{D(\ell-h)}{F_*}
\end{equation}
are well defined and positive. Indeed, $h$ is a weighted mean of the $h_j$, with weights $a_j/F_*$, so $0<h<\ell$.

\subsection{Main results}
\begin{introtheorem}[Direct coordinate, Conjecture 1.10]\label{thm:pick}
There is an absolutely continuous positive measure $\mu_Q$ on $[0,1]$, of mass $1/C$ and with strictly positive density on $(0,1)$, such that
\[
 Q(x)=x\int_{[0,1]}\frac{d\mu_Q(t)}{1-xt}\qquad (x\in\mathbb C\setminus[1,\infty)).
\]
For positive integers $m,d$, the coefficient of $z^m$ in $(Cz-1)^d q_{\mathbf N}(z)$ is positive if $m\ge d+1$ and has sign $(-1)^{d+1-m}$ if $m\le d+1$.
\end{introtheorem}

The two rules agree at the common endpoint. For example, at $d=2$ the first two signs are $+,-$ and the coefficient in each degree from three onwards is positive. The same measure yields strictly positive generalized Hankel minors for each order of differencing.

\begin{introtheorem}[Dominant singularity, Conjecture 1.8]\label{thm:radius}
Suppose $\Phi\ge4$. The radius of convergence of $Z$ is $\rho$, and its only singularity on the circle of convergence is $\rho$. The coefficients satisfy
\begin{equation}\label{eq:mainasymp}
 b_n\sim-\frac{\rho^{-n}}C
 \begin{cases}
 \displaystyle\frac1{c\,n^2(\log n)^2},&\Phi=4,\\[5pt]
 \displaystyle\frac{c}{(1+U'(1))^{\Phi/2}n^{\Phi/2}},&\Phi\ge5 .
 \end{cases}
\end{equation}
\end{introtheorem}

\begin{introtheorem}[Inverse coefficients, Conjecture 1.9]\label{thm:signs}
Every $b_n$ with $n\ge1$ is nonzero. Its sign is given by the following table.
\[
\begin{array}{c|cccc}
 &n=1& n=2& n=3 & n\ge4\\ \hline
 \Phi\le3 &+&-&+&(-1)^{n-1}\\
 \Phi=4  &+&-&+&-\\
 \Phi\ge5&+&-&-&-
\end{array}
\]
\end{introtheorem}

\begin{example}[The change of sign at degree three]\label{ex:quadintro}
Write $U=u_1x+u_2x^2+\cdots$. Multiplying $FU=G$ gives $u_1=a_1h_1$ and $u_2=a_2h_2-a_1u_1$. Comparing coefficients in $Q(CZ(q))=q$ gives
\[
 b_2=-Cu_1,\qquad b_3=C^2\bigl(\tfrac32u_1^2-u_2\bigr).
\]
Indeed, $q_{\mathbf N}(z)=z+Cu_1z^2+C^2(u_2+u_1^2/2)z^3+\cdots$, and the cubic coefficient of the composition is $b_3+2Cu_1b_2+C^2(u_2+u_1^2/2)$. For four copies of 2 the parameters are four halves. Hence $C=256$, $a_1=1/16$, $a_2=(3/8)^4$, $h_1=4$, $h_2=14/3$. Substitution yields $u_1=1/4$, $u_2=157/2048$, and therefore
\[
 b_2=-64,\qquad b_3=256^2(192-157)/2048=1120,
\]
as in \eqref{eq:quadintro}. This calculation explains the two lowest nonlinear signs. The exclusion of later exceptions requires uniform estimates.
\end{example}

\subsection{Extensions to real parameters}
The integer tuples provide complementary parameters, a special
normalization and an arithmetic lower bound on a gamma product.
Section~\ref{sec:real} treats arbitrary lists
$0<\alpha_1\le\cdots\le\alpha_d<1$ with
$s=\sum_i(1-\alpha_i)$. For the direct coordinate we obtain a
criterion for general probability densities
(Proposition~\ref{pr:general-law}) and Theorem~\ref{th:real-direct}
for all lists of length at most two or with $\alpha_1+\alpha_2\le1$.
For the inverse the following table records sufficient conditions in
Theorems~\ref{th:tilted-radius}, \ref{th:sharp-all} and~\ref{th:sharp4}. Each column by itself suffices.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Conclusion & Arbitrary mean & Mean at most $1/2$\\
\midrule
Unique dominant singularity and leading asymptotic & $s\ge5/2$ & $d\ge5$\\
Strict negativity in every degree $n\ge4$ & $s\ge s_5$ & $d\ge5$\\
Strict negativity in every degree $n\ge2$ & $s\ge1+2\log3$ & $d\ge7$\\
\bottomrule
\end{tabular}
\end{center}
The means enter through product estimates, while the total excess
determines the local exponent. A subtraction on the outer circle
allows the jump amplitude to approach zero. Proposition~\ref{ex:real-limit}
illustrates why low-rank sign patterns require additional information.

Section~\ref{sec:mix} computes the first negative moment and identifies
the two inverse germs considered in \cite[Remark 1.7]{KR} by continuation
along the real axis. Appendix~\ref{app:negative} computes the local
asymptotics on this branch and gives a pole criterion after every
finite power substitution. Theorem~\ref{th:mix-cone} gives a sharp criterion
for products with real exponents and for their reciprocal transforms.
For nonnegative exponents the criterion is simply that their sum is at
most one.

\subsection{The unrestricted direct result and the Gauss inverse}
Section~\ref{sec:logodds} removes all restrictions on the real
list for the direct coordinate. It also admits nonunit denominator
parameters with $0<a_i\le1\le b_i$, $a_i<b_i$.
The density $f$ of $Y=-\log T$ need not be log-concave.
Instead the reweighted function $e^w f(\log(1+e^w))$ is log-concave,
a property preserved under the convolutions in the proof.
Theorem~\ref{th:volterra} determines exactly when the original
density is log-concave for unit denominators.

Section~\ref{sec:gaussreal} characterizes strict alternation for
one real parameter and gives the radius and leading asymptotic
for every real pair $0<a\le b<1$ with unit denominators. Put
$\tau=|1-a-b|$ and $\delta=b-a$. The radius is $Q(1-)$ when
$\tau>\delta$ and $1/\tau$ is nonintegral. Otherwise it is
$\exp(-\pi\cot(\pi a))$. The proof distinguishes a removable
positive endpoint from a genuine singularity, and treats the
equal-parameter cusp by a separate coefficient estimate.

\subsection{Proof strategy and dependencies}
Krattenthaler and Rivoal \cite[Sections 9 and 11--13]{KR} give modular descriptions in low rank and explain two implications. A complete sign rule in rank at least four would identify the radius, while control of the peripheral singularities leads to eventual signs. Neither implication locates the last exceptional degree. Krattenthaler and Rivoal \cite[p.~201]{KR} already record strict alternation for $(2,2)$ and $(2,2,2)$ from their modular formulas. For $(2,6)$ the inverse is $1/j$, and Asai, Kaneko and Ninomiya \cite[Corollary~2]{AKN19} proved strict alternation in every degree. These three cases are included to give a common derivation. The rank-one inverse is elementary. Roan \cite{Roan} records initial expansions in the elliptic cases. Our low-rank argument derives strict inequalities in every degree from the modular identities.

For the direct coordinate we use the correspondence between Pick functions and Hausdorff moment sequences discussed in \cite{LP}. A product of beta variables first gives a Pick representation for $U$. Passing from $U$ to $Q$ requires an upper bound for the argument of $Q$ because the exponential is periodic in the imaginary direction. The key estimate is a comparison of the density of a sum of logarithms with an exponential having the same principal value. We also obtain the initial alternation observed in \cite[p.~202]{KR}.

For the inverse, the local form in \cite[Lemma 4.3(iii)]{KR} is decisive in rank four. A term of the form $(1-x)\log(1-x)$ in the direct coordinate changes the scale of Lagrange inversion. We integrate the jump of the inverse powers of $Q$ to obtain the logarithmic factor in \eqref{eq:mainasymp}. This approach also supplies explicit estimates for degrees before the asymptotic regime.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[
 every node/.style={font=\small,align=center},
 block/.style={draw=black!60,rounded corners=1.7pt,inner xsep=4pt,inner ysep=5pt,
   text width=3.95cm,minimum height=1.02cm},
 focus/.style={block,fill=blue!4,draw=citeblue!65},
 arrow/.style={-{Stealth[length=1.7mm]},draw=black!65,line width=.55pt}]
\node[block] (beta) at (0,0) {Beta moments\\and the quotient $U$};
\node[block] (pick) at (-4.75,-1.8) {Boundary phase\\and the Pick measure};
\node[block] (lag) at (0,-1.8) {Lagrange inversion\\on a slit domain};
\node[block] (mod) at (4.75,0) {Modular identities\\in ranks $1,2,3$};
\node[block] (eff) at (4.75,-1.8) {Effective bounds\\and finite certificates};
\node[focus] (A) at (-4.75,-3.6) {Theorem A\\Direct differences};
\node[focus] (B) at (0,-3.6) {Theorem B\\Radius and asymptotics};
\node[focus] (C) at (4.75,-3.6) {Theorem C\\All inverse signs};
\draw[arrow] (beta.west) -| (pick.north);
\draw[arrow] (beta) -- (lag);
\draw[arrow] (pick) -- (A);
\draw[arrow] (lag) -- (B);
\draw[arrow] (lag) -- (eff);
\draw[arrow] (eff) -- (C);
\draw[arrow] (mod.east) -- ++(.36,0) |- (C.east);
\end{tikzpicture}
\caption{Proof structure. The effective estimates use the integral for the coefficients directly. The asymptotic formula is not needed to infer the signs of the finitely many initial coefficients.}\label{fig:road}
\end{figure}

\subsection{Guide to the ranges}
Section~\ref{sec:pick} proves Theorem~\ref{thm:pick}. Section~\ref{sec:low} treats the alternating families. Section~\ref{sec:lag} sets up the integral used in higher ranks. Sections~\ref{sec:four} and~\ref{sec:radius} prove the two parts of Theorem~\ref{thm:radius}. Sections~\ref{sec:shore}--\ref{sec:high} complete the effective sign argument. Table~\ref{tab:coverageintro} lists sufficient thresholds. We allow an overlap between the checked and the estimated degrees to test the change of method.

\begin{table}[htbp]
\centering\small
\caption{Coverage of the inverse coefficients. The linear term is always one.}\label{tab:coverageintro}
\begin{tabular}{@{}lll@{}}
\toprule
Rank & Argument in large degree & Remaining degrees or bound\\
\midrule
$1$--$3$ & Formal power series & None\\
$4$ & Logarithmic cut, $n\ge2049$ & $n\le2048$\\
$5$--$9$ & Common contour, $n\ge1537$ & $n\le1536$\\
$10$--$14$ & Circular arc, $n\ge32\Phi$ & $n<32\Phi$\\
$15$--$35$ & Circular arc, $n\ge\max(32\Phi,\Phi^2)$ & Two majorant series\\
$\ge36$ & Circular arc, $n\ge\Phi^2$ & Uniform convolution estimate\\
\bottomrule
\end{tabular}
\end{table}
The computations with intervals in ranks 4 through 14 are part of the proof. The majorants for ranks 15 through 35 admit an independent integer calculation. Section~\ref{sec:checks} describes which computations are logically needed and which serve as independent checks.

\subsection{Boundary factors in every length}
Theorem~\ref{th:twobeta} treats two arbitrary beta factors
with first parameter one. The proof passes from the boundary
values of two solutions of a differential equation to truncated
moments of a sum of independent real variables. The resulting
differential inequality is sharp at the infinite end of the cut.
Proposition~\ref{pr:allunitphase} gives the first correction
there for any number of factors. Theorem~\ref{th:sharpglobal}
proves the global inequality at every length by a bilateral Laplace
transform and a signed integral identity. In particular it completes
the sufficiency part of Theorem~\ref{th:mix-extended}.
The program \texttt{commutator.py} tests the multiplier identities.
The program \texttt{two\_phase.py} checks the algebra and
sample values independently of the analytic proof.

\subsection{Scope of the moment argument}
The moment interpretation of the difference problem already
appears in \cite[p.~202]{KR}. Our use of \cite{LP} concerns the
Pick characterization in Theorem~1. The correction in
\cite{LPcorr15} concerns the Fuss--Catalan argument for their
Theorem~5. In Section~\ref{sec:mixtures15} we pass from finite
lists to measure spaces of dilated factors and determine when
finite support prevents strict inequalities of every order.
The Dirichlet representation for the periods and the determinant
integration formula are classical \cite{MK15,Andre15}.
The mirror quintic also occurs in \cite{PMquint15}, which studies
Hodge groups and special values. We use no algebraic independence
or specialization result from that paper.

Section~\ref{sec:antecedents16} identifies the classical special cases of the
univalence and density arguments. Theorem~\ref{th:signed16} gives a sharp
perturbation bound for the logarithmic mixtures. Its proof uses the
oscillation of the canonical density at each point and a countable
approximation to the ball of mean-zero perturbations.

Theorem~\ref{th:radius17} permits any family of conserved linear
quantities. Its countability argument projects the perturbations
onto the sigma algebra seen by the canonical kernel.

\section{The measure of the direct coordinate}\label{sec:pick}

We first obtain a positive kernel for the logarithmic quotient $U$.
The main issue is to control its exponential. In the upper half-plane,
$\arg x+\Im U(x)$ is positive, but exponentiation preserves the upper
half-plane only if this angle stays below $\pi$ as well. We prove the
upper bound on the cut by comparing a probability density with a single
exponential of suitably chosen slope.

\subsection{Beta products and the logarithmic solution}

Write $\mathcal A=(\alpha_j)_{1\le j\le\Phi}$ and $\psi=\Gamma'/\Gamma$.
The multiplication formula for $\psi$ gives
\[
 \sum_{b=1}^N\{\psi(1)-\psi(b/N)\}=N\log N.
\]
Grouping fractions by their reduced denominators and applying M\"obius
inversion, we obtain
\begin{align*}
 \sum_{\substack{1\le b<N\\(b,N)=1}}\{\psi(1)-\psi(b/N)\}
 &=\sum_{d\mid N}\mu_{\rm M}(N/d)d\log d\\
 &=\left.\frac{d}{ds}\left(N^s\prod_{p\mid N}(1-p^{-s})\right)\right|_{s=1}\\
 &=\varphi(N)\left(\log N+\sum_{p\mid N}\frac{\log p}{p-1}\right).
\end{align*}
Here $\mu_{\rm M}$ is the M\"obius function and $p$ runs over primes.
Summing over the entries of the tuple gives
$\ell=\sum_j\{\psi(1)-\psi(\alpha_j)\}$. In particular,
\begin{equation}\label{eq:earlydig}
 \ell-h_n=\sum_j\{\psi(n+1)-\psi(n+\alpha_j)\}
         =O((n+1)^{-1}),
\end{equation}
where the first identity uses $\psi(u+1)-\psi(u)=1/u$ and the last
estimate follows from the asymptotic expansion of $\psi$.

Let $T_j$ be independent random variables with beta parameters
$(\alpha_j,1-\alpha_j)$. Put $T=\prod_jT_j$, $Y=-\log T$, and denote
the law of $T$ by $\mu$. For $\Re s>-\min_j\alpha_j$ the beta integral gives
\[
 M(s)=\mathbb E T^s=
 \prod_{j=1}^{\Phi}\frac{\Gamma(s+\alpha_j)}
 {\Gamma(\alpha_j)\Gamma(s+1)}.
\]
Differentiation under the integral is valid on compact subsets of this
half-plane, since a logarithmic factor is absorbed by a small decrease in
$\Re s$. Thus $M(n)=a_n$ and
\[
 M'(n)=a_n\sum_j\{\psi(n+\alpha_j)-\psi(n+1)\}=a_n(h_n-\ell).
\]
Taking $n=0$ gives $\mathbb E Y=\ell$. Summing the geometric series for
$|x|<1$, then continuing to $\Omega=\mathbb C\setminus[1,\infty)$, gives
\begin{equation}\label{eq:earlybeta}
 \begin{aligned}
 K_x(t)&=(1-xt)^{-1},\qquad F(x)=\mathbb E K_x(T),\\
 G(x)&=\mathbb E[(\ell+\log T)K_x(T)],\qquad
 U(x)=\ell-\frac{\mathbb E[Y K_x(T)]}{F(x)} .
 \end{aligned}
\end{equation}
Indeed, $K_x(t)$ is uniformly bounded for $0\le t\le1$ when $x$ is in a
compact subset of $\Omega$. Moreover, $F(x)>0$ on the real interval
$x<1$, and $\Im K_x(t)=t\Im x/|1-xt|^2$ has the sign of $\Im x$ for
$t>0$. Hence $F$ is zero-free in $\Omega$.

\begin{lemma}\label{lem:earlyU}
For $\Im x>0$ one has $\Im U(x)>0$.
\end{lemma}
\begin{proof}
Multiplying the quotient by $\overline{F(x)}/\overline{F(x)}$ uses the identity
\[
 \Im(K_x(s)\overline{K_x(t)})=
 \frac{(s-t)\Im x}{|1-xs|^2|1-xt|^2}.
\]
Interchanging the two variables in half the integral therefore gives
\[
 \Im U(x)=\frac{\Im x}{2|F(x)|^2}
 \iint_{(0,1)^2}
 \frac{(s-t)(\log s-\log t)}{|1-xs|^2|1-xt|^2}\,d\mu(s)\,d\mu(t).
\]
The integrand is positive off the diagonal, and the law $\mu$ has a
density. This proves strict positivity.
\end{proof}

\subsection{The density at the endpoint}

The density of $-\log T_j$ on $y>0$ is
\[
 p_\alpha(y)=c_\alpha e^{-\alpha y}(1-e^{-y})^{-\alpha},
 \qquad c_\alpha=\frac1{\Gamma(\alpha)\Gamma(1-\alpha)},
 \qquad \alpha=\alpha_j .
\]
For use here and in Section~\ref{sec:four}, put
\[
 L_\alpha(y)=e^{-\alpha y/2}
        \left(\frac{y/2}{\sinh(y/2)}\right)^\alpha,\qquad L_\alpha(0)=1.
\]
Then $p_\alpha(y)=c_\alpha y^{-\alpha}L_\alpha(y)$. Let
$s=\sum_j(1-\alpha_j)=\Phi/2$. In the convolution of the densities,
set $y_j=yS_j$ with $S_j\ge0$ and $\sum S_j=1$. The Jacobian for the
first $\Phi-1$ variables is $y^{\Phi-1}$. The remaining power of $y$
is therefore $y^{s-1}$. The simplex integral of $\prod S_j^{-\alpha_j}$
is $\prod_j\Gamma(1-\alpha_j)/\Gamma(s)$. Consequently the density $f$
of $Y$ is
\begin{equation}\label{eq:earlyDir}
 f(y)=\frac{D\,y^{s-1}}{\Gamma(s)}\,
       \mathbb E\prod_{j=1}^{\Phi}L_{\alpha_j}(yS_j),
\end{equation}
where $S$ has the Dirichlet law with parameters $(1-\alpha_j)_j$.
In particular $f>0$ on $(0,\infty)$ and is real analytic there.
After removal of the factor $y^{s-1}$ it extends analytically to zero.
Indeed, the factors $L_{\alpha_j}$ extend to complex neighborhoods of
compact intervals of the nonnegative axis and their product stays
uniformly bounded there for $S$ in the closed simplex.

\begin{lemma}\label{lem:earlyendpoint}
If $\Phi\ge2$, $Q(x)$ has a finite strictly positive limit at $x=1$
from the slit plane, including the one-sided traces. For $\Phi=2$ this
limit equals $1$.
\end{lemma}
\begin{proof}
Put $r=1-T$, $\xi=1-1/x$. Then $1-xT=x(r-\xi)$.
The density of $r$ near zero is
$f(-\log(1-r))/(1-r)=r^{s-1}a(r)$ with
$a$ analytic and $a(0)=D/\Gamma(s)$. For
$\mathbb E[Y K_x(T)]$ the density has the additional factor
$-\log(1-r)=r+O(r^2)$. Fix a sufficiently small $\delta>0$.
The part $r\ge\delta$ is regular near $\xi=0$, and in the remaining
integral one writes
\[
 a(r)=a(\xi)+(r-\xi)\int_0^1 a'(\xi+t(r-\xi))\,dt.
\]
Thus only $J_b(\xi)=\int_0^\delta r^b/(r-\xi)\,dr$ can contribute a
singularity, with $b=s-1$ or $s$. The recursion and initial cases are
\begin{align*}
 J_b&=\delta^b/b+\xi J_{b-1}\quad (b>0),\\
 J_0&=\log(\delta-\xi)-\log(-\xi),\\
 J_{-1/2}&=\pi/\sqrt{-\xi}-\int_\delta^\infty\frac{r^{-1/2}}{r-\xi}\,dr .
\end{align*}
The last relation follows by scaling for $\xi<0$ and analytic continuation.
The logarithm and square root are real for $-\xi>0$. In particular every
positive integral or half-integral $b$ gives a finite limit, uniformly
up to both sides of the slit. For $s>1$ this proves the claim because
$F(1)>0$. For $s=1$ the leading term of $F$ is
$-D\log(-\xi)$ and $\mathbb E[Y K_x(T)]$ stays bounded. Hence $U\to\ell$
and $Q(x)=xe^{U(x)-\ell}\to1$.
\end{proof}

\subsection{Log-concavity for complementary pairs and the extra half}

\begin{lemma}\label{lem:earlypair}
Let $b$ be the convolution of $p_\alpha$ and $p_{1-\alpha}$,
and put $\gamma=\min(\alpha,1-\alpha)$. Then $b$ is strictly log-concave
on $(0,\infty)$, and $e^{\gamma y}b(y)$ is increasing there.
\end{lemma}
\begin{proof}
In \eqref{eq:earlyDir} we now have $s=1$ and $b(0+)=c_\alpha>0$.
Writing $L$ for the Laplace transform of $b$, the gamma recurrence gives
\[
 (z+1)^2 L(z+1)=(z+\alpha)(z+1-\alpha)L(z).
\]
To invert this identity, extend $b$ by zero to the negative axis.
In distributional notation the left side transforms
$(\partial_y+1)^2(e^{-y}b)=e^{-y}\partial_y^2 b$, and the right side
transforms $\partial_y^2 b+\partial_y b+\alpha(1-\alpha)b$.
Restriction to $y>0$ removes all endpoint terms and gives
\[
 D_y b''+b'+a b=0,\qquad D_y=1-e^{-y},\quad a=\alpha(1-\alpha).
\]
Set $r=-b'/b$. Substituting $b''/b=r^2-r'$ gives
\[
 D_y r'=D_y r^2-r+a .
\]
Since $r$ is analytic at zero and $D_y=y+O(y^2)$, comparison of the
constant and linear terms yields $r(0)=a$ and $2r'(0)=a^2$.
The smaller root of $D_y X^2-X+a$ is
\[
 r_-(y)=\frac{2a}{1+\sqrt{1-4aD_y}}
       =a+a^2y+O(y^2).
\]
It is strictly increasing for every finite $y>0$. Initially $r<r_-$.
At a first contact $r'=0$ and $r_-'>0$, impossible for a first zero
of $r-r_-$ approached from below. Hence the quadratic is positive at
$r(y)$, so $r'>0$ and $(\log b)''=-r'<0$. Finally
$r<r_-<2a/(1+\sqrt{1-4a})=\gamma$, whence
$(e^{\gamma y}b)'=(\gamma-r)e^{\gamma y}b>0$.
\end{proof}

The convolution theorem for log-concave functions
\cite{SW} now applies to any collection of complete pairs extended
by zero on the negative axis. For odd rank the unpaired density
$p_{1/2}$ is singular at zero. We need a separate argument for it.

\begin{lemma}\label{lem:earlytilt}
Suppose $B>0$ is nondecreasing and log-concave on $(0,\infty)$,
and $g\ge0$ is nonincreasing, positive on some initial interval, up to a null set, and integrable on each $(0,R)$. Extend both functions
by zero on the negative axis. Then $B*g$ is log-concave on $(0,\infty)$.
\end{lemma}
\begin{proof}
Put $g_j=\min(g,j)$ on the positive axis and $H_j=B*g_j$.
For fixed $v\ge0$, $B(x-v)/B(x)$ is nondecreasing in $x>0$.
It is zero for $x<v$, while for $x>v$ the forward increment
$\log B(x)-\log B(x-v)$ is nonincreasing by concavity.
Use right limits at endpoints. Consequently
\[
 \frac{H_j(x)}{B(x)}=\int_0^\infty \frac{B(x-v)}{B(x)}g_j(v)\,dv
\]
is nondecreasing. The derivative of the zero extension of $g_j$ is the
sum of $g_j(0+)\delta_0$ and a nonpositive measure on $(0,\infty)$.
Convolving with the locally bounded function $B$ shows that $H_j$ is
locally absolutely continuous and, almost everywhere,
\[
 \frac{H_j'(x)}{B(x)}
 =g_j(0+)-\int_{(0,\infty)}\frac{B(x-v)}{B(x)}\,(-dg_j(v)).
\]
The right side is nonincreasing. It is nonnegative almost everywhere,
since translating $B$ to the right in its argument increases its value
and hence $H_j$ is nondecreasing. Thus both factors in
\[
 (\log H_j)'=\frac{H_j'}{B}\,\frac{B}{H_j}
\]
have nonnegative nonincreasing representatives. Their product has this
property as well, so $\log H_j$ is concave. For fixed $x>0$ the limit
$H_j(x)\uparrow (B*g)(x)$ is finite, being bounded by
$B(x)\int_0^x g(v)\,dv$. Passage to this limit in the log-concavity
inequality completes the proof.
\end{proof}

\begin{proposition}\label{prop:earlylogconcave}
The density $f$ in \eqref{eq:earlyDir} is log-concave for every $\Phi\ge2$.
\end{proposition}
\begin{proof}
The even case follows from Lemma~\ref{lem:earlypair} and convolution.
For odd $\Phi\ge3$ select a pair with smallest parameter
$\gamma\le1/2$ among all pairs. Let $B$ be the density of the sum of
the paired variables multiplied by $e^{\gamma y}$. It is log-concave,
since the logarithm has changed by a linear function. Also
\[
 e^{\gamma y}(b_1*b_2)(y)
 =\big((e^{\gamma\,\cdot}b_1)*(e^{\gamma\,\cdot}b_2)\big)(y).
\]
Thus $B$ is the convolution of an increasing function from the selected
pair with nonnegative functions supported on the positive half-line.
It is nondecreasing by pointwise comparison under the integral.
The remaining tilted density is
\[
 g(y)=\pi^{-1}e^{(\gamma-1/2)y}(1-e^{-y})^{-1/2},\qquad y>0.
\]
Both factors are nonincreasing, and $g(y)=O(y^{-1/2})$ at zero.
Lemma~\ref{lem:earlytilt} shows that $B*g=e^{\gamma y}f(y)$ is log-concave.
Removing the exponential preserves log-concavity.
\end{proof}

\subsection{Boundary values and an exponential comparison}

For $\Phi\ge2$ set
\[
 \mathcal L(x)=\log x+U(x)-\ell,\qquad 0<\arg x<\pi .
\]
This specifies a logarithm of $Q$ in the upper half-plane. Fix $u>0$,
put $k(v)=(1-e^{-v})^{-1}$, and extend $f$ by zero on the negative
axis. Introduce two real numbers depending on $u$,
\[
 A=\operatorname{PV}\int_{\mathbb R} k(v) f(u+v)\,dv,\qquad
 B=\int_{\mathbb R}v k(v) f(u+v)\,dv .
\]
The latter is an ordinary integral. Indeed $vk(v)\to1$ at zero and
grows at most linearly for positive $v$, and $\mathbb E Y<\infty$.
It is strictly positive. In the variable $Y=u+v$, approaching
$x=e^u$ from above gives the denominator
$1-e^{-v}-i0\,e^{-u-v}$. The zero at $v=0$ has derivative one.
The Plemelj formula therefore gives
\[
 F(e^u+i0)=A+i\pi f(u),\qquad
 \mathbb E[Y K_{e^u+i0}(T)]=u(A+i\pi f(u))+B .
\]
The expectation on the left denotes a boundary value. Subtracting the
second identity divided by the first from $\log(e^u)=u$ gives
\begin{equation}\label{eq:earlytrace}
 \mathcal L(e^u+i0)=-\frac{B}{A+i\pi f(u)},\qquad
 \Im\mathcal L(e^u+i0)=\frac{\pi f(u)B}{A^2+\pi^2 f(u)^2}.
\end{equation}

\begin{lemma}\label{lem:earlycomparison}
For all $u>0$,
\[
 0<B<\frac{A^2+\pi^2 f(u)^2}{f(u)} .
\]
In particular $0<\Im\mathcal L(e^u+i0)<\pi$.
\end{lemma}
\begin{proof}
Choose $a\in(0,1)$ uniquely by $A=\pi f(u)\cot(\pi a)$.
The function $g(v)=f(u)e^{-av}$ matches both the value $f(u)$
at $v=0$ and the principal value $A$. To see the second assertion,
substitute $t=e^{-v}$, split at $t=1$, and invert $t$ on the upper part.
This gives
\begin{align*}
 \frac1{f(u)}\operatorname{PV}\int_{\mathbb R} k(v)g(v)\,dv
 &=\operatorname{PV}\int_0^\infty\frac{t^{a-1}}{1-t}\,dt
 =\int_0^1\frac{t^{a-1}-t^{-a}}{1-t}\,dt\\
 &=\psi(1-a)-\psi(a)=\pi\cot(\pi a).
\end{align*}
The coefficient of $1/v$ in $k(v)g(v)$ is independent of $a$,
so differentiation in $a$ removes the singularity. The tails after
differentiation decay exponentially, uniformly on compact subintervals
of $0<a<1$. Hence
\[
 \int_{\mathbb R} v k(v)g(v)\,dv
 =\pi^2 f(u)\csc^2(\pi a)
 =\frac{A^2+\pi^2f(u)^2}{f(u)} .
\]
It remains to compare the first moments. Put
$H(v)=k(v)(f(u+v)-g(v))$. The matching values at zero cancel the pole
so that $H$ is integrable, and the matching principal values give
$\int_{\mathbb R}H=0$. On $v>-u$ the function
$\phi(v)=\log f(u+v)-\log g(v)$ is concave by
Proposition~\ref{prop:earlylogconcave}, and $\phi(0)=0$. Thus its
secant slope $\phi(v)/v$ is nonincreasing through both sides of zero.
For $v\ne0$, $H(v)$ has the sign of this slope, because $k(v)$ has
the sign of $v$. Also $H(v)>0$ for $v<-u$. Consequently $H$ changes
sign only from positive to negative, and both signs occur on sets of
positive measure. Choosing any separating point $v_0$ gives
\[
 B-\int_{\mathbb R}vk(v)g(v)\,dv
 =\int_{\mathbb R}(v-v_0)H(v)\,dv<0.
\]
This proves the strict inequality.
\end{proof}

\subsection{From the boundary to a Hausdorff measure}

\begin{proposition}\label{prop:earlyPick}
For $\Phi\ge2$, $Q$ maps the upper half-plane into itself.
\end{proposition}
\begin{proof}
The function $V=\Im\mathcal L$ is positive harmonic by
Lemma~\ref{lem:earlyU}. Its boundary values are $\pi$ on the negative axis,
zero on $(0,1)$, and strictly between these two values on $(1,\infty)$
by Lemma~\ref{lem:earlycomparison}. In applying the Poisson formula one
must also exclude a singular boundary measure and a term supported at
infinity. Indeed the positive harmonic representation is
\[
 V(a+ib)=\beta b+\frac1\pi\int_{\mathbb R}
 \frac{b}{(a-t)^2+b^2}\,d\tau(t),\qquad b>0,\quad \beta\ge0 .
\]
Away from $0,1$, the boundary values are continuous up to the line,
by analyticity off the cut and the locally analytic density in the
Plemelj formula. Testing against a continuous function of compact
support in any such interval and sending $b\downarrow0$ identifies
$d\tau$ there with $V(t+i0)\,dt$. At $0$ the function $V$ is bounded
by the choice of $\arg x$ and analyticity of $U$. At $1$ boundedness
follows from the proof of Lemma~\ref{lem:earlyendpoint}. An atom at
either point would cause growth of order $1/b$ on approach along the
normal, so there are no remaining atoms.

To see that $\beta=0$, project $K_{iR}(T)$ onto the bisector of the
first quadrant. This yields
\[
 |F(iR)|\ge 2^{-1/2}\mathbb E|K_{iR}(T)|
 \ge\frac1{\sqrt{2(1+R^2)}} .
\]
Since $T>0$ almost surely and $\mathbb E Y<\infty$, dominated convergence
gives $\mathbb E[Y|K_{iR}(T)|]\to0$. Thus \eqref{eq:earlybeta} gives
\[
 0\le\beta\le V(iR)/R
 \le\frac{\pi}{2R}
 +\frac{\sqrt{2(1+R^2)}}R\mathbb E[Y|K_{iR}(T)|]\longrightarrow0 .
\]
The Poisson kernel has integral one, and the boundary density takes
values in $[0,\pi]$ with strict inequalities on a nonempty interval.
It follows that $0<V<\pi$ in the half-plane. Therefore
$\Im Q=e^{\Re\mathcal L}\sin V>0$.
\end{proof}

We record the elementary rank-one calculation separately. Here
$\mathbf N=(2)$, $C=4$ and $F(x)=(1-x)^{-1/2}$. With $\theta=x\,d/dx$
one has $((1-x)\theta-x/2)F=0$. For $n\ge1$,
\[
 n a_n h_n-(n-1/2)a_{n-1}h_{n-1}
 = n a_n\left(\frac1{n-1/2}-\frac1n\right)=\frac{a_{n-1}}{2n}.
\]
Consequently
\[
 (1-x)F\theta U=((1-x)\theta-x/2)G
 =\tfrac12\int_0^x F(t)\,dt=1-\sqrt{1-x}.
\]
Integration with $U(0)=0$ gives
\begin{equation}\label{eq:earlyrankone}
 U(x)=2\log\frac2{1+\sqrt{1-x}},\qquad
 Q(x)=\frac{1-\sqrt{1-x}}{1+\sqrt{1-x}},\qquad
 Z_{(2)}(q)=\frac{q}{(1+q)^2}.
\end{equation}
The square root is positive for $x<1$ and has negative imaginary part
in the upper half-plane. For $w=\sqrt{1-x}$ the imaginary part of the
displayed $Q$ is $-2\Im w/|1+w|^2$, also positive on the upper side
of the cut $x>1$.

\begin{proof}[Proof of Theorem~\ref{thm:pick}]
In every rank, $Q$ is a Pick function that extends holomorphically with
real values across $(-\infty,1)$. By the Herglotz representation and
its inversion formula, its representing measure $\sigma$ is supported
on $[1,\infty)$. Subtract $Q(0)=0$ to obtain
\begin{align}
 Q(x)&=b x+\int_{[1,\infty)}
       \left(\frac1{s-x}-\frac1s\right)d\sigma(s)\notag\\
 &=x\left(b+\int_{[1,\infty)}\frac{s^{-2}\,d\sigma(s)}{1-x/s}\right)
 =x\int_{[0,1]}\frac{d\mu_Q(t)}{1-xt}.\label{eq:earlyHaus}
\end{align}
Here $\mu_Q$ consists of $b\delta_0$, $b\ge0$, and the image of
$s^{-2}d\sigma(s)$ under $s\mapsto1/s$. Its mass is $Q'(0)=1/C$.
The continuous trace on $(1,\infty)$ gives
$d\sigma(s)=\pi^{-1}\Im Q(s+i0)\,ds$ there. The factor $s^{-2}$
cancels the Jacobian of the change to $t=1/s$. For $\Phi\ge2$,
$u=-\log t$ and $D_u=A^2+\pi^2 f(u)^2$, \eqref{eq:earlytrace} gives
\begin{equation}\label{eq:early_density}
 \frac{d\mu_Q}{dt}(t)=\frac1\pi\Im Q(1/t+i0)
 =\frac1\pi e^{-AB/D_u}
 \sin\left(\frac{\pi f(u)B}{D_u}\right)>0\quad(0<t<1).
\end{equation}
For rank one the first equality and \eqref{eq:earlyrankone} give
$2\sqrt{t(1-t)}/\pi$.

Finiteness of $Q(1-)$ excludes an atom at $t=1$.
To exclude $b>0$, first observe that
\[
 R F(-R)=\mathbb E\frac{R}{1+RT}\uparrow\mathbb E[1/T]=\infty,
 \qquad R\mathbb E[K_{-R}(T)\mathbf 1_{\{Y\le M\}}]\le e^M.
\]
The divergence follows already from one beta factor at zero. Under
the probability law with density $K_{-R}(T)/F(-R)$ relative to the
original law, $\mathbb P_R(Y\le M)\to0$ for every fixed $M$.
Thus $\mathbb E_R Y\ge M\mathbb P_R(Y>M)$ implies
$\mathbb E_R Y\to\infty$. By \eqref{eq:earlybeta},
$U(-R)=\ell-\mathbb E_R Y\to-\infty$. On the other hand,
\eqref{eq:earlyHaus} and bounded convergence give
$b=\lim_{R\to\infty}Q(-R)/(-R)=0$. This proves absolute continuity
on the full interval.

For $m\ge d+1$ expand $(x-1)^d$ and extract coefficients in
\eqref{eq:earlyHaus}. At each $t$ the resulting sum is
\[
 \sum_{j=0}^d(-1)^{d-j}\binom dj t^{m-1-j}
 =t^{m-1-d}(1-t)^d .
\]
Its integral is strictly positive. For the initial range
$1\le m\le d+1$, put $k=m-1$ and substitute $x=-w$. Then
\begin{align*}
 (-1)^{d-k}[x^m](x-1)^d Q(x)
 &=\int_0^1[w^k]\frac{(1+w)^d}{1+tw}\,d\mu_Q(t)\\
 &=\int_0^1\sum_{j=0}^k (1-t)^j
      \binom{d-1-j}{k-j}\,d\mu_Q(t)>0 .
\end{align*}
Indeed the rational function in the first line equals
$(1+w)^{d-1}\sum_{j\ge0}((1-t)w/(1+w))^j$.
All coefficients used in the second line are nonnegative, including
$\binom{-1}{0}=1$ when $k=j=d$, and the summand $j=k$ is positive in
the interior. Finally the substitution $x=Cz$ multiplies each
coefficient of degree $m$ by $C^m>0$.
\end{proof}

\subsection{Univalence and moment minors}

\begin{corollary}\label{cor:earlyunivalence}
The function $Q$ is univalent on $\Re x<1$ and $Q'(x)>0$ for real $x<1$.
\end{corollary}
\begin{proof}
For distinct $x,y$ in that half-plane,
\[
 \frac{Q(x)-Q(y)}{x-y}
 =\int_0^1\frac{d\mu_Q(t)}{(1-tx)(1-ty)}.
\]
Both reciprocal factors have arguments in $(-\pi/2,\pi/2)$.
If the two imaginary parts have the same weak sign with at least one
nonzero, the product has strictly positive or strictly negative imaginary
part for every $0<t<1$. If the signs are opposite the product has
positive real part. For real $x,y$ it is positive. In each case the
integral cannot vanish. On the real interval differentiation gives
$Q'(x)=\int_0^1(1-tx)^{-2}\,d\mu_Q(t)>0$.
\end{proof}

\begin{corollary}\label{cor:earlyminors}
Let $M_j^{(d)}=\int_0^1t^j(1-t)^d\,d\mu_Q(t)$ for $j,d\ge0$.
For any two strictly increasing lists $r_i,s_i$ of nonnegative integers,
$1\le i\le l$, one has $\det(M_{r_i+s_j}^{(d)})_{i,j=1}^l>0$.
\end{corollary}
\begin{proof}
Expand the determinant, using one integration variable per row.
Symmetrizing the resulting integral in the $l$ variables gives
\[
 \det(M_{r_i+s_j}^{(d)})
 =\frac1{l!}\int_{(0,1)^l}
 \det(t_j^{r_i})\det(t_j^{s_i})\prod_{j=1}^l(1-t_j)^d\,d\mu_Q(t_j).
\]
The product of determinants is symmetric. The integral divided by $l!$
therefore equals the integral over $0<t_1<\cdots<t_l<1$.
Each generalized Vandermonde is strictly positive there. Indeed, if
one vanished, a nonzero polynomial with at most $l$ monomials would
have $l$ distinct positive roots, contradicting Descartes' rule of signs.
The sign is constant on this connected simplex. Taking $t_j=\epsilon^{l+1-j}$
as $\epsilon\downarrow0$, the diagonal term has the unique least exponent
of $\epsilon$ by strict rearrangement, and its sign is positive.
The simplex has positive measure by \eqref{eq:early_density} and its
rank-one counterpart.
\end{proof}

\section{Strict alternation in ranks one through three}\label{sec:low}

If $d>2$, the involution $a\mapsto d-a$ pairs the reduced residues,
so $\varphi(d)$ is even. The product formula for $\varphi$ gives
$\varphi(d)=2$ precisely for $d=3,4,6$. Up to permutation the nine
tuples in question are therefore
\[
 (2),\qquad \mathbf T\in\mathcal T=\{(2,2),(3),(4),(6)\},
 \qquad (2,\mathbf T)\quad(\mathbf T\in\mathcal T).
\]
Put $P_{\mathbf N}(t)=-Z_{\mathbf N}(-t)$, so the desired conclusion
is strict positivity in every degree $m\ge1$. The first case follows
from $P_{(2)}=t/(1-t)^2=\sum_{m\ge1}m t^m$ by
\eqref{eq:earlyrankone}. For rank two we recall the modular identities
from \cite[\S9]{KR} in the variable $q$ with $Z_{\mathbf N}'(0)=1$.
All subsequent sign estimates are formal power series arguments.

\subsection{A coefficient comparison}

\begin{lemma}\label{lem:earlyrecip}
Let $A=1-at+\sum_{j\ge2}A_jt^j$, $a>0$, $\alpha\ge1$. Suppose $R>0$
satisfies
\begin{equation}\label{eq:earlyreccrit}
 a-\alpha\sum_{j\ge2}|A_j|R^{1-j}\ge R .
\end{equation}
Then $A^{-\alpha}=\sum_{n\ge0}d_nt^n$ satisfies $d_0=1$ and
$d_n\ge R d_{n-1}>0$ for $n\ge1$. For $B=\sum_{j\ge0} B_jt^j$
with convergent sums on the right, one has
\begin{align}
 [t^n]B A^{-\alpha}
 &\ge d_n\left(B_0-\sum_{j\ge1}|B_j|R^{-j}\right)
      &&(n\ge0), \label{eq:earlyrec0}\\
 [t^n]B A^{-\alpha}
 &\ge B_0 d_n+d_{n-1}\left(B_1-\sum_{j\ge2}|B_j|R^{1-j}\right)
      &&(n\ge1).\label{eq:earlyrec1}
\end{align}
\end{lemma}
\begin{proof}
From $A(A^{-\alpha})'=-\alpha A'A^{-\alpha}$, the coefficient of
$t^{n-1}$ gives
\[
 n d_n=(n+\alpha-1)a d_{n-1}
        -\sum_{j=2}^n(n+(\alpha-1)j)A_jd_{n-j}.
\]
Assuming the growth estimate through $n-1$ gives
$0<d_{n-j}\le R^{1-j}d_{n-1}$ for $1\le j\le n$.
The coefficient $(n+(\alpha-1)j)/n$ is at most $\alpha$ and the
factor on $a d_{n-1}$ after division by $n$ is at least one.
Thus \eqref{eq:earlyreccrit} closes the induction, including the empty
sum at $n=1$. In $\sum_{j=0}^nB_jd_{n-j}$, retain the constant term
and bound the others by $|B_j|R^{-j}d_n$ in absolute value for
\eqref{eq:earlyrec0}. Keeping the linear term too, and measuring the
remaining terms in units of $d_{n-1}$, gives \eqref{eq:earlyrec1}.
\end{proof}

\subsection{The tuples \texorpdfstring{$(2,2)$ and $(4)$}{(2,2) and (4)}}

Use the theta convention
\[
 \theta_2(q)=\sum_{j\in\mathbb Z}q^{(j+1/2)^2},\qquad
 \theta_3(q)=\sum_{j\in\mathbb Z}q^{j^2},\qquad
 \lambda(q)=\theta_2(q)^4/\theta_3(q)^4 .
\]
The two formulas in \cite[(9.8)]{KR} give
\[
 Z_{(2,2)}(q)=\frac{\lambda(q)}{16}
 =q\prod_{n\ge1}\frac{(1-q^{4n})^8}{(1-(-q)^n)^8}.
\]
Substitution of $q=-t$ cancels precisely the denominator factors
whose indices are divisible by four. Hence
\[
 L(t):=P_{(2,2)}(t)
 =t\prod_{\substack{n\ge1\\4\nmid n}}(1-t^n)^{-8}.
\]
Only finitely many factors affect each coefficient. Each factor has
nonnegative coefficients, and the factor for $n=1$ alone contributes
$\binom{m+6}{7}>0$ in degree $m$ after multiplication by $t$.
Dividing the first expression for $Z_{(4)}$ in \cite[(9.6)]{KR}
by $\theta_3^8$ in numerator and denominator gives
\[
 Z_{(4)}=\frac{\lambda}{16(1+\lambda)^2},\qquad
 P_{(4)}=\frac{L}{(1-16L)^2}
 =\sum_{j\ge0}(j+1)16^j L^{j+1}.
\]
The term $j=0$ is strictly positive in every positive degree, and all
other terms have nonnegative coefficients.

\subsection{The tuple \texorpdfstring{$(3)$}{(3)} and the hexagonal norm}

Set
\[
 S(q)=\theta_3(q)\theta_3(q^3)+\theta_2(q)\theta_2(q^3)
     =\sum_{n\ge0}r(n)q^n .
\]
The two products count, respectively, pairs of even integers and pairs
of odd integers satisfying $u^2+3v^2=4n$. Thus $r(0)=1$ and $r(1)=6$,
the latter from $(\pm2,0)$ and $(\pm1,\pm1)$. Reduction modulo three
shows $r(3n+2)=0$. Moreover $r(3n)=r(n)$ because
$(u,v)\mapsto(-3v,u)$ multiplies the norm by three and preserves equal
parity. If $U^2+3V^2=12n$ then $3\mid U$ and the inverse is
$(V,-U/3)$, which still has equal parity. Splitting by residues modulo
three now gives the formal identity
\[
 S(q^{1/3})=S(q)+6 q^{1/3}T(q),\qquad
 T(q)=\sum_{k\ge0}\frac{r(3k+1)}6 q^k,\qquad T(0)=1 .
\]
The theta expression following \cite[(9.4), p.~225]{KR} becomes
\[
 Z_{(3)}(q)=\frac{\big(S(q^{1/3})-S(q)\big)^3}{216 S(q)^3}
           =q\left(\frac{T(q)}{S(q)}\right)^3 .
\]
This computation removes fractional powers before the sign substitution.

There are at most $2\lfloor2\sqrt{n/3}\rfloor+1$ choices of $v$, and
at most two choices of $u$ for each $v$. Therefore
$r(n)\le8\sqrt{n/3}+2\le6n$ for $n\ge2$, since
$8/\sqrt6+1<6$. The bound $r(n)\le6n$ also holds at $n=1$.
For $k\ge1$, using $3k+1\le4k^2$ gives
\[
 r(3k+1)\le8\sqrt{(3k+1)/3}+2\le(16/\sqrt3+2)k<12k.
\]
Apply Lemma~\ref{lem:earlyrecip} with $A=S(-t)$, $\alpha=1$ and $R=5$.
Since $r(2)=0$, the tail in \eqref{eq:earlyreccrit} satisfies
\[
 \sum_{k\ge2}r(k)5^{1-k}
 \le6\sum_{k\ge3} k5^{1-k}
 =6\left((1-1/5)^{-2}-1-2/5\right)=39/40 .
\]
Thus $6-39/40=201/40>5$. Writing $B=T(-t)$ gives
\[
 \sum_{k\ge1}|B_k|5^{-k}\le 2\sum_{k\ge1}k5^{-k}
 =\frac{2/5}{(1-1/5)^2}=\frac58 .
\]
Equation~\eqref{eq:earlyrec0} yields
$[t^n](B/A)\ge3d_n/8>0$ for every $n\ge0$. Consequently
$P_{(3)}(t)=t(B/A)^3$ has all the required signs.

\subsection{The tuple \texorpdfstring{$(6)$}{(6)} and Eisenstein series}

Let $\sigma_s(k)=\sum_{d\mid k}d^s$ and use
\[
 E_4(q)=1+240\sum_{k\ge1}\sigma_3(k)q^k,\qquad
 E_6(q)=1-504\sum_{k\ge1}\sigma_5(k)q^k .
\]
In the notation of \cite[(9.3), (9.7)]{KR},
\[
 J=\frac{E_4^3}{E_4^3-E_6^2},\qquad
 Z_{(6)}(1-432Z_{(6)})=\frac1{1728 J}.
\]
Completing the square yields
\[
 (1-864 Z_{(6)})^2=1-1728Z_{(6)}(1-432Z_{(6)})
 =1-\frac1J=\frac{E_6^2}{E_4^3}.
\]
The square root with constant coefficient one is unique over
$\mathbb Q[[q]]$. Hence
\[
 P_{(6)}(t)=\frac{E_6(-t)E_4(-t)^{-3/2}-1}{864}.
\]
For $k\ge1$ use $\sigma_s(k)\le k^{s+1}$ and $k\le2^{k-1}$.
With $A=E_4(-t)$, $\alpha=3/2$ and $R=200$ one obtains
\[
 \sum_{k\ge2}\sigma_3(k)200^{1-k}
 \le\sum_{k\ge2}(16/200)^{k-1}=\frac2{23},\qquad
 240-360\cdot\frac2{23}=\frac{4800}{23}>200 .
\]
This verifies \eqref{eq:earlyreccrit}. For $B=E_6(-t)$ we have
$B_0=1$, $B_1=504$, and
\[
 \sum_{k\ge2}|B_k|200^{1-k}
 \le504\sum_{k\ge2}(64/200)^{k-1}=504\cdot\frac8{17}<504.
\]
Keeping the positive linear term in \eqref{eq:earlyrec1} proves
$[t^n]B A^{-3/2}>0$ for $n\ge1$. Subtracting one affects only degree zero.

\subsection{A uniform quadratic pullback for rank three}

The four rank-three formulas in \cite[\S9.3]{KR} have a common
normalization. We derive it here to make the passage to the logarithmic
solutions explicit.

\begin{lemma}\label{lem:earlyrankthree}
For $\mathbf T\in\mathcal T$,
\[
 Z_{(2,\mathbf T)}(q)=Z_{\mathbf T}(q)-C_{\mathbf T} Z_{\mathbf T}(q)^2,
 \qquad (C_{(2,2)},C_{(3)},C_{(4)},C_{(6)})=(16,27,64,432).
\]
\end{lemma}
\begin{proof}
Write $a,1-a$ for the parameters of $\mathbf T$, $d=a(1-a)$ and
$C_0=C_{\mathbf T}$. In the variable $x=C_0 z$ the two functions
$F(x)$ and $F(x)\log(x/C_0)+G(x)$ solve
\[
 x(1-x)y''+(1-2x)y'-d y=0 .
\]
Indeed, in Euler notation the equation is
$\theta^2 y=x(\theta+a)(\theta+1-a)y$. Equating coefficients gives
the recurrence for $a_n$ in the analytic solution. The terms without
$\log x$ in the second solution give
\[
 h_n-h_{n-1}=(n-1+a)^{-1}+(n-a)^{-1}-2/n.
\]
For the quadratic change $X=4x(1-x)$ take the inverse branch
$x=(1-\sqrt{1-X})/2$. Substituting $y(x)=H(X)$ uses
$X'=4(1-2x)$, $(X')^2=16(1-X)$ and $X''=-8$.
After division by four the equation becomes
\[
 X(1-X)H''+(1-3X/2)H'-(d/4)H=0 .
\]
Write it as $H''+P H'+R H=0$. If $H_1,H_2$ are any two solutions,
$V=H_1H_2$ satisfies $V''=-PV'-2RV+2H_1'H_2'$.
Differentiating and using
$(H_1'H_2')'=-2P H_1'H_2'-R V'$ gives
\[
 V'''+3P V''+(P'+2P^2+4R)V'+(2R'+4PR)V=0 .
\]
With $P=(1-3X/2)/(X(1-X))$ and $R=-d/(4X(1-X))$, the last two
coefficients simplify to $(1-(3+d)X)/(X^2(1-X))$ and
$-d/(2X^2(1-X))$, respectively. Multiplication by $X^3(1-X)$ now gives
\[
 \left[\Theta^3-X(\Theta+1/2)(\Theta+a)(\Theta+1-a)\right]V=0,
 \qquad \Theta=X\,d/dX .
\]
This is the equation for the augmented tuple in the scaled variable
$X=4C_0 z_{\rm new}$.

Choose $H_1=F(x(X))$ and
$H_2=H_1\log(x(X)/C_0)+G(x(X))$. Then $H_1^2$ has constant term one,
and the logarithmic normalization follows from
\[
 H_1H_2-H_1^2\log(X/(4C_0))
 =H_1G(x(X))-H_1^2\log(1-x(X)).
\]
The right side is analytic with constant term zero. The rank-three
equation determines the analytic solution uniquely from its constant
term, since the multiplier of its $X^n$ coefficient is $n^3$ for
$n\ge1$. Two logarithmic solutions with the same logarithmic part
differ by an analytic one, so the zero constant term also fixes the
second solution uniquely. Thus the exponential of $H_1H_2/H_1^2$
gives both canonical coordinates. Equating their inverses gives
$z_{\rm new}=X/(4C_0)=(x/C_0)(1-x)=z-C_0z^2$.
\end{proof}

It follows that $P_{(2,\mathbf T)}=P_{\mathbf T}+C_{\mathbf T}P_{\mathbf T}^2$,
which has positive coefficients in all positive degrees. This proves
the first line of Theorem~\ref{thm:signs}. As a normalization check,
the supplement compares the formulas with an independent Lagrange
inversion in the first $64$ degrees of all nine tuples, a total of
$576$ coefficient comparisons.

\section{Lagrange inversion on a slit domain}\label{sec:lag}

The following two consequences of inversion separate the coefficient
estimate from the question of analytic continuation. In \eqref{eq:scalenorm}
the inverse germ of $Q$ is $CZ$. Hence for $n\ge1$
\begin{equation}\label{eq:earlyLag}
 b_n=\frac{C^{n-1}}n[x^{n-1}]e^{-nU(x)}
     =\frac1{2\pi i Cn}\oint_\Gamma Q(x)^{-n}\,dx .
\end{equation}
For example, start with the Cauchy integral of $Z(q)q^{-n-1}$ around
zero and substitute $q=Q(x)$. On a small positively oriented circle,
\[
 \oint x Q(x)^{-n-1}Q'(x)\,dx
 =-\frac1n\oint x\,d(Q(x)^{-n})
 =\frac1n\oint Q(x)^{-n}\,dx.
\]
Expanding $Q^{-n}=C^n x^{-n}e^{-nU}$ gives the coefficient formula.
Since $F$ has no zeros in $\Omega$ and $Q$ vanishes only at zero
there, the contour can be deformed in $\Omega$ while preserving its
index around zero.

\begin{proposition}\label{prop:earlyjump}
Let $\Phi\ge4$. Suppose the limiting contour $\Gamma$ traverses both
sides of $[1,1+\delta]$, and the remaining arcs have total length
at most $L_\Gamma$ with $\log|Q/\rho|\ge\epsilon>0$. On the upper side
write
\[
 A(v)+iB(v)=\log(1+v)+U(1+v+i0)-h,\qquad
 I_n=\int_0^\delta e^{-nA(v)}\sin(nB(v))\,dv .
\]
Then
\begin{equation}\label{eq:earlyjump}
 b_n=\frac{\rho^{-n}}{2\pi Cn}\big(-2 I_n+E_n\big),\qquad
 E_n\in\mathbb R,\qquad |E_n|\le L_\Gamma e^{-\epsilon n}.
\end{equation}
In particular $2 I_n>L_\Gamma e^{-\epsilon n}$ implies $b_n<0$.
\end{proposition}
\begin{proof}
To take the contour limit for fixed $n$, use the continuity of the
traces on compact subintervals of the open cut. At the endpoint $1$
the value $Q\to\rho>0$ from Lemma~\ref{lem:earlyendpoint} bounds the
integrand, so a shrinking circular indentation contributes $o(1)$.
The upper side is traversed from $1$ to $1+\delta$, and the lower side
in the opposite direction. Their sum after multiplication by $\rho^n$
is
\[
 \int_0^\delta e^{-nA(v)}
     \big(e^{-inB(v)}-e^{inB(v)}\big)\,dv=-2i I_n .
\]
The remaining integral times $1/i$ is real by \eqref{eq:earlyLag}
and is at most $L_\Gamma e^{-\epsilon n}$ in absolute value.
\end{proof}

\begin{proposition}\label{prop:earlycont}
Let $\Phi\ge4$ and suppose the finitely many compact parametrized arcs
of a limiting contour for \eqref{eq:earlyLag} carry continuous traces of
$Q$ with $|Q|\ge\rho$. If equality implies $Q=\rho$, the radius of $Z$
is at least $\rho$ and $Z$ extends holomorphically across every point
of $|q|=\rho$ except possibly $q=\rho$.
\end{proposition}
\begin{proof}
For $|q|\le r<\rho$, summing \eqref{eq:earlyLag} after multiplication
by $nq^{n-1}$ gives
\begin{equation}\label{eq:earlycont}
 C Z'(q)=\frac1{2\pi i}\int_\Gamma
   \sum_{n\ge1}\frac{q^{n-1}}{Q(x)^n}\,dx
   =\frac1{2\pi i}\int_\Gamma\frac{dx}{Q(x)-q}.
\end{equation}
The geometric series converges uniformly because $|q/Q(x)|\le r/\rho$.
If $|q_0|=\rho$ and $q_0\ne\rho$, the image of the contour, including
both traces, is compact and omits $q_0$. Its positive distance from $q_0$
gives a disk of holomorphy for the last integral. A local primitive
matching $Z$ at a point in the overlap yields the claimed continuation.
\end{proof}

\section{Rank four and the logarithmic singularity}\label{sec:four}

In rank four the linear approximation to $Q$ at the endpoint is replaced
by a logarithmic term. We will bound that term and the phase separately.
The proof uses two estimates on a single contour, one for its boundary
values on the slit and one for its other arcs. We give the interval
construction of both estimates and then the sign and asymptotic arguments.

\subsection{The fourteen tuples and the contour}

The condition $\varphi(N)\le4$ restricts the prime factors of $N$ to
$2,3,5$, of exponents at most $3,1,1$. Filtering these products gives
\[
 \begin{array}{c|ccc}
 \varphi(N)&1&2&4\\ \hline
 N&2&3,4,6&5,8,10,12 .
 \end{array}
\]
The partitions $4$, $2+2$, $2+1+1$, $1+1+1+1$ contribute $4,6,3,1$
tuples, respectively. Table~\ref{tab:earlycut} lists them all.

Take $\delta=1/50$ in Proposition~\ref{prop:earlyjump}. The upper
exterior arc starts with the straight segment in $x$ from $1.02$ to
$1/(.98-.02i)$. We call this segment the bridge. It is followed by
the images under $x=1/w$ of the four line segments with successive
vertices
\begin{equation}\label{eq:earlyvertices}
 .98-.02i,\qquad .75-.25i,\qquad .25-.2i,\qquad -.2i,\qquad -.2 .
\end{equation}
The lower arc is the reflected path traversed backwards. The upper
path stays in $\Im x>0$ except at its real endpoints, and the continuous
argument of $x$ increases in total from zero to $\pi$. Reflection
therefore gives index one around zero. Together with the two sides
of the slit this gives an admissible limiting contour. The bridge
has length less than one. On the four segments we have $|dx|=|dw|/|w|^2$.
The first three have $|w|\ge .75,.2,.2$, respectively, and on the last
one $|w|^2\ge .02$ by direct minimization. Consequently
\[
 L_\Gamma\le2\left(1+\frac{.46}{.75^2}+
           \frac{.55}{.2^2}+\frac{.25}{.2^2}+\frac{.4}{.02}\right)<100.
\]

\begin{proposition}[Bounds on the two sides of the cut]\label{prop:earlycut}
For $0<v\le1/49$ the entries of Table~\ref{tab:earlycut} satisfy
\begin{equation}\label{eq:earlycut}
 \begin{aligned}
 a_-\log(1/v)+d_-&<A(v)/v<a_+\log(1/v)+d_+,\\
 b_-&<B(v)/v<b_+ .
 \end{aligned}
\end{equation}
All displayed decimal endpoints are rational numbers.
\end{proposition}

\begin{table}[tbp]
\centering\small
\caption{Certified lower and upper bounds in \eqref{eq:earlycut}.
The range $v\le1/49$ includes the whole slit used for inversion.}
\label{tab:earlycut}
\begin{tabular}{@{}lrrrrrr@{}}\toprule
Tuple & $a_-$ & $a_+$ & $d_-$ & $d_+$ & $b_-$ & $b_+$\\\midrule
$(2,2,2,2)$ & 0.4422 & 0.4595 & 0.7488 & 1.1725 & 1.3787 & 1.4435\\
$(2,2,3)$ & 0.4288 & 0.4449 & 0.7786 & 1.1949 & 1.3380 & 1.3975\\
$(2,2,4)$ & 0.4116 & 0.4262 & 0.8159 & 1.2231 & 1.2857 & 1.3388\\
$(2,2,6)$ & 0.3868 & 0.3993 & 0.8681 & 1.2637 & 1.2099 & 1.2544\\
$(3,3)$ & 0.4118 & 0.4267 & 0.8070 & 1.2095 & 1.2861 & 1.3403\\
$(3,4)$ & 0.3903 & 0.4037 & 0.8419 & 1.2311 & 1.2202 & 1.2681\\
$(3,6)$ & 0.3597 & 0.3711 & 0.8899 & 1.2614 & 1.1260 & 1.1657\\
$(4,4)$ & 0.3637 & 0.3756 & 0.8734 & 1.2400 & 1.1379 & 1.1797\\
$(4,6)$ & 0.3264 & 0.3363 & 0.9155 & 1.2569 & 1.0223 & 1.0563\\
$(6,6)$ & 0.2806 & 0.2886 & 0.9482 & 1.2474 & 0.8795 & 0.9064\\
$(5)$ & 0.3888 & 0.4018 & 0.8541 & 1.2469 & 1.2158 & 1.2621\\
$(8)$ & 0.3541 & 0.3648 & 0.9104 & 1.2841 & 1.1090 & 1.1460\\
$(10)$ & 0.3143 & 0.3233 & 0.9438 & 1.2852 & 0.9854 & 1.0156\\
$(12)$ & 0.3450 & 0.3548 & 0.9388 & 1.3140 & 1.0813 & 1.1146\\
\bottomrule\end{tabular}
\end{table}

\subsection{Density estimates for the cut}

Put $r=1-T$, $y=-\log(1-r)$, and let $p_T$ be the density of $T$.
Since $dr/dy=e^{-y}$ for $r=1-e^{-y}$, we have
$p_T(1-r)=e^y f(y)$. Define $P(r)=p_T(1-r)/r$. Equation~\eqref{eq:earlyDir}
with $s=\Phi/2=2$ gives
\begin{equation}\label{eq:earlyPr}
 \begin{aligned}
 P(r)&=D\,\frac yr\,e^y\,\mathcal B(y),\qquad F_*=\int_0^1 P(r)\,dr,\\
 \mathcal B(y)&=\mathbb E\left[
 e^{-yW/2}\prod_{i=1}^4
 \left(\frac{yS_i/2}{\sinh(yS_i/2)}\right)^{\alpha_i}\right],
 \qquad W=\sum_i\alpha_i S_i .
 \end{aligned}
\end{equation}
In particular $P(0)=D$ by continuity. Set
$\gamma=\min_i\alpha_i$, $\beta=\max_i\alpha_i$ and
\[
 \mu_1=\tfrac12\sum_i\alpha_i(1-\alpha_i),\qquad
 \kappa=\tfrac16\sum_i\alpha_i(1-\alpha_i)(2-\alpha_i).
\]
Incrementing the $i$th parameter in the Dirichlet integral once or twice
gives $\mathbb E S_i=(1-\alpha_i)/2$ and
$\mathbb E S_i^2=(1-\alpha_i)(2-\alpha_i)/6$.
Hence $\mathbb E W=\mu_1$ and $\mathbb E\sum_i\alpha_i S_i^2=\kappa$.

\begin{lemma}\label{lem:earlydensity}
For all $y\ge0$,
\begin{equation}\label{eq:earlyB}
 -\frac{\mu_1y}{2}-\frac{\kappa y^2}{24}
 \le\log\mathcal B(y)\le
 \min\left(-\frac{\gamma y}{2},
      -\frac{\mu_1 y}{2}+\frac{(\beta-\gamma)^2 y^2}{32}\right).
\end{equation}
If $\eta=1/10$ and $0\le r\le\eta$, then
\begin{equation}\label{eq:earlyPlocal}
 D\le P(r)\le P_{\max}:=\frac{D}{(1-\eta)^2},
 \qquad 0\le P'(r)\le\frac{2P(r)}{1-r}.
\end{equation}
\end{lemma}
\begin{proof}
The inequality $1\le\sinh t/t\le e^{t^2/6}$ follows by comparing
power series, since $(2j+1)!\ge6^j j!$ by induction. Apply the lower
bound $\log\mathbb E X\ge\mathbb E\log X$ to the integrand in
\eqref{eq:earlyPr}. The linear term gives $-\mu_1 y/2$ and the
hyperbolic factors give at least $-y^2\kappa/24$. For the upper bounds
drop those factors, which are at most one, and use $W\in[\gamma,\beta]$.
The first bound is immediate. For the second define
$H(t)=\log\mathbb E e^{t(W-\mu_1)}$. We have $H(0)=H'(0)=0$ and
$H''(t)=\operatorname{Var}_t(W)$ under exponential tilting.
This variance is at most $(\beta-\gamma)^2/4$ by measuring the squared
distance from the midpoint of the interval. Integrating twice gives
$H(-y/2)\le(\beta-\gamma)^2y^2/32$.

For the derivative bound, the logarithmic derivative of the factor
$L_{\alpha_i}(yS_i)$ in \eqref{eq:earlyDir} is
\[
 -\alpha_i S_i\left(\frac12+\frac12\coth u-\frac1{2u}\right),
 \qquad u=yS_i/2 .
\]
For $u>0$ one has $0\le\coth u-1/u\le1$, by $\tanh u\le u$ and
$e^{2u}\ge1+2u$. Thus the logarithmic derivative of
$e^y\prod_iL_{\alpha_i}(yS_i)$ lies between $1-W\ge0$ and $1$.
Integration preserves the inequalities for the function and its
derivative. Moreover,
\[
 \frac yr=\int_0^1\frac{dt}{1-rt},\qquad
 0\le\frac{d}{dr}\frac yr
 =\int_0^1\frac{t\,dt}{(1-rt)^2}\le\frac1{1-r}\frac yr .
\]
Using $dy/dr=1/(1-r)$ gives $0\le P'/P\le2/(1-r)$. Integration from
zero with $P(0)=D$ proves \eqref{eq:earlyPlocal}.
\end{proof}

\subsection{Subtraction at the moving pole}

Write
\[
 a=\frac{v}{1+v},\qquad
 d(r)=\ell-h+\log(1-r),\qquad K(r)=(1-r)d(r)P(r).
\]
Here $a$ is the position of the moving pole, distinct from the bounds
$a_\pm$. Since $F_*h=G(1)$, \eqref{eq:earlybeta} gives
$\int_0^1d(r)P(r)\,dr=0$. For $H=P,K,dP$, with $dP$ denoting the pointwise product, define
\[
 \mathcal R_H(a)=\operatorname{PV}\int_0^1\frac{H(r)}{r-a}\,dr
                   +i\pi H(a).
\]
Consider the upper trace at $x=1+v+i0$. Then
\begin{equation}\label{eq:earlytraces}
 S=xF(x)=F_*+a\mathcal R_P(a),\qquad
 I=x(G(x)-hF(x))=v\mathcal R_K(a),\qquad U(x)-h=I/S .
\end{equation}
Indeed $x/(1-xT)=1/(r-a-i0)$ and
$r/(r-a)=1+a/(r-a)$. The zero integral of the product $d(r)P(r)$
also gives
\[
 I=a\,\mathcal R_{dP}(a),\qquad
 \mathcal R_K(a)=(1-a)\mathcal R_{dP}(a),\qquad a/(1-a)=v .
\]
The two algebraic identities hold for the principal values and the
imaginary parts separately.

As $a\le1/50<\eta$, subtract $H(a)$ on $[0,\eta]$ to isolate the
logarithm explicitly. We get
\begin{align}
 \Re\mathcal R_H(a)&=H(a)\log(1/v)+e_H(a),\label{eq:earlyreg}\\
 e_H(a)&=H(a)\log((\eta-a)(1+v))
        +\int_0^\eta\frac{H(r)-H(a)}{r-a}\,dr
        +\int_\eta^1\frac{H(r)}{r-a}\,dr .\notag
\end{align}
The logarithm comes from
$\log((\eta-a)/a)=\log(1/v)+\log((\eta-a)(1+v))$.
The local difference integral for $P$ is enclosed in
$[0,2\eta P_{\max}/(1-\eta)]$ by \eqref{eq:earlyPlocal}.
For $K$ we use $d(\eta)>0$, verified below, and
\[
 K'=d(r)(1-r)P'-(d(r)+1)P .
\]
Since $0\le(1-r)P'\le2P$, the last expression is between
$-(d(r)+1)P$ and $(d(r)-1)P$. Hence the absolute value of the
difference integral for $K$ is at most $\eta(\ell-h+1)P_{\max}$.

The tail integral involving $P$ can converge slowly when $\gamma$ is
small. One factor of $1-r$ is gained from the identity
\begin{equation}\label{eq:earlytail}
 \int_\eta^1\frac{P(r)}{r-a}\,dr=
 \frac{F_*-\int_0^\eta P(r)\,dr+
             \int_\eta^1\frac{(1-r)P(r)}{r-a}\,dr}{1-a}.
\end{equation}
To verify it, multiply by $1-a=(r-a)+(1-r)$ inside the integral.
The subtracted integral lies between $\eta D$ and $\eta P_{\max}$.
Both remaining tails now use the same basic weight. For $y=-\log(1-r)$
we have $dr=e^{-y}\,dy$, so their integrands in $y$ are
\[
 \frac{e^{-2y}P(1-e^{-y})}{1-e^{-y}-a}
 \quad\text{and}\quad
 (\ell-h-y)\frac{e^{-2y}P(1-e^{-y})}{1-e^{-y}-a}.
\]
For $y\ge40$, $r>.99$ and $r-a>.97$. Also $P(r)\le D y e^y/r$
by \eqref{eq:earlyPr} and $0<\ell-h<40$. Integration by parts gives
the respective bounds for the absolute remainders
\[
 \frac{D(40+1)e^{-40}}{.99\cdot .97},
 \qquad
 \frac{D(40^2+2\cdot40+2)e^{-40}}{.99\cdot .97}.
\]
The first remainder is nonnegative.

\subsection{Interval evaluation of the boundary constants}

\begin{proof}[Proof of Proposition~\ref{prop:earlycut}]
For clarity, we give the precise intervals and finite partitions used
to certify the inequalities. For every $j\ge1$, log-convexity gives
\[
 \frac{\Gamma(j+\alpha)}{\Gamma(j+1)}
 \le\frac{\Gamma(j)^{1-\alpha}\Gamma(j+1)^\alpha}{\Gamma(j+1)}
 =j^{\alpha-1}.
\]
Multiplying over all four parameters shows $a_j\le D j^{-2}$.
For $F_N=\sum_{j=0}^N a_j$ and $G_N=\sum_{j=0}^N a_jh_j$ it follows that
\begin{equation}\label{eq:earlyendpointbounds}
 0\le F_*-F_N\le D/N,\qquad 0\le G(1)-G_N\le\ell D/N .
\end{equation}
At $N=4096$ these intervals and $h=G(1)/F_*$ certify
$-\log(1-\eta)<\ell-h<40$ for every row, as used above.

Subdivide $[-\log(1-\eta),40]$ into $8192$ equal closed subintervals.
On each use \eqref{eq:earlyPr} and \eqref{eq:earlyB} with
$a\in[0,1/50]$ for the two integrands after \eqref{eq:earlytail}.
Sum the interval ranges times the common width and add the stated
tail bounds. In particular the interval assigned to an integral
covers every value of $a$ under consideration. Add the local difference
integrals and the explicit logarithm of \eqref{eq:earlyreg}.

The final calculation uses $M=\Re S/|S|^2$, $N_1=\Im S/|S|^2$, so
$S^{-1}=M-iN_1$. Writing $L=\log(1/v)$ in \eqref{eq:earlytraces},
\[
 S=F_*+P(a)aL+a e_P+i\pi aP(a),\qquad
 I/v=K(a)L+e_K+i\pi K(a).
\]
Taking real and imaginary parts of $\log(1+v)+I/S$ gives
\begin{align*}
 \frac{A(v)}v&=\mathfrak a L+\mathfrak d,\qquad
 \frac{B(v)}v=\mathfrak b,\\
 \mathfrak a&=K(a)M,\\
 \mathfrak d&=\frac{\log(1+v)}v+e_K M+\pi K(a)N_1,\\
 \mathfrak b&=\pi K(a)M-
     \frac{\pi K(a)P(a)\,aL}{|S|^2}-e_K N_1 .
\end{align*}
Here $e_H=e_H(a)$. The last line uses $N_1=\pi aP(a)/|S|^2$, so the
only logarithm unbounded at zero occurs in $aL$.

For $j=0,\ldots,99$, use the intervals
\[
 v\in[j/4900,(j+1)/4900],\qquad
 a\in[j/(4900+j),(j+1)/(4901+j)] .
\]
Enclose $aL$ by the endpoint values of $v\log(1/v)$ divided by the
interval for $1+v$. The numerator increases throughout this range and
has value zero at $v=0$. Use $1/(1+v)\le\log(1+v)/v\le1$,
$1\le-\log(1-a)/a\le1/(1-a)$ with their continuous values at zero,
and evaluate $M$ as $1/(\Re S+(\Im S)^2/\Re S)$.
Thus no division by an interval containing zero is required.
For each of $\mathfrak a,\mathfrak d,\mathfrak b$ take the hull over
the $100$ intervals. The program
\texttt{boundary.py} uses $100$-bit Arb arithmetic
\cite{Arb} and verifies that each such hull lies strictly between the
respective two endpoints in Table~\ref{tab:earlycut}. In particular,
rounding to obtain candidate decimals is followed by strict interval
comparisons with those decimals. Since $L>0$ on the open range, this
proves \eqref{eq:earlycut}.
\end{proof}

\subsection{The exterior contour by differential equations}

\begin{proposition}\label{prop:earlyarc}
On the bridge and the remaining four exterior arcs of
\eqref{eq:earlyvertices}, together with their conjugates,
$\log|Q/\rho|>.015$.
\end{proposition}
\begin{proof}
For a branch of $\log x$ continued through the upper half-plane set
$Y_0=F(x)$ and $W_0=F(x)\log x+G(x)$. We have
$\log|Q/\rho|=\Re(W_0/Y_0)-h$. The two functions solve
\begin{equation}\label{eq:earlyode}
 (\theta^4-xP_4(\theta))f=0,\qquad
 P_4(t)=\prod_{i=1}^4(t+\alpha_i)=t^4+\sum_{j=0}^3c_j t^j,\qquad
 \theta=x\,d/dx .
\end{equation}
For $F$, this is $m^4a_m=P_4(m-1)a_{m-1}$. For $W_0$, the terms
in $\log x$ cancel by the same identity. The remaining terms for $m\ge1$
are
\[
 m^4a_m(h_m-h_{m-1})+4m^3a_m-P_4'(m-1)a_{m-1}=0,
\]
since $P_4'/P_4=\sum_i(t+\alpha_i)^{-1}$.
For either solution put $V_j=\theta^j f$, $0\le j\le3$.
Equation~\eqref{eq:earlyode} gives the two first-order systems
\begin{equation}\label{eq:earlyodesystems}
 \begin{array}{ll}
 \partial_x V_j=V_{j+1}/x\quad(j<3),&
 \displaystyle\partial_x V_3=\frac{\sum c_j V_j}{1-x},\\[4pt]
 \partial_w V_j=-V_{j+1}/w\quad(j<3),&
 \displaystyle\partial_w V_3=-\frac{\sum c_j V_j}{w(w-1)} .
 \end{array}
\end{equation}
The $w$ system uses $dx/dw=-1/w^2$. The sums here and below are over
$j=0,1,2,3$.

\smallskip\noindent\emph{Initial values.}
Start at $x_0=.98+.02i$ and use $N=8000$, $r_0=.981>|x_0|$.
For $0\le j\le3$ compute the sums of $m^j a_m x_0^m$ and
$m^j a_m h_m x_0^m$ through $m=N$, with $0^0=1$.
Since $a_m\le1$ and $h_m\le\ell$, each tail is bounded by
\[
 (\ell+1)\frac{(N+1)^3 r_0^{N+1}}
     {1-r_0((N+2)/(N+1))^3}.
\]
Indeed the denominator uses the largest successive ratio in the
tail of $m^3 r_0^m$. To obtain the $W_0$ vector from these enclosures use
$\theta^j W_0=\theta^j G+\log x\,\theta^j F+j\theta^{j-1}F$,
omitting the last term at $j=0$. Use the upper bound
$h\le(G_N+\ell D/N)/F_N$ from \eqref{eq:earlyendpointbounds}.

\smallskip\noindent\emph{Series recurrences.}
At a center $z$ in either coordinate write the vector as
$\sum_{k\ge0}v_k\xi^k$, where $v_{j,k}$ is component $j$ of $v_k$.
For $x=z+\xi$ comparison of coefficients in \eqref{eq:earlyodesystems}
after clearing denominators gives
\begin{align*}
 (k+1)z v_{j,k+1}&=v_{j+1,k}-k v_{j,k} &&(j<3),\\
 (k+1)(1-z)v_{3,k+1}&=\sum_j c_j v_{j,k}+k v_{3,k}.
\end{align*}
For $w=z+\xi$, using
$(z+\xi)(z-1+\xi)=z(z-1)+(2z-1)\xi+\xi^2$, we obtain
\begin{align*}
 (k+1)z v_{j,k+1}&=-v_{j+1,k}-k v_{j,k}\quad(j<3),\\
 (k+1)z(z-1)v_{3,k+1}
 &=-\sum_jc_jv_{j,k}-(2z-1)k v_{3,k}-(k-1)v_{3,k-1}.
\end{align*}
Here $v_{3,-1}=0$, so the last summand vanishes for $k=0,1$.

\smallskip\noindent\emph{Truncation and coverage.}
On $|\xi|\le R$ the matrix norm for the maximum vector norm is bounded by
\begin{align*}
 M_x&=\max\left(\frac1{|z|-R},\frac{\sum_j c_j}{|1-z|-R}\right),\\
 M_w&=\max\left(\frac1{|z|-R},
           \frac{\sum_j c_j}{(|z|-R)(|1-z|-R)}\right).
\end{align*}
The disks below avoid both $0$ and $1$. With the corresponding bound $M$,
Gr\"onwall's inequality along a radius yields
$\|V(z+\xi)\|_\infty\le\|V(z)\|_\infty e^{MR}$ on the disk.
Cauchy's estimate on its boundary bounds $\|v_k\|_\infty$ by
$\|V(z)\|_\infty e^{MR}R^{-k}$. Thus a step $\Delta$ with
$u=|\Delta|/R<1$ and degree $K$ has remainder at most
\begin{equation}\label{eq:earlyodetail}
 \|V(z)\|_\infty e^{MR}\frac{u^{K+1}}{1-u}.
\end{equation}
For propagation to the next center, evaluate the polynomial at
$\Delta$. To certify all points of a step, evaluate it again by
Horner's rule at $\Delta[0,1]$. Add \eqref{eq:earlyodetail} to the
error radius of each real and imaginary component in both evaluations.

Use degree $54$, $R=.008$ and $u<.1$ in $x$. The initial point is
joined to $1/(.98-.02i)$ by $100$ equal steps. From this common value
continue to $1.02$ by $60$ equal steps covering the bridge.
For the other four segments start again at the common value and pass
to $w$. Use degree $65$ and
$R=\min(|z|,|1-z|)/4$ with lower distance bounds. At each step halve
the proposed increment in the unit segment parameter, starting from
one, until it fits in the remaining parameter interval and its length
in $w$ is at most $\min(|z|,|1-z|)/24$. The additional interval test
$u<.21$ is enforced before applying \eqref{eq:earlyodetail}.
There are $222$ elementary segments per tuple in $w$.

For each covered segment take the lower endpoint of the interval
for $\Re(W_0/Y_0)$ and subtract the upper bound for $h$.
The $320$-bit calculations in \texttt{bridges.py} and
\texttt{ode\_path.py} give the bridge and exterior columns of
Table~\ref{tab:earlycert}. The minima exceed $.02911$ and $.02878$,
respectively, both greater than $.015$. Conjugation preserves the
modulus and supplies the same estimate on the reflected path.
\end{proof}

\subsection{The sign beyond degree 2048}

\begin{proposition}\label{prop:earlymass}
For every rank-four tuple, $b_n<0$ when $n\ge2049$.
\end{proposition}
\begin{proof}
Let $n_0=2049$, $T_n=1+\log n$, $u=1/T_n$ and
$\lambda=\pi/b_+$. On putting $y=nv$ we have
\[
 n I_n=\int_0^{n/50} e^{-nA(y/n)}\sin(nB(y/n))\,dy .
\]
By \eqref{eq:earlycut} the sine is nonnegative up to $\lambda$.
On $u\le y\le2u$, which lies in $(0,n/50)$,
\[
 b_- y\le nB(y/n)\le 2b_+/T_{n_0}<\pi/2 ,
 \qquad \sin(nB(y/n))\ge 2 b_- y/\pi .
\]
Also $\log(n/y)\le\log n+\log T_n$, so on this subinterval
\begin{align*}
 nA(y/n)&\le\frac{2}{T_n}
  \left(a_+(\log n+\log T_n)+d_+\right)\\
 &\le 2a_+(1+1/e)+2d_+/T_{n_0}.
\end{align*}
Here $\log T_n/T_n\le1/e$. Integrating $2b_-y/\pi$ from $u$ to $2u$
shows that the positive contribution to $nI_n$ is at least $K_0/T_n^2$,
where
\[
 K_0=\frac{3 b_-}{\pi}\exp\big(-2a_+(1+1/e)-2d_+/T_{n_0}\big).
\]

To bound any loss after $\lambda$, use $|\sin(nB)|\le1$ and put
$D_n(y)=y(d_-+a_-\log(n/y))$. For $y\le n/50$ we have
\[
 nA(y/n)\ge D_n(y),\qquad
 D_n'(y)=d_-+a_-(\log(n/y)-1)\ge d_*:=d_-+a_-(\log50-1)>0.
\]
Consequently
\[
 \int_\lambda^{n/50} e^{-nA(y/n)}\,dy
 \le e^{-D_n(\lambda)}
   \int_\lambda^\infty e^{-d_*(y-\lambda)}\,dy
 =\frac{e^{-D_n(\lambda)}}{d_*}.
\]
Thus $nT_n^2 I_n\ge K_0(1-R_n)$, where
\[
 R_n=\frac{T_n^2}{K_0 d_*}
       \exp\big(-\lambda(d_-+a_-(\log n-\log\lambda))\big).
\]
Its logarithmic derivative with respect to $\log n$ is
$2/T_n-a_-\lambda<0$ already at $n_0$ and decreases thereafter.
The lower bounds for $K_0(1-R_{n_0})$ appear in
Table~\ref{tab:earlycert}. The minimum exceeds $.275539$.

It remains to compare with the exterior contribution. From
Proposition~\ref{prop:earlyarc},
\[
 nT_n^2 |E_n|\le100 nT_n^2 e^{-.015n}<10^{-6}.
\]
Indeed the derivative of the logarithm of the middle expression with
respect to $n$ is $(1+2/T_n)/n-.015<0$, and its value before taking
the logarithm at $n_0$ is below $6.85\cdot10^{-7}$.
The program \texttt{masses.py} checks the endpoint comparisons and the
two derivative tests at $180$ bits. It follows from
\eqref{eq:earlyjump} that $b_n<0$.
\end{proof}

\begin{remark}[A common margin for all fourteen tuples]\label{rem:earlymargin}
The implication from the two contour bounds to the sign also admits
a short check using a single set of constants for every row. Replace
$(a_-,a_+,d_-,d_+,b_-,b_+)$ by
$(.28,.46,.74,1.32,.87,1.45)$ and start charging the tail at
$2.16<\pi/1.45$. Since $8.62<T_{n_0}<8.63$ and $d_*>1.55$, the mass
in units of $nT_n^2 I_n$ exceeds
\[
 \frac{3\cdot.87}{22/7}
    \exp(-.92(1+1/2.7)-2.64/8.62)>.173 .
\]
Using $\log(2.16)<.78$, the loss in the same units at $n_0$ is bounded
by
\[
 \frac{8.63^2}{1.55}\exp(-2.16(.74+.28(7.62-.78)))<.156 .
\]
This bound decreases with $n$ because $2/T_n-.28\cdot2.16<0$.
Even the resulting weaker lower bound $nT_n^2 I_n>.017$ suffices.
\end{remark}

\begin{table}[tbp]
\centering\small
\caption{Rank-four verification. The coefficients $b_2$ and $b_3$ are exact.
The bridge and exterior columns bound
$\log|Q/\rho|$ from below in their respective regions.
$K_{\rm net}$ is a lower bound for $n(1+\log n)^2 I_n$ when $n\ge2049$.
The last column gives the minimum relative accuracy in bits of the
first $2048$ inverse coefficients.}\label{tab:earlycert}
\setlength{\tabcolsep}{3.5pt}\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Tuple & $C$ & $b_2$ & $b_3$ & Bridge & Exterior & $K_{\rm net}$ & Bits \\
\midrule
$(2,2,2,2)$ & 256 & $-64$ & $1120$ & 0.030922 & 0.030367 & 0.275539 & 1069\\
$(2,2,3)$ & 432 & $-108$ & $3294$ & 0.031015 & 0.030481 & 0.277803 & 1076\\
$(2,2,4)$ & 1024 & $-256$ & $19296$ & 0.031120 & 0.030614 & 0.280254 & 1088\\
$(2,2,6)$ & 6912 & $-1728$ & $933984$ & 0.031249 & 0.030781 & 0.282701 & 1104\\
$(3,3)$ & 729 & $-180$ & $8910$ & 0.030959 & 0.030450 & 0.280617 & 1107\\
$(3,4)$ & 1728 & $-420$ & $47070$ & 0.030875 & 0.030398 & 0.283201 & 1149\\
$(3,6)$ & 11664 & $-2772$ & $1980126$ & 0.030732 & 0.030298 & 0.285158 & 1206\\
$(4,4)$ & 4096 & $-960$ & $213600$ & 0.030552 & 0.030111 & 0.285678 & 1227\\
$(4,6)$ & 27648 & $-6144$ & $6866784$ & 0.030070 & 0.029678 & 0.286072 & 1335\\
$(6,6)$ & 186624 & $-37440$ & $84900960$ & 0.029115 & 0.028780 & 0.282382 & 1515\\
$(5)$ & 3125 & $-770$ & $171525$ & 0.031054 & 0.030581 & 0.282911 & 1127\\
$(8)$ & 65536 & $-15808$ & $71416416$ & 0.030930 & 0.030507 & 0.284710 & 1188\\
$(10)$ & 800000 & $-179520$ & $6827618400$ & 0.030201 & 0.029828 & 0.284522 & 1329\\
$(12)$ & 2985984 & $-732096$ & $170505085536$ & 0.031160 & 0.030752 & 0.283952 & 1167\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The finite range and its normalization}

Set $y=Cq$. The forward series is $R(x)=xe^{U(x)}$ and its inverse
$X(y)=C Z(y/C)$ has coefficient $d_n=C^{1-n}b_n$ in degree $n$.
In particular $d_n$ and $b_n$ have the same sign. To construct $R$
start at $a_0=1$ and $h_0=0$, and iterate
\[
 a_m=a_{m-1}\prod_{\alpha\in\mathcal A}\frac{m-1+\alpha}{m},\qquad
 h_m=h_{m-1}+\sum_{\alpha\in\mathcal A}
                 \left(\frac1{m-1+\alpha}-\frac1m\right).
\]
For $U=\sum_{m\ge1}u_mx^m$ and $e^U=\sum_{m\ge0}e_mx^m$, $e_0=1$,
the identities $FU=G$ and $(e^U)'=U'e^U$ give
\[
 u_m=a_mh_m-\sum_{j=1}^{m-1}a_j u_{m-j},
 \qquad
 e_m=\frac1m\sum_{j=1}^m j u_j e_{m-j}.
\]
Write $S_{k,m}=[y^m]X(y)^k$. A transparent version of the last
operation, reversion, is the triangular recursion $d_1=1$,
$S_{1,m}=d_m$ and, for $m\ge2$,
\begin{equation}\label{eq:earlyreverse}
 S_{k,m}=\sum_{j=1}^{m-k+1}d_j S_{k-1,m-j}\quad(2\le k\le m),
 \qquad d_m=-\sum_{k=2}^m e_{k-1} S_{k,m}.
\end{equation}
Indeed, expand $R(X(y))=X(y)+\sum_{k\ge2}e_{k-1}X(y)^k=y$.
The upper bound $m-k+1\le m-1$ makes the recursion triangular.

For $m=2,3$ these formulas give
\[
 b_2=-Ca_1h_1,\qquad
 b_3=C^2\big(\tfrac32 a_1^2h_1^2-a_2h_2+a_1^2h_1\big).
\]
Substitution of the four reduced fractions for each row gives the
integer values in Table~\ref{tab:earlycert}. In particular, the
positive cubic coefficient can be checked before interval arithmetic.

For the full computation, \texttt{degrees.py} performs the
series operations by Arb routines modulo $x^{2049}$ at precision
$3100$ bits. The constant and linear coefficients of $R$ are exactly
zero and one. Since no higher input coefficients can influence the
truncated inverse by \eqref{eq:earlyreverse}, the test is finite and
has no analytic remainder. The comparison requires strictly positive
lower endpoints for $d_1,d_3$ and strictly negative upper endpoints
for all other $d_n$, $1\le n\le2048$. All $14\cdot2048=28672$
comparisons succeed with the accuracies in Table~\ref{tab:earlycert}.
The separate program \texttt{check\_low.py} computes
\eqref{eq:earlyreverse} in rational arithmetic through degree ten
and checks containment of all $140$ exact values in independently
reverted balls. Together with Proposition~\ref{prop:earlymass} this
proves the rank-four part of Theorem~\ref{thm:signs}.

\subsection{The radius and the critical asymptotic constant}

\begin{proof}[Proof of Theorem~\ref{thm:radius} in rank four]
Proposition~\ref{prop:earlycut} gives $A(v)>0$ along the open slit,
and Proposition~\ref{prop:earlyarc} supplies a strict margin on its
complement. At the common endpoint $Q(1)=\rho$. Therefore
Proposition~\ref{prop:earlycont} applies. We first show that $Z$
is singular at $\rho$ and then determine the coefficient asymptotic.

\smallskip\noindent\emph{The singularity on the positive axis.}
From Stirling's formula and \eqref{eq:earlydig},
\[
 a_j=D j^{-2}+O(j^{-3}),\qquad
 a_j h_j=D\ell j^{-2}+O(j^{-3}).
\]
Put $\tau=1-x$ and $L=\log(1/\tau)$ for $0<x<1$. In $F'$ the main
term is $D\sum_{j\ge1}x^{j-1}/j=DL/x$ and the error series is bounded.
In $F''$ the main term is $D\sum_{j\ge2}(1-1/j)x^{j-2}$ and the error
is $O(L+1)$. The same argument applies to $G$ with $D\ell$ in place
of $D$. Thus as $x\uparrow1$,
\begin{align*}
 F'&=D L+O(1),& G'&=D\ell L+O(1),\\
 F''&=D/\tau+O(L),&G''&=D\ell/\tau+O(L).
\end{align*}
Integrating the first line gives
$F=F_*+D\tau\log\tau+O(\tau)$ and
$G=G(1)+D\ell\tau\log\tau+O(\tau)$, consistently with
\cite[Lemma 4.3(iii)]{KR}. To avoid differentiating a remainder, use
$FU=G$ in the form
\[
 U'=\frac{G'-UF'}{F},\qquad
 U''=\frac{G''-UF''-2F'U'}F .
\]
As $U\to h$ and $L^2=o(1/\tau)$, these imply $U'\sim cL$ and
$U''\sim c/\tau$ with $c=D(\ell-h)/F_*>0$.
From $(\log Q)'=1/x+U'$ it follows that
$Q'\sim\rho cL$ and $Q''\sim\rho c/\tau$.
By Corollary~\ref{cor:earlyunivalence} the increasing branch satisfies
$Z(Q(x))=x/C$ throughout $0<x<1$. Differentiating twice gives
\[
 Z''(Q(x))=-\frac{Q''(x)}{C Q'(x)^3}
       \sim-\frac1{C\rho^2c^2\tau L^3}\longrightarrow-\infty .
\]
The singularity at $\rho$ proves that the radius is exactly $\rho$.

\smallskip\noindent\emph{The jump and its integral.}
For $v\downarrow0$ let $L_v=\log(1/v)$. By
\eqref{eq:earlyPlocal} and the bounds following \eqref{eq:earlyreg},
$P(a)=D+O(v)$, $K(a)=D(\ell-h)+O(v)$, and $e_P,e_K=O(1)$.
In \eqref{eq:earlytraces} this yields
\begin{align*}
 \Re S &=F_*+O(vL_v),& \Im S &=O(v),\\
 \Re I &=D(\ell-h)vL_v+O(v),&
 \Im I &=\pi D(\ell-h)v+O(v^2).
\end{align*}
Using $\Im(I/S)=(\Im I\Re S-\Re I\Im S)/|S|^2$ and the analogous
real part, we conclude that
\begin{equation}\label{eq:earlycritical}
 A(v)=cv\log(1/v)+O(v),\qquad
 B(v)=\pi cv+O(v^2\log(1/v)).
\end{equation}
In particular the exponential and sine in $I_n$ have different
scales. Set $s=n\log n\,v$. For fixed $s>0$,
\[
 nA\left(\frac{s}{n\log n}\right)
 =cs\frac{\log n+\log\log n-\log s}{\log n}
   +O(s/\log n)\longrightarrow cs .
\]
Also $nB(v)\to0$ and $(\log n)\sin(nB(v))\to\pi cs$.
On $0<v\le n^{-1/2}$ the inequalities in \eqref{eq:earlycut} give
\[
 nA(v)\ge a_-s/2,\qquad
 (\log n)|\sin(nB(v))|\le b_+s .
\]
After the change of variable, the integrand of
$n(\log n)^2 I_n$ on this part, extended by zero, is therefore
dominated by $b_+s e^{-a_-s/2}$. For large $n$ the rest,
$n^{-1/2}\le v\le1/50$, has $nA(v)\ge d_-\sqrt n$ and contributes
at most $n(\log n)^2 e^{-d_-\sqrt n}/50$ in the same normalization.
By dominated convergence,
\[
 n(\log n)^2 I_n\longrightarrow
 \int_0^\infty\pi cs e^{-cs}\,ds=\frac{\pi}{c}.
\]
Finally \eqref{eq:earlyjump} has $|E_n|\le100e^{-.015n}$, whence
\[
 b_n=-\frac{\rho^{-n}}{\pi C n}I_n+
 O\left(\frac{\rho^{-n}e^{-.015n}}n\right)
 \sim-\frac{\rho^{-n}}{C c\,n^2(\log n)^2} .
\]
This proves the asserted critical case.
\end{proof}

\section{The dominant singularity in rank at least five}\label{sec:radius}

We prove the remaining part of Theorem~\ref{thm:radius}. There are
two distinct analytic issues. On a contour for inversion we must keep
$|Q|$ above the candidate radius $\rho$, with equality only at the
positive real vertex. At that vertex we must also show that inversion
preserves a singularity. The first issue will be settled by estimates
independent of the tuple. The second depends on the order at which a
derivative of the hypergeometric series diverges.

Throughout this section set
\[
 d=\Phi\ge5,\qquad p=d/2,\qquad \lambda=1+U'(1-).
\]
Thus $p$ denotes the half-rank. We will prove that $\lambda$ is
finite. We retain $\ell=\log C$, $F_*=F(1)$ and $h=U(1)$.

\subsection{Moments of the logarithmic quotient}

Lemma~\ref{lem:earlyU} gives
$\Im U(x)>0$ for $\Im x>0$. We need a measure for $U$ itself.
We write it as $\nu$ to distinguish it from the measure $\mu_Q$ in
Theorem~\ref{thm:pick}. Since $U$ is real analytic on $(-\infty,1)$,
the representing measure $\sigma$ in the Herglotz formula is supported
on $[1,\infty)$. Subtracting the value at zero gives
\[
 U(x)=\gamma x+\int_{[1,\infty)}
       \left(\frac{1}{u-x}-\frac1u\right)d\sigma(u),
 \qquad \gamma\ge0.
\]
Indeed $U(0)=0$. The difference of kernels is
$x/(u^2(1-x/u))$. Push $u^{-2}d\sigma(u)$ forward by $t=1/u$ and
add $\gamma$ times the point mass at zero. The resulting positive
measure $\nu$ is finite, of mass $U'(0)$, and satisfies
\begin{equation}\label{eq:mid-stieltjes}
 U(x)=x\int_{[0,1]}\frac{d\nu(t)}{1-xt},
 \qquad U(1/w)=\int_{[0,1]}\frac{d\nu(t)}{w-t}.
\end{equation}
Below, integrals with respect to $\nu$ run over $[0,1]$.

\begin{lemma}[A single majorant for every tuple]\label{lem:mid-major}
For $j\ge1$ set $m_j=[x^j]U(x)$ and
$P_j=4^{-j}\binom{2j}{j}$. Then
\begin{equation}\label{eq:mid-major}
 0\le m_j\le a_jh_j\le
 g_j:=10P_j^5\sum_{l=j+1}^{2j}\frac1l
 <\frac{2}{5j^{5/2}}.
\end{equation}
For each $j$ the majorant $g_j$ is attained by $a_jh_j$ for the tuple
$(2,2,2,2,2)$.
\end{lemma}

\begin{proof}
Expansion of \eqref{eq:mid-stieltjes} gives
$m_j=\int t^{j-1}\,d\nu(t)\ge0$. Taking coefficients in $G=FU$ gives
\[
 a_jh_j=m_j+\sum_{i=1}^{j-1}a_{j-i}m_i.
\]
All terms on the right are nonnegative. It remains to maximize $a_jh_j$.

Fix a complementary pair $\alpha,1-\alpha$ and write
$u=\alpha(1-\alpha)\in(0,1/4]$. For each $l\ge0$,
\[
 (l+\alpha)(l+1-\alpha)=l(l+1)+u,\qquad
 \frac1{l+\alpha}+\frac1{l+1-\alpha}
   =\frac{2l+1}{l(l+1)+u}.
\]
Thus the pair contributes a factor $uD_j(u)$ to $a_j$ and a summand
$1/u-2+R_j(u)$ to $h_j$, where
\begin{align*}
 D_j(u)&=\prod_{l=1}^{j-1}\frac{l(l+1)+u}{(l+1)^2},\\
 R_j(u)&=\sum_{l=1}^{j-1}
     \left(\frac{2l+1}{l(l+1)+u}-\frac2{l+1}\right).
\end{align*}
The numerator after clearing denominators in each difference is
$l+1-2u>0$. Also
\[
 0\le -R_j'(u)
 \le \sum_{l\ge1}\frac{2l+1}{l^2(l+1)^2}
 =\sum_{l\ge1}\left(\frac1{l^2}-\frac1{(l+1)^2}\right)=1.
\]
These estimates include $j=1$, with the empty sum equal to zero.

Let $H$ be the contribution to $h_j$ of the remaining parameters.
Each remaining pair contributes at least $2$ at $l=0$, and an
unpaired $1/2$ contributes $1$. Hence $H\ge d-2$. Up to a positive
factor independent of $u$, the product to be maximized is
\[
 D_j(u)\{1+u(H-2+R_j(u))\}.
\]
The first factor is positive and nondecreasing. The expression in braces
is positive, with derivative
\[
 H-2+R_j(u)+uR_j'(u)\ge d-4-u>0.
\]
Consequently we may replace each pair in turn by two copies of $1/2$
when forming an upper bound.

For a single half-parameter the product is $(1/2)_j/j!=P_j$ and
the harmonic sum is
\[
 \sum_{l=0}^{j-1}\left(\frac{2}{2l+1}-\frac1{l+1}\right)
 =2\sum_{l=j+1}^{2j}\frac1l .
\]
With $d$ half-parameters the result is $2dP_j^d\sum_{l=j+1}^{2j}1/l$.
The ratio when $d$ increases by one is $(1+1/d)P_j\le3/5$ for $d\ge5$,
since $P_j\le P_1=1/2$. This proves the claimed extremum at $d=5$.
Finally $P_j\le1/\sqrt{\pi j}$ by the Wallis bound, also obtained
from $\Gamma(j+1/2)^2\le\Gamma(j)\Gamma(j+1)$ by log-convexity.
The remaining sum is strictly less than $\log2$. Now use
$10\log2/\pi^{5/2}<2/5$.
\end{proof}

For every nonnegative integer $b$ define the tail $H_b=\sum_{j>b}m_j$.
By monotone convergence and Lemma~\ref{lem:mid-major},
\begin{equation}\label{eq:mid-tails}
 H_b=\int\frac{t^b}{1-t}\,d\nu(t),\qquad
 h=H_0,\qquad
 U'(1-)=\sum_{j\ge1}j m_j=\int\frac{d\nu(t)}{(1-t)^2}<\infty .
\end{equation}
In particular $\nu$ has no atom at $1$. We record the following
bounds, all derived from this one majorant.
\begin{equation}\label{eq:mid-num}
 \begin{gathered}
 h<0.252,\qquad m_1\le5/32,\qquad m_2<0.044,\qquad U'(1-)<0.686,\\
 H_1<0.096,\qquad H_2<0.053,\qquad H_4<0.025.
 \end{gathered}
\end{equation}
Here and below finite decimals in inequalities denote exact rational
numbers. To check \eqref{eq:mid-num}, start with $P_0=1$ and
$L_0=0$, and form the rational numbers
\[
 P_j=\frac{2j-1}{2j}P_{j-1},\qquad
 L_j=L_{j-1}+\frac{1}{2j-1}-\frac{1}{2j},\qquad g_j=10P_j^5 L_j .
\]
The increments give $L_j=\sum_{l=j+1}^{2j}1/l$. For $j>100$,
integration of $2u^{-5/2}/5$ and $2u^{-3/2}/5$ from $100$ to
infinity bounds the two remainders. This gives
\[
 \sum_{j=1}^{100}g_j+\frac4{15\cdot100^{3/2}}<0.251759,\qquad
 \sum_{j=1}^{100}jg_j+\frac4{5\sqrt{100}}<0.685613 .
\]
For $H_b$ with $b=1,2,4$ omit the first $b$ summands of the first
majorant. For general $b$, convexity gives
$j^{-5/2}\le\int_{j-1/2}^{j+1/2}u^{-5/2}\,du$. Hence
\begin{equation}\label{eq:mid-Hb}
 H_b\le\frac4{15}(b+1/2)^{-3/2}.
\end{equation}

\subsection{A contour separated from the critical value}

In the $w=1/x$ plane follow the three pieces
\[
 \begin{array}{c@{\qquad}l}
 \mathcal D & w=1-u-iu,\quad 0\le u\le1/2,\\
 \mathcal H & w=a-i/2,\quad a\text{ decreasing from }1/2\text{ to }0,\\
 \mathcal A_0 & |w|=1/2,\quad \Re w\le0,\ \Im w\le0,
                 \quad -i/2\text{ to }-1/2,
 \end{array}
\]
and then their complex conjugates in reverse order. The resulting
clockwise Jordan curve encloses $[0,1)$ and passes through $1$.
Its image $\Gamma$ under inversion has winding number one about zero,
because $\arg(1/w)=-\arg w$. The slit $[1,\infty)$ in the $x$ plane
is the inverse image of $(0,1]$ in the $w$ plane, so $\Gamma$ and
its interior avoid the slit apart from the vertex at $1$. Since
$|dx|=|dw|/|w|^2$, the three upper pieces in $x$ have lengths at most
$\sqrt2$, $2$ and $\pi$, respectively. For example,
$|w|^2=(1-u)^2+u^2\ge1/2$ along $\mathcal D$.
The total length is less than $14$.

\begin{proposition}[Contour margins]\label{prop:mid-contour}
Put
\[
 M(w)=\log|Q(1/w)/\rho|=-\log|w|+\Re U(1/w)-h.
\]
On the indicated pieces and their conjugates,
\begin{equation}\label{eq:mid-contour}
 \begin{aligned}
 M(w)&>0.52u &&\text{on }\mathcal D,\quad 0<u\le1/5,\\
 M(w)&>0.1 &&\text{on }\mathcal D,\quad 1/5<u\le1/2,
                \quad\text{and on }\mathcal H\cup\mathcal A_0 .
 \end{aligned}
\end{equation}
On the smaller intervals $0<u\le1/10$ and $0<u\le1/20$ the first
constant $0.52$ can be replaced by $0.67$ and $0.78$, respectively.
\end{proposition}

\begin{proof}
For the diagonal put $r=1-t$, $y=r/u$ with $u>0$, and
$\Delta(y)=1+(y-1)^2$. The two kernels in the difference
$h-\Re U(1/w)$ satisfy
\[
 \frac1r-\frac{r-u}{(r-u)^2+u^2}
 =\frac{u(2u-r)}{r((r-u)^2+u^2)}
 =\frac{2-y}{r\Delta(y)}.
\]
Consequently
\begin{equation}\label{eq:mid-loss}
 h-\Re U(1/w)
 =\int\frac{2-y}{\Delta(y)}\frac{d\nu(t)}{1-t}
 =u\int\frac{y(2-y)}{\Delta(y)}\frac{d\nu(t)}{(1-t)^2}.
\end{equation}
The last multiplier is at most one since
$y(2-y)=1-(y-1)^2$. The loss is thus less than $0.686u$.
The geometric term
\[
 f(u)=-\tfrac12\log((1-u)^2+u^2)
\]
has derivative $(1-2u)/((1-u)^2+u^2)$ and second derivative
$-4u(1-u)/((1-u)^2+u^2)^2$. It is increasing and concave on
$[0,1/2]$. Its chord between the endpoints gives
$f(u)\ge u\log2$. This already yields $M(w)>0$ on the open
diagonal. The stronger margins are needed for the coefficient
estimates in Section~\ref{sec:mid}.

Only $0\le y\le2$ can give a positive contribution to the first
integral in \eqref{eq:mid-loss}. On this interval we have
\begin{equation}\label{eq:mid-polys}
 \frac{2-y}{\Delta(y)}
 \le \min\left\{\frac72(1-y/4)^4,\ \frac94(1-y/3)^2,\ 2(1-y/2)\right\}.
\end{equation}
Multiplying the second and third differences by $\Delta(y)$ gives
$(y-1)^2((y-3)^2+1)/4$ and $(y-1)^2(2-y)$, respectively.
For the first difference, multiplication by $512\Delta(y)$ gives
\[
 2560-6656y+6720y^2-3360y^3+910y^4-126y^5+7y^6.
\]
We detail the short polynomial check since it will be used again.
If $R(u_0+z)=\sum_{j=0}^N c_jz^j$, then
\begin{equation}\label{eq:mid-bern}
 R(u_0+z)=\sum_{i=0}^N B_i\binom Ni z^i(1-z)^{N-i},
 \qquad B_i=\sum_{j=0}^i c_j\frac{\binom ij}{\binom Nj}.
\end{equation}
This follows by expanding $z^j(z+(1-z))^{N-j}$ and collecting the
terms with the same $i$. The basis functions are nonnegative and sum
to one for $0\le z\le1$. For $N=6$ the two lists of $B_i$ are
\[
\begin{array}{c|rrrrrrr}
u_0& B_0&B_1&B_2&B_3&B_4&B_5&B_6\\ \hline
0&2560&4352/3&2368/3&408&598/3&287/3&55\\
1&55&43/3&110/3&80&128&176&224
\end{array}
\]
and their positivity proves the first inequality.

For $0<u\le1/5$ take $b=\lfloor1/u\rfloor\ge5$. On $0\le y\le2$,
\[
 t^b=(1-uy)^b\ge(1-y/b)^b\ge(1-y/4)^4 .
\]
For the last step, the logarithmic derivative of $(1-y/v)^v$ in
$v>y$ is $\log(1-z)+z/(1-z)$ with $z=y/v$. This is nonnegative,
as its derivative in $z$ is $z/(1-z)^2$ and its value at zero is
zero. By \eqref{eq:mid-loss}, \eqref{eq:mid-polys} and
\eqref{eq:mid-Hb},
\[
 \frac{h-\Re U(1/w)}{u}\le\frac{7H_b}{2u}
 \le \frac{14}{15}\frac{b+1}{(b+1/2)^{3/2}} .
\]
The last expression decreases with $b$. On $0<u\le1/k$ its value
at $b=k$ suffices. Concavity of $f$ also gives $f(u)/u\ge kf(1/k)$.
The following table subtracts an upper bound for the loss from a
lower bound for the geometric term.
\[
\begin{array}{c|ccc}
 k & k f(1/k)\text{ exceeds}&\text{loss}/u\text{ is below}& M(w)/u\text{ exceeds}\\ \hline
 5 &0.964&0.435&0.52\\
10 &0.992&0.303&0.67\\
20 &0.998&0.212&0.78
\end{array}
\]
For the remaining diagonal intervals $[u_0,u_1]$ use $t\ge1-u_1y$
in \eqref{eq:mid-polys}. In order, the three bounds there now
involve $t^4$, $t^2$ and $t$. Since $f$ is increasing, we obtain
\[
\begin{array}{c|cc}
 {[u_0,u_1]}&\text{upper bound for } h-\Re U(1/w)
       &\text{lower estimate for }M(w)\\ \hline
 {[1/5,1/4]}&7H_4/2&f(1/5)-7(0.025)/2>0.105\\
 {[1/4,1/3]}&9H_2/4&f(1/4)-9(0.053)/4>0.115\\
 {[1/3,1/2]}&2H_1&f(1/3)-2(0.096)>0.101
\end{array}
\]

On $\mathcal H$ the identity
$(w-t)^{-1}=w^{-1}+t/(w(w-t))$ and $|w-t|\ge1/2$ give
\[
 h-\Re U(1/w)
 \le H_1+m_1\left(1-\frac a{a^2+1/4}\right)+\frac{2m_2}{|w|}.
\]
Here we used $h=H_1+m_1$. The parenthesis is
$(a-1/2)^2/(a^2+1/4)$, nonnegative and decreasing for $0\le a\le1/2$.
For $a_0\le a\le a_1$ and $r_*\le\sqrt{a_0^2+1/4}$ we therefore have
\[
 M(w)>-\tfrac12\log(a_1^2+1/4)-0.096
 -\frac5{32}\left(1-\frac{a_0}{a_0^2+1/4}\right)-\frac{0.088}{r_*}.
\]
Substitution gives the bounds
\[
\begin{array}{c|ccc}
 {[a_0,a_1]}&[0,1/4]&[1/4,2/5]&[2/5,1/2]\\ \hline
 r_*&1/2&1/2&16/25\\
 M(w)\text{ exceeds}&0.153&0.142&0.109 .
\end{array}
\]
Finally on $\mathcal A_0$ we have $\Re w\le0$ and
$|w-t|\ge|w|=1/2$. This gives
$M(w)\ge\log2-h-2m_1>0.128$.

The rational checks in \texttt{radius.py} use the following
elementary bound. For $x>1$ set $z=(x-1)/(x+1)$. Then
\[
 0<\log x-2\sum_{j=0}^{15}\frac{z^{2j+1}}{2j+1}
 \le\frac{2z^{33}}{33(1-z^2)} .
\]
This is the power series for $2\operatorname{arctanh}z$ with a
geometric bound on its tail.
\end{proof}

\subsection{Radius and the unique boundary singularity}

\begin{proposition}\label{prop:mid-radius}
For $\Phi\ge5$ the radius of $Z$ is $\rho$. Its only singularity on
$|q|=\rho$ is the positive real point $q=\rho$.
\end{proposition}

\begin{proof}
We first justify use of the contour at its vertex. Approaching $x=1$
from inside $\Gamma$ amounts to approaching $w=1$ from the exterior
of the curve in the $w$ plane. Near $1$ the vector $w-1$ thus makes
an angle at least $\pi/4$ with the negative real direction. For $r=1-t$
the cosine rule gives
\[
 |w-t|^2\ge |w-1|^2+r^2-\sqrt2\,r|w-1|
 \ge (1-1/\sqrt2)(|w-1|^2+r^2).
\]
The kernel in \eqref{eq:mid-stieltjes} is therefore dominated by a
constant times $(1-t)^{-1}$, which is integrable by
\eqref{eq:mid-tails}. Dominated convergence gives
$U(1/w)\to h$ and $Q(1/w)\to\rho$. The small interior arc replacing
the vertex has length tending to zero, and for fixed $n$ the integrand
$Q^{-n}$ remains bounded on it.

By \eqref{eq:earlyLag} and the deformation just justified,
\begin{equation}\label{eq:mid-inversion}
 b_n=\frac1{2\pi i Cn}\int_\Gamma Q(x)^{-n}\,dx .
\end{equation}
Proposition~\ref{prop:mid-contour} gives $|Q(x)|\ge\rho$ on $\Gamma$,
with equality only at $x=1$. Hence
$|b_n|\le\operatorname{length}(\Gamma)\rho^{-n}/(2\pi Cn)$, proving
convergence on $|q|<\rho$. The
hypotheses of Proposition~\ref{prop:earlycont} are now satisfied.
In particular, \eqref{eq:earlycont} continues $Z'$ through every point
of $|q|=\rho$ except possibly $\rho$, because $Q(\Gamma)$ stays at
positive distance from each such point. A local primitive continues $Z$.

It remains to show that $\rho$ is actually singular. On $(0,1)$,
$Q'(x)=e^{U(x)}(1+xU'(x))/C>0$ by \eqref{eq:mid-stieltjes}, and
$Q'(1-)=\rho\lambda$ is positive and finite. On $(0,\rho)$, $CZ(q)$
agrees with the increasing real inverse of $Q$ by uniqueness of
analytic continuation from zero. Thus
\[
 Z(\rho-)=1/C,\qquad Z'(\rho-)=1/(C\rho\lambda)>0 .
\]
If $Z$ were holomorphic at $\rho$, $CZ$ would have a holomorphic
local inverse at $1$, extending $Q$. Since $CQ(x)/x$ tends to
$e^h\ne0$, a local logarithm would then extend $U$ holomorphically
to $1$.

To rule this out, let $j_0=\lceil p-1\rceil$. Stirling's formula
gives $a_j\sim D j^{-p}$. Also
\[
 \ell-h=\frac{\sum_{j\ge0}a_j(\ell-h_j)}{F_*}>0 .
\]
For $i<j_0$ we have $i-p<-1$, so $F^{(i)}(1-)$ is finite. For the
next derivative consider the difference
\begin{align*}
 G^{(j_0)}(x)-U(x)F^{(j_0)}(x)
 &=\sum_{j\ge j_0}
 \frac{j!}{(j-j_0)!}\,a_j\big(h_j-U(x)\big)x^{j-j_0}.
\end{align*}
Since $U(x)\le h$ for $0<x<1$ and $h_j\uparrow\ell$, we have
$h_j-U(x)\ge(\ell-h)/2$ for every sufficiently large $j$, uniformly
in $x$. The tail tends to $+\infty$ as $x\uparrow1$ because
$j_0-p\ge-1$. The finitely many other terms stay bounded.
On the other hand, Leibniz's rule applied to $G=FU$ expresses
the same difference as
\[
 \sum_{i=0}^{j_0-1}\binom{j_0}{i} F^{(i)}(x)U^{(j_0-i)}(x).
\]
A holomorphic extension of $U$ at $1$ would keep this sum bounded.
The contradiction proves the assertion.
\end{proof}

\begin{example}[First divergent derivatives]
For $d=5$ and $6$ one has $j_0=2$ in both cases. At $x=1$ the
corresponding tails in the last argument dominate constant multiples
of $\sum j^{-1/2}$ and $\sum j^{-1}$, respectively. Thus the obstruction
occurs at the second derivative even though $Q'(1-)$ is finite and
nonzero. In rank four the first derivative already diverges, which
accounts for the change of scale in Section~\ref{sec:four}.
\end{example}

\subsection{The jump at the cut and the asymptotic constant}

To compute the constant in Theorem~\ref{thm:radius}, we need an
expansion that holds all the way to the two sides of the slit.
Write $T=\prod_{\alpha} T_\alpha$ and $Y=-\log T$ as in
Section~\ref{sec:pick}, with independent factors indexed by the
occurrences of the parameters. Denote their densities by $p_T$ and
$f_Y$ for $T$ and $Y$, respectively.

\begin{lemma}[Local density and first-order expansion]\label{lem:mid-local}
As $r\downarrow0$,
\[
 p_T(1-r)=\frac{D}{\Gamma(p)}r^{p-1}(1+O(r)),
\]
with an analytic factor multiplying $r^{p-1}$. Uniformly as $x\to1$
in the slit plane, including both boundary values,
\begin{equation}\label{eq:mid-linear}
 \begin{aligned}
 F(x)&=F_*+F'(1-)(x-1)+o(|x-1|),\\
 G(x)&=G(1)+G'(1-)(x-1)+o(|x-1|).
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
In \eqref{eq:earlyDir} the simplex expectation has total Dirichlet
parameter $p=\sum_j(1-\alpha_j)$. The identity
\[
 L_\alpha(u)=e^{-\alpha u/2}
     \left(\frac{u/2}{\sinh(u/2)}\right)^\alpha
     =\left(\frac{u}{e^u-1}\right)^\alpha
\]
puts that formula in a form convenient for differentiating the
integrand later. With $\mathbb E_S$ denoting this expectation,
\begin{equation}\label{eq:mid-dirichlet}
 f_Y(y)=\frac D{\Gamma(p)}y^{p-1}
     \mathbb E_S\prod_{j=1}^d
       \left(\frac{yS_j}{e^{yS_j}-1}\right)^{\alpha_j}.
\end{equation}
The factors are analytic near zero, with constant term one and a
common neighborhood for all points of the simplex. Termwise integration
therefore gives an analytic function of $y$. Since
$p_T(1-r)=f_Y(-\log(1-r))/(1-r)$ and $-\log(1-r)=r+O(r^2)$, this
proves the density assertion.

For the boundary expansion use the integral reduction of
Lemma~\ref{lem:earlyendpoint}. With $\xi=1-1/x$ the two numerators
$p_T(1-r)$ and $(\ell+\log(1-r))p_T(1-r)$ have the common form
$r^{p-1}a(r)$, where $a$ is analytic near zero. Splitting off
$a(\xi)$ leaves a regular integral. Up to an analytic factor the
possible singularity is therefore that of
$J_{p-1}(\xi)=\int_0^\delta r^{p-1}/(r-\xi)\,dr$.
Iterating $J_b=\delta^b/b+\xi J_{b-1}$ to the base cases in the
proof of Lemma~\ref{lem:earlyendpoint} shows explicitly that the
nonanalytic terms of $J_{p-1}$ are
\[
 \begin{cases}
   -\xi^{p-1}\log(-\xi),&p\in\mathbb Z,\\
   \pi\xi^{p-1/2}/\sqrt{-\xi},&p\in\tfrac12+\mathbb Z.
 \end{cases}
\]
For instance $p=5/2$ requires two iterations to reach $J_{-1/2}$,
while $p=3$ requires two to reach $J_0$.
The corresponding sizes are $O(|\xi|^{p-1}(1+|\log|\xi||))$ and
$O(|\xi|^{p-1})$, respectively. Both estimates hold
up to the two sides of the slit, since the argument of $-\xi$ is
bounded there. As $p-1>1$ and $\xi=(x-1)+O((x-1)^2)$, they are
$o(|x-1|)$. Identification of the analytic constant and linear terms
along $x\uparrow1$ proves \eqref{eq:mid-linear}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:radius}]
On the upper side $x=1+v+i0$ put
$A(v)+iB(v)=\log(1+v)+U(x)-h$. Since $F_*>0$, division in
\eqref{eq:mid-linear} gives, uniformly up to the slit,
\[
 U(x)=h+\frac{G'(1-)-hF'(1-)}{F_*}(x-1)+o(|x-1|).
\]
Thus $\log(Q(x)/\rho)=\lambda(x-1)+o(|x-1|)$ and
$A(v)\sim\lambda v$. We need the first \emph{nonzero} imaginary
term. At $a=v/(1+v)$ the boundary formula
$(r-a-i0)^{-1}=\operatorname{PV}(r-a)^{-1}+i\pi\delta_a$ gives
\[
 \Im F(x)=\frac{\pi}{1+v}p_T(1-a),\qquad
 \Im G(x)=(\ell-\log(1+v))\Im F(x).
\]
Using the imaginary part of $G\overline F/|F|^2$ yields
\begin{align}
 B(v)&=\frac{\Im F(x)}{|F(x)|^2}
       \big((\ell-\log(1+v))\Re F(x)-\Re G(x)\big)\notag\\
 &\sim K_* v^{p-1},\qquad
 K_*=\frac{\pi D(\ell-h)}{\Gamma(p)F_*}
     =\frac{\pi c}{\Gamma(p)}>0 .
 \label{eq:mid-jump}
\end{align}
Here $G(1)=hF_*$ and $a/v\to1$ were used in the last line.

Replace the vertex of $\Gamma$ by the two sides $0<v\le\epsilon$
of the slit and the two arcs of $|x-1|=\epsilon$ joining them to the
diagonal. Indeed on the upper diagonal
\[
 x-1=\frac{(1+i)u}{1-(1+i)u},
\]
so its argument tends to $\pi/4$ and its modulus increases for small
$u>0$. On the connecting arcs $|\arg(x-1)|\le\pi/3$ if $\epsilon$
is small enough. The uniform linear expansion then gives
$\log|Q(x)/\rho|\ge\lambda\epsilon/4$ there. The rest of the exterior
contour is a compact subset away from the vertex, with positive
margin by Proposition~\ref{prop:mid-contour}. The boundary
integrals are limits of integrals in the slit plane, by
Lemma~\ref{lem:mid-local} and continuity of the traces. For fixed
small $\epsilon$ and some $\kappa>0$, \eqref{eq:mid-inversion} becomes
\begin{equation}\label{eq:mid-laplace}
 b_n=-\frac{\rho^{-n}}{\pi Cn}
       \int_0^\epsilon e^{-nA(v)}\sin(nB(v))\,dv
       +O(\rho^{-n}e^{-\kappa n}/n).
\end{equation}
The upper side is traversed from $1$ to $1+\epsilon$.
The difference between its integrand and the lower one is
$e^{-nA}(e^{-inB}-e^{inB})=-2i e^{-nA}\sin(nB)$ after normalization
by $\rho^n$.

Set $y=nv$ and multiply the integral in \eqref{eq:mid-laplace} by
$n^{p-1}$. Its integrand on $0\le y\le n\epsilon$, extended by zero
elsewhere, becomes
\[
 e^{-nA(y/n)} n^{p-2}\sin(nB(y/n)).
\]
For each fixed $y>0$, $nA(y/n)\to\lambda y$ and
$nB(y/n)\sim K_*y^{p-1}n^{2-p}\to0$. Therefore the integrand tends
to $K_*e^{-\lambda y}y^{p-1}$. Decreasing $\epsilon$ if necessary,
$A(v)\ge\lambda v/2$ and $|B(v)|\le2K_*v^{p-1}$. The inequality
$|\sin t|\le|t|$ now gives the integrable majorant
$2K_* e^{-\lambda y/2}y^{p-1}$. By dominated convergence the
normalized integral tends to $K_*\Gamma(p)/\lambda^p$. Substituting
\eqref{eq:mid-jump} into \eqref{eq:mid-laplace} gives
\[
 b_n\sim-\frac{\rho^{-n}}{\pi C n^p}
          \frac{K_*\Gamma(p)}{\lambda^p}
       =-\frac{\rho^{-n}}{C}\,\frac{c}{\lambda^p n^p},
\]
as asserted.
\end{proof}

\section{Uniform estimates on the two sides of the cut}\label{sec:shore}

The equivalent in \eqref{eq:mainasymp} holds for each fixed tuple.
To bound the degree where the sign is certain, we need estimates
on an entire interval with constants uniform in the parameters.
The lower side is the complex conjugate of the upper side, so it
suffices to study the latter. From now on write
\[
 d=\Phi\ge5,\qquad s=d/2,\qquad \beta=s-2,\qquad
 D_0=D/\Gamma(s).
\]
Thus $s$ is the half-rank denoted by $p$ in Section~\ref{sec:radius}.
As before, $A(v)+iB(v)=\log(1+v)+U(1+v+i0)-h$.

\begin{proposition}[A uniform interval on the cut]\label{prop:mid-shore}
For every tuple of rank $d\ge5$ and $0<v\le1/25$,
\begin{equation}\label{eq:mid-shore}
 \begin{aligned}
 \log(1+v)&<A(v)<3v,\\
 2\ell D_0 v[\log(1+v)]^\beta&<B(v)<\pi(1+v)\ell D_0 v^{s-1}.
 \end{aligned}
\end{equation}
The tuple-dependent factor satisfies
\begin{equation}\label{eq:mid-prefactor}
 \frac{s\log16}{(2\pi)^s\Gamma(s)}
 \le\ell D_0\le\frac{s\pi^{1-s}}{\Gamma(s)}<0.34.
\end{equation}
In particular, on the same interval,
\begin{equation}\label{eq:mid-shore2}
 \begin{aligned}
 0.98v&<A(v)<3v,\\
 2(0.98)^{s-2}\ell D_0v^{s-1}&<B(v)
    <1.04\pi\ell D_0v^{s-1}<1.12v^{s-1}.
 \end{aligned}
\end{equation}
On $0<v\le1/50$ the corresponding bounds are
\begin{equation}\label{eq:mid-shore3}
 \begin{aligned}
 0.99v&<A(v)<3v,\\
 2(0.99)^{s-2}\ell D_0v^{s-1}&<B(v)
    <3.21\ell D_0v^{s-1}<1.1v^{s-1}.
 \end{aligned}
\end{equation}
\end{proposition}

We first bound the constants in the density. We then estimate two
real principal values separately. Their signs will ensure that taking
the quotient $G/F$ preserves a positive linear lower bound for $A$.

\subsection{The prefactor and two moments at the endpoint}

\begin{lemma}\label{lem:mid-prefactor}
The estimate \eqref{eq:mid-prefactor} holds. More explicitly,
\begin{equation}\label{eq:mid-k0}
 \ell>6.9,\qquad
 D<0.058,\qquad \ell D<0.45,\qquad
 \Gamma(s)>1.329,\qquad D_0<0.044 .
\end{equation}
If $d$ is odd the lower bound in \eqref{eq:mid-prefactor} can be
multiplied by $\sqrt2$.
\end{lemma}
\begin{proof}
Section~\ref{sec:pick} gives $\ell=\sum_j(\psi(1)-\psi(\alpha_j))$.
By $\psi''(t)=-2\sum_{m\ge0}(m+t)^{-3}<0$ and
$\sum_j\alpha_j=d/2$, Jensen's inequality gives
\[
 \ell\ge d(\psi(1)-\psi(1/2))=d\log4=s\log16>6.9.
\]
The multiset of parameters is invariant under $\alpha\mapsto1-\alpha$.
The reflection formula consequently gives
\[
 D^2=\prod_{j=1}^d\frac{\sin(\pi\alpha_j)}{\pi}.
\]
For a denominator $N$ write $\Psi_N(X)$ for the cyclotomic
polynomial of order $N$. As $N>1$, the value $\Psi_N(1)$ is a nonzero
integer. Its factorization over the primitive roots of unity gives
\[
 \prod_{\substack{1\le a<N\\(a,N)=1}} 2\sin(\pi a/N)
 =\prod_{\substack{1\le a<N\\(a,N)=1}}|1-e^{2\pi ia/N}|
 =|\Psi_N(1)|\ge1 .
\]
Multiplying over the blocks gives $(2\pi)^{-s}\le D\le\pi^{-s}$.
In odd rank at least one
denominator is $2$ because $\varphi(N)$ is even for $N>2$.
That block contributes the integer $2$, giving the extra factor
$\sqrt2$ in the lower bound for $D$.

For an upper bound on $\ell D$ we estimate the contribution of each
pair to $\ell$ together with its sine factor. For $0<t<1$,
\begin{align*}
 \psi(1)-\psi(t)
 &=\frac1t-1+
       \sum_{m\ge1}\frac{1-t}{(m+t)(m+1)}\\
 &\le\frac1t-1+(1-t)\sum_{m\ge1}\frac1{m(m+1)}
   =\frac1t-t .
\end{align*}
The sum for $t$ and $1-t$ is at most $1/(t(1-t))-1$.
For $0<t\le1/2$ the alternating sine series gives
\begin{align*}
 \frac{\sin(\pi t)}{\pi t}
 &\le 1-\frac{\pi^2t^2}{6}+\frac{\pi^4t^4}{120}
 \le 1-\left(\frac{\pi^2}{6}-\frac{\pi^4}{480}\right)t^2\\
 &\le1-\frac43t^2
 \le1-\frac{t^2}{1-t+t^2}
 =\frac{1-t}{1-t+t^2}.
\end{align*}
The penultimate inequality uses $1-t+t^2\ge3/4$. Thus
$\sin(\pi t)(1/(t(1-t))-1)\le\pi$, also for $t>1/2$ by symmetry.
In the product formula for $D$ each pair contributes
$\sin(\pi t)$ after extracting $\pi^{-s}$. All other sine factors
are at most one. The unpaired half contributes $\log4<\pi/2$ to
$\ell$ and sine factor one. Summing the individual estimates
therefore gives
\[
 \ell D\le
 \pi^{-s}\big(\lfloor d/2\rfloor\pi+
                (d-2\lfloor d/2\rfloor)\pi/2\big)
 =s\pi^{1-s}.
\]
The latter decreases on $s\ge5/2$ since its logarithmic derivative
is $1/s-\log\pi<0$. Hence $D\le\pi^{-5/2}<0.058$ and
$\ell D\le(5/2)\pi^{-3/2}<0.45$.
The gamma recurrence on integers and half-integers starting with
$\Gamma(5/2)=3\sqrt\pi/4$ and $\Gamma(3)=2$ gives
$\Gamma(s)>1.329$. Division yields both $D_0<0.044$ and
$\ell D_0<0.45/1.329<0.34$.
\end{proof}

In terms of $r=1-T$, define
\[
 P(r)=\frac{p_T(1-r)}r,\qquad
 J=\int_0^1\frac{(1-r)P(r)}r\,dr .
\]
By log-convexity,
$\Gamma(m+\alpha)\le\Gamma(m)^{1-\alpha}\Gamma(m+1)^\alpha$.
Consequently $a_m=\mathbb E T^m\le D m^{-s}$ for $m\ge1$.
Expanding the positive kernels gives
\begin{align}
 F_*&=\int_0^1P(r)\,dr=\mathbb E\frac1{1-T}
      =\sum_{m\ge0}a_m\le1+D\zeta(5/2)<1.08,\label{eq:mid-F}\\
 J&=\mathbb E\frac{T}{(1-T)^2}
      =\sum_{m\ge1}m a_m\le D\zeta(3/2)<2.63D.\label{eq:mid-J}
\end{align}
For the two zeta bounds one can use
$\zeta(q)\le\sum_{m=1}^{16}m^{-q}+16^{1-q}/(q-1)$, giving
upper bounds $1.35$ and $2.63$, respectively. The endpoint identity
$\int_0^1(\ell+\log(1-r))P(r)\,dr=G(1)=hF_*$ follows from the
logarithmic moment formula in Section~\ref{sec:pick}. As $h_0=0$
and $h_m<\ell$,
\[
 0\le h=\frac{\sum_{m\ge1}a_mh_m}{F_*}
    \le\frac{\ell(F_*-1)}{F_*},\qquad
 \ell-h\ge\ell/F_* .
\]
We shall use the centered weight and its associated numerator
\begin{equation}\label{eq:mid-centered}
 d(r)=\ell-h+\log(1-r),\qquad
 K(r)=(1-r)d(r)P(r),\qquad
 \int_0^1d(r)P(r)\,dr=0 .
\end{equation}
The argument $r$ distinguishes $d(r)$ from the rank $d$.

\subsection{Density estimates near the endpoint}

\begin{lemma}\label{lem:mid-density}
For $0<r<1$ write $y=-\log(1-r)$. Then
\begin{align}
 P(r)&=D_0\frac{y^{\beta+1}}r E(y)=D_0 r^\beta H(r),
       \label{eq:mid-density}\\
 E(y)&=e^y\,\mathbb E_S\prod_{j=1}^d
     \left(\frac{yS_j}{e^{yS_j}-1}\right)^{\alpha_j},
 \qquad H(r)=(y/r)^{\beta+1}E(y).\notag
\end{align}
These functions satisfy
\begin{equation}\label{eq:mid-regularity}
 \begin{aligned}
 1\le E(y)&\le e^y,&
 0\le E'(y)/E(y)&\le1,\\
 1\le H(r)&\le(1-r)^{-\beta-2},&
 0\le H'(r)/H(r)&\le(\beta+2)/(1-r).
 \end{aligned}
\end{equation}
For $\eta=3/20$ both $P$ and $K$ are positive and increasing on
$0<r\le\eta$, with $K'(r)/K(r)>1$.
\end{lemma}

\begin{proof}
Formula \eqref{eq:mid-density} follows from
\eqref{eq:mid-dirichlet} and $dy/dr=e^y$. For each fixed $S$,
the logarithmic derivative of the integrand including $e^y$ equals
\[
 1-\sum_j\alpha_j S_j
       \left(\frac{e^{yS_j}}{e^{yS_j}-1}-\frac1{yS_j}\right).
\]
The parenthesis extends continuously to $1/2$ at zero and lies in
$[0,1]$ for positive argument $u$. Indeed its lower bound follows
from $1-e^{-u}\le u$, and the upper bound from $e^u\ge1+u$.
Since $\sum_j\alpha_j S_j\le1$, the derivative of the integrand is
between zero and the integrand itself. We may differentiate under the
expectation on compact $y$ intervals. Integration of
$0\le E'/E\le1$ from $E(0)=1$ proves the first line of
\eqref{eq:mid-regularity}.

Now $y/r=\int_0^1(1-rt)^{-1}\,dt$ lies in $[1,(1-r)^{-1}]$,
and its logarithmic derivative lies in $[0,(1-r)^{-1}]$ because
$t/(1-rt)\le1/(1-r)$ under the integral. Together with
$y'=1/(1-r)$ this proves the second line.
On the local interval, $d(r)\ge6.9/1.08+\log(0.85)>6$.
The function $P$ is increasing because $\beta\ge1/2$ and $H'\ge0$.
Differentiating \eqref{eq:mid-centered} gives
\[
 \frac{K'}K=\frac\beta r+\frac{H'}H
       -\frac{1+1/d(r)}{1-r}
 \ge\frac{1/2}{0.15}-\frac{7/6}{0.85}>1 .
\]
\end{proof}

\subsection{Two principal values with controlled signs}

For $0<v\le1/25$ let $a=v/(1+v)$, so $a\le1/26<\eta/2$.
For $W=P,K$ define
\[
 R_W=\operatorname{PV}\int_0^1\frac{W(r)}{r-a}\,dr,\qquad
 R_W^{\rm loc}=\operatorname{PV}\int_0^\eta\frac{W(r)}{r-a}\,dr .
\]
Subtracting the value at the pole gives the ordinary integral
formula
\begin{equation}\label{eq:mid-desing}
 R_W^{\rm loc}=W(a)\log\frac{\eta-a}{a}
            +\int_0^\eta\frac{W(r)-W(a)}{r-a}\,dr .
\end{equation}
The logarithm is positive. The divided differences are nonnegative
by Lemma~\ref{lem:mid-density}.

\begin{lemma}\label{lem:mid-pv}
The bounds
\[
 0<R_P^{\rm loc}<1.05D_0,\qquad
 0<R_P<1.72,\qquad 0<R_K<1.97
\]
hold throughout $0<v\le1/25$.
\end{lemma}

\begin{proof}
\emph{Local upper bound for $P$.}
When $\beta=1/2$, the derivative of $r^\beta$ is unbounded at zero.
Separate it by writing
\[
 \frac{R_P^{\rm loc}}{D_0}
 =H(a)\operatorname{PV}\int_0^\eta\frac{\sqrt r}{r-a}\,dr
   +\int_0^\eta \sqrt r\frac{H(r)-H(a)}{r-a}\,dr .
\]
With $r=t^2$ the singular integral has integrand
$2t^2/(t^2-a)=2+2a/(t^2-a)$, so its value is
\[
 2\sqrt\eta-\sqrt a\log\frac{\sqrt\eta+\sqrt a}{\sqrt\eta-\sqrt a}
 \le2\sqrt\eta .
\]
The bounds $H(a)\le0.96^{-5/2}$ and
$\sup_{[0,\eta]}H'\le(5/2)0.85^{-7/2}$ from
\eqref{eq:mid-regularity} now give
\[
 R_P^{\rm loc}/D_0
 \le2\sqrt\eta\,0.96^{-5/2}
     +\frac23\eta^{3/2}\frac52\,0.85^{-7/2}<1.05 .
\]

For $\beta\ge1$ put $\tau=\eta/(1-\eta)=3/17$. Differentiating
$P=D_0 r^\beta H$ and using \eqref{eq:mid-regularity} gives
\begin{align*}
 P'(r)/D_0
 &\le r^{\beta-1}(1-r)^{-\beta-2}
       \left(\beta+(\beta+2)\frac r{1-r}\right)\\
 &\le 0.85^{-3}\tau^{\beta-1}\big(\beta+(\beta+2)\tau\big)<2.5 .
\end{align*}
The logarithmic derivative of the last majorant in $\beta$ is at
most $\log\tau+(1+\tau)/(1+3\tau)<0$, and the value at $\beta=1$
is below $2.5$. As $P(0)=0$, we get $P(a)\le2.5aD_0$.
The mean value theorem in \eqref{eq:mid-desing} yields
\[
 R_P^{\rm loc}/D_0\le2.5\{a\log(\eta/a)+\eta\}
                   \le2.5(\eta/e+\eta)<1.05.
\]
These two cases exhaust the possible values of $\beta$.

\emph{Sign of the second principal value.}
Although $K$ is increasing locally, it is negative near $r=1$.
The centering in \eqref{eq:mid-centered} controls this part.
For $a<r\le\eta$, integration of $K'/K>1$ gives
$K(a)\le K(r)e^{-(r-a)}$. For $0<r<a$ it gives
$K(a)\ge K(r)e^{a-r}$. Using $1-e^{-t}\ge t/2$ for $0\le t\le1$
and $e^t-1\ge t$ shows on either side of $a$ that
\[
 \frac{K(r)-K(a)}{r-a}\ge K(r)/2 .
\]
It follows that
$R_K^{\rm loc}\ge(0.85/2)\int_0^\eta d(r)P(r)\,dr$.
Set $r_0=1-\exp(h-\ell)$, the unique zero of $d(r)$. We have
$r_0\ge1-\exp(-6.9/1.08)>0.99$. The function
$w(r)=(1-r)/(r-a)$ decreases on $[\eta,1]$. Hence
$(w(r)-w(r_0))d(r)\ge0$ there. Integrating and using centering
gives
\[
 \int_\eta^1\frac{K(r)}{r-a}\,dr
 \ge w(r_0)\int_\eta^1d(r)P(r)\,dr
 =-w(r_0)\int_0^\eta d(r)P(r)\,dr .
\]
Since $w(r_0)<0.01/(0.99-1/26)<0.02<0.85/2$, adding the two parts
gives $R_K>0$.

\emph{Global upper bounds.}
On the local interval $g(r)=(1-r)d(r)$ is positive and decreasing
because $g'=-d(r)-1<0$. It is bounded by $\ell$. Therefore
\[
 R_K^{\rm loc}=g(a)R_P^{\rm loc}
        +\int_0^\eta\frac{g(r)-g(a)}{r-a}P(r)\,dr
 \le\ell R_P^{\rm loc}.
\]
For $r\ge\eta$ we have
$1/(r-a)\le(1-a/\eta)^{-1}/r\le1.35/r$.
Use $P/r=P+(1-r)P/r$ and $K/r\le\ell(1-r)P/r$.
Equations \eqref{eq:mid-F} and \eqref{eq:mid-J} then imply
\begin{align*}
 0<R_P&<1.05D_0+1.35(F_*+J)\\
 &<1.05(0.044)+1.35(1.08+2.63(0.058))<1.72,\\
 0<R_K&<1.05\ell D_0+1.35\ell J\\
 &<1.05(0.34)+1.35(2.63)(0.45)<1.97 .
\end{align*}
\end{proof}

\subsection{Division and control of the phase}

\begin{proof}[Proof of Proposition~\ref{prop:mid-shore}]
In the slit plane put $\xi=1-1/x$ and set
$S=xF(x)$ and $I=x(G(x)-hF(x))$. Since $r/(r-\xi)=1+\xi/(r-\xi)$,
the moment representation and \eqref{eq:mid-centered} give
\begin{align}
 S&=\int_0^1\frac{rP(r)}{r-\xi}\,dr
   =F_*+\xi\int_0^1\frac{P(r)}{r-\xi}\,dr,\notag\\
 I&=\int_0^1\frac{r d(r)P(r)}{r-\xi}\,dr
   =\xi\int_0^1\frac{d(r)P(r)}{r-\xi}\,dr
   =\frac{\xi}{1-\xi}\int_0^1\frac{K(r)}{r-\xi}\,dr .
 \label{eq:mid-SI}
\end{align}
In the last equality expand $1-r=(1-\xi)-(r-\xi)$ in $K$ and
use centering again. As $x\to1+v+i0$, we have $\xi\to a+i0$ and
$\xi/(1-\xi)\to v$. The Plemelj boundary formula yields
\begin{equation}\label{eq:mid-SItrace}
 \begin{aligned}
 S&=F_*+a(R_P+i\pi P(a)),\\
 I&=v(R_K+i\pi K(a)),\qquad U(x)-h=I/S .
 \end{aligned}
\end{equation}
Continuity at the endpoint itself follows from Lemma~\ref{lem:mid-local}.
It can also be seen directly in \eqref{eq:mid-SI}. For each fixed
tuple both $P$ and $K$ vanish at zero and have derivative
$O(r^{-1/2})$ there, hence are H\"older continuous of exponent $1/2$.
For $\xi$ near zero subtract $W(t)$ in the local integral of
$W=P,K$ with $t=\max(0,\Re\xi)$. Since $|r-\xi|\ge|r-t|$, the
remainder is bounded in absolute value by a constant times
$\int_0^\eta |r-t|^{-1/2}\,dr\le4\sqrt\eta$. The term split off is
$W(t)(\log(\eta-\xi)-\log(-\xi))$, of size
$O(\sqrt{|\xi|}(1+|\log|\xi||))$. The two integrals in the last
expressions for $S$ and $I$ are therefore bounded as $\xi\to0$.
This gives $S\to F_*$ and $I\to0$ along either side.

At $r=a$ put $y=-\log(1-a)=\log(1+v)$. We have
$1\le y/a\le1+v$, $y\le v$ and $1\le E(y)\le1+v$. Thus
\eqref{eq:mid-density} gives
\begin{align}
 D_0y^\beta&\le P(a)\le D_0(1+v)^2v^\beta<0.01,\notag\\
 0&<K(a)\le\ell D_0(1+v)v^\beta<0.071 .
 \label{eq:mid-atpole}
\end{align}
The last two bounds follow on using $v^\beta\le1/5$.
Write $S=S_R+iS_I$. From \eqref{eq:mid-SItrace} and
Lemma~\ref{lem:mid-pv},
\[
 \begin{aligned}
 1\le S_R&<1.08+1.72/26<1.15,\\
 0<S_I&<0.01\pi/26<0.0013,\qquad
 1\le |S|^2<1.15^2+0.0013^2<1.325 .
 \end{aligned}
\]
Taking real parts after multiplying $I$ by $\overline S$ gives
\[
 0<\frac{A(v)-\log(1+v)}v
   =\frac{R_K S_R+\pi K(a)S_I}{|S|^2}
   <1.97+\pi(0.071)(0.0013)<2,
\]
where $S_R/|S|^2\le1/S_R\le1$ was used. Taking imaginary parts gives
\[
 \frac{B(v)}{\pi v}
   =\frac{K(a)S_R-aP(a)R_K}{|S|^2}<K(a).
\]
For the lower bound,
$d(a)=\ell-h-\log(1+v)\ge\ell/1.08-0.04>0.918\ell$. Factoring
$P(a)\ell$ out of the numerator now yields
\begin{align*}
 \frac{B(v)}{vP(a)\ell}
 &=\frac\pi{|S|^2}
   \left((1-a)\frac{d(a)}{\ell}S_R-\frac{aR_K}{\ell}\right)\\
 &>\frac\pi{1.325}\left(0.96(0.918)-\frac{0.04(1.97)}{6.9}\right)>2 .
\end{align*}
Inserting \eqref{eq:mid-atpole} proves \eqref{eq:mid-shore}.
Lemma~\ref{lem:mid-prefactor} proves \eqref{eq:mid-prefactor}.
Finally $v-v^2/2<\log(1+v)<v$ for $v>0$, while
$1.04\pi(0.34)<1.12$ and $1.02\pi<3.21$ with
$3.21(0.34)<1.1$. These inequalities give
\eqref{eq:mid-shore2} and \eqref{eq:mid-shore3}. In particular
$0<B(v)<\pi$ throughout the interval, so this continuous phase equals
the principal argument there.
\end{proof}

The program \texttt{bank\_check.py} checks the 35 numerical
comparisons underlying this section using real balls at 160-bit
precision. The analytic inequalities
preceding each comparison make the check uniform in the tuple and
in $v$.

\section{An effective contour and the signs in ranks five through nine}\label{sec:mid}

We now make the small arc construction in
\eqref{eq:mid-laplace} quantitative. The cut will extend to
$x=1+1/25$. In the $w$ plane this endpoint is $25/26$.
A short vertical segment joins it to the diagonal used for the radius.
The required bound on this segment is a bound on the real part of
$U-h$, even where its two integral kernels separately have a pole
in the boundary limit.

\subsection{The connecting segment}

\begin{proposition}\label{prop:mid-bridge}
For $d\ge5$ put $a=1/26$. In $w=1/x$ coordinates the upper path in $x$
from $1+1/25+i0$ to $-2$ consists of four pieces.
\[
 \begin{array}{c@{\qquad}l}
 \mathcal V & w=1-a-ib,\quad 0\le b\le a,\\
 \mathcal D_a & w=1-u-iu,\quad a\le u\le1/2,\\
 \mathcal H & w=v-i/2,\quad v\text{ decreasing from }1/2\text{ to }0,\\
 \mathcal A_0 & |w|=1/2,\quad -i/2\text{ to }-1/2
                       \text{ in the third quadrant}.
 \end{array}
\]
On the entire path, including boundary values,
\begin{equation}\label{eq:mid-bridge}
 M(w)=\log|Q(1/w)/\rho|>0.032.
\end{equation}
Its length in the $x$ plane, added to that of its conjugate, is
less than $14$.
\end{proposition}

\begin{figure}[hbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,
 contour/.style={draw=citeblue,very thick},
 axis/.style={draw=black!55,thin,->},
 cut/.style={draw=linkred,line width=1.15pt}]
\begin{scope}[x=3.65cm,y=3.65cm]
 \draw[axis] (-.64,0)--(1.18,0) node[below] {$\Re w$};
 \draw[axis] (0,-.635)--(0,.33) node[left] {$\Im w$};
 \draw[cut] (0,0)--(1,0);
 \draw[black!55,dashed] (1,0)--(.961538,-.038462);
 \draw[contour] (.961538,0)--(.961538,-.038462)
    --(.5,-.5)--(0,-.5) arc[start angle=-90,end angle=-180,radius=.5];
 \draw[contour,->] (.81,-.19)--(.685,-.315);
 \draw[contour,->] (.34,-.5)--(.185,-.5);
 \draw[contour,->] (-.25,-.433013) arc[start angle=-120,end angle=-140,radius=.5];
 \node[below right] at (.72,-.28) {$\mathcal D_a$};
 \node[below] at (.25,-.5) {$\mathcal H$};
 \node[below left] at (-.37,-.338) {$\mathcal A_0$};
 \node[above] at (-.5,0) {$-1/2$};
 \node[above right] at (0,0) {$0$};
 \node[above] at (1,0) {$1$};
 \node[below left] at (0,-.5) {$-i/2$};
 \draw[black!65,densely dotted] (.90,.055) rectangle (1.05,-.095);
\end{scope}
\begin{scope}[shift={(5.6cm,0cm)},x=1.85cm,y=1.85cm]
 \draw[axis] (-.1,0)--(2.52,0);
 \draw[cut] (0,0)--(2.2,0);
 \draw[black!55,dashed] (2.2,0)--(1.2,-1);
 \draw[contour] (1.2,0)--(1.2,-1)--(.23,-1.97);
 \draw[contour,->] (1.2,-.23)--(1.2,-.66);
 \draw[contour,->] (.83,-1.37)--(.56,-1.64);
 \fill (2.2,0) circle (1.2pt) node[above] {$1$};
 \fill (1.2,0) circle (1.2pt) node[above] {$1-a$};
 \fill (1.2,-1) circle (1.2pt) node[below right] {$1-a-ia$};
 \node[left] at (1.13,-.48) {$\mathcal V$};
 \node[left] at (.54,-1.52) {$\mathcal D_a$};
\end{scope}
\end{tikzpicture}
\caption{The lower path in the $w$ plane maps to the upper path in
$x$. The right panel enlarges the neighborhood of $w=1$. The dotted
frame locates that neighborhood. The dashed line is the original
diagonal, and the segment $[1-a,1]$ on the real axis represents the
part of the cut used for the jump integral.}\label{fig:mid-contour}
\end{figure}

\begin{proof}
The length bound follows from $|dx|=|dw|/|w|^2$ and the three
lengths already estimated in Section~\ref{sec:radius}. The additional
segment has $|w|\ge1-a$, giving the total upper bound
\[
 2\left(\frac{a}{(1-a)^2}+\sqrt2+2+\pi\right)<14 .
\]
We prove the margin first on $\mathcal V$ and then on the remaining
path shown in Figure~\ref{fig:mid-contour}.

\emph{A real lower bound for the denominator.}
Let $\xi=a+ib$ with $0<b\le a$, $w=1-\xi$ and $x=1/w$. Retain
the functions $P,K$ of Section~\ref{sec:shore} and write
\[
 S=xF(x)=\int_0^1\frac{rP(r)}{r-\xi}\,dr,\qquad
 I=S(U(x)-h)=\frac{\xi}{1-\xi}\int_0^1\frac{K(r)}{r-\xi}\,dr
\]
as in \eqref{eq:mid-SI}. The first integral gives $\Im S>0$.
Since $\Im x>0$, Lemma~\ref{lem:earlyU} gives $\Im U(x)>0$.
The identity
$\Re I=(\Re S)\Re(U(x)-h)-(\Im S)\Im U(x)$ then shows that
\begin{equation}\label{eq:mid-ratio}
 \Re(U(x)-h)\ge\frac{\Re I}{\Re S}\quad\text{whenever }\Re S>0 .
\end{equation}
Put $\Delta=(r-a)^2+b^2$. The contribution of $[0,2a]$ to $\Re S$
is nonnegative. Indeed, pairing $r=a-t$ with $r=a+t$ gives
\[
 \int_0^a\frac{t}{t^2+b^2}
     \big((a+t)P(a+t)-(a-t)P(a-t)\big)\,dt\ge0
\]
by monotonicity. On $r\ge2a$,
$r(r-a)-\Delta=a(r-a)-b^2\ge a^2-b^2\ge0$.
Thus $\Re S\ge F_*-\int_0^{2a}P(r)\,dr$.
For $r\le2a$, \eqref{eq:mid-regularity} gives
\[
 P(r)\le D_0 r^{s-2}(1-r)^{-s}
       =D_0\frac{\sqrt r}{(1-r)^{5/2}}
                \left(\frac r{1-r}\right)^{s-5/2}
       \le0.044(1-2a)^{-5/2}\sqrt r.
\]
Upon integration,
\begin{equation}\label{eq:mid-ReS}
 \Re S\ge1-0.044(1-2a)^{-5/2}\frac23(2a)^{3/2}>0.999 .
\end{equation}

\emph{The numerator.}
Put $c_0=a-a^2-b^2\ge a(1-2a)>0$. Direct multiplication gives
$\xi/(1-\xi)=(c_0+ib)/|1-\xi|^2$, and hence
\[
 \Re I=\frac1{|1-\xi|^2}
       \int_0^1\frac{c_0(r-a)-b^2}{\Delta}K(r)\,dr .
\]
Split the integral at $r_1=9a/4$ and $r_0=1-\exp(h-\ell)$, where
$r_1<0.15$ and $r_0>0.99$.

On $[0,r_1]$ the term containing $c_0(r-a)$ has nonnegative integral.
On $[0,2a]$ use the preceding pairing with $K$ in place of $rP$,
and on $[2a,r_1]$ each factor is nonnegative. By the bound for $P$
just used and $\ell D_0<0.34$, we have
\[
 K(r)\le0.34(1-r_1)^{-3/2}\sqrt r<0.39\sqrt r
 \qquad(0<r\le r_1).
\]
Since $b^2/((r-a)^2+b^2)$ increases with $b$, use $b=a$ to bound
the remaining loss and $|1-\xi|^2\ge(1-a)^2$. The substitution
$r=ay$ gives the upper bound
\begin{equation}\label{eq:mid-initial}
 \frac{0.39a^{3/2}}{(1-a)^2}
       \int_0^{9/4}\frac{\sqrt y}{1+(y-1)^2}\,dy
 <\frac{0.39a^{3/2}}{(1-a)^2}\,1.8<0.149a .
\end{equation}
For clarity, $\sqrt y\le(1+y)/2=1+(y-1)/2$, so the integral is at
most
\[
 \left[\arctan(y-1)+\tfrac14\log(1+(y-1)^2)\right]_0^{9/4}
 =\frac\pi4+\arctan(5/4)+\tfrac14\log(41/32)<1.8.
\]
Here $\arctan(5/4)-\pi/4\le1/8$ by the derivative on $[1,5/4]$,
and $\log(41/32)<9/32$. The last comparison in
\eqref{eq:mid-initial} is equivalent, after division by $a$ and
squaring, to $(0.39\cdot1.8)^2 a<0.149^2(1-a)^4$.

On $[r_1,r_0]$ we have $K\ge0$ and
\[
 c_0(r-a)-b^2\ge a^2\big((1-2a)5/4-1\big)>0.
\]
Finally for $r>r_0$ write $z=-\log(1-r)>\ell-h$.
The maximum of $e^{-z}(z-\ell+h)$ is attained at $z=\ell-h+1$,
and so
\[
 (1-r)|d(r)|\le e^{h-\ell-1}<0.001.
\]
This follows from $\ell>6.9$, $h<0.252$ and $e^7>1000$. The
positive kernel numerator is at most $a(r-a)$ and
$\Delta\ge(r-a)^2$. It follows that the final loss is at most
\[
 \frac{0.001a}{(1-a)^2(0.99-a)}
            \int_{r_0}^1P(r)\,dr
 \le\frac{0.001a F_*}{(1-a)^2(0.99-a)}<0.0013a .
\]
Together the three estimates give $\Re I>-0.1503a$.
Equations \eqref{eq:mid-ratio} and \eqref{eq:mid-ReS} yield
$\Re(U(x)-h)>-0.151a$. Thus all of $\mathcal V$ satisfies
\[
 M(w)\ge f(a)-0.151a>0.03261 .
\]
The endpoint $b=0$ follows by the upper boundary value in
\eqref{eq:mid-SItrace}, since the lower numerical bound is independent
of $b$.

\emph{The first two intervals on the diagonal.}
The bound $0.78u$ in Proposition~\ref{prop:mid-contour} is sufficient
at $u=1/24$, but is too small at $u=1/26$. For the missing interval
we sharpen \eqref{eq:mid-polys} to
\[
 \frac{2-y}{1+(y-1)^2}\le3(1-y/8)^8\qquad(0\le y\le2).
\]
To verify the inequality, form the degree-ten polynomial
\[
 R(y)=3(1+(y-1)^2)(8-y)^8-8^8(2-y).
\]
Using \eqref{eq:mid-bern}, the smallest coefficients in the Bernstein
basis on $[0,1]$ and $[1,2]$ are $517187$ and $1092027/5$,
respectively. This finite check uses only multiplication and binomial
coefficients.

For $1/(k+1)\le u\le1/k$ with $k=24,25$ the same monotonicity
argument as in the proof of Proposition~\ref{prop:mid-contour} gives
$t^k=(1-uy)^k\ge(1-y/8)^8$ on $[0,2]$. Equations
\eqref{eq:mid-loss} and \eqref{eq:mid-Hb} give
\[
 M(w)\ge f(1/(k+1))-3H_k
 \ge f(1/(k+1))-\frac45(k+1/2)^{-3/2}.
\]
For $k=24$ use $\frac45(k+1/2)^{-3/2}<0.0066$, and for $k=25$
use $0.00622$. The resulting lower bounds are $0.03335$ and
$0.03220$, respectively. On the next three intervals the bounds
from Proposition~\ref{prop:mid-contour} are
\[
\begin{array}{c|ccc}
 u &[1/24,1/20]&[1/20,1/10]&[1/10,1/5]\\ \hline
 M(w)\text{ exceeds}&0.78/24&0.67/20&0.52/10 .
\end{array}
\]
Each exceeds $0.032$. The rest of the path has $M(w)>0.1$,
which completes the proof.
\end{proof}

\subsection{An explicit threshold for all five ranks}

\begin{proposition}\label{prop:mid-sign}
If $5\le d\le9$ and $n\ge1537$, then $b_n<0$.
\end{proposition}

\begin{proof}
Here $s=d/2$ ranges from $5/2$ to $9/2$ in steps of $1/2$.
Since $s\log16>d$ and $2\pi<7$, Proposition~\ref{prop:mid-shore}
implies, for $0<v\le1/25$,
\begin{equation}\label{eq:mid-uniform}
 \begin{aligned}
 0.98v&<A(v)<3v,\\
 2(0.98)^{s-2}\frac{d}{7^s\Gamma(s)}v^{s-1}
    &<B(v)<1.12v^{s-1}.
 \end{aligned}
\end{equation}
Join the two paths in Proposition~\ref{prop:mid-bridge} to both
sides of the slit, oriented as in Proposition~\ref{prop:earlyjump}.
The curve is the deformation of $\Gamma$ obtained by inserting the
segment $\mathcal V$ and its reflection, with the two boundary values
of $[1-a,1]$ in the $w$ plane. The only zero of $Q$ off the slit
is the simple zero at the origin. The endpoint limit follows from
Lemma~\ref{lem:mid-local}. Thus \eqref{eq:earlyjump} gives
\begin{equation}\label{eq:mid-contour-sign}
 \begin{aligned}
 2\pi C n\rho^n b_n&=-2I_n+E_n,\qquad |E_n|<14e^{-0.032n},\\
 I_n&=\int_0^{1/25}e^{-nA(v)}\sin(nB(v))\,dv .
 \end{aligned}
\end{equation}
It suffices to prove $nI_n>E_n^*$, where
$E_n^*=7n e^{-0.032n}$. Appendix~\ref{app:arc} gives an independent
differential equation verification with a margin of $0.039$ on
another exterior contour. The analytic margin $0.032$ suffices here.

Set $y=nv$. The scaled integral is
\[
 nI_n=\int_0^{n/25}e^{-nA(y/n)}\sin(nB(y/n))\,dy .
\]
Define $\lambda_n=(2.7n^{s-2})^{1/(s-1)}$. For $y\le\lambda_n$
within the range of integration,
\[
 nB(y/n)<1.12\,y^{s-1}n^{2-s}
          \le1.12\cdot2.7<\pi.
\]
Only $y>\lambda_n$ can contribute a negative part. Its absolute
contribution is at most
\[
 V_n=\int_{\lambda_n}^\infty e^{-0.98y}\,dy
     =\frac{e^{-0.98\lambda_n}}{0.98}.
\]
This remains an upper bound when $\lambda_n\ge n/25$.

For $n\ge1537$ the interval $0\le y\le1$ lies inside both
$[0,n/25]$ and $[0,\lambda_n]$. There
$0\le nB(y/n)\le1.12/\sqrt n<0.03$, so
$\sin(nB)\ge0.9\,nB$ by $\sin t\ge t-t^3/6$. Also
$e^{-nA(y/n)}\ge e^{-3}>1/21$. The contribution of this interval
is bounded below by
\begin{align*}
 \int_0^1 e^{-nA(y/n)}\sin(nB(y/n))\,dy
 &\ge\frac{1.8(0.98)^{s-2}d}{21\cdot7^s\Gamma(s)}
            n^{2-s}\int_0^1 y^{s-1}\,dy\\
 &>\frac{1.7d}{21s\,7^s\Gamma(s)}n^{2-s}.
\end{align*}
In the last step we used $1.8(0.98)^{5/2}>1.7$.
The finite comparisons in the supplement use the weaker lower
bound obtained by dropping a factor of $n$. In their notation,
\begin{equation}\label{eq:mid-Pn}
 P_n=\frac{1.7d}{21s\,7^s\Gamma(s)}n^{1-s},\qquad
 nI_n> nP_n-V_n\ge P_n-V_n .
\end{equation}
This explicit relaxation allows the comparison to be read directly
from the accompanying numerical records.

For each fixed $s$ regard $n$ temporarily as a positive real variable.
Since $\lambda_n$ is proportional to $n^{(s-2)/(s-1)}$, the two
logarithmic derivatives are
\begin{align*}
 n\frac{d}{dn}\log\frac{V_n}{P_n}
     &=s-1-0.98\,\frac{s-2}{s-1}\lambda_n,\\
 n\frac{d}{dn}\log\frac{E_n^*}{P_n}
     &=s-0.032n .
\end{align*}
Both are decreasing. Their negativity at $n_0=1537$ and the bound
$(V_{n_0}+E_{n_0}^*)/P_{n_0}<1$ prove the required estimate for
all $n\ge n_0$. The relevant comparisons are displayed in
Table~\ref{tab:mid-threshold}. For the second logarithmic derivative one simply
uses $0.032 n_0=49.184>9/2$.

\begin{table}[htbp]
\centering\small
\caption{Comparisons at $n_0=1537$. Comparing the second and third
columns verifies negativity of the first logarithmic derivative.
The last two columns give strict one-sided bounds.}\label{tab:mid-threshold}
\begin{tabular}{@{}cccc@{}}
\toprule
$d$& $s-1$ &
 $0.98\,\lambda_{n_0}(s-2)/(s-1)$ exceeds &
 $(V_{n_0}+E_{n_0}^*)/P_{n_0}$ is below\\
\midrule
5 & $1.5$ & $7$  & $0.020$\\
6 & $2$   & $31$ & $0.000001$\\
7 & $2.5$ & $70$ & $0.000009$\\
8 & $3$   & $120$ & $0.002$\\
9 & $3.5$ & $170$ & $0.305$\\
\bottomrule
\end{tabular}
\end{table}
These are finite elementary comparisons involving only powers,
exponentials and gamma values at integers or half-integers. The script
\texttt{closure.py} uses 160-bit real balls to test both derivative signs and
the common upper bound $0.32$ on the ratio. In the most restrictive
row, $d=9$, the ratio lies between $0.30487$ and $0.30488$.
Equations \eqref{eq:mid-Pn} and \eqref{eq:mid-contour-sign} now
give $b_n<0$ in the asserted range.
\end{proof}

\subsection{Certification of the initial degrees}

\begin{proposition}[Finite ranges]\label{prop:mid-prefix}
For $5\le d\le9$ and $2\le n\le1536$ one has $b_n<0$.
For $10\le d\le15$ the same assertion holds for $2\le n\le512$.
\end{proposition}

\begin{proof}
\emph{Enumeration.}
A tuple may be sorted in nondecreasing order because the series
depend only on the multiset of parameters. To bound its entries,
write $N=\prod_{p^e\parallel N}p^e$ using $p$ for a prime in this
paragraph. Then
\[
 \frac{\varphi(N)^2}{N}=
    \prod_{p^e\parallel N}p^{e-2}(p-1)^2\ge\frac12.
\]
Indeed for $e=1$ and $p\ge3$ the factor is at least $4/3$, and
for $e\ge2$ it is at least one. The only smaller factor is $1/2$
at $p=2$, $e=1$. Thus $2\le N_i\le2d^2$ when $\varphi(N_i)\le d$.

Form the sorted list $(q_j,w_j)$ with $2\le q_j\le2d^2$ and
$w_j=\varphi(q_j)\le d$. Denote by $\mathcal T(R,j)$ the ordered
tuples of total rank $R$ with all denominator indices at least $j$.
The empty tuple is the only member when $R=0$, and otherwise
\[
 \mathcal T(R,j)=
 \bigsqcup_{\substack{i\ge j\\w_i\le R}}
    \big\{(q_i,\mathbf M):\ \mathbf M\in\mathcal T(R-w_i,i)\big\}.
\]
The rank decreases at each step. Using $i$ as the next lower bound
allows repeated denominators, while the first entry distinguishes
the branches. This proves completeness and uniqueness. For instance,
a rank-five tuple must contain $2$, since all other totients are
even. Removing a single $2$ from the sorted tuple gives exactly
one of the fourteen rank-four tuples.

\emph{Formal computation.}
Let $N$ now denote the last degree required in a given row of
Table~\ref{tab:mid-prefix}. Use $x=Cz$ and $y=Cq$. The series to
be reverted is
\[
 W(x)=C Q(x)=x e^{U(x)},\qquad
 X(y)=W^{-1}(y)=C Z(y/C)=\sum_{n\ge1}x_n y^n .
\]
It follows that $x_n=C^{1-n}b_n$, so their signs coincide.
Starting with $a_0=1$ and $h_0=0$, compute through $j=N-1$
using
\begin{align*}
 a_j&=a_{j-1}\prod_{\alpha\in\mathcal A}\frac{j-1+\alpha}{j},\\
 h_j&=h_{j-1}+\sum_{\alpha\in\mathcal A}
                \left(\frac1{j-1+\alpha}-\frac1j\right).
\end{align*}
For clarity, if $e^{U(x)}=\sum_{j\ge0} e_j x^j$ then the identities
$FU=G$ and $(e^U)'=U'e^U$ give
\[
 m_j=a_jh_j-\sum_{i=1}^{j-1}a_{j-i}m_i,\qquad
 e_0=1,\qquad
 e_j=\frac1j\sum_{i=1}^j i m_i e_{j-i}\quad(j\ge1).
\]
Thus $W=x+\sum_{k=2}^N e_{k-1}x^k\bmod x^{N+1}$.
The identity $W(X(y))=y$ determines $x_1=1$ and, for $n\ge2$,
\begin{equation}\label{eq:mid-revert}
 x_n=-\sum_{k=2}^n e_{k-1}
       \sum_{\substack{j_1+\cdots+j_k=n\\j_i\ge1}}
             x_{j_1}\cdots x_{j_k}.
\end{equation}
Every $j_i$ on the right is at most $n-1$. This triangular identity
also explains why truncating $F,G$ modulo $x^N$ suffices for
reversion through $y^N$. The implementation in \texttt{global\_degrees.py} uses fast series
division, exponentiation and reversion in Arb~\cite{Arb}.

\emph{Strict comparisons.}
Every rational input is enclosed in a real ball at the working
precision. At each degree the interval for $x_n$ must have positive
lower endpoint for $n=1$ or negative upper endpoint for $n\ge2$.
A failed comparison triggers a fresh computation at double
precision, with at most six attempts. Failure to separate any
interval from zero after those attempts stops the test. All rows
passed. The accompanying files list the sorted tuple, last degree,
working precision and smallest relative accuracy of its coefficient
balls. A separate count compares the complete list with the enumeration
above.

\begin{table}[htbp]
\centering\small
\caption{Initial coefficient certificates. Counts include $b_1=1$.
Precision is the largest working precision used in the row.
Accuracy is the smallest certified relative accuracy over all its
coefficients. Both quantities are in bits.}\label{tab:mid-prefix}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Rank & Tuples & Last degree & Precision & Accuracy\\
\midrule
5 & 14 & 1536 & 960 & 122\\
6 & 40 & 1536 & 576 & 99\\
7 & 40 & 1536 & 576 & 300\\
8 & 106 & 1536 & 256 & 94\\
9 & 106 & 1536 & 256 & 158\\
10 & 254 & 512 & 112 & 82\\
11 & 254 & 512 & 112 & 89\\
12 & 582 & 512 & 112 & 91\\
13 & 582 & 512 & 112 & 93\\
14 & 1256 & 512 & 112 & 94\\
15 & 1256 & 512 & 112 & 95\\
\bottomrule
\end{tabular}
\end{table}

The two blocks in Table~\ref{tab:mid-prefix} contain $306$ and
$4184$ tuples. They account for
$306\cdot1536+4184\cdot512=2\,612\,224$ certified coefficients in
$4490$ tuples, including the linear terms.
\end{proof}

\begin{example}[Five half-parameters]\label{ex:mid-five}
Take $\mathbf N=(2,2,2,2,2)$. Then $C=4^5=1024$,
$a_1=1/32$, $a_2=(3/8)^5$, $h_1=5$ and $h_2=35/6$. Thus
\[
 m_1=\frac5{32},\qquad
 m_2=\left(\frac38\right)^5\frac{35}6-\frac5{1024}
     =\frac{2515}{65536}.
\]
Equation \eqref{eq:mid-revert} gives
$x_2=-e_1=-m_1$ and
$x_3=-2e_1x_2-e_2=\tfrac32m_1^2-m_2=-115/65536$.
Rescaling gives
\[
 Z(q)=q-160q^2-1840q^3+O(q^4).
\]
This example exhibits the change in the third coefficient from
the rank-four computation in Example~\ref{ex:quadintro}.
\end{example}

Propositions~\ref{prop:mid-sign} and~\ref{prop:mid-prefix} prove
Theorem~\ref{thm:signs} for $5\le d\le9$. For $10\le d\le14$ the
analytic threshold in Section~\ref{sec:high} is $32d\le448$, so
the computation through $512$ overlaps the next argument. The
rank-fifteen row checks the transition to the uniform proof, which
covers all initial degrees for $d\ge15$.

\section{Uniform signs from rank ten onwards}\label{sec:high}

In this section put $d=\Phi$, $s=d/2$ and
\[
 N_d=\max(32d,d^2)=\max(64s,4s^2).
\]
We use a circle of fixed radius in the $x$-plane. Its contribution decays exponentially with $n$. The more delicate issue is that the jump of $U$ on the cut can also become small as the rank increases. We retain the dependence on $D$ in both estimates below.

\begin{proposition}\label{pr:hi}
If $d\ge10$ and $n\ge N_d$, then $b_n<0$. If $d\ge15$, the same conclusion holds for $2\le n\le N_d$.
\end{proposition}

We prove the large-degree assertion first, then estimate the initial degrees by convolutions. For $10\le d\le14$ the initial degrees are covered by Section~\ref{sec:mid}.

\subsection{Product estimates that retain the dependence on the parameters}

Write the complementary pairs as $(u_i,1-u_i)$ and put
\[
 p_i=4u_i(1-u_i),\quad P=\prod_i p_i,\quad
 p_i^*=\frac{9p_i}{8+p_i},\quad P_*=\prod_i p_i^*,\quad
 c_j=\frac{(1/2)_j}{j!}=4^{-j}\binom{2j}{j}.
\]
An unpaired half contributes a factor $c_j$ in $a_j$ and contributes one in $h_1$.

\begin{lemma}\label{lem:products-hi}
The following bounds hold for $d\ge10$ and integers $j,r,t\ge1$.
\begin{align}
 d\le h_1\le\ell\le h_1+d/2,\qquad
 & h_1P\le d,\quad h_1P_*\le d,\quad
 \ell\max(P,P_*)\le 3d/2,\label{eq:hh1}\\
 a_j\le P c_j^d,\qquad
 &\frac{a_ra_t}{a_{r+t}}\le P_*\left(\frac{c_rc_t}{c_{r+t}}\right)^d,
 \qquad \frac{c_rc_t}{c_{r+t}}\le\frac23,\label{eq:hh2}\\
 (2\pi)^{-s}\le D\le P\pi^{-s},\qquad &\ell D\le 3s\pi^{-s}.\label{eq:hh3}
\end{align}
\end{lemma}

\begin{proof}
A pair contributes $1/u_i+1/(1-u_i)-2=4/p_i-2$ to $h_1$. Since $(1-p_i^*)/p_i^*=8(1-p_i)/(9p_i)$, we can write
\[
 h_1=d+4\sum_i\frac{1-p_i}{p_i}
     =d+\frac92\sum_i\frac{1-p_i^*}{p_i^*}.
\]
For any $0<q_i\le1$, the expansion of $\prod_i(q_i+1-q_i)=1$ gives
\[
 \prod_iq_i+\sum_i(1-q_i)\prod_{k\ne i}q_k\le1 .
\]
Only the terms with zero or one factor of the form $1-q_i$ are retained. Multiplying the two expressions for $h_1$ by the corresponding products proves $h_1P,h_1P_*\le d$, since $d\ge9/2$. For $k\ge1$,
\[
 \frac1{k+\alpha}-\frac1{k+1}
 =\frac{1-\alpha}{(k+\alpha)(k+1)}
 \le\frac{1-\alpha}{k(k+1)} .
\]
Summing in $k$ and using $\sum_\alpha(1-\alpha)=d/2$ proves \eqref{eq:hh1}.

Let $R_j=a_j/c_j^d$. The contribution of a pair to $R_j$ is
\[
 \prod_{k=0}^{j-1}
 \frac{(k+u_i)(k+1-u_i)}{(k+1/2)^2}
 =\prod_{k=0}^{j-1}\left(1-\frac{(u_i-1/2)^2}{(k+1/2)^2}\right).
\]
The successive quotients $R_{j+1}/R_j$ are nondecreasing and at most one, so $R_j\le R_1=P$. For positive indices,
\[
 \frac{R_{r+1}R_t/R_{r+t+1}}{R_rR_t/R_{r+t}}
 =\frac{R_{r+1}/R_r}{R_{r+t+1}/R_{r+t}}\le1 .
\]
Symmetry gives the same comparison in $t$. Thus the maximum is at $r=t=1$. The factors for $k=0,1$ are $p_i$ and $(8+p_i)/9$, respectively, so $R_1^2/R_2=P_*$. The same quotient argument for $c_{j+1}/c_j=(j+1/2)/(j+1)$ gives the maximum $c_1^2/c_2=(1/4)/(3/8)=2/3$. This proves \eqref{eq:hh2}.

Finally reflection of the gamma function gives
\[
 D^2=\pi^{-d}\prod_{\alpha\in\mathcal A}\sin(\pi\alpha).
\]
For each $N_i$ the product of $2\sin(\pi a/N_i)$ over the reduced fractions is the absolute value of the cyclotomic polynomial of index $N_i$ at one. This is a nonzero integer, and hence $D^2\ge(2\pi)^{-d}$. For the opposite inequality write $v=|1-2u_i|$. Concavity of the sine on $[0,\pi/4]$ gives $\sin(\pi v/4)\ge v/\sqrt2$, whence
\[
 \sin(\pi u_i)=1-2\sin^2(\pi v/4)\le1-v^2=p_i.
\]
The paired factors in $D$ are $\sin(\pi u_i)/\pi$, and a single half contributes $\pi^{-1/2}$. This proves the upper bound, and multiplying by $\ell$ and using \eqref{eq:hh1} gives the last assertion.
\end{proof}

\subsection{The quotient and its Euler derivative on an annulus}
We use the beta product $T$ of Section~\ref{sec:pick}. Denote by $B(t)$ the density of $Y=-\log T$ and set $H(t)=(\ell-t)B(t)$. In particular $\int B=1$ and $\int H=0$. For $x=e^w$ off the cut,
\begin{equation}\label{eq:logdens}
 F(e^w)=1+\int_0^\infty\frac{B(t)}{e^{t-w}-1}\,dt,\qquad
 G(e^w)=\int_0^\infty\frac{H(t)}{e^{t-w}-1}\,dt .
\end{equation}
This follows by splitting $(1-e^{w-t})^{-1}=1+(e^{t-w}-1)^{-1}$. A dot below denotes differentiation with respect to $w$, so that $\dot F=xF'(x)$.

\begin{lemma}\label{lem:annulus}
For $0\le\Re w\le1/4$, $|\Im w|\le\pi$ and $d\ge10$, including the two limiting values on the cut,
\begin{equation}\label{eq:hhsmall}
 |U(e^w)|\le1/20,\qquad |\dot U(e^w)|\le1/8 .
\end{equation}
\end{lemma}

\begin{proof}
We give the details of the three estimates used to control the singular kernel in \eqref{eq:logdens}.

\smallskip\noindent\emph{Step 1. The density and its first two derivatives.}
For one parameter the density is $(e^t-1)^{-\alpha}/(\Gamma(\alpha)\Gamma(1-\alpha))$. Factor out $t^{-\alpha}$, and make the substitution $t_\alpha=t S_\alpha$ in the convolution. The Jacobian is $t^{d-1}$ and the powers of $t$ in the densities multiply to $t^{-s}$. The integral over the simplex has normalizing factor $\prod_\alpha\Gamma(1-\alpha)/\Gamma(s)$. Hence
\begin{equation}\label{eq:Vhi}
 B(t)=K t^{s-1}V(t),\qquad K=\frac D{\Gamma(s)},\qquad
 V(t)=\mathbb E\prod_\alpha
 \left(\int_0^1e^{tS_\alpha v}\,dv\right)^{-\alpha},
\end{equation}
where $S$ has the Dirichlet distribution with parameters $1-\alpha$. The variable inside the expectation, say $J(t,S)$, lies between $e^{-t}$ and 1, since $\sum\alpha S_\alpha\le1$. For fixed $S$ and $\alpha$, let $\mathbb E_\alpha$ and $\operatorname{Var}_\alpha$ refer to the probability density proportional to $e^{tS_\alpha v}$ on $0\le v\le1$. Logarithmic differentiation gives
\[
 (\log J)'=-\sum_\alpha\alpha S_\alpha\mathbb E_\alpha v,\qquad
 (\log J)''=-\sum_\alpha\alpha S_\alpha^2\operatorname{Var}_\alpha(v).
\]
Both quantities lie in $[-1,0]$. The identities $J'=J(\log J)'$ and $J''=J((\log J)'^2+(\log J)'')$ justify differentiation under the expectation and give $|V'|\le1$, $|V''|\le2$.

On $[0,1/2]$ set $b=2^{1-s}\pi^{-s}/\Gamma(s)$. Differentiating $t^{s-1}V(t)$ once and twice and using \eqref{eq:hh3} bounds $B,B',B''$ in absolute value by
\[
 \beta_0=b,\qquad \beta_1=(2s-1)b,\qquad
 \beta_2=\bigl(4(s-1)(s-2)+4(s-1)+2\bigr)b.
\]
For $H,H',H''$, the corresponding bounds are $3s \beta_0$, $3s \beta_1+\beta_0$, $3s \beta_2+2\beta_1$. Indeed $\ell-t>0$ on this interval, $\ell D\le3s\pi^{-s}$, and $H''=(\ell-t)B''-2B'$. The largest bounds occur at $s=5$. To see this, expand each polynomial factor as a positive sum of products of distinct factors among $s,s-1,s-2$, using $2s-1=2(s-1)+1$. The logarithmic derivative of each product is bounded by
\[
 1/s+1/(s-1)+1/(s-2)\le47/60<\log(2\pi),
\]
whereas $b=2(2\pi)^{-s}/\Gamma(s)$ and $\Gamma$ increases for $s\ge5$. At $s=5$, $\Gamma(5)=24$ and $\pi>3.14$ yield the following outward bounds.
\begin{equation}\label{eq:hiBd}
\begin{array}{c|rrr}
 A&\|A\|_\infty&\|A'\|_\infty&\|A''\|_\infty\\ \hline
 B&0.000009&0.00008&0.00060\\
 H&0.00013 &0.0012&0.009
\end{array}
\end{equation}

\smallskip\noindent\emph{Step 2. Local subtraction.}
Put $y=\Re w$, $\eta=1/2$ and $J_A(w)=\int_0^\eta A(t)/(e^{t-w}-1)\,dt$ for $A=B,H$. For $\Im w\ne0$,
\begin{align}
 J_A(w)&=\int_0^\eta\frac{A(t)-A(y)}{e^{t-w}-1}\,dt
       +A(y)\{\log(1-e^{w-\eta})-\log(1-e^w)\}.\label{eq:subtracthi}
\end{align}
The two principal logarithms are obtained by integrating the kernel in $t$. The segment $1-e^{w-t}$ stays off the negative real axis. Since $|e^{t-w}-1|\ge|e^{t-y}-1|\ge e^{-1/4}|t-y|$, the integral in \eqref{eq:subtracthi} has modulus at most $\eta e^{1/4}\|A'\|_\infty$. For $0<y\le1/4$ the moduli of the two arguments of the logarithms lie in $[1-e^{-1/4},2]$ and $[y,1+e^{1/4}]$, respectively. The difference of their arguments has absolute value at most $2\pi$. Thus the brace has modulus at most $9+|\log y|$. As $A(0)=0$ and $y(9+|\log y|)\le3$, this proves
\begin{equation}\label{eq:localJ}
 |J_A|\le4\|A'\|_\infty,\qquad
 |\dot J_A|\le4\|A''\|_\infty+4\|A\|_\infty .
\end{equation}
For the second bound differentiate the kernel in $w$, which is the negative of its derivative in $t$. Integration by parts gives $\dot J_A=J_{A'}-A(\eta)/(e^{\eta-w}-1)$. Use $A'(0)=0$ and $(e^{1/4}-1)^{-1}<4$. The subtracted integrals pass to the two boundary values by dominated convergence, including at $y=0$ where $y\log y\to0$. On the upper lip the last logarithm in \eqref{eq:subtracthi} has argument $-\pi$, so $\Im J_A(y+i0)=\pi A(y)$.

\smallskip\noindent\emph{Step 3. The remaining integral.}
For $t\ge\eta$ put $\xi=e^{1/4}$ and $r=e^{-1/4}$. We can expand in $e^{w-t}$, of modulus at most $r$. Keep the first two terms separately. Starting at $j=3$ factor out $e^{3(y-t)}$ and bound the remaining geometric series in absolute value. For the derivative the multiplier becomes $j$ and $\sum_{k\ge0}(k+3)r^k=3/(1-r)+r/(1-r)^2$. By \eqref{eq:hh2}, the resulting bounds for the tail of $F-1$ and its derivative are
\begin{align*}
 L_0&=\xi c_1^d+\xi^2c_2^d+\frac{\xi^3c_3^d}{1-r},\\
 L_1&=\xi c_1^d+2\xi^2c_2^d+
        \xi^3c_3^d\left(\frac3{1-r}+\frac{r}{(1-r)^2}\right).
\end{align*}
For $G$ and $\dot G$ use $2dL_0$ and $2dL_1$. In fact the two moments in the inequality below are $a_j$ and $(\ell-h_j)a_j$, respectively. For $j\ge1$,
\begin{align*}
 \int_0^\infty |\ell-t|B(t)e^{-jt}\,dt
 &\le\ell a_j+(\ell-h_j)a_j\\
 &\le(\ell+d/2)P c_j^d\le 2d c_j^d.
\end{align*}
We used $\ell-h_j\le\ell-h_1\le d/2$. All four bounds decrease with $d$, since $(d+1)c_j/d<1$. Substituting $d=10$, $(c_1,c_2,c_3)=(1/2,3/8,5/16)$, $\xi<1.285$, $r<0.779$ gives upper bounds $0.0015,0.0021,0.030,0.042$, respectively. Equations \eqref{eq:hiBd} and \eqref{eq:localJ} now give
\begin{align*}
 |F-1|&<0.0015+4(0.00008)<0.002,\\
 |\dot F|&<0.0021+4(0.00060+0.000009)<0.005,\\
 |G|&<0.030+4(0.0012)<0.035,\\
 |\dot G|&<0.042+4(0.009+0.00013)<0.080 .
\end{align*}
Thus $|F|>0.998$, and the quotient rule yields
\[
 |U|<\frac{0.035}{0.998}<\frac1{20},\qquad
 |\dot U|<\frac{0.080}{0.998}
           +\frac{0.035\cdot0.005}{0.998^2}<\frac18 .
\]
\end{proof}

\subsection{A lower bound for the entire oscillatory integral}

\begin{proof}[Proof of Proposition~\ref{pr:hi} for $n\ge N_d$]
On the upper side of the cut define
\[
 A(y)+iW(y)=y+U(e^y+i0)-h,\qquad 0\le y\le1/4.
\]
Here $y$ denotes $\log x$, whereas the parameter on the straight cut in the preceding sections was $x-1$. As $A(0)=0$ and $|A'(y)-1|\le1/8$ by Lemma~\ref{lem:annulus}, we have
\begin{equation}\label{eq:hiphase}
 7y/8\le A(y)\le9y/8.
\end{equation}
Equivalently, integrate $\dot U$ along a line of constant positive imaginary part and take the limit in \eqref{eq:hhsmall}. The imaginary parts in \eqref{eq:logdens} are $\pi B(y)$ and $\pi(\ell-y)B(y)$. Expanding $\Im(FU)=\Re F\cdot W+\Im F\cdot\Re U$ gives
\[
 W(y)=\pi B(y)\frac{\ell-y-\Re U(e^y+i0)}{\Re F(e^y+i0)} .
\]
By \eqref{eq:Vhi}, $e^{-y}\le V(y)\le1$. Since $\ell\ge10$ and $0.998<\Re F<1.002$, the ratio $W(y)/(\pi\ell K y^{s-1})$ for $y>0$ lies between
\[
 \frac{e^{-1/4}(1-0.30/10)}{1.002}>\frac12
 \quad\text{and}\quad \frac{1+0.05/10}{0.998}<2 .
\]
In particular,
\begin{equation}\label{eq:hiW}
 \tfrac12\pi\ell K y^{s-1}\le W(y)\le2\pi\ell K y^{s-1}.
\end{equation}

Deform the Lagrange contour to $|x|=e^{1/4}$ and the lips of $[1,e^{1/4}]$. On the circle,
\[
 \log|Q(x)/\rho|=1/4+\Re U(x)-h\ge 1/4-2/20=3/20 .
\]
The endpoint arcs shrink to zero because the boundary values are bounded and nonzero there. On the upper lip $dx=e^y\,dy$ and $Q(x)^{-n}=\rho^{-n}e^{-nA(y)-inW(y)}$. Subtracting the conjugate on the lower lip gives
\begin{equation}\label{eq:hiintegral}
 \begin{aligned}
 Cn\rho^n b_n&=-I_n/\pi+E_n,& |E_n|&\le e^{1/4-3n/20},\\
 I_n&=\int_0^{1/4}e^{y-nA(y)}\sin(nW(y))\,dy .
 \end{aligned}
\end{equation}
The factor $e^{1/4}$ in the bound for $E_n$ is the circle length divided by $2\pi$.

\smallskip\noindent\emph{Linear contribution.}
For $z\ge0$, $\sin z\ge z-z^3/6$. Indeed the difference has third derivative $1-\cos z\ge0$ and its first three Taylor data at zero vanish. This global lower bound permits us to use the whole integration interval even where the sine changes sign. Put
\[
 M_n=\frac{n\pi\ell D}{(9n/8)^s}.
\]
By \eqref{eq:hiphase} and \eqref{eq:hiW}, the integral of the linear term is bounded below by
\begin{align*}
 \frac{n\pi\ell K}{2}\int_0^{1/4} e^{-9ny/8}y^{s-1}\,dy
 &=\frac{M_n}{2\Gamma(s)}
      \int_0^{9n/32} e^{-v}v^{s-1}\,dv
 \ \ge\ \frac{M_n}4 .
\end{align*}
For the last step, the omitted integral divided by $\Gamma(s)$ is at most
$\Gamma(s+1)/((9n/32)\Gamma(s))=32s/(9n)\le1/2$. This follows by inserting $v/(9n/32)\ge1$ in the tail.

\smallskip\noindent\emph{Cubic loss.}
Extending the integral of the nonnegative cubic bound to infinity shows that its size is at most
\[
 B_n^*=\frac{(2n\pi\ell K)^3}{6}
 \int_0^\infty e^{-(7n/8-1)y} y^{3s-3}\,dy
 =\frac{(2n\pi\ell K)^3}{6}
       \frac{\Gamma(3s-2)}{(7n/8-1)^{3s-2}} .
\]
For $0\le a\le1$ log-convexity gives
$\Gamma(s+a)\le\Gamma(s)^{1-a}\Gamma(s+1)^a=s^a\Gamma(s)$.
The gamma triplication formula therefore implies
\begin{align*}
 \frac{\Gamma(3s-2)}{\Gamma(s)^3}
 &=\frac{3^{3s-1/2}}{2\pi(3s-1)(3s-2)}
       \frac{\Gamma(s+1/3)\Gamma(s+2/3)}{\Gamma(s)^2}\\
 &\le \frac{3^{3s-1/2}s}{2\pi(3s-1)(3s-2)}\le27^s .
\end{align*}
Substitute $K=D/\Gamma(s)$, divide by $M_n$ and use $7n/8-1\ge4n/5$ for $n\ge320$ to obtain
\begin{align*}
 \frac{B_n^*}{M_n}
 &=\frac43\pi^2(\ell D)^2 n^2
    \frac{(9n/8)^s}{(7n/8-1)^{3s-2}}
    \frac{\Gamma(3s-2)}{\Gamma(s)^3}\\
 &\le 2\pi^2(\ell D)^2 n^{4-2s}(9/8)^s(5/4)^{3s-2}27^s\\
 &\le180s^2\,7^s n^{4-2s}<1/20 .
\end{align*}
Indeed, \eqref{eq:hh3} leaves the prefactor $18\pi^2(4/5)^2<180$ and the base $27(9/8)(5/4)^3/\pi^2<7$. For $s\ge5$ the bound decreases with $n$. Its logarithmic derivative in $s$ is $2/s+\log7-2\log n<0$, so the corner $s=5,n=320$ suffices. We conclude that $I_n>M_n/5$.

\smallskip\noindent\emph{Comparison with the circle.}
We claim $3n/20>s\log(8n)$. The difference has derivative $3/20-s/n>0$ for $n\ge64s$. When $5\le s\le16$ it suffices to use $n=64s$, where, after division by $s$, the comparison is $9.6>\log(512s)$. For $s\ge16$, use $n=4s^2$. Now $3s/5-\log(32s^2)$ is positive at $16$ and has positive derivative $3/5-2/s$. This proves the claim. Consequently, \eqref{eq:hh3} and $9\pi/4<8$ give
\[
 |E_n|<2(8n)^{-s},\qquad
 \frac{I_n}{\pi}>\frac{n\ell D}5(9n/8)^{-s}
 \ge\frac{n\ell}5(8n)^{-s}.
\]
Since $n\ell>10$, the cut term dominates in \eqref{eq:hiintegral}, proving $b_n<0$.
\end{proof}

\begin{remark}[A second radius argument in high rank]\label{rem:radius-hi}
The preceding bounds give $Cn\rho^n|b_n|>(n\ell/5-2)(8n)^{-s}$ and thus the lower bound $\rho^{-1}$ for $\limsup |b_n|^{1/n}$. The contour gives the upper bound since $|Q|\ge\rho$. For completeness, summing the logarithmic series under the integral gives
\[
 Z(q)=-\frac1{2\pi i C}\int_{\mathcal C}
              \log(1-q/Q(x))\,dx,\qquad |q|<\rho,
\]
where $\mathcal C$ includes both lips. The union of the rays $\{\lambda Q(x):x\in\mathcal C,\ \lambda\ge1\}$ is closed. Indeed, for a convergent sequence on these rays the factors $\lambda$ are bounded by $|\,\lambda Q(x)\,|/\rho$, and the parametrized traces of $Q$ form a compact set. The only point of these rays with modulus $\rho$ is $\rho$. The principal logarithm therefore gives continuation across all other points of the circle. The radius just proved forces a singularity at the remaining point.
\end{remark}

\subsection{Convolution bounds in the initial degrees}

\begin{proof}[Proof of Proposition~\ref{pr:hi} for $2\le n\le N_d$ and $d\ge15$]
Write $U=\sum_{j\ge1}u_jx^j$. First we record the bounds needed on $u_j$. A direct proof is useful since it also controls the error in the linear term below. The ratios $a_{j+1}/a_j=\prod_\alpha (j+\alpha)/(j+1)$ are nondecreasing. Thus, for $1\le j<m$,
\[
 a_{m-j}\le\frac{a_m}{a_{m-1}}a_{m-1-j}.
\]
Starting with $u_1=a_1h_1>0$ and using $FU=G$ twice gives the induction
\begin{align*}
 u_m&=a_mh_m-\sum_{j=1}^{m-1}a_{m-j}u_j\\
 &\ge a_mh_m-\frac{a_m}{a_{m-1}}
            \sum_{j=1}^{m-1}a_{m-1-j}u_j
  =a_m(h_m-h_{m-1})>0 .
\end{align*}
In particular $u_m\le a_mh_m\le\ell a_m$.

Set $m=n-1$. The linear and higher terms in the Lagrange formula are
\begin{equation}\label{eq:highlinear}
 C^{1-n}b_n=-u_m+\sum_{k=2}^m
       \frac{(-1)^k n^{k-1}}{k!}[x^m]U^k .
\end{equation}
When $n=2$ the sum is empty. Henceforth $n\ge3$. Put
$\lambda=3dn/2$ and $A_d(x)=\sum_{j\ge1}c_j^d x^j$. Define the positive majorant
\begin{align}
 \mathcal E(d,n)
 &=\frac32\left(\frac{[x^m]\exp(\lambda A_d(x))}
                         {\lambda c_m^d}-1\right)\notag\\
 &=\frac32\sum_{k=2}^m\frac{\lambda^{k-1}}{k!}
     \sum_{\substack{j_1+\cdots+j_k=m\\j_i\ge1}}
             \left(\frac{\prod_i c_{j_i}}{c_m}\right)^d .\label{eq:EH}
\end{align}
The subtraction removes the linear contribution $\lambda c_m^d$. To bound each remaining term, merge $j_1$ with $j_2$, then their sum with $j_3$, and continue. More explicitly, for $m_i=j_1+\cdots+j_i$, \eqref{eq:hh2} gives
\begin{equation}\label{eq:mergehi}
 \frac{\prod_i a_{j_i}}{a_m}
   =\prod_{i=2}^k\frac{a_{m_{i-1}}a_{j_i}}{a_{m_i}}
   \le P_*^{\,k-1}\left(\frac{\prod_i c_{j_i}}{c_m}\right)^d.
\end{equation}
After division by $a_mh_1$, the product $\prod_i u_{j_i}$ contributes at most $(\ell/h_1)(\ell P_*)^{k-1}$ times the last power in \eqref{eq:mergehi}. Now $\ell/h_1\le3/2$ and $n\ell P_*\le\lambda$ by \eqref{eq:hh1}. This proves
\begin{equation}\label{eq:nonlinhi}
 \frac1{a_mh_1}\sum_{k=2}^m\frac{n^{k-1}}{k!}[x^m]U^k\le\mathcal E(d,n).
\end{equation}

There is a second error. Replacing $u_m$ by $a_mh_1$ in the linear term costs at most
\begin{align*}
 \frac{a_mh_1-u_m}{a_mh_1}
 &=1-\frac{h_m}{h_1}+\frac1{a_mh_1}\sum_{j=1}^{m-1}a_{m-j}u_j\\
 &\le\frac32\sum_{j=1}^{m-1}\left(\frac{c_j c_{m-j}}{c_m}\right)^d
 \le\frac2\lambda\,\mathcal E(d,n).
\end{align*}
Here $h_m\ge h_1$, $P_*\le1$, and the last inequality retains only the $k=2$ summand in \eqref{eq:EH}. Thus \eqref{eq:highlinear} and \eqref{eq:nonlinhi} give the sufficient condition
\begin{equation}\label{eq:signhi}
 \frac{C^{1-n}b_n}{a_mh_1}\le -1+(1+2/\lambda)\mathcal E(d,n)<0
 \quad\text{if}\quad \mathcal E(d,n)<9/10 .
\end{equation}
Indeed $\lambda\ge135/2$ and $(1+4/135)9/10<1$.

\smallskip\noindent\emph{The two majorants for $15\le d\le35$.}
At fixed $n$ and fixed composition, increasing $d$ by one multiplies a summand of \eqref{eq:EH} by
\[
 \left(1+\frac1d\right)^{k-1}\frac{\prod_i c_{j_i}}{c_m}
 \le\left(\left(1+\frac1d\right)\frac23\right)^{k-1}<1 .
\]
The inequality follows by applying the last part of \eqref{eq:hh2} at each of the $k-1$ mergers. Since $N_{15}=480$ and $\max_{16\le d\le35}N_d=1225$, only two series are needed. We give an integer certificate to make the finite inequalities reproducible without an interval library.

Start with $a=3$ and the appropriate upper limit $N=480$ or $1225$. Form successive blocks $[a,b]$ by
\[
 b=\min(N,a+\max(1,\lfloor a/4\rfloor)),\qquad a_{\rm next}=b+1 .
\]
Within a block, replace $\lambda$ in \eqref{eq:EH} by $\lambda_b=3db/2$. This is an upper bound because all powers of $\lambda$ in the sum have nonnegative coefficients. If
$\exp(\lambda_b A_d(x))=\sum_{m\ge0}e_mx^m$, formal differentiation yields
\[
 e_0=1,\qquad m e_m=\lambda_b\sum_{j=1}^m j c_j^d e_{m-j}.
\]
For $M=2^{192}$ let $L_j,H_j$ be the floor and ceiling of
$M\binom{2j}j^{d}/4^{jd}$. Recursively compute the integers
\begin{equation}\label{eq:integerhi}
 V_0=M,\qquad
 V_m=\left\lceil\frac{3db}{2mM}\sum_{j=1}^m j H_j V_{m-j}\right\rceil
 \qquad (1\le m<b).
\end{equation}
Indeed, inserting $c_j^d\le H_j/M$ and $e_{m-j}\le V_{m-j}/M$ in the exact recurrence gives $Me_m\le V_m$. For $m=n-1$ with $a\le n\le b$ check $L_m>0$ and form
\[
 \mathcal E(d,n)\le
 \frac32\left(\frac{2V_m}{3db L_m}-1\right)
 =\frac{3(2V_m-3dbL_m)}{2(3dbL_m)} .
\]
No division is required for the comparison with $9/10$. Multiply the numerator by ten and the positive denominator by nine. The largest bounds, rounded up to the nearest multiple of $10^{-12}$, are
\[
 \begin{array}{c|r|r|c}
 d & N & n\ \text{at the largest block bound}& \text{upper bound}\\ \hline
 15&480&421&0.608380125088\\
 16&1225&1031&0.868900440027
 \end{array}
\]
The integer calculation in \texttt{integers.py} checks all $N-2$ inequalities for each row. A second calculation in \texttt{bounds.py} uses 256-bit real balls and the truncated exponential modulo $x^b$. It identifies the indicated indices. Either calculation suffices for \eqref{eq:signhi}.

\smallskip\noindent\emph{A uniform convolution bound for $d\ge36$.}
For $d\ge36$ we have $N_d=d^2$. Put $S_d=\sum_{j\ge1}c_j^d$. Two elementary comparisons follow from $c_{j+1}/c_j=(j+1/2)/(j+1)$, namely
\begin{align*}
 (j+1)c_{j+1}^2-jc_j^2&=\frac{c_j^2}{4(j+1)}\ge0,\\
 (j+1)c_j^2-(j+2)c_{j+1}^2
 &=\frac{(3j+2)c_j^2}{4(j+1)^2}\ge0 .
\end{align*}
For every composition into $k$ parts, some $j_i\ge m/k$. The first comparison then gives $c_{j_i}/c_m\le\sqrt{m/j_i}\le\sqrt{k}$. Once the position $i$ and the other parts are fixed, $j_i$ is determined. Summing freely over the other indices and allowing $k$ choices of $i$ gives
\begin{equation}\label{eq:kfoldhi}
 \sum_{j_1+\cdots+j_k=m,\ j_i\ge1}
 \left(\frac{\prod_i c_{j_i}}{c_m}\right)^d
 \le k^{s+1}S_d^{\,k-1}
 \le (2^{s+1}S_d)^{k-1},
\end{equation}
since $k\le 2^{k-1}$. The second comparison gives $c_j^2/c_1^2\le2/(j+1)$. Retaining $j=1,2$ and integrating the remaining tail yields
\begin{align*}
 S_d&\le 2^{-d}\left(1+(2/3)^s+\int_2^\infty(2/(t+1))^s\,dt\right)\\
 &=2^{-d}\left(1+(2/3)^s(1+3/(s-1))\right)\le1.1\cdot2^{-d}
\end{align*}
for $s\ge18$. Thus
\[
 X=\lambda 2^{s+1}S_d\le 3.3d^3 2^{-d/2}<0.6.
\]
The upper bound is maximal at $d=36$ because $3/d-(\log2)/2<0$ thereafter. Finally $k!\ge2\cdot3^{k-2}$ for $k\ge2$, so \eqref{eq:EH} and \eqref{eq:kfoldhi} give
\[
 \mathcal E(d,n)\le\frac32\sum_{k=2}^\infty \frac{X^{k-1}}{k!}
 \le\frac{3X}{4(1-X/3)}<0.57 .
\]
This proves \eqref{eq:signhi} for the remaining ranks and completes the proof of Proposition~\ref{pr:hi}.
\end{proof}

\section{Completion of the proofs and finite verification}\label{sec:checks}

\begin{proof}[Conclusion of the proofs of Theorems~\ref{thm:pick}--\ref{thm:signs}]
The representation and both coefficient ranges of Theorem~\ref{thm:pick} were obtained in Section~\ref{sec:pick}. Section~\ref{sec:four} proves the critical case of Theorem~\ref{thm:radius}, and Section~\ref{sec:radius} gives the other ranks. In both cases we prove continuation through every point of $|q|=\rho$ except $\rho$, and prove that $Z$ is singular at $\rho$.

For Theorem~\ref{thm:signs}, Section~\ref{sec:low} handles every degree in ranks at most three. For rank four the last computational degree is $2048$ and the analytic argument starts at $2049$. For ranks five to nine the corresponding degrees are $1536$ and $1537$. In ranks ten to fourteen the greatest threshold $32d$ is $448$, whereas the last checked degree is $512$. For $d\ge15$ the two assertions of Proposition~\ref{pr:hi} overlap at $N_d$. This accounts for every positive degree in every rank.
\end{proof}

\subsection{What is certified by computation}
The file \texttt{verify\_large\_rank.py} gives rational checks of the numerical constants in Section~\ref{sec:high}. The proof uses arbitrary-precision real and complex balls as implemented in Arb \cite{Arb}. In a strict comparison a ball must lie entirely in the required open interval. An interval containing zero cannot certify a sign. The finite series coefficients are computed in $x=Cz$ and $y=Cq$, so both the reversion routine and any independent composition check must use $[y^n]CZ(y/C)=C^{1-n}b_n$.

The finite coefficient count is
\begin{align*}
 14\cdot 2048&=28\,672 &&(d=4),\\
 (14+40+40+106+106)\cdot1536&=470\,016 &&(5\le d\le9),\\
 2(254+582+1256)\cdot512&=2\,142\,208 &&(10\le d\le15).
\end{align*}
These add up to $2\,640\,896$ coefficients across $4\,504$ tuples. The counts include the linear coefficients and a redundant check in rank fifteen. Only the degrees below the corresponding analytic thresholds are required. A second enumeration, based on a sieve for Euler's totient, checks the completeness of the tuple lists.

For the rank-four bounds one must also certify the cut and the remaining contour. For ranks five to nine the common contour estimates of Sections~\ref{sec:shore} and~\ref{sec:mid} suffice. Appendix~\ref{app:arc} gives an independent contour verification for those ranks. In the proof of Proposition~\ref{pr:hi}, the two finite lists of majorant inequalities can be verified using only integers by \eqref{eq:integerhi}. Beyond rank 35 neither a tuple enumeration nor a finite coefficient comparison enters the proof.

\subsection{Separate checks}
The supplement also tests the direct differences for $28$ tuples through degree $32$. There are $\sum_{m=2}^{32}(m-1)=496$ tests per tuple and $13\,888$ in all. The rank-one to rank-three modular identities are compared with independent series reversions through degree $64$. For the four quadrics a separate integer implementation reconstructs the first $2048$ coefficients and checks composition modulo two primes. These checks test normalization and implementation. The implications covering infinitely many indices are proved above.

\section{Real parameters and estimates in terms of the total excess}\label{sec:real}

Let $d\ge1$ and let $0<\alpha_1\le\cdots\le\alpha_d<1$ be arbitrary
real numbers. Define
\[
 \delta_i=1-\alpha_i,\quad s=\sum_{i=1}^d\delta_i,\qquad
 \ell=\sum_{i=1}^d\big(\psi(1)-\psi(\alpha_i)\big),\quad
 C=e^\ell,\qquad D=\prod_i\Gamma(\alpha_i)^{-1}.
\]
We call $s$ the total excess of the denominator parameters over the
numerator parameters in the gamma ratios. Use
\eqref{eq:coeffinit}--\eqref{eq:scalenorm} to define $a_j,h_j,F,G,U,Q,Z$
and $b_j$ with this list, and \eqref{eq:criticaldata} for $s>1$.
Now $a_j\sim D j^{-s}$ by the gamma ratio estimate. In particular
the convergence threshold depends on $s$, which may vary continuously
with $d$ fixed. The beta identities \eqref{eq:earlybeta} and
\eqref{eq:earlyDir} and Lemma~\ref{lem:earlyU} hold with this $s$.
Their proofs use the individual parameters and the formula for $\ell$.

\subsection{A criterion on the logarithmic density}
\begin{proposition}\label{pr:general-law}
Let $Y$ have a positive log-concave density on $(0,\infty)$ and
finite mean $\ell$, and put $T=e^{-Y}$. Form $F,G,U$ by
\eqref{eq:earlybeta}, and $Q=xe^{U-\ell}$. Then $Q/x$ is a Hausdorff
series of mass $e^{-\ell}$, with strictly positive continuous density
on $(0,1)$ and no mass at $1$. Its only possible atom is at zero,
of mass
\[
 \exp\left(-\frac{\mathbb E[Y e^Y]}{\mathbb E[e^Y]}\right)
\]
if both moments are finite, and of mass zero otherwise. Both sign
rules in Theorem~\ref{thm:pick} hold after the substitution $x=Cz$.
\end{proposition}
\begin{proof}
On every compact interval inside $(0,\infty)$ the logarithm of the
density is concave and finite, hence locally Lipschitz. The density
is therefore locally H\"older continuous of every order below one.
The Plemelj formulas on the open cut apply by a smooth localization
there, with the complementary part analytic near the point in question.
The symmetrization in Lemma~\ref{lem:earlyU} and the comparison in
Lemma~\ref{lem:earlycomparison} apply verbatim. For the Poisson
argument of Proposition~\ref{prop:earlyPick} it suffices at $1$ to
exclude a point mass. At $x=1+ib$ as $b\downarrow0$,
\[
 \left|\mathbb E[Y K_x(T)]\right|
 \le \mathbb E\frac{Y}{1-e^{-Y}}\le1+\ell.
\]
Also $\Re F(1+ib)$ is bounded away from zero by restricting to
$1\le Y\le2$, since the real part of the kernel is positive everywhere.
Thus the normal values of $U$ are bounded. This excludes a point mass
in the Poisson representation there. The argument at infinity uses
only $T>0$ and the finite mean. Consequently $Q$ is Pick and
\eqref{eq:earlyHaus} holds with strictly positive interior density
by \eqref{eq:early_density}.

For $0<x<1$, $Q(x)=x\exp(-\mathbb E[Y K_x(T)]/F(x))\le1$, excluding
mass at $1$. For $R>0$ the value $Q(-R)/(-R)$ is the exponential of
the negative ratio of $\mathbb E[YR/(1+RT)]$ to $\mathbb E[R/(1+RT)]$.
Monotone convergence gives the stated limit when the denominator
stays bounded. If the denominator diverges, the escape of the tilted
law proved after \eqref{eq:early_density} makes this ratio tend to
infinity. The sign argument of Theorem~\ref{thm:pick} uses only the
positive density on the interior and nonnegativity at the endpoints.
\end{proof}

\begin{theorem}[Real beta products]\label{th:real-direct}
Theorem~\ref{thm:pick} and Corollaries~\ref{cor:earlyunivalence}
and~\ref{cor:earlyminors} hold in each of the following cases.
\[
 d=1,\qquad d=2,\qquad d\ge3\ \text{ and }\ \alpha_1+\alpha_2\le1.
\]
In particular they apply when the mean parameter is at most $1/2$.
\end{theorem}
\begin{proof}
First suppose that $d\ge2$ and $a=\alpha_1$, $b=\alpha_2$ satisfy
$w=a+b\le1$. The density $B$ of the first two logarithms solves
\[
 (1-e^{-y})B''+wB'+abB=0 .
\]
Indeed its Laplace transform solves
$(z+1)^2L(z+1)=(z+a)(z+b)L(z)$, so the distributional calculation of
Lemma~\ref{lem:earlypair} gives this equation. At $w=1$ that lemma
proves log-concavity and monotonicity of $e^{ay}B$. For $w<1$ put
$D_y=1-e^{-y}$ and $r=-B'/B$. We have
\[
 D_y r'=D_y r^2-wr+ab,\qquad
 r_-(y)=\frac{2ab}{w+\sqrt{w^2-4abD_y}} .
\]
The smaller root $r_-$ increases strictly towards $a$.
By \eqref{eq:earlyDir}, $B(y)$ is $y^{1-w}$ times an analytic factor
positive at zero. Thus $r=-(1-w)/y+O(1)<r_-$ initially.
At any first contact from below, $r'=0<r_-'$, a contradiction.
It follows that $r'>0$ and $r<a$, proving both assertions.
For every subsequent parameter $\alpha_i$ the tilted density is
proportional to
$e^{-(\alpha_i-a)y}(1-e^{-y})^{-\alpha_i}$, a decreasing locally
integrable function on the positive half-line, integrable at zero.
Lemma~\ref{lem:earlytilt} applies successively, since the convolution
of a nonnegative nondecreasing function extended by zero with a
nonnegative function of positive support stays nondecreasing.
Removing the tilt leaves a log-concave density. Now use
Proposition~\ref{pr:general-law}. The inverse moment $\mathbb E[1/T]$
diverges, so there is no atom at zero.

For $d=2$, $a+b>1$, replace $(a,b)$ by $(1-b,1-a)$. The logarithmic
quotient $U$ is invariant under this replacement. To see this, the
Gauss equation for the original pair is
\[
 x(1-x)Y''+(1-(1+a+b)x)Y'-abY=0 .
\]
Substitution of $Y=(1-x)^{1-a-b}\widetilde Y$ gives the same equation
for $\widetilde Y$ with the reflected parameters. The normalized
solutions $F$ and $F\log x+G$ are unique with $F(0)=1,G(0)=0$ by
the coefficient recurrence in \eqref{eq:coeffinit}. Hence both are
multiplied by the same factor and $U$ is unchanged. The scaling of
$Q$ by a positive constant preserves all required properties.

Finally let $d=1$, $\alpha=\alpha_1$. The binomial series gives
$F=(1-x)^{-\alpha}$. The coefficient recurrence gives
\[
 ((1-x)\theta-\alpha x)G
 =(1-\alpha)\int_0^x F(v)\,dv=1-(1-x)^{1-\alpha},
 \qquad 1+\theta U=(1-x)^{\alpha-1}.
\]
Thus $U$ has a finite limit at $1$, since $\alpha>0$. On $x>1$
the upper phase of $\mathcal L=\log x+U-\ell$ is
\[
 \sin(\pi\alpha)\int_1^x(t-1)^{\alpha-1}\frac{dt}{t}.
\]
This increases strictly from zero to $\pi$ by the beta integral.
The proof of Proposition~\ref{prop:earlyPick}, followed by the
subtracted representation \eqref{eq:earlyHaus}, proves the result.
The two corollaries follow from their original proofs throughout.
\end{proof}

\subsection{The inverse for real parameters}

\begin{theorem}[Radius, asymptotics and all-degree signs]\label{th:real-inverse}
In either of the ranges
\begin{equation}\label{eq:regionsreal}
 s\ge3,\qquad\text{or}\qquad d\ge5,\quad s\ge d/2 ,
\end{equation}
the unique dominant singularity of $Z$ is $\rho$, with
\[
 b_n\sim-\frac{\rho^{-n}}C\,
 \frac{D(\ell-h)}{F_*(1+U'(1-))^s n^s}.
\]
In either of the smaller ranges
\begin{equation}\label{eq:real-all}
 s\ge9,\qquad\text{or}\qquad d\ge12,\quad s\ge d/2 ,
\end{equation}
we have $b_n<0$ for every $n\ge2$.
\end{theorem}
The first alternative in each line is independent of the length
of the list. It includes lists where every parameter exceeds $1/2$.
For instance, one may take $d=30$ and all $\alpha_i=7/10$.
The second alternative admits nonsymmetric irrational perturbations
of lists of halves with nonpositive sum of the perturbations.
We prove the two assertions in turn.

\begin{lemma}[Coefficient majorants]\label{lem:real-maj}
Write $H_j^{[v]}=\sum_{k=1}^j k^{-v}$ and $H_j=H_j^{[1]}$ in this
section, reserving the notation $T_b$ for the tail $\sum_{j>b}m_j$
of the coefficients $m_j=[x^j]U$. For $j\ge1$,
\begin{align}
 m_j&\le a_j h_j\le 3 e^{-3H_j} H_j^{[2]} &&(s\ge3),\label{eq:real-maj}\\
 m_j&\le a_j h_j\le g_j &&(d\ge5,\ s\ge d/2),\label{eq:real-maj2}
\end{align}
where $g_j$ was defined in \eqref{eq:mid-major}.
\end{lemma}
\begin{proof}
As in \eqref{eq:mid-stieltjes}, $m_j\ge0$ and $FU=G$ gives the
first inequality. Set $p_{ik}=\delta_i/k$. Then
\[
 a_j=\prod_{k=1}^j\prod_i(1-p_{ik}),\qquad
 a_jh_j=\sum_{k=1}^j\frac1k\,a_j\sum_i\frac{p_{ik}}{1-p_{ik}} .
\]
At $k=1$ the factor
$\prod_i(1-\delta_i)\sum_i\delta_i/(1-\delta_i)$ is the probability
of exactly one success in independent Bernoulli trials. We maximize its
polynomial extension on the closed cube with $\sum\delta_i=s$. With
two variables of fixed sum, it is affine in their product. A maximizer
with fewest interior coordinates has all of those coordinates equal.
Indeed, an unequal interior pair admits variations in both directions
of its product. A nonzero slope contradicts maximality, and a zero
slope allows one coordinate to move to the boundary. With one
coordinate equal to one the value is at most $e^{1-s}$, by
$1-z\le e^{-z}$ on the other factors. With two such coordinates
the value is zero. Otherwise with $r$ interior coordinates the value
is $s(1-s/r)^{r-1}$. This increases with $r>s$ for $s\ge2$, since,
putting $v=s/r$, the logarithmic derivative of the power is
\[
 \log(1-v)+(1-1/r)v/(1-v)
 =\sum_{k\ge2}\left(1-\frac1k-\frac1s\right)v^k\ge0 .
\]
For $s\ge3$ the limiting bound $s e^{-s}$ also dominates $e^{1-s}$.
For $s\ge d/2$, $d\ge5$ and $r\le d$, the displayed probability is at most
$d2^{-d}$ since $s(1-s/d)^{d-1}$ decreases for $s>1$. In the
one-certain-success case AM--GM bounds the probability by
$(d/(2(d-1)))^{d-1}\le d2^{-d}$. This follows from
$2(1+1/(d-1))^{d-1}\le d$ by direct calculation for $d=5$ and
$2e<6$ thereafter. The factors with $k>1$ outside this probability
are bounded by AM--GM at equal deficits.

For each summand with $k\ge2$, averaging any two parameters can only
increase the summand. Here are the details. Write the two parameters
as $a,b$, put $t=a+b$, $u=ab$, $l=k-1$, and $z=l^2+lt+u$. After
discarding positive constants and the factors at levels other than
$1,k$, the dependence on the pair is
\[
 uz\left(\frac{2l+t}{z}-\frac2{l+1}+J\right),\qquad
 J=\sum_{i\ {\rm outside\ the\ pair}}
 \left(\frac1{l+\alpha_i}-\frac1{l+1}\right)
 \ge\frac{s-2+t}{(l+1)^2}.
\]
Its derivative in $u$ equals
\[
 \frac{2l-(l-1)t-4u}{l+1}+(l^2+lt+2u)J .
\]
For $t\le1$ the first term is positive since $4u\le t^2$.
For $1\le t\le2$ it is at least $2-t-2/(l+1)$, while the second
term is at least $l(t+1/2)/(l+1)$ since $s\ge5/2$.
Their sum is positive. Each discarded factor of the pair increases
with $u$. The maximum is therefore at equal parameters, by successive
averaging of a largest and a smallest entry, which tends to the
constant list. At equality of the entries, writing $z_0=s/d$,
the summand is proportional to
$z_0\prod_{r=1}^j(1-z_0/r)^{d-\mathbf1_{\{r=k\}}}$.
Its logarithmic derivative in $z_0$ is at most
$1/z_0-d/(1-z_0)<0$ when $s\ge5/2$. For $s\ge d/2$ the bound
at $z_0=1/2$ and Lemma~\ref{lem:mid-major} now give
\eqref{eq:real-maj2}.

For $s\ge3$ we can pad the list with any number of zero deficits
before averaging. Such entries make no contribution and all
polynomial comparisons extend to them by continuity. In the limit
of length $r\to\infty$ the product tends to $e^{-sH_j}$ and the
$k$th harmonic multiplier tends to $s/k^2$. Together with the bound
at $k=1$ this gives $s e^{-sH_j}H_j^{[2]}$, decreasing for $s\ge3$.
\end{proof}

\begin{proof}[Proof of the first assertion of Theorem~\ref{th:real-inverse}]
In the second range of \eqref{eq:regionsreal}, \eqref{eq:real-maj2}
gives every numerical bound in \eqref{eq:mid-num} and \eqref{eq:mid-Hb}.
For the first range use $H_j\ge\log j+\gamma_{\rm E}$, where
$\gamma_{\rm E}>0.57$ denotes Euler's constant. In fact
$3e^{-3\gamma_{\rm E}}\pi^2/6<0.9$, and thus $m_j<0.9j^{-3}$.
Summing \eqref{eq:real-maj} through $10$ and adding
$0.9/(2\cdot10^2)$ to each ordinary tail and $0.9/10$ to the
first moment gives
\[
 (T_0,T_1,T_2,T_4)<(0.233,0.084,0.042,0.017),\quad
 m_1<0.150,\quad m_2<0.042,\quad U'(1-)<0.486 .
\]
The tuple inequality is componentwise. For $b\ge5$ one may use
$T_b\le0.45/(b+1/2)^2$ by the midpoint integral bound for a convex
function. This is smaller than \eqref{eq:mid-Hb} for $b\ge5$.
These estimates give exactly the hypotheses used on the contour
of Proposition~\ref{prop:mid-contour}. The proof of
Proposition~\ref{prop:mid-radius} applies with $p=s$ and the first
divergent derivative at $\lceil s-1\rceil$.

For completeness, a real exponent in Lemma~\ref{lem:mid-local}
requires one more base case. For $-1<b<0$,
\[
 J_b(\xi)=\frac{\pi(-\xi)^b}{\sin(\pi(b+1))}
          -\int_\delta^\infty\frac{r^b}{r-\xi}\,dr .
\]
For $\xi<0$ this is the beta integral after scaling by $-\xi$.
Analytic continuation gives the same formula up to either lip, with
the power positive on the negative $\xi$-axis. The last integral is
analytic near zero. The recursion for $J_{s-1}$ therefore gives the
same $o(|x-1|)$ error for every real $s>2$, including the logarithmic
case. The jump computation \eqref{eq:mid-jump} and dominated
convergence in \eqref{eq:mid-laplace} use only $s>2$. They yield the
stated constant.
\end{proof}

\subsection{Two bounds for products of coefficients}
We next prove the second assertion of Theorem~\ref{th:real-inverse}.
The cyclotomic lower bound on $D$ can fail by an arbitrarily large
factor for real parameters. We will retain a factor $\ell D$ in
the outer integral as well as in the jump. The initial coefficients
require a different estimate, uniform even when several $\alpha_i$
approach zero.

\begin{lemma}\label{lem:real-prod}
For $r,t\ge1$ put $R_{rt}=a_ra_t/a_{r+t}$ and
$c_j=4^{-j}\binom{2j}{j}$. In the range $s\ge9$ we have
\begin{align}
 &D\le e^{-\gamma_{\rm E}s},\quad \ell D\le2s e^{-\gamma_{\rm E}s},
 \quad a_1\le e^{-s},\quad \ell a_1\le 2s e^{-s},\notag\\
 &R_{rt}\le e^{-s(H_r+H_t-H_{r+t})},\quad
 \ell R_{rt}\le2s e^{-s(H_r+H_t-H_{r+t})}.
 \label{eq:real-harmonic}
\end{align}
In the range $d\ge12$, $s\ge d/2$, write $T=s-d/2\ge0$ in this
lemma. Then
\begin{align}
 &D\le\pi^{-d/2},\qquad \ell D\le (3d/2)\pi^{-d/2},
 \quad a_1\le2^{-d},\quad (\ell+s)a_1\le 2d\,2^{-d},\notag\\
 &R_{rt}\le(c_rc_t/c_{r+t})^d,\qquad
 \ell R_{rt}\le(3d/2+5T)e^{-4T/3}(c_rc_t/c_{r+t})^d .
 \label{eq:real-central}
\end{align}
\end{lemma}
\begin{proof}
We use $h_1=\sum\delta_i/\alpha_i\ge s$ and
$h_1\le\ell\le h_1+s$, by the tail estimate in
Lemma~\ref{lem:products-hi}. The following elementary observation
absorbs small parameters. For $0<f_i\le1$ and $L>0$,
\begin{equation}\label{eq:absorb}
 \left(L+\sum_i v_i\right)\prod_i f_i\le L
 \quad\text{if}\quad 0\le v_i\le L(1/f_i-1).
\end{equation}
Expand $\prod_i(1+(1/f_i-1))$ and retain its constant and linear terms.

First $h_1=s+\sum_i\delta_i^2/\alpha_i$. Define
$f(z)=e^{z/2}(1-z)/(1-z/2)$ for $0\le z<1$. Since
$e^{-z/2}(1-z/2)\ge(1-z/2)^2$, we get
$1/f(z)-1\ge z^2/(4(1-z))$. Thus $h_1\prod_i f(\delta_i)\le s$.
The same inequality holds for the smaller factors $e^{z}(1-z)$,
since $e^{z/2}(1-z/2)\le1$. This proves the bounds for $a_1$.
Log-convexity at $2$ gives
$\Gamma(2-z)\ge\exp(-(1-\gamma_{\rm E})z)$, so that
$D\le a_1\exp((1-\gamma_{\rm E})s)$.
Finally
\[
 R_{rt}=\prod_i\prod_{k=1}^r
        \frac{1-\delta_i/k}{1-\delta_i/(k+t)} .
\]
In the logarithm the linear terms sum to $-s(H_r+H_t-H_{r+t})$.
Every higher term is nonpositive. The terms of order at least two for
$k=1$ alone contribute at most $\log f(\delta_i)$ for each $i$.
Indeed their contribution is
\[
 -\sum_{j\ge2}\frac{\delta_i^j}{j}\big(1-(1+t)^{-j}\big)
 \le-\sum_{j\ge2}\frac{\delta_i^j}{j}\big(1-2^{-j}\big)
 =\log f(\delta_i).
\] This proves \eqref{eq:real-harmonic}.

For the second set of bounds let $u_i=\alpha_i-1/2$, so that
$\sum u_i=-T$. Direct division yields
\[
 h_1=d+4T+4\sum_i u_i^2/\alpha_i .
\]
For $a=1/2+u$ set
$f_*(a)=3a e^{-4u/3}/(1+a)$ and $f_0(a)=2ae^{-2u}$.
Then
\[
 \frac1{f_*(a)}-1\ge\frac{(1+a)(1+4u/3)-3a}{3a}
 =\frac{4u^2}{9a},\qquad
 \frac1{f_0(a)}-1=\frac{e^{2u}-1-2u}{2a}\ge\frac{2u^2}{3a}.
\]
For the last bound use the degree-three Taylor polynomial with
nonnegative remainder and $u\ge-1/2$. Therefore
\eqref{eq:absorb} applies with $v_i=4u_i^2/\alpha_i$ and any $L\ge9$.
We have $a_1=2^{-d}e^{-2T}\prod f_0(\alpha_i)$, so
$(\ell+s)a_1\le(2d+6T)e^{-2T}2^{-d}\le 2d\,2^{-d}$.
The tangent to $\log\Gamma$ at $3/2$ gives
\[
 D\le\pi^{-d/2}\exp(-(2-\psi(3/2))T)\prod_i f_0(\alpha_i).
\]
Since $2-\psi(3/2)=\gamma_{\rm E}+2\log2>1$,
$(3d/2+5T)\exp(-(2-\psi(3/2))T)\le3d/2$.
This proves both estimates involving $D$.

For $R_{rt}$ consider $g_{k,t}(a)=\log(k+a)-\log(k+t+a)$,
$0\le k<r$. It is increasing and concave in $a$, so subtracting
its tangent at $1/2$ leaves a nonpositive remainder.
For $k=0$ this remainder decreases weakly with $t$ because its derivative
is the negative of the remainder in the tangent inequality for
the convex function $a\mapsto 1/(t+a)$. At $t=1$ the remainder is
$\log f_*(a)$. The sum of the tangent slopes over $k$ is at least
$g'_{0,1}(1/2)=4/3$, where the prime denotes differentiation in $a$.
Exponentiation gives
\[
 R_{rt}\le(c_rc_t/c_{r+t})^d\,e^{-4T/3}\prod_i f_*(\alpha_i).
\]
Using \eqref{eq:absorb} with $L=3d/2+5T$ now proves the last claim.
\end{proof}

\subsection{A relative bound for the outer circle}

\begin{lemma}\label{lem:real-annulus}
In the ranges \eqref{eq:real-all}, for
$0\le\Re w\le0.45,\ |\Im w|\le\pi$, including both traces,
\[
 |F(e^w)-1|<0.002,\qquad
 |U(e^w)|<0.03,\qquad|\dot U(e^w)|<1/8,\qquad
 |U(e^w)|\le9\ell D .
\]
\end{lemma}
\begin{proof}
Use \eqref{eq:logdens} and \eqref{eq:Vhi} with the present $s$ and
split the integrals at $\eta=1$. Put $b=D/\Gamma(s)$.
From $0<V\le1$, $|V'|\le1$, $|V''|\le2$ the suprema of
$B,B',B''$ on $[0,1]$ are bounded by $b,sb,(s^2-s+2)b$.
The corresponding bounds for $H=(\ell-t)B$ are
$\ell b,(\ell s+1)b,(\ell(s^2-s+2)+2s)b$.
To bound the products with $\ell$ use Lemma~\ref{lem:real-prod}.
For $s\ge9$ replace $D$ by $e^{-0.57s}$ and $\ell D$ by
$3s e^{-0.57s}$. For $6\le s<9$ in the second range use
$\pi^{-6}$ and $3s\pi^{-6}$ respectively. In either set of bounds
the maximum occurs at the left endpoint. Indeed the logarithmic
derivatives of the polynomial factors are at most
$1/s+1/(s-1)+1/(s-2)$ by writing $s^2-s+2=s(s-1)+2$.
This sum is below $\psi(6)$, and $\psi$ increases.
Substitution gives
\[
\begin{array}{c|ccc}
 &\|\,\cdot\,\|_\infty&\|(\,\cdot\,)'\|_\infty&\|(\,\cdot\,)''\|_\infty\\ \hline
 B&0.000009&0.000053&0.00028\\
 H&0.00016&0.001&0.0052
\end{array}
\]
as upper bounds.

For $A=B,H$, the subtraction in \eqref{eq:subtracthi} now yields
\[
 |J_A|\le6\|A'\|_\infty,\qquad
 |\dot J_A|\le6\|A''\|_\infty+2\|A\|_\infty.
\]
Indeed $1-e^{\Re w-1}\ge1-e^{-0.55}$, and the difference of logarithms
is bounded by $9+|\log y|$ for $0<y=\Re w\le0.45$ by the argument in \eqref{eq:subtracthi}. The
kernel bound and the vanishing at zero give the multiplier
$e^{0.45}+0.45(9-\log0.45)<6$. The endpoint term is at most
$\|A\|_\infty/(e^{0.55}-1)<2\|A\|_\infty$.

On $t\ge1$ the absolute kernel and its derivative are bounded by
$3.72e^{-t}$ and $8.8e^{-t}$, by summing the geometric series with
ratios of modulus at most $e^{-0.55}$. The two weighted integrals
are bounded by $a_1$ and $(\ell+s)a_1$ as in
Lemma~\ref{lem:annulus}. The previous lemma bounds these by
$1/4096$ and $24/4096$, respectively, in both ranges.
Consequently
\[
\begin{aligned}
 |F-1|&\le3.72/4096+6(0.000053)<0.002,\\
 |\dot F|&\le8.8/4096+6(0.00028)+2(0.000009)<0.004,\\
 |G|&\le3.72(24/4096)+6(0.001)<0.028,\\
 |\dot G|&\le8.8(24/4096)+6(0.0052)+2(0.00016)<0.084 .
\end{aligned}
\]
These give the first three claims by division and the quotient rule.
For the last one, $a_1\le D$ by log-convexity of $\Gamma$ on $[1,2]$,
and $s\le\ell$. Keeping the factors in the bounds for $G$ gives
\[
 \frac{|G|}{\ell D}\le 7.44+\frac{6(s+1/s)}{\Gamma(s)}<8
 \qquad(s\ge6).
\]
The last fraction is decreasing by logarithmic differentiation.
Division by $0.998$ finishes the proof.
\end{proof}

\begin{proof}[Proof of the all-degree assertion of Theorem~\ref{th:real-inverse}]
We first estimate the jump when $n$ is at least the lower bound in the table. A nonintegral bound is rounded up.
\begin{equation}\label{eq:real-threshold}
\begin{array}{c|ccc}
 &6\le s\le6.5&6.5<s<9&s\ge9\\ \hline
 n\ \text{at least}&90&130&8s^2/5
\end{array}
\end{equation}
In the first two columns we also require $d\ge12$, $s\ge d/2$.
Use the circle of radius $e^{0.45}$ and the two sides of the cut.
The argument for \eqref{eq:hiphase} and \eqref{eq:hiW} still gives
\[
 \tfrac78 y\le A(y)\le\tfrac98y,\qquad
 \tfrac12\pi\ell K y^{s-1}\le W(y)\le2\pi\ell K y^{s-1}
 \quad(0<y\le0.45).
\]
Here $K=D/\Gamma(s)$, and for the lower phase estimate one uses
$e^{-0.45}(1-0.48/6)/1.002>1/2$.
Use the notation $I_n,M_n,B_n^*$ of Section~\ref{sec:high}, now
integrating through $0.45$. The linear integral still exceeds
$M_n/4$ since the discarded gamma tail has relative mass at most
$s/(0.45\cdot9n/8)<1/2$. For the cubic integral, we have
$\ell D\le3s e^{-0.57s}$ in both ranges. For $6\le s<9$ this
uses $\pi^{-6}\le e^{-0.57s}$.
The triplication argument and $7n/8-1\ge4n/5$ give
\[
 \frac{B_n^*}{M_n}
 \le 18\pi^2(4/5)^2s^2
 \left(27(9/8)(5/4)^3e^{-1.14}\right)^s n^{4-2s}
 \le350s^2\,20^s n^{4-2s}<\frac1{20}.
\]
The final bound decreases with $n\ge90$ and $s\ge6$ by logarithmic
differentiation, and the corner $(6,90)$ suffices.
Therefore $I_n/\pi>n\ell D(9n/8)^{-s}/5$.

For the outer integral in \eqref{eq:hiintegral}, the normalized
integrand is $x^{-n}e^{nh}e^{-nU(x)}$. Its integral around the
circle is unchanged on replacing $e^{-nU(x)}$ by $e^{-nU(x)}-1$,
since $n\ge2$. The subtraction is legitimate even at the junction
of the two boundary traces, where the subtracted term has the same
value. From $|e^z-1|\le |z|e^{|z|}$ and
Lemma~\ref{lem:real-annulus} we obtain
\[
 |E_n|\le 9n\ell D\exp(0.45-0.39n).
\]
Thus the small factor $\ell D$ cancels from the comparison. It
suffices that
\[
 0.39n>0.45+\log45+s\log(9n/8).
\]
The difference increases with $n$ in each indicated range. In the
first two columns check $(90,6.5)$ and $(130,9)$.
In the last, at $n=8s^2/5$ the difference has derivative
$1.248s-2-\log(1.8s^2)>0$ for $s\ge9$ and is positive at $9$.
This proves negativity beyond the specified cutoffs.

\smallskip\noindent\emph{Initial coefficients.}
The formula \eqref{eq:highlinear} gives the case $n=2$. For $n\ge3$
let $m=n-1$. We give the finite comparison in a form that covers
both types of products. Choose positive numbers $w_j$ for $j\ge1$,
$B_0>0$ and $L>0$ satisfying
\begin{equation}\label{eq:real-w}
 \ell/h_1\le B_0,\qquad R_{rt}\le w_rw_t/w_{r+t},\qquad
 \ell R_{rt}\le L w_rw_t/w_{r+t}.
\end{equation}
For $\lambda=Ln$ define
\[
 \mathcal E_w(n)= B_0\left(
 \frac{[x^m]\exp(\lambda\sum_{j\ge1}w_jx^j)}{\lambda w_m}-1\right)
 =B_0\sum_{k=2}^m\frac{\lambda^{k-1}}{k!}
 \sum_{\substack{j_1+\cdots+j_k=m\\ j_i\ge1}}
 \frac{\prod_i w_{j_i}}{w_m}.
\]
As in \eqref{eq:mergehi}, merging $k-1$ times uses the last bound
of \eqref{eq:real-w} at each step. Since $0<u_j\le\ell a_j$ as
in the proof of Proposition~\ref{pr:hi}, the nonlinear loss after
division by $a_m h_1$ is at most $\mathcal E_w(n)$. For the linear
loss one has
\[
 \frac{a_m h_1-u_m}{a_m h_1}
 \le B_0\sum_{j=1}^{m-1}R_{j,m-j}\le\frac2\lambda\mathcal E_w(n).
\]
We used the unweighted bound of \eqref{eq:real-w} for this last
comparison. In the finite table below $\lambda\ge33$, and
$0.94(1+2/33)<1$. Therefore an upper bound $0.94$ suffices.

For $6\le s<9$ use $w_j=c_j^d$ and $B_0=3/2$, since
$h_1=\sum\delta_i/\alpha_i\ge2s$ by Jensen's inequality and
$s\ge d/2$. We may use $L=3d/2$ by \eqref{eq:real-central}.
For $d=12$, $s>6.5$, the stronger $L=11$ follows from
$(18+5T)e^{-4T/3}\le20.5e^{-2/3}<11$ at $T=s-6\ge1/2$.
For $d\ge13$, each summand of the majorant with $L=3d/2$ decreases
with $d$, because each merger has $c_rc_t/c_{r+t}\le2/3$.
Thus it suffices to test $d=13$ throughout this last range.

For $s\ge9$ use $w_j=e^{-sH_j}$, $B_0=2$ and $L=2s$
by \eqref{eq:real-harmonic}. Every summand decreases with $s$
at fixed $n$, since $H_r+H_t-H_{r+t}\ge1/2$ and the logarithmic
derivative is at most $(k-1)(1/s-1/2)<0$.
The inequality for the harmonic numbers follows by increasing
$r,t$ from $1,1$. In each interval $[s_0,s_1)$ it thus suffices
to use $s=s_0$ for all $n\le\lceil 8s_1^2/5\rceil$.

\begin{center}
\begin{tabular}{@{}lcrrr@{}}
\toprule
 Range & $w_j$ & $L$ & Last $n$ & Upper bound\\
\midrule
 $d=12,\ 6\le s\le6.5$ & $c_j^{12}$&18&90&0.833\\
 $d=12,\ 6.5<s<9$ & $c_j^{12}$&11&130&0.695\\
 $d\ge13,\ d/2\le s<9$ & $c_j^{13}$&19.5&130&0.598\\
 $9\le s<10$ & $e^{-9H_j}$&18&160&0.930\\
 $10\le s<12$ & $e^{-10H_j}$&20&231&0.495\\
 $12\le s<15$ & $e^{-12H_j}$&24&360&0.179\\
 $15\le s<48$ & $e^{-15H_j}$&30&3687&0.070\\
\bottomrule
\end{tabular}
\end{center}

The finite bounds use successive blocks starting with $a=3$ and
ending at $b=\min(N,a+\lfloor a/20\rfloor)$, then starting at
$b+1$, where $N$ is the indicated last degree. Use $\lambda=Lb$
in the whole block by monotonicity of the positive sum.
If $E(x)=\exp(Lb\sum w_jx^j)$, differentiation gives
$E_0=1$ and
\[
 E_m=\frac{Lb}{m}\sum_{j=1}^m j w_j E_{m-j}.
\]
It suffices to check $B_0(E_m/(Lb\,w_m)-1)$ against the last column
for each $m=n-1$ in the block. The supplied
\texttt{verify\_real.py} evaluates these truncated exponentials in
384-bit ball arithmetic. All comparisons use strict upper bounds.

\smallskip\noindent\emph{The unbounded range.}
For $s\ge48$ and $n\le8s^2/5$, put $S=\sum_{j\ge1}e^{-sH_j}$.
Since $H_j\ge 1+\log((j+1)/2)$ by integral comparison,
\[
 S\le e^{-s}\left(1+\int_1^\infty (2/(t+1))^s\,dt\right)
 =e^{-s}(1+2/(s-1)).
\]
In a composition choose a part $j_i\ge m/k$.
Then $H_m-H_{j_i}\le\log(m/j_i)$, so $w_{j_i}/w_m\le k^s$.
Summation as in \eqref{eq:kfoldhi} bounds the inner sum by
$k^{s+1}S^{k-1}\le(2^{s+1}S)^{k-1}$. Hence
\[
 X=2sn\,2^{s+1}S\le8s^3(2/e)^s<0.36,\qquad
 \mathcal E_w(n)\le \frac{X}{1-X/3}<0.41 .
\]
The bound for $X$ decreases from $s=48$, and the second comparison
uses $k!\ge2\cdot3^{k-2}$. This covers the unbounded range and
finishes the proof.
\end{proof}

\subsection{Pairing the kernel and retaining the cubic term}

The circle in the preceding proof was chosen so that a derivative
estimate holds on the entire annulus. A larger circle becomes
available if we control only the real part on its boundary. This
improves the range of all-degree signs.

\begin{theorem}[Negativity at smaller excess]\label{th:paired-signs}
For a finite list of real parameters in $(0,1)$, we have $b_n<0$
for all $n\ge2$ under either condition
\[
            s\ge5,\qquad\text{or}\qquad d\ge8,\quad s\ge d/2 .
\]
\end{theorem}

\begin{proof}
Theorem~\ref{th:real-inverse} handles $s\ge9$. We use the following
three ranges for the rest of the proof. The column $Y$ is the logarithm
of the radius of a circle in the $x$-plane, $N$ is the first degree
treated on that circle, and $L,w_j$ are used for coefficient bounds.
The number $J$ will be a lower bound for $\log|Q/\rho|$ on the circle.
\begin{equation}\label{eq:paired-table}
\begin{array}{c|ccccc}
\text{Conditions} & Y & N & J & L & w_j\\ \hline
4\le s<5,\ d\ge8,\ s\ge d/2 & 1.64&22&1.27&8& c_j^8\\
5\le s<6                    & 2&19&1.60&5&e^{-5H_j}\\
6\le s<9                    & 2&30&1.60&6&e^{-6H_j}
\end{array}
\end{equation}
As in Lemma~\ref{lem:real-prod}, $c_j=4^{-j}\binom{2j}j$.
Write $D_j^{(2)}=\sum_{k=1}^j k^{-2}$ to distinguish these
harmonic sums from the density constant $D$.

\smallskip\noindent
\emph{Step 1. Product bounds for the three ranges.}
The contribution of $k$ to $h_j$ is
$\sum_i\delta_i/(k(k-\delta_i))$. It lies between $s/k^2$
and $h_1/k^2$ since $k-\delta_i\ge k(1-\delta_i)$. Hence
\[
  \ell\ge \zeta(2)s>6.5,\qquad
  h_j\le h_1 D_j^{(2)},\qquad \ell<1.65 h_1.
\]
For the data in \eqref{eq:paired-table} we claim
\begin{equation}\label{eq:paired-products}
 a_j\le w_j,\quad h_1 a_j\le Lw_j,\quad
 R_{rt}\le\frac{w_rw_t}{w_{r+t}},\quad
 h_1 R_{rt}\le L\frac{w_rw_t}{w_{r+t}} .
\end{equation}
Here $R_{rt}=a_ra_t/a_{r+t}$, with all indices positive.

In the last two rows the absorption argument of
Lemma~\ref{lem:real-prod} applies already at $s\ge4$, since
$1/f(z)-1\ge z^2/(4(1-z))$ for its factor $f$.
It gives $h_1a_1\le s e^{-s}$ and
$h_1R_{rt}\le s e^{-s(H_r+H_t-H_{r+t})}$. To pass from
$a_1$ to $a_j$ use $\prod_i(1-\delta_i/k)\le e^{-s/k}$ at
each $k\ge2$. The same estimates without $h_1$ omit the multiplier
$s$. Substitution of $L$ for $s$ increases every upper bound,
since $H_r+H_t-H_{r+t}\ge1/2$. Also the gamma tangent in
that lemma gives
\[
             \ell D\le 1.65s e^{-0.57s}<0.478 .
\]

For the first row put $u_i=\alpha_i-1/2$ and $T=s-d/2$.
In the notation of Lemma~\ref{lem:real-prod}, its estimate for
$f_0$ applies at $d\ge8$. For $a=1/2+u$ the second-order
Taylor lower bound for $e^{4u/3}$ yields
\[
 \frac1{f_*(a)}-1
 \ge\left(\frac49+\frac{8(1+a)e^{-2/3}}{27}\right)
           \frac{u^2}{a}
 \ge \frac{u^2}{2a}.
\]
Indeed $4u/3\ge-2/3$ and the second derivative of the
exponential on the segment from zero is at least $e^{-2/3}$.
Thus \eqref{eq:absorb} with $d+4T$ absorbs the sum
$4\sum_i u_i^2/\alpha_i$ for either product of factors.
The estimates of that lemma give
\[
 h_1 R_{rt}\le (d+4T)e^{-4T/3}(c_rc_t/c_{r+t})^d,\quad
 h_1a_1\le(d+4T)e^{-2T}2^{-d}.
\]
At each subsequent level $k$ the arithmetic-geometric mean
inequality supplies the factor $(1-1/(2k))^d$. Both prefactors
decrease with $T$, and $c_rc_t/c_{r+t}\le2/3$ by
Lemma~\ref{lem:products-hi}. Consequently the bounds at $d=8$
suffice, also without $h_1$. The gamma tangent for the first row
gives
\[
 \ell D\le(3d/2+5T)e^{-(2-\psi(3/2))T}\pi^{-d/2}
 \le12\pi^{-4}<0.124,
\]
where we used $\ell\le h_1+s$. This proves \eqref{eq:paired-products}.

Here are the consequences needed for the contour. Write
$K=D/\Gamma(s)$, and retain $B(t)=K t^{s-1} V(t)$,
$H(t)=(\ell-t)B(t)$ from \eqref{eq:Vhi} and \eqref{eq:logdens}.
Then
\begin{align}
 &a_1<0.00674,\quad h_1a_1<0.0337,\quad
 F_*-1<0.008,\quad \ell\sum_{j\ge1} a_j<0.062,\notag\\
 &\ell\sum_{j\ge1}j a_j<0.071,\qquad
 h<0.062,\quad \ell K<0.021,\quad (s-1)\ell K<0.084 .
 \label{eq:paired-data}
\end{align}
For the sums apply \eqref{eq:paired-products} with
$\ell<1.65h_1$ through $40$ and integrate the power bound
for the tail. For $c_j^8$ the Wallis bound gives $(\pi j)^{-4}$,
and for $e^{-5H_j}$ use $j^{-5}/16$ from $H_j\ge\log j+0.57$.
The row with $L=6$ is dominated by $L=5$ in these sums.
The bound for $h$ follows from $F_*\ge1$ and $G(1)\le
\ell\sum_{j\ge1}a_j$. For the last two bounds use the estimates
for $\ell D$ and the increase of $\Gamma(s)$ and $\Gamma(s-1)$
on $s\ge4$.

\smallskip\noindent
\emph{Step 2. A paired estimate for the real part.}
For $0<y\le Y$ and $0<v<y$, both $P=B$ and $P=H$ satisfy
\begin{equation}\label{eq:paired-ratio}
                 P(y+v)\ge e^v P(y-v)>0 .
\end{equation}
Indeed $V'/V\in[-1,0]$ by the pointwise logarithmic derivative
bound in \eqref{eq:Vhi}. The logarithm of the quotient, divided
by $2v$, is bounded below by
\[
 \frac{s-1}{y}-1-\frac{1}{\ell-2y}.
\]
Here $\log((y+v)/(y-v))\ge 2v/y$, and the last term bounds
the loss from $\ell-t$ in $H$. For $s\ge5$ use $Y=2$ and
$\ell>6.5$, giving a lower bound $0.6$. For $4\le s<5$
use $3/1.64-1-1/(6.5-3.28)>1/2$.

For real $\theta$ let $K_\theta(v)=(e^{v-i\theta}-1)^{-1}$.
The real parts at $v$ and $-v$ add to $-1$. Thus the integrand
in \eqref{eq:logdens} paired over $t=y\pm v$ has real part
\[
   (P(y+v)-P(y-v))\Re K_\theta(v)-P(y-v).
\]
For $v>0$, $\Re K_\theta(v)$ increases with $\cos\theta$
by differentiation, and its minimum is $-1/(1+e^v)$.
The minimum of the paired expression therefore occurs at
$\theta=\pi$. On the cut $\theta=0$ the paired expression
is nonnegative by \eqref{eq:paired-ratio}. All these assertions
apply to the boundary integrals by symmetric principal values.

Write $H_+=\max(H,0)$, $H_-=\max(-H,0)$. Differentiation of
the Laplace transform of $B$ at one gives
$\int H(t)e^{-t}\,dt=h_1a_1$. Also
\[
 \int_0^\infty H_-(t)e^{-t}\,dt\le e^{-\ell-1}<0.00056
\]
by maximizing $(t-\ell)e^{-t}$ for $t\ge\ell$. Beyond $2y$
the kernel is bounded below in real part by its value at $\pi$,
and in modulus by $1/(e^{t-y}-1)$. We have proved on
$0\le y\le Y$ that
\begin{align*}
 \Re F(e^{y+i\theta})&\ge1-e^Y a_1>0.95,\\
 \Re G(e^{y+i\theta})&\ge
 -e^Y\left(h_1a_1+0.00056+
                  \frac{0.00056}{1-e^{Y-\ell}}\right)>-0.26.
\end{align*}
At zero the bounds follow by a limit. Since the imaginary parts
of $U$ and $F$ have the same weak sign by
\eqref{eq:mid-stieltjes} and the beta integral,
\[
  \Re U=\frac{\Re G+\Im F\Im U}{\Re F}\ge-0.30 .
\]
In particular $\log|Q/\rho|\ge Y-0.30-0.062>J$ on the circle.
On the upper lip, pairing at $\theta=0$ even gives
\begin{equation}\label{eq:paired-lip}
 \Re F\ge1,\qquad
 \Re G\ge -\frac{e^Y e^{-\ell-1}}{1-e^{Y-\ell}}>-0.005 .
\end{equation}

\smallskip\noindent
\emph{Step 3. A relative bound on the circle.}
We show $|U(e^{Y+i\theta})|\le400\ell D$. First,
$4^{s-2}/\Gamma(s)<3.56$ on $4\le s<9$.
For $k=\lfloor s\rfloor$ take the tangent to $\log\Gamma$ at $k$
and use $\psi(k)\ge\log(k-1)$, the secant slope from $k-1$ to $k$.
This gives the five upper bounds
$4^{k-2}\max(1,4/(k-1))/(k-1)!$.
On $0\le t\le2Y\le4$, the two terms in
\[
 H'=K t^{s-2}\left((s-1)(\ell-t)V
                      -t(V-(\ell-t)V')\right)
\]
are differences of nonnegative quantities. Each of the two terms
in the parentheses is at most $8\ell$, so $|H'|\le29\ell D$.
Also $|H(Y)|\le 7.12\ell D$ since $Y\le2$.
Subtract $H(Y)$ in the integral over this interval. As
$|v K_\theta(v)|\le 2/(1-e^{-2})<2.4$ for $|v|\le Y$,
the resulting integral has modulus at most $4\cdot2.4\cdot29\ell D$.
The integral of the constant kernel factor satisfies
\[
 \left|\int_{-Y}^Y K_\theta(v)\,dv\right|\le Y+\pi
\]
by the primitive $\log(1-e^{-v+i\theta})$ and the fact that the
endpoint moduli have ratio $e^Y$. The argument varies by at most
$\pi$ along the straight segment, including the one-sided limits.
Finally the part beyond $2Y$ is bounded by
\[
 \frac{e^Y}{1-e^{-Y}}\int_0^\infty |H(t)|e^{-t}\,dt
 \le \frac{e^Y}{1-e^{-Y}}\,2\ell a_1
 \le 19\ell D,
\]
since $\int tB(t)e^{-t}\,dt=(\ell-h_1)a_1$ and $a_1\le D$.
Adding the three bounds for $G$ and dividing by $0.95$ proves
the assertion.

\smallskip\noindent
\emph{Step 4. Local and global bounds on the cut.}
Set $A(y)+iW(y)=y+U(e^y+i0)-h$. We need
\begin{align}
 A(y)&\ge0.85y,\quad
 0<W(y)\le1.01\pi\ell K y^{s-1}
                                  &&(0<y\le Y),\notag\\
 A(y)&\le1.30y,\quad
 W(y)\ge\tfrac12\pi\ell K y^{s-1}
                                  &&(0<y\le1/2).
 \label{eq:paired-phase}
\end{align}
The identity $W=\pi B(y)(\ell-y-\Re U)/\Re F$ and
\eqref{eq:paired-lip} give the upper bound for $W$.
Strict positivity follows from the direct coordinate theorem.
For $1/2\le y\le Y$, $A(y)\ge y-0.005-0.062>0.85 y$.

For smaller $y$ compare the real parts of the integrals at $y$
and zero. In $0\le t\le 2y\le1$,
\[
   H(t)\le0.021t^3,\qquad H'(t)\le0.084t^2,
\]
and the corresponding estimates for $B$ have an extra divisor
$\ell$. The paired integral for $H$ lies between zero and
\[
 \frac{0.084}{3}\int_0^y
        \frac{(y+v)^3-(y-v)^3}{v}\,dv
 =\frac{0.084}{3}\left(6+\frac23\right)y^3<0.047y .
\]
At zero the unpaired integral over the same interval lies between
zero and $0.021(2y)^3/3\le0.014y$. For $t\ge2y$ we have
\[
 0< K_0(t-y)-K_0(t)
 =\frac{e^{-t}(e^y-1)}{(1-e^{-t})(1-e^{y-t})}
 \le\frac{2.6 y e^{-t}}{(1-e^{-t})^2},
\]
using $1-e^{-t}\le 2(1-e^{y-t})$. Integrate this majorant against
$H_+\le\ell B$ and use
$\int B(t)e^{-t}(1-e^{-t})^{-2}\,dt=\sum_{j\ge1}ja_j$.
For $H_-$ use its support $t\ge\ell$ and the bound from Step~2.
Combining the local and distant parts gives
\[
 -0.016 y\le\Re G-G(1)\le0.232 y,\qquad
 -0.003 y\le\Re F-F_*\le0.036 y .
\]
For example the upper bound for $G$ uses
$0.047+2.6(0.071)<0.232$, and the lower bound uses
$0.014+2.6(0.00056)/(1-e^{-6.5})^2<0.016$.
In $\Re U-h$ the numerator after division by $\Re F$ is
\[
 (\Re G-G(1))-h(\Re F-F_*)+\pi B(y) W(y).
\]
The final term is at most $0.001y$ by the upper phase estimate.
We get $-0.02y\le\Re U-h\le0.24y$. Finally $\Re F\le1.03$
and $B(y)\ge e^{-y} K y^{s-1}$. The desired lower bound for
$W$ follows since $e^{-1/2}(1-0.712/6.5)/1.03>1/2$.
This proves \eqref{eq:paired-phase}.

\smallskip\noindent
\emph{Step 5. All degrees $n\ge N$.}
Use \eqref{eq:hiintegral} with upper limit $Y$ and circle
$|x|=e^Y$. Set $M=n\pi\ell D/(1.30n)^s$. In the inequality
$\sin(nW)\ge nW-(nW)^3/6$, keep the linear integral only through
$y=1/2$. By \eqref{eq:paired-phase} it is at least
\[
 \frac{n\pi\ell K}{2}\int_0^{1/2}e^{-1.30ny}y^{s-1}\,dy
 \ge \frac M2\left(1-\frac{2s}{1.30n}\right)>\frac M4 .
\]
The middle inequality is the first-moment bound for the gamma tail.
For the cubic loss integrate the nonnegative majorant to infinity.
Since $0.85n-1\ge0.79 n$ for $n\ge19$, this loss divided by $M$
is at most
\[
 \frac{\pi^2(1.01)^3}{6}(\ell D)^2
 \frac{\Gamma(3s-2)}{\Gamma(s)^3}
 \frac{1.30^s n^{4-2s}}{(0.85-1/n)^{3s-2}} .
\]
Triplication as in Section~\ref{sec:high} gives
\[
 \frac{\Gamma(3s-2)}{\Gamma(s)^3}\le
 27^s\frac{s}{2\pi\sqrt3(3s-1)(3s-2)}<0.0034\cdot27^s ,
\]
because the multiplier decreases for $s\ge4$. With this bound and
the respective constants $0.124,0.478$ for $\ell D$ the expression
decreases in $n$, and also decreases in $s$ because
$27(1.30)/(0.79^3 n^2)<1$. Evaluate at $(n,s)=(22,4),(19,5)$
to obtain a bound $0.04$ in both ranges.

On the outer circle subtract one from $e^{-nU}$ as in the proof
of Theorem~\ref{th:real-inverse}. Integration along the line from
zero to $-nU$ gives
\[
 |e^{-nU}-1|\le n|U|\exp\big(n\max(0,-\Re U)\big).
\]
Steps~2 and~3 bound the circle contribution $|E_n|$ by
$400n\ell D\exp(2-nJ)$, using $Y-h-0.30>J$.
This is less than $M/(10\pi)$, since
\[
               4000(1.30n)^s<e^{nJ-2}.
\]
In each row the logarithm of the ratio of the right side to the
left increases in $n\ge N$ by $J-s/n>0$. Substitution of the
right endpoint of the $s$ interval and $n=N$ suffices. Therefore
$I_n/\pi>|E_n|$, proving the required sign.

\smallskip\noindent
\emph{Step 6. Keeping the contribution of the two singleton parts.}
For $3\le n<N$ let $m=n-1$, $u_j=[x^j]U$, and define
\[
 r_{mj}=\frac{w_jw_{m-j}}{w_m},\qquad
 D_m^*=\sum_{j=1}^{m-1}r_{mj}.
\]
Since $0\le u_j\le a_jh_j$, the identity $FU=G$ gives
\[
 u_m=a_mh_m-\sum_{j=1}^{m-1}a_{m-j}u_j
 \ \ge\ a_mh_m(1-D_m^*).
\]
In the Lagrange expression $[x^m]e^{-nU}$ divide by $n a_mh_m$.
The linear term is at most $-1+D_m^*$. The quadratic term is
at most
\[
       \frac{nL}{2}\sum_{j=1}^{m-1}
                          D_{\min(j,m-j)}^{(2)}r_{mj},
\]
since $h_j h_{m-j}/h_m\le h_{\min(j,m-j)}$.
For $m\ge4$ the two end terms together have the sharper upper bound
\[
     X=n h_1 R_{1,m-1}\le Y_m:=nLr_{m1}.
\]
The three distinct permutations of $(1,1,m-2)$ in the cubic term
give a negative contribution of magnitude at least
\begin{align*}
 \frac{n^2 u_1^2 u_{m-2}}{2a_m h_m}
 &\ge \frac{X^2}{2}
 \frac{a_m a_{m-2}}{a_{m-1}^2}
          (1-D_{m-2}^*)\frac{h_{m-2}}{h_m}
 \ \ge\ \frac{\eta_m X^2}2,\\
 \eta_m&=(1-D_{m-2}^*)\left(1-\frac1{(m-1)^2}-\frac1{m^2}\right).
\end{align*}
Here $u_1=a_1h_1$, the quotients $a_j/a_{j-1}$ increase with $j$,
and Step~1 bounds the two omitted harmonic increments by
$h_1((m-1)^{-2}+m^{-2})$. In the finite ranges below,
$0<\eta_m\le1$ and $Y_m<1$. Thus $X-\eta_m X^2/2$ increases on
$[0,Y_m]$. In our upper bound for the quadratic and cubic terms
together we can subtract $\eta_m Y_m^2/2$ from the quadratic
majorant. For $m<4$ omit this subtraction. All uncounted odd
terms can be discarded in an upper bound.

For even $k\ge4$ define the positive convolution sums
\[
 C_{1,m}=w_m,\qquad
 C_{k,m}=\sum_{j=1}^{m-k+1}
          C_{k-1,m-j}\,w_jD_j^{(2)}\quad(2\le k\le m).
\]
Indeed, in a composition $j_1+\cdots+j_k=m$ bound
$h_{j_1}/h_m\le1$ and each remaining $h_{j_i}$ by
$h_1 D_{j_i}^{(2)}$. Merge the parts successively using
the last estimate of \eqref{eq:paired-products}. This shows that
the $k$th term after normalization is at most
$(nL)^{k-1}C_{k,m}/(k! w_m)$.

Adding the bounds, we need to verify the inequality
\[
 D_m^*+\frac{nL}{2}\sum_{j=1}^{m-1}
       D_{\min(j,m-j)}^{(2)}r_{mj}
 -\frac{\eta_mY_m^2}{2}
 +\sum_{\substack{4\le k\le m\\k\ {\rm even}}}
     \frac{(nL)^{k-1}C_{k,m}}{k! w_m}<1.
\]
The subtraction is zero for $m<4$. The maxima of the computed
upper bounds satisfy
\[
\begin{array}{c|c|c|c}
 L&\text{degrees}&\text{maximizing degree}&\text{strict upper bound}\\\hline
 8&3,\ldots,21&21&0.987\\
 5&3,\ldots,18&18&0.964\\
 6&3,\ldots,29&29&0.800
\end{array}
\]
The script \texttt{paired\_signs.py} checks the sums and the
auxiliary inequalities by rational arithmetic. For each exponential
of a positive argument, halve the argument until $z\le1$, use
the Taylor polynomial of degree $40$ with an upper remainder
$z^{41}/(41!(1-z/42))$, and undo the halvings by squaring.
Use upper bounds for numerator weights and lower bounds for
denominator weights. In the cubic correction use this same
upper value for $Y_m$ in the combined function
$X-\eta_m X^2/2$, and the corresponding lower value for $\eta_m$.
The monotonicity just proved justifies the direction of these
roundings. Thus the inverse coefficient is negative in the whole
finite range. Finally $b_2=-Ca_1h_1<0$.
\end{proof}

The bounds in Theorem~\ref{th:paired-signs} are sufficient.
A sharp uniform threshold follows in Theorem~\ref{th:sharp-all}.

\subsection{The dominant singularity at excess at least five halves}

\begin{theorem}[A tilted contour]\label{th:tilted-radius}
For every real list in $(0,1)$ with $s\ge5/2$, the unique dominant
singularity is $\rho$ and
\[
 b_n\sim -\frac{\rho^{-n}}{C}
     \frac{D(\ell-h)}{F_*(1+U'(1-))^s n^s}.
\]
In particular, all such lists have eventually negative coefficients.
\end{theorem}
\begin{proof}
We give the details of the contour estimate, since the separate
bounds used in Proposition~\ref{prop:mid-contour} can fail for
the present coefficient majorant.

\emph{Step 1. A majorant without a length restriction.}
As in Lemma~\ref{lem:real-maj}, $0\le m_j\le a_j h_j$. In its
proof the probability of exactly one success is bounded by
$\max(e^{1-s},s e^{-s})$ for $s\ge5/2$. The factors of levels
$2$ through $j$ multiply this by at most $e^{-s(H_j-1)}$.
For the other summands the averaging argument there uses only
$s\ge5/2$, so after padding with zero deficits their sum is at most
$s e^{-sH_j}(H_j^{[2]}-1)$. The resulting bounds decrease for
$s\ge5/2$, whence
\[
 m_j\le V_j:=e^{-5H_j/2}
          \left(2.719+\tfrac52(H_j^{[2]}-1)\right)
        <1.06 j^{-5/2}.
\]
Here $e<2.719$, $H_j\ge\log j+0.57$ and
$H_j^{[2]}<1.65$. With $T_k=\sum_{j>k}m_j$ we obtain
\[
 m_1<0.224,\quad m_2<0.079,\quad h<0.417,\quad T_1<0.194 .
\]
For these and subsequent finite sums use
$\overline T_k=\sum_{j=k+1}^{25} V_j+2(1.06)/(3\cdot25^{3/2})$
for $0\le k\le25$, integrating the remaining power bound.
For all positive $k$, $T_k\le 2(1.06)/(3 k^{3/2})$.

\emph{Step 2. The diagonal.}
Use $w=1/x$, and start with $w=1-u-(3/5)iu$ for
$0\le u\le1/2$. Put $y=(1-t)/u$ for $u>0$.
Taking the real part of \eqref{eq:mid-stieltjes} yields
\[
 h-\Re U(1/w)=
  \int\frac{1.36-y}{(1-y)^2+0.36}\,\frac{d\nu(t)}{1-t}.
\]
The integrand is nonpositive for $y\ge1.36$. For $0<u\le v\le1/2$
and any nonnegative integer $k$, set
\[
 R(v,k)=\max_{0\le y\le1.36}
 \frac{1.36-y}{((1-y)^2+0.36)(1-vy)^k}.
\]
Then the loss is at most $R(v,k)T_k$ since $t\ge1-vy$
on the retained interval.

First let $0<u\le1/16$ and $k=\lfloor1/u\rfloor$. We have
$t^k\ge(1-y/k)^k\ge(1-y/4)^4$ on this interval of $y$
by the monotonicity used in \eqref{eq:mid-polys} and its proof.
Using $R(1/4,4)<4$, proved below, we get
\[
 \frac{h-\Re U(1/w)}u\le
      \frac{8(1.06)(k+1)}{3k^{3/2}}<0.76.
\]
In contrast $-\log|w|\ge u-0.68u^2$ by $\log z\le z-1$.
For $1/16\le u\le1/2$ start at $a=1/16$ and use successive
intervals $[a,v]$ with $v=\min(11a/10,1/2)$, replacing $a$
by $v$ each time. In all 22 intervals we have, for
$k=\lfloor1/v\rfloor$,
\[
 -\tfrac12\log((1-a)^2+0.36a^2)
              > R(v,k)\overline T_k+0.01 .
\]
The left side increases with $a$ on this range, so this proves
$\log|Q(1/w)/\rho|>0$ away from the vertex on the diagonal.

Here and in Step~3 all numerical comparisons are rational
inequalities. For $R(v,k)$ use the maximum over $0\le j<136$
of
\[
 \frac{1.36-p}{((\max(0,1-q,p-1))^2+0.36)(1-vq)^k},
          \qquad p=j/100,\quad q=(j+1)/100.
\]
This bounds the numerator above and both denominator factors
below on $[p,q]$. To bound $-\tfrac12\log z$ below for
$0<z<1$ use $\sum_{i=0}^{11}((1-z)/(1+z))^{2i+1}/(2i+1)$.
The script \texttt{paired\_signs.py} carries out the comparisons
using the exponential bounds from the proof of
Theorem~\ref{th:paired-signs}.

\emph{Step 3. The horizontal segment and the closing arc.}
Write $b=3/10$ and continue along $w=a-ib$ from $a=1/2$ to zero.
For $0\le a\le b$ the real part of $1/(w-t)$ is at least
$-1/(2b)$, so
\[
  \log|Q(1/w)/\rho|\ge
      -\tfrac12\log(2b^2)-0.417-\frac{0.224}{2b}>0 .
\]
For $b\le a\le1/2$ put $r=(a^2+b^2)^{1/2}$. Subtraction gives
\[
 \frac{a}{r^2}-\Re\frac1{w-t}
 =\frac{t}{r^2}\frac{b^2-a(a-t)}{(a-t)^2+b^2}
 \le t\left(\frac1{2br}+\frac1{2r^2}\right).
\]
Indeed, for any real $z$ the maximum of $(b^2-az)/(z^2+b^2)$
is $(r+b)/(2b)$, as follows by completing the square. Since
$a/r^2\ge1.47$ and $m_1\ge m_2$, integration yields
\[
 h-\Re U(1/w)\le
 T_1+\left(\frac1{2br}+\frac1{2r^2}-0.47\right)m_2.
\]
For $p=j/40$, $12\le j<20$, and $a\in[p,p+1/40]$, the strict
comparison is
\[
 -\tfrac12\log((p+1/40)^2+b^2)>
 0.194+0.079\left(\frac1{2b(0.8p+0.6b)}
                     +\frac1{2(p^2+b^2)}-0.47\right).
\]
We used $r\ge0.8p+0.6b$ by Cauchy--Schwarz.
Finally on $|w|=b$ in the left lower quadrant, $|w-t|\ge b$,
and $-\log b-0.417-0.224/b>0$. Close the contour by reflection.

\emph{Step 4. Passage to the inverse.}
The angle at the vertex in the domination argument of
Proposition~\ref{prop:mid-radius} can now be taken to be
$\arctan(3/5)$. The cosine rule supplies the positive factor
$1-\cos(\arctan(3/5))$ in place of $1-1/\sqrt2$.
Thus the integral representation and continuation across every
point of the circle except $\rho$ follow as there. We have
$U'(1-)<\infty$ by Step~1, and the first divergent derivative
test with index $\lceil s-1\rceil$ in that proposition proves
singularity at $\rho$. On the new diagonal $\arg(x-1)$ tends to
$\arctan(3/5)<\pi/3$, so the same small connecting arcs are
available. The real-exponent local expansion in the proof of
Theorem~\ref{th:real-inverse} applies since $s>2$. In
\eqref{eq:mid-laplace} this gives $A(v)\sim(1+U'(1-))v$
and $B(v)\sim\pi D(\ell-h)v^{s-1}/(\Gamma(s)F_*)$.
The substitution $y=nv$ and the integrable majorant given after
that formula yield the stated asymptotic.
\end{proof}

\subsection{The exact upper threshold for the cubic coefficient}

An obstruction in degree three shows that a sharp excess threshold
for simultaneous negativity must exceed three. The extremizing
lists can have a single parameter near zero, with the other
parameters close to one.

\begin{theorem}[The cubic threshold]\label{th:cubic-threshold}
Let $s_0=1+2\log 3$. Among all finite lists in $(0,1)$ of
prescribed total excess $s$, a positive $b_3$ is possible if and
only if
\[
                     1/5<s<s_0 .
\]
For $s\ge s_0$ and for $0<s<1/5$ the cubic coefficient is strictly
negative. At $s=1/5$ it vanishes for length one and is strictly
negative otherwise. For each $2\le s<s_0$ one can realize all
three signs in degree three, including zero.
\end{theorem}
\begin{proof}
Put $t_i=\delta_i/(2(1-\delta_i))$, $q_i=t_i/(1+t_i)$,
$T=\sum_i t_i$, $V=\sum_i q_i$, and $P=\prod_i(1+t_i)^{-1}$.
Then $a_1^2/a_2=P$, $h_1=2T$ and $h_2=h_1+V/2$.
The cubic formula of Example~\ref{ex:quadintro} becomes
\begin{equation}\label{eq:cubic-criterion}
 \frac{b_3}{C^2a_2 h_1}=P(1+3T)-1-\frac{V}{4T}.
\end{equation}

First suppose $s\le1/5$. Regard the $q_i$ as probabilities of
independent successes. Then $P$ is the probability of no successes,
and $PT$ is the probability of exactly one. Consequently
$P(1+3T)\le1+2PT\le1+2V$. Since
$q_i=\delta_i/(2-\delta_i)$,
\[
 V\le\frac{s}{2-s},\qquad
 \frac VT=\frac{\sum_i t_i(1-q_i)}{\sum_i t_i}
     \ge\frac{2(1-s)}{2-s}.
\]
The right side of \eqref{eq:cubic-criterion} is at most
$(5s-1)/(2(2-s))$. For more than one entry the bound for $V$
is strict. For a single entry equality holds in the formula
for the upper bound.

Now let $a=s/2$ and $X=T-a\ge0$. We have $V\ge a$.
For $0\le u\le1$ set $g(u)=(2-u)e^{-u/2}$. Then
$g''(u)=(3/2-u/4)e^{-u/2}$ decreases. Hence
\[
 \frac{g(u)-2+2u}{u^2}
   =\int_0^1(1-v)g''(uv)\,dv
   \ge g(1)=e^{-1/2}.
\]
With $u=\delta_i$, division by $2(1-u)$ gives
\[
 (1+t_i)e^{-\delta_i/2}\ge
       1+e^{-1/2}(t_i-\delta_i/2).
\]
Multiplication and retention of the constant and linear terms
yield $P^{-1}\ge e^a(1+e^{-1/2}X)$. Thus $b_3<0$ follows if
\[
 e^a(1+e^{-1/2}X)\left(1+\frac{a}{4(a+X)}\right)
                   >1+3a+3X .
\]
At $a_0=1/2+\log 3$, $e^{a_0}=3\sqrt e>3a_0$. The left side
at $a_0$ is at least $3\sqrt e+3X+3a_0/4$, which exceeds
the right side because $3\sqrt e>1+9a_0/4$. Both inequalities
follow, for example, from $\sqrt e>1.64$ and $\log 3<1.10$.
At fixed $X$, the derivative of the left side in $a$ is at least
$e^a>3$ for $a\ge a_0$. This proves the strict upper threshold.

To see sharpness, the length-one case supplies $b_3>0$ for
$1/5<s<1$. At $s=1$, take $r$ equal deficits $1/r$ and let
$r$ increase. Then $P\to e^{-1/2}$, $T,V\to1/2$ and
\eqref{eq:cubic-criterion} tends to
$(5/2)e^{-1/2}-5/4>0$. For $1<s<s_0$ take
\[
 \delta_1=1-\epsilon,\qquad
 \delta_i=(s-1+\epsilon)/r\quad(2\le i\le r+1).
\]
At fixed $r>s$ let $\epsilon$ decrease to zero. The quantity
$T$ diverges, $V$ stays bounded and $P\to0$. Also
$PT$ tends to the product of $(1+t_i)^{-1}$ over $i>1$ at
$\epsilon=0$. As $r\to\infty$ this product tends to
$e^{-(s-1)/2}$. The resulting iterated limit in
\eqref{eq:cubic-criterion} is $3e^{-(s-1)/2}-1>0$.
Taking first $r$ sufficiently large and then $\epsilon$ sufficiently
small gives the asserted finite list.

Finally, for $2\le s<s_0$ retain the same sufficiently large length
$r+1$, take two deficits $1-\epsilon$ and distribute
$s-2+2\epsilon$ equally among the remaining $r-1$ entries.
Now $P=O(\epsilon^2)$, $T=O(\epsilon^{-1})$ and $V/T\to0$.
The right side of \eqref{eq:cubic-criterion} tends to $-1$.
A line segment between lists of the two strict signs lies in the
open cube with fixed sum. Continuity supplies a zero.
\end{proof}

\subsection{All possible signs of the cubic coefficient}

We keep the length free and prescribe the total excess $s$.
Two further transition points describe when the cubic can be
negative, or zero.

\begin{theorem}[Cubic signs at fixed excess]\label{th:cubic-complete}
Let $s_0=1+2\log 3$ and put
\[
 \tau=1+\sqrt{11/19},\qquad
 (1+3\sigma/2)e^{-\sigma/2}=5/4,\quad 3/10<\sigma<1/3.
\]
The latter equation has a unique solution in the indicated interval.
For finite real lists in $(0,1)$ of excess $s$, the set of
attainable signs of $b_3$ is given by
\[
\begin{array}{c|c}
 s & \text{attainable signs}\\ \hline
 (0,1/5) & -\\
 1/5 & -,0\\
 (1/5,\sigma) & -,0,+\\
 {[\sigma,\tau)} & +\\
 \tau & 0,+\\
 (\tau,s_0) & -,0,+\\
 {[s_0,\infty)} & -
\end{array}
\]
At $\tau$ equality occurs only for the list of length two with
both deficits $\tau/2$. At $\sigma$, the zero of the limiting
expression for equal deficits is never attained by a finite list.
\end{theorem}

\begin{proof}
Use $P,T,V$ from~\eqref{eq:cubic-criterion} and put
\[
 R(y)=\frac{2(1-y)}{2-y},\qquad
 P=\prod_i R(\delta_i),\qquad
 T=\sum_i\frac{\delta_i}{2(1-\delta_i)},\qquad
 V=\sum_i\frac{\delta_i}{2-\delta_i}.
\]
The cubic has the sign of $P(1+3T)-1-V/(4T)$.
The function $h(s)=(1+3s/2)e^{-s/2}$ has derivative
$(5-3s)e^{-s/2}/4$. Thus $h$ is strictly increasing up to $5/3$.
The bounds
\[
 e^{3/20}>1+3/20+(3/20)^2/2>29/25,\qquad
 e^{1/6}<1/(1-1/6)=6/5
\]
give $h(3/10)<5/4<h(1/3)$, proving the assertion about $\sigma$.

\emph{Step 1. A reduction for a linear expression in $T$.}
Fix $0<s<2$ and a length for which the list exists. To bound
$P(A+BT)$ from below for real $A$ and $B>0$, extend the expression
to the closed cube at fixed sum. The extension is continuous since
\[
 PT=\sum_i\frac{\delta_i}{2-\delta_i}
                  \prod_{j\ne i}R(\delta_j).
\]
At most one entry can equal one. If one does, the expression is
$B\prod_{j\ne i}R(\delta_j)\ge B R(s-1)$.
Indeed $(\log R)'(y)=-1/((1-y)(2-y))$ decreases, so
$\log R(a+b)-\log R(a)\le\log R(b)$ for $a+b<1$.

Choose a minimizer having the fewest interior entries.
If there is no entry equal to one, take any two interior entries
$y,z$, keep $q=y+z$ fixed and let $v=yz$. Denote the product
and sum from all other entries by $P_*,T_*$. The expression is
\[
 P_*\frac{4(A+BT_*)(1-q+v)+2B(q-2v)}{4-2q+v}.
\]
This follows by multiplying $R(y)R(z)$ and adding the two
contributions to $T$. A fractional linear function with positive
denominator is monotone or constant. If $y\ne z$ then $v$ can
vary in both directions, so minimality forces constancy. One can
then move a coordinate to the boundary, contrary to the choice of
minimizer. Thus all positive entries in this case are equal.
For $k$ such entries the value is
\begin{equation}\label{eq:cubic-equal}
 E_k(A,B)=R(s/k)^k\left(A+\frac{Bs}{2(1-s/k)}\right).
\end{equation}

\emph{Step 2. Comparing all equal lists simultaneously.}
For $k\ge2$ put $z=s/k$, $a=A/(A+Bs/2)$, assuming
$A+Bs/2>0$ and $|a|<1$. For $0<z\le s/2$ the logarithm of
the right side of~\eqref{eq:cubic-equal}, with $k=s/z$, is
\begin{align*}
 L(z)&=\log(A+Bs/2)+\log(1-az)-\log(1-z)\\
 &\qquad +\frac{s}{z}\big(\log(1-z)-\log(1-z/2)\big)\\
 &=\log(A+Bs/2)-s/2+
   \sum_{j\ge1}\left(\frac{1-a^j}{j}
    -\frac{s(1-2^{-j-1})}{j+1}\right)z^j .
\end{align*}
The sign of the $j$th coefficient is the sign of $R_j(a)-s$, where
\[
 R_j(a)=\frac{j+1}{j}\frac{1-a^j}{1-2^{-j-1}}.
\]
If the coefficients are nonnegative up to an index $b$ and
nonpositive thereafter, with a strictly positive first coefficient,
then
\begin{equation}\label{eq:cubic-ends}
 E_k(A,B)>\min\{(A+Bs/2)e^{-s/2},E_2(A,B)\}
                         \qquad(k>2).
\end{equation}
In fact $z^{1-b}L'(z)$ is nonincreasing. Each term of index
$j\le b$ is a nonnegative multiple of $z^{j-b}$ and each remaining
term is a nonpositive multiple of a positive power. Hence $L$ can
only increase and then decrease, or increase throughout. Analyticity
and the first coefficient exclude any constant subinterval.
This proves the strict interior bound. The same conclusion holds
if every coefficient is positive.

For $0\le a\le1/2$, $R_j(a)$ strictly decreases in $j$.
Indeed the ratio $R_{j+1}(a)/R_j(a)$ is largest at $a=1/2$
because
\[
 \frac{1-a^{j+1}}{1-a^j}
   =1+\frac{a^j}{1+a+\cdots+a^{j-1}}
\]
increases in $a$, as is seen by dividing by $a^j$ for $a>0$.
At $a=1/2$ the ratio equals
\[
 \frac{j(j+2)}{(j+1)^2}
 \left(1+\frac{2^j}{(2^j-1)(2^{j+2}-1)}\right)<1 .
\]
The last inequality is equivalent to
$j(j+2)<4\cdot2^j-5+2^{-j}$. It holds directly for $j=1$,
and for $j\ge2$ the stronger inequality without $2^{-j}$
follows by induction starting at two, since $4\cdot2^j>2j+3$.

\emph{Step 3. Strict positivity for $\sigma\le s\le5/3$.}
Take $A=1,B=3$. In this range
$R_1(a)=4s/(1+3s/2)>s$. For $s\ge2/3$ the preceding
monotonicity applies. For $s\le2/3$, every $j\ge2$ satisfies
\[
 R_j(a)\ge1-a^2
  =s\frac{3+9s/4}{(1+3s/2)^2}\ge\frac98 s>s.
\]
Here the middle quotient decreases up to $2/3$.
Thus~\eqref{eq:cubic-ends} applies throughout.
The limiting value $h(s)$ is at least $5/4$, and
\[
 E_2(1,3)-\frac54=-\frac{37s^2-72s+16}{4(4-s)^2}>0 .
\]
The numerator polynomial $37s^2-72s+16$ is convex and negative
at both $3/10$ and $5/3$. For $k=1$ when allowed,
$E_1(1,3)=(2+s)/(2-s)>5/4$. At a boundary with a unit entry
the lower bound is $3R(s-1)\ge3R(2/3)=3/2$.
Step 1 therefore gives $P(1+3T)>5/4$ for every finite list.
Since $V\le T$, this proves strict positivity.

\emph{Step 4. Retaining the harmonic quotient near $\tau$.}
We now take $5/3\le s\le\tau$. Write
$t_i=\delta_i/(2(1-\delta_i))$. We have
$V=\sum_i t_i R(\delta_i)$ and
$\sum_i t_i\delta_i=T-s/2$. Since $R''(y)=-4/(2-y)^3<0$,
Jensen's inequality with weights $t_i/T$ gives
\[
 \frac VT\le R\left(1-\frac{s}{2T}\right)
            =\frac{2s}{2T+s}.
\]
Equality requires all deficits to be equal. It suffices for
nonnegativity to prove $P\Phi_s(T)\ge1$, where
\[
 \Phi_s(T)=\frac{(1+3T)(4T+2s)}{4T+3s}.
\]
Indeed this gives $P(1+3T)\ge1+s/(2(2T+s))\ge1+V/(4T)$.
For fixed $T>0$ the function $\Phi_s(T)$ decreases strictly in $s$,
and
\[
 \Phi_\tau''(T)=\frac{8\tau(9\tau-4)}{(4T+3\tau)^3}>0.
\]
Take the tangent at $T_*=\tau/(2-\tau)$. We have
$\Phi_s(T)\ge\Phi_\tau(T)\ge A+BT$, where
\begin{align*}
 B&=3-\frac{\tau(9\tau-4)}{(4T_*+3\tau)^2}
    =\frac{5209-17\sqrt{209}}{1664},\\
 A&=\Phi_\tau(T_*)-BT_*=
      \frac{1085-85\sqrt{209}}{3328}.
\end{align*}
In particular $-1/20<A<0$ and $149/50<B<3$ by
$14.45<\sqrt{209}<14.46$. Consequently $A+Bs/2>12/5$ and
$|a|<1/40$. We have $R_1(a)>s$, and for $j\ge3$
\[
 R_j(a)\le\frac43\frac{1+40^{-3}}{1-2^{-4}}<5/3.
\]
Either sign of the second coefficient allows~\eqref{eq:cubic-ends}.

The limiting expression $(A+Bs/2)e^{-s/2}$ increases for $s<2$,
as its derivative is $e^{-s/2}(B-A-Bs/2)/2>0$.
At $s=5/3$ it exceeds one since $e^{5/6}<12/5$. For example,
the exponential series has tail from degree three bounded by
$(5/6)^3/(6(1-5/24))$, which proves this last inequality.
The possible unit entry gives $B R(s-1)>1$.
Indeed $\tau<53/30$, so $R(s-1)>R(23/30)=14/37$
and $(149/50)(14/37)>1$.

For two equal entries,
\[
 E_2(A,B)=\frac{4(2-s)(A(2-s)+Bs)}{(4-s)^2},\qquad
 \frac{d}{ds}E_2(A,B)=
 \frac{8\big((2s-4)A+(4-3s)B\big)}{(4-s)^3}<0
\]
by the bounds on $A,B$ and $s\ge5/3$.
At $s=\tau$ the tangent is exact. Direct substitution of the
two equal deficits in~\eqref{eq:cubic-criterion} gives
\[
 P(1+3T)-1-\frac V{4T}
       =-\frac{19s^2-38s+8}{2(4-s)^2}.
\]
This is zero at $\tau$, and Jensen's inequality is an equality,
so $E_2(A,B)=1$ there. Combining Steps 1 and 2 now gives
$P(A+BT)\ge1$. Strict decrease in $s$ of $\Phi_s(T)$ forces
strict positivity for $s<\tau$. Equality at $\tau$ requires
equal deficits and $T=T_*$ by strict convexity. The equal-list
formula $T=\tau/(2(1-\tau/k))$ then forces $k=2$.

\emph{Step 5. Attainment.}
For $0<s<\sigma$ take $k$ equal deficits $s/k$.
Then $P\to e^{-s/2}$ and $T,V\to s/2$, so the normalized
cubic tends to $h(s)-5/4<0$. Large finite lengths therefore
supply the negative sign. For $\tau<s<2$ the two equal deficits
give a negative sign by the preceding quadratic formula.
Every strict sign persists on extending a list to any longer
length by first padding with zeros and then moving a sufficiently
small amount from a positive deficit to the added coordinates.
The criterion is continuous in this procedure since $T>0$.
Whenever both strict signs are attainable, put them at a common
length and interpolate by a straight segment at fixed sum.
This gives a zero inside the open cube.
Theorem~\ref{th:cubic-threshold} supplies all the positive cases,
the endpoint $1/5$, the remaining signs for $2\le s<s_0$,
and strict negativity for $s\ge s_0$. This proves the table.
\end{proof}

\subsection{The sharp uniform threshold in all nonlinear degrees}

\begin{theorem}\label{th:sharp-all}
For arbitrary finite real lists in $(0,1)$ the least $S$ such that
$s\ge S$ forces $b_n<0$ for every $n\ge2$ is
\[
                         S=1+2\log3.
\]
In fact $s\ge 3.1971$ suffices for every $n\ge4$.
\end{theorem}

We give the analytic and finite parts separately. All numerical
bounds below apply for $3.197\le s\le5$, except that the finite
check starts at an endpoint just below $3.1971$.
The small gap between $3.1971$ and $1+2\log3$ isolates the cubic
obstruction. No assertion about the optimal separate threshold for
degrees at least four is needed.

\begin{lemma}\label{lem:sharp-tail}
If $3.197\le s\le5$, then $b_n<0$ for $n\ge37$.
\end{lemma}
\begin{proof}
\emph{Step 1. Uniform constants.}
Write $p_l=\sum_i\delta_i^l$, $T=h_1-s=\sum_i X_i$,
$X_i=\delta_i^2/(1-\delta_i)$ and $\tau=a_1 h_1$.
For $0\le z\le1$ the function
\[
 g(z)=\frac{e^{-z}-1+z}{z^2}
     =\int_0^1(1-v)e^{-zv}\,dv
\]
with its continuous value at zero is convex and decreasing. Its
tangent at one gives $g(z)\ge e^{-1}+0.103(1-z)$ since
$3/e-1>0.103$. Thus
\[
 \frac{e^{-s}}{a_1}=\prod_i(1+X_i g(\delta_i))\ge1+T/e,\qquad
 \tau\le s e^{-s},
\]
as $s>e$. By the gamma tangent in Lemma~\ref{lem:real-prod} and
$\ell/h_1\le\zeta(2)$, we have
\[
 \ell>5.2,\quad \ell D\le 1.65 s e^{-0.57s}<0.86,\quad
 \ell K<0.36,\qquad (s-1)\ell K<0.9.
\]
Indeed $\ell\ge s\zeta(2)$ and $\Gamma(s)>2.4$ follows by expanding
$\log\Gamma$ at 3 through the linear term, with $\psi(3)>0.92$
and $\psi'(x)=\sum_{j\ge0}(x+j)^{-2}>1/x$ on $[3,3.197]$.
For the last bound use $\Gamma(s-1)\ge1$.
Also $a_j\le e^{-sH_j}$ and $a_jh_j\le s D_j^{(2)}e^{-sH_j}$
by separating the first factor and using the increment bound
from Theorem~\ref{th:paired-signs}. Consequently
\[
 h\le G(1)<0.193,\quad \sum_{j\ge1}ja_j<0.09,\quad
 \sum_{j\ge1}j a_jh_j<0.347,\quad F_*<1.056.
\]
For clarity, summing the two majorants through 100 at $s=3.197$
gives upper bounds $0.05535,0.19192$ without $j$ and
$0.08864,0.34341$ with $j$. For the tails use
$e^{-0.57s}j^{-s}$ times $1$ or $5.28$, integrating from 100
with the respective weight. Exponentials here and below can be
bounded by the halving and Taylor rule of Theorem~\ref{th:paired-signs}.

\emph{Step 2. The whole circle and the remote lip.}
Let $Y=1.64$ and $0\le y\le Y$. In \eqref{eq:Vhi} the mean of
$v$ under the exponential tilt of parameter $z=tS_\alpha$ increases
in $z$ by the variance formula. At $z=3.28$ it is
$(1-e^{-z})^{-1}-1/z<0.75$. Thus $V'/V\ge-0.75$ on $[0,2Y]$.
For $P=B,H$ the logarithm of $P(y+v)/P(y-v)$ divided by $2v$
is at least
\[
       (s-1)/y-0.75-1/(\ell-2y)>0,\qquad 0<v<y .
\]
The minimum of the paired real part is therefore at angle $\pi$
as in Step 2 of Theorem~\ref{th:paired-signs}. The same proof,
using $\int H_-e^{-t}\,dt\le e^{-\ell-1}<0.00204$, gives
\[
 \Re F\ge1-e^y a_1>0.788,\qquad
 \Re U\ge-\frac{e^y(\tau+0.0042)}{1-e^y a_1}>-0.89.
\]
Indeed $a_1<0.041,\ \tau<0.131$ and
$0.00204(1+(1-e^{Y-5.2})^{-1})<0.0042$.
On the lip write $A(y)+iW(y)=y+U(e^y+i0)-h$ as before. We get
\[
 0<W(y)=\pi B(y)\frac{\ell-y-\Re U}{\Re F}
 \le 1.5\pi\ell K y^{s-1}\qquad(0<y\le Y).
\]
For $1.3\le y\le Y$, $y+\Re U-h\ge J$ at every angle, where
the table also records constants for later use.
\[
\begin{array}{c|ccccc}
 {[a,b]}&a_1\text{ bound}&\tau\text{ bound}&J&
 g_0\le\Gamma(s)&X\\ \hline
 {[3.197,3.5]}&0.041&0.131&0.52&2.4&11\\
 {[3.5,4]}&0.0302&0.106&0.64&3.3&14\\
 {[4,5]}&0.0184&0.0733&0.80&6&21
\end{array}
\]
In fact $y-0.193-e^y(\tau+0.0042)/(1-e^y a_1)$ is concave
by the geometric series, so substitution at both endpoints suffices.
On $1\le y\le1.3$ the logarithmic quotient bound above exceeds
$1/2$. Pairing on the lip now gives $\Re F\ge1$ and
$\Re G\ge-e^{1.3}0.00204/(1-e^{1.3-5.2})>-0.008$.
Hence $A(y)>0.79$ there.

\emph{Step 3. A comparison with the vertex.}
For $0<y\le1$ put $P=B$ or $P=(\ell-h-t)B(t)$. We claim
\[
 \frac{P(y+v)}{P(y-v)}
 \ge\frac{\sinh((y+v)/2)}{\sinh((y-v)/2)}\quad(0<v<y).
\]
Indeed $(\log\sinh(t/2))'\le1/t+t/12$ by comparing the
power series of $(1+z^2/3)\sinh z$ and $z\cosh z$ at $z=t/2$.
The logarithm of the left ratio minus that of the right ratio,
divided by $2v$, is at least
\[
 (s-2)/y-0.75-1/(5.2-0.193-2y)-y/12>0 .
\]
With $k(v)=(e^v-1)^{-1}$ the exact identity
\[
 \frac{1+k(v)+k(y-v)}{k(v)-k(y+v)}
 =\frac{\sinh((y+v)/2)}{\sinh((y-v)/2)}
\]
now shows that the paired integral over $[0,2y]$ at $y$ is at
least the integral over that same interval at zero. Outside it,
$k(t-y)-k(t)>0$. For the negative part of the second $P$,
supported beyond $c=\ell-h>5$, the loss is at most
\[
 \frac{(e-1)y}{(1-e^{-4})^2}
       \int_c^\infty (t-c)B(t)e^{-t}\,dt
 \le\frac{(e-1)y e^{-c-1}}{(1-e^{-4})^2}<0.006 y.
\]
It follows that $\Re F\ge F_*$ and
$\Re G-h\Re F\ge G(1)-hF_*-0.006y=-0.006y$.
Using $\Re F(\Re U-h)=\Re G-h\Re F+\pi B(y) W(y)$ gives
\[
          A(y)\ge0.994y,\qquad W(y)\le\pi\ell K y^{s-1}.
\]

For $y\le6/37$ we also need reverse estimates. On $0<t\le2y$
we have $H'(t)\le0.9 t^{1.197}\le0.73t$, and the same bound
divided by $\ell$ holds for $B'$. Thus the paired integral of
$H$ is at most
\[
 \int_0^y\frac{H(y+v)-H(y-v)}{v}\,dv
 \le1.46 y^2 <0.24 y.
\]
Here $H(y+v)\ge H(y-v)$ by the preceding comparison.
For $t\ge2y$ the kernel difference is at most
$2.18y e^{-t}/(1-e^{-t})^2$ since
$2(e^y-1)/y<2.18$. Its integral against $H_+$ is bounded
by $2.18y(0.347+0.00204/(1-e^{-5.2})^2)$, expanding the
kernel against $H$ first and adding the negative part back.
Consequently $\Re G-G(1)<1.01y$ and
$\Re F\le F_*+y(0.24/5.2+2.18\cdot0.09)<1.1$.
Also $\pi B W\le \pi^2(0.36)^2 y^{4.394}/5.2 <0.001 y$.
We conclude
\[
 A(y)\le2.1y,\qquad
 W(y)\ge0.68\pi\ell K y^{s-1},
\]
using $V(y)\ge e^{-y}$ and
$e^{-6/37}(1-(0.193+2.1\cdot6/37)/5.2)/1.1>0.68$.

\emph{Step 4. Comparison of integrals.}
Use \eqref{eq:hiintegral} with upper endpoint $Y$ and put
$M=n\pi\ell D/(2.1n)^s$. On $[0,6/n]$ we have
$nW\le n\pi(0.36)(6/n)^{2.197}<0.77$. Thus
$\sin(nW)\ge0.90 nW$. The integral here is at least
\[
 0.90(0.68)M\left(1-\frac{s}{12.6}\right)>0.36M
\]
by the first moment bound for the gamma tail. Up to $X/n$ the
sine remains nonnegative since $n(0.86/g_0)(X/n)^{a-1}<1$
at $n=37$ and this expression decreases.
For all $z\ge0$ we have $\sin z\ge-z/\pi$ by splitting at $\pi$.
The losses on $[X/n,1]$, $[1,1.3]$ and $[1.3,Y]$, divided by
$M$, are respectively at most
\begin{align*}
 &\frac{e(2.1)^b X^{b-1}e^{-0.994 X}}
 {\pi g_0(0.994-(b-1)/X)}<0.046,\\
 &\frac{0.30(1.5)e^Y 1.3^{b-1}(2.1n)^b e^{-0.79 n}}
 {\pi g_0}<0.001,\qquad
 \frac{0.34(1.5)e^Y Y^{b-1}(2.1n)^b e^{-Jn}}
 {\pi g_0}<0.023.
\end{align*}
For the first bound set $u=ny$ and use
$u^{s-1}\le X^{b-1}\exp((b-1)(u-X)/X)$ for $u\ge X$.
The last two bounds decrease with $n$ so only the three rows
at $n=37$ are required. This proves $I_n>0.29M$.

When $\ell D\ge0.07$ the circle error satisfies
$\pi |E_n|/M\le e^{Y-nJ}(2.1n)^b/(0.07n)<0.04$ by the same
endpoint test. Otherwise $\tau\le\ell D<0.07$ and
$a_1\le\tau/s<0.022$, giving $Y+\Re U-h>1$ on the circle.
There $|U|\le400\ell D$ follows by the subtraction in Step 3
of Theorem~\ref{th:paired-signs}. Explicitly, on $[0,2Y]$,
$t^{s-2}/\Gamma(s)\le6$ by using the three rows above
(with $2Y=3.28$). Hence $|H'|\le 24\ell D$ since the two
nonnegative terms after extracting $K t^{s-2}$ are bounded by
$4\ell$ and $2Y(1+\ell)\le4\ell$. Also $|H(Y)|\le7\ell D$.
The bound for $|G|/(\ell D)$ is therefore
$2Y(2.4)24+7(Y+\pi)+2e^Y/(1-e^{-Y})$, to be divided by $0.788$.
After subtracting the constant in the exponential on the circle,
$\pi|E_n|/M\le400 e^{Y-n}(2.1n)^5<0.001$.
In either case $I_n/\pi>|E_n|$ as required.
\end{proof}

\begin{lemma}\label{lem:sharp-finite}
If $3.1971\le s\le5$, then $b_n<0$ for $4\le n\le36$.
\end{lemma}
\begin{proof}
The verification uses four interval coordinates, independent of
the length of the list. We explain how an enclosure in those
coordinates yields a test for all lists in the box. It is important
to control cancellation in the change of variable before raising
a series to a large power.

\emph{Step 1. Feasible boxes.}
Retain $p_l,T,X_i,\tau$ from the preceding proof. Take as coordinates
$s,r=s/h_1,p=p_2,\tau$. Initially $0<r<1,\ 0<p\le5,\
0<\tau\le0.131$. Since $T=s(1-r)/r$, the following inequalities
involve only the four coordinates.
\[
 p\le s(1-r),\qquad p\ge T(1-\sqrt p),
\]
\[
 \max\{p(p/s)^{l-2},\,(\max(0,1-p/T))^l\}
 \le p_l\le p\min(1,\sqrt p)^{l-2}\quad (l\ge3).
\]
Indeed, under the probabilities $\delta_i/s$, Jensen's inequality
for $1/(1-z)$ gives $1/r\ge1/(1-p/s)$, and Jensen's inequality
for $z^{l-1}$ gives the first lower bound on $p_l$.
If $d_*=\max\delta_i$, then
$p=\sum_i X_i(1-\delta_i)\ge T(1-d_*)$ and $d_*\le\sqrt p$.
These prove the remaining bounds.

One further estimate shortens the subdivision. For
$0\le u\le\min((p-1)_+,T/2)$,
\[
 \sum_{i<j}X_iX_j\ge u(T-u).
\]
In fact, if $\max X_i=M\ge T/2$, the sum is at least
$M(T-M)$ and $T-M\ge p-1$ by omitting the largest summand.
Otherwise $\sum_i X_i^2\le T^2/2$ gives the result.
Keeping the pair terms in the product for $e^{-s}/a_1$ and
using the tangent to $g$ in the linear term gives
\[
 \tau\le\frac{s e^{-s}}{
 r+0.36787s(1-r)+0.103pr+
 0.1353u(s(1-r)-ur)} .
\]
The implementation takes $u$ to be the smaller of the two
lower endpoint bounds on $(p-1)_+$ and $T/2$. The first two
terms in the denominator together decrease in $r$ since
$0.36787s>1$. These tests also work on closed boxes meeting
$r=0,1$, using only the lower bound for $T$ and interpreting a
vacuous lower bound on $d_*$ as zero.

\emph{Step 2. Coefficients before and after substitution.}
All series can be truncated after degree 35. Put
\[
 d_{lj}=\sum_{k=2}^j k^{-l},\quad
 A_j^0=\frac{a_j}{a_1}
 =\exp\left(-\sum_{l\ge1}p_l d_{lj}/l\right),\quad
 B_j^0=\frac{a_jh_j}{\tau}
 =A_j^0\left(1+\frac r s\sum_{l\ge1}p_l d_{l+1,j}\right).
\]
The first equality with an exponential follows by expanding
$\log(1-\delta_i/k)$ for $k\ge2$. The last formula expands
$\delta_i/(k(k-\delta_i))$ for those same levels, leaving
$h_1=s/r$ separate. Superscript zero denotes the original variable.
Take $c$ equal to the midpoint of the interval for $\tau$,
replacing it by zero if its lower endpoint is less than half
that midpoint. Substitute $x=X(y)=y(1-cy)$ and let $A,B$
be the coefficient vectors of the substituted series with
original vectors $A^0,B^0$, indexed from 1. The substitution
matrix is $S(c)_{ji}=c^{j-i}S_{ji}$ with
\[
 S_{ji}=(-1)^{j-i}\binom i{j-i},\qquad
 (S^{-1})_{ji}=\frac ij\binom{2j-i-1}{j-i}\quad(1\le i\le j).
\]
The inverse formula follows by Lagrange inversion applied to the
$i$th power of the inverse of $y(1-y)$.
Define
\[
 Z_l=S\,\operatorname{diag}(d_{lj})\,S^{-1},\qquad
 Z_l(c)_{ji}=c^{j-i}(Z_l)_{ji}.
\]
The common factor $c^{j-i}$ comes from
$c^{j-k}c^{k-i}$ in the product, and the formula extends to $c=0$.
Conjugating the two coefficient formulas gives
\[
 \partial_{p_l}A=-Z_l(c)A/l,\qquad
 B=A+(r/s)\sum_{l\ge1}p_l Z_{l+1}(c) A.
\]
The advantage is that $Z_l$ can be formed once, before introducing
the parameter intervals.

\emph{Step 3. A componentwise enclosure.}
Let $L=32$ and take $\widehat p_l$ to be the midpoint for
$l\le L$, zero otherwise. First evaluate $\widehat A=S(c)
\widehat A^0$ with these point parameters. Put
$W_{ji}=\sum_k|S_{jk}|(S^{-1})_{ki}$. For $l>L$,
$d_{lj}\le 2^{-l}(1+2/(l-1))$ by integration and $p_l\le5$.
Thus absolute bounds for the omitted sums in the derivative along
the segment and in $B$ are obtained respectively with
$6W_{ji}2^{-L}/L$ and $6W_{ji}2^{-L}$ before multiplication by
$c^{j-i}$. In particular define
\[
 E_{ji}=c^{j-i}\left(
 \sum_{l=1}^L\frac{\operatorname{rad}(p_l)}{l}
                      |(Z_l)_{ji}|+\frac{6W_{ji}}{L2^L}\right).
\]
Here the radius measures the maximum distance from the chosen
midpoint. On the straight segment from $\widehat p$ to the actual
moment vector, differentiate $A$ in the segment parameter.
The resulting derivative in component $j$ is bounded by
$\sum_{i\le j}E_{ji}|A_i|$. The absolutely convergent majorant
above justifies the infinite sum even if the center is not a
moment vector. Integrating from zero to any point on the segment
and bringing the diagonal error to the left gives the recursive
enclosure
\[
 |A_j-\widehat A_j|\le R_j,\qquad
 R_j=\frac{E_{jj}|\widehat A_j|+
       \sum_{i<j}E_{ji}(|\widehat A_i|+R_i)}
      {1-E_{jj}} .
\]
Indeed one can take the supremum of the error along the segment
before solving this scalar inequality. Subdivide if $E_{jj}>0.85$.
The second formula of Step 2 now encloses $B$, including its tail.

\emph{Step 4. A strict sign test for each box.}
Write $U(X(y))=\tau\sum_{j\ge1}V_j y^j$. Since
$F(X)=1+\tau(r/s)A$ and $G(X)=\tau B$,
\[
 V_j=B_j-\tau(r/s)\sum_{i=1}^{j-1} A_i V_{j-i},\qquad
 K_j=jV_j-c^j/\tau .
\]
Use zero for the last term when $c=0$. Put
$R(y)=U(X(y))+\log(1-cy)$ so $yR'(y)=\tau\sum K_j y^j$.
For each $n$ define
$e^{-nR(y)}=1-n\tau\sum_{j\ge1}P_j y^j$.
Differentiating, multiplying by $y$ and equating coefficients gives
\[
 P_j=\frac{K_j-n\tau\sum_{i=1}^{j-1}K_iP_{j-i}}{j}.
\]
The substitution in the Lagrange residue includes the Jacobian:
\begin{align*}
 C^{1-n}b_n
 &=\frac1n\operatorname*{Res}_{y=0}
       y^{-n}e^{-nR(y)}(1-2cy)\,dy\\
 &=-\tau(P_{n-1}-2cP_{n-2})\qquad(n\ge4).
\end{align*}
Thus an interval lower endpoint strictly above zero for the
parenthesis proves the desired sign. The choice of $c$ keeps
the linear coefficient $\tau-c$ of $R$ small.

\emph{Step 5. Reproduction.}
The standalone file \texttt{sharp\_signs.cpp} implements these
operations. Split the coordinate of largest weighted radius,
using weights $(1,0.37,0.24,6)$ in the displayed order.
Try the sign test when that maximum is below $0.11$, and continue
bisecting failed boxes. The independent runs, with argument
$0,\ldots,7$ in order, returned the following counts of terminal
boxes passing the test or the higher moment feasibility check:
\[
\begin{array}{c|r@{\qquad}c|r}
s\text{ interval}&\text{count}&s\text{ interval}&\text{count}\\\hline
{[3.197,3.21]}&84726 &[3.30,3.40]&71544\\
{[3.21,3.23]}&90733 &[3.40,3.60]&40762\\
{[3.23,3.26]}&86332 &[3.60,4]&13535\\
{[3.26,3.30]}&63247 &[4,5]&4950
\end{array}
\]
Adjacent endpoints are identical binary64 values. The first is
strictly below $3.1971$. Initial feasibility discards precede these
counts. No unresolved box reached the depth limit.

For precision, use IEEE binary64 round-to-nearest with contraction
disabled and without reassociation. Each interval addition and
multiplication is padded by $10^{-14}$ times the sum or product of
the operand magnitudes, respectively. These exceed the rounding
errors, since the unit roundoff is $2^{-53}$ and each endpoint
uses fewer than ten elementary operations including padding.
Reciprocals of positive endpoints are similarly enlarged before
multiplication. The point exponential uses the degree 20 Taylor
polynomial at the argument divided by 32, with absolute remainder
at most $e/21!<10^{-18}$, then five interval squarings.
The auxiliary nonnegative sums for $E$ and $R$ are enlarged by
a relative $10^{-11}$, covering fewer than 1000 elementary operations
on any one summation path within each component with relative loss at most
$(1-2^{-53})^{-1000}-1<2\cdot10^{-13}$ before the diagonal division.
In that division the denominator is at least $0.15$, and the
coefficient $E_{jj}$ has already been rounded upwards.
The preliminary feasibility tests use separate margins.
For $p\le s(1-r)$ and the lower bound on $d_*$ the error
margin is $10^{-14}$. In the latter test a positive bound is
used only when the quotient is at most one. In the test
$p\ge T(1-\sqrt p)$ the lower estimate of $1-\sqrt p$ is
decreased by $10^{-14}$, absorbing the relative error in $T$
when the bound is positive. The test also allows an absolute
margin $10^{-10}$. For the upper bound on $\tau$ the denominator
is at least one in exact arithmetic. The argument $u$ is at most
four and $u r\le s(1-r)/2$ at the chosen endpoints. Thus all
terms in that denominator have absolute value below ten, with
no cancellation of more than a factor two in its last
parenthesis. A relative error of at most $100\cdot2^{-53}$
in each nonzero term suffices to cover the arithmetic, including
the choice of the smaller lower bound for $u$. The extra
$10^{-10}$ in the resulting upper bound more than covers this
error. The reciprocal powers in the harmonic sums use rounded
$1/i$ as an initial factor. At each multiplication the extra
relative factor error of at most $2^{-53}$ is also covered by
the $10^{-14}$ padding.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sharp-all}]
For $s\ge5$ use Theorem~\ref{th:paired-signs}. Below five,
Lemmas~\ref{lem:sharp-tail} and~\ref{lem:sharp-finite} cover every
$n\ge4$ when $s\ge3.1971$. We have $b_2=-C\tau<0$ and
$1+2\log3>3.1971$. Theorem~\ref{th:cubic-threshold} proves the
remaining sign at and above this endpoint, and supplies a finite
counterexample for any proposed smaller uniform threshold by
choosing $s$ strictly between $\max(1,S)$ and $1+2\log3$.
\end{proof}

\subsection{Removing the cubic term lowers the sufficient excess}
\label{sec:lowerthree}

The previous proof leaves room for a further reduction.
We give the details because estimates at the outer circle lose
precision near excess three.

\begin{lemma}\label{lem:tailthree}
If $3\le s\le3.2$ and $n\ge33$, then $b_n<0$.
\end{lemma}
\begin{proof}
Retain the notation of Lemma~\ref{lem:sharp-tail}. Take
$Y=1.5$, $u=e^Y$, and $x=4/33$. The estimates in its first step
with lower endpoint $3$ give
\begin{align*}
 &\ell>4.93,\quad\ell D<0.90,\quad \ell K<0.45,\quad
       (s-1)\ell K<0.90,\quad a_1<0.05,\quad\tau<0.15,\\
 &F_*<1.071,\qquad h\le G(1)<0.233,\qquad
 \sum_{j\ge1}ja_j<0.126,\qquad
 \sum_{j\ge1}ja_jh_j<0.472 .
\end{align*}
Indeed $\ell D\le1.65s e^{-0.57s}$, $\Gamma(s)\ge2$,
$\Gamma(s-1)\ge1$, and $\tau\le se^{-s}$.
Sum $e^{-3H_j}$ and $3D_j^{(2)}e^{-3H_j}$ through $10^3$,
with and without weight $j$. For the tails integrate
$e^{-1.71}t^{-3}$ and $4.95e^{-1.71}t^{-3}$, inserting the
same weight.

\emph{Step 1. A second moment on the circle.}
As $2/Y-0.75-1/(4.93-2Y)>0$, the paired minima are again
at angle $\pi$ for the nonnegative parts. We have
$\int H_- e^{-t}\,dt<0.0027$ and
$0.0027(1+(1-e^{Y-4.93})^{-1})<0.0056$.
Thus on $0\le y\le Y$,
\[
      \Re F\ge1-u a_1>0.775,\qquad
      \Re G\ge -u(\tau+0.0056),\qquad \Re U>-0.91.
\]
In particular $W(y)\le1.6\pi\ell K y^{s-1}$ on the lip.
For $\tau<0.118$ the circle exponent
$Y+\Re U-h$ already exceeds $0.54$, and for $\tau<0.07$
it exceeds $0.88$, using $a_1\le\tau/3$.

Suppose henceforth that $\tau\ge0.118$. With $q=e^{-t}$, take
$P=B$ or $H_+$ and write $m_j=\int P(t)q^j\,dt$ locally.
By concavity of $\log(1-z/2)$ on $[0,1]$,
\[
 a_2/a_1=\prod_i(1-\delta_i/2)\ge 2^{-s}>0.108,
 \qquad a_3/a_2\le e^{-s/3}.
\]
Consequently $m_2\ge0.108 a_1$ for $B$ and
$m_2\ge0.108\tau$ for $H_+$. For both choices $m_3/m_2<0.415$.
Indeed $h_3/h_2\le1+1/9$, since the increment at level three
is at most $h_1/9$. The extra term from the negative part is
at most $e^{-3\ell}/(3e)$ in the third moment, so
\[
 \frac{m_3}{m_2}
 \le \frac{10}{9e}
       +\frac{e^{-3(4.93)}}{3e(0.108)(0.118)}<0.415
\]
for $H_+$, and the bound for $B$ is immediate.
By Jensen's inequality with probability measure $Pq^2\,dt/m_2$,
\[
 \int\frac{u q}{1+u q}P(t)\,dt
 =u m_1-u^2\int\frac{P(t)q^2}{1+u q}\,dt
 \le u m_1-\frac{u^2m_2}{1+0.415u}.
\]
Writing $v=u-0.108u^2/(1+0.415u)$, the improved bounds at
$y=Y$ are $\Re F\ge1-va_1$ and $\Re G\ge-v\tau-0.0056u$.
Hence
\[
      Y+\Re U-h\ge Y-0.233-
          \frac{0.15v+0.0056u}{1-0.05v}>0.54 .
\]

\emph{Step 2. The lip.}
For $0<y\le0.8$ the comparison with the vertex applies since
\[
 \frac1{0.8}-0.75-\frac1{4.93-0.233-1.6}-\frac{0.8}{12}>0 .
\]
The loss from $t>\ell-h$ is less than $0.01y$ by the same
kernel estimate with $\ell-h>4.69$. Thus $A(y)\ge0.99y$
and $W(y)\le\pi\ell K y^{s-1}$ there.
For $0.8\le y\le1$ the paired logarithmic quotient exceeds
$1/2$ and gives $\Re F\ge1$, $\Re G\ge-0.013$.
For $1\le y\le1.5$ the paired term is bounded below by
$-H(y-v)$ since $H(y+v)\ge H(y-v)$. Its integral is at least
$-0.45(1.5)^{0.2}y^3/3$ by integrating the power bound up to
$y$. The negative tail costs less than $0.013$. It follows that
\[
 A(y)\ge y-0.233-
          \frac{0.45(1.5)^{0.2}y^3/3+0.013}{0.775}>0.53
\]
by concavity and both endpoint tests. Thus $A>0.53$ throughout
$[0.8,Y]$.

For $0<y\le x$, $H'(t)\le0.90t$ for $0<t\le2y$, and
$B'(t)\le0.90t/\ell$. The argument of Step 3 of
Lemma~\ref{lem:sharp-tail} gives a local contribution at most
$1.8y^2$ for $H$. Using $2(e^x-1)/x<2.13$ for the rest gives
\begin{align*}
 (\Re G-G(1))/y&\le1.8x+
      2.13\left(0.472+\frac{0.0027}{(1-e^{-4.93})^2}\right)<1.24,\\
 \Re F&\le1.071+x(1.8x/4.93+2.13(0.126))<1.11 .
\end{align*}
Also $\pi B W/y\le\pi^2(0.45)^2 x^3/4.93<0.001$.
Consequently $A(y)\le2.30y$ and
$W(y)\ge0.70\pi\ell K y^{s-1}$, since
$e^{-x}(1-(0.233+2.30x)/4.93)/1.11>0.70$.

\emph{Step 3. The sign of the integral.}
Use $M=n\pi\ell D/(2.30n)^s$. Up to $4/n$ we have
$nW\le\pi(0.45)16/n<0.69$ and hence $\sin(nW)\ge0.91nW$.
The positive contribution divided by $M$ is at least
\[
       0.91(0.70)(1-3.2/9.2)>0.41
\]
by the first moment bound. Up to $X/n$ with $X=8.55$ the
sine is nonnegative because $0.45X^2/33<1$. Using again
$\sin z\ge-z/\pi$, the losses on $[X/n,0.8]$ and $[0.8,Y]$
in units of $M$ are at most
\[
 \frac{e^{0.8}(2.30)^{3.2}X^{2.2}e^{-0.99X}}
 {2\pi(0.99-2.2/X)}<0.17,\qquad
 \frac{0.7(1.6)u Y^{2.2}(2.30n)^{3.2}e^{-0.53n}}{2\pi}
 <0.053 .
\]
Here the first expression integrates the exponential majorant
after $v=ny$ exactly as in Lemma~\ref{lem:sharp-tail}.
When $\ell D\ge0.07$, the circle contributes at most
\[
     \pi |E_n|/M\le
      e^{Y-0.54n}(2.30n)^{3.2}/(0.07n)<0.04 .
\]
Otherwise $\tau\le\ell D<0.07$. As in the preceding circle
estimate, $t^{s-2}/\Gamma(s)\le 3^{1.2}/2<2$ up to $2Y$,
so $|H'|\le 8\ell D$ there and $|H(Y)|\le 2\ell D$.
Subtracting $H(Y)$ bounds $|U|/(\ell D)$ by
\[
  \frac{2Y(2.4)8+2(Y+\pi)+2e^Y/(1-e^{-Y})}{0.775}<400.
\]
After subtracting the constant exponential on the circle we
obtain
\[
 \pi|E_n|/M\le400e^{Y-0.88n}(2.30n)^{3.2}<0.001.
\]
All estimates involving $n$ decrease for $n\ge33$. Therefore
$I_n/\pi>|E_n|$. The file \texttt{tail\_three.py} verifies
the numerical inequalities by interval arithmetic.
\end{proof}

\begin{theorem}\label{th:three}
For every finite list in $(0,1)$ of total excess $s\ge3$,
one has $b_n<0$ for all $n\ge4$. Consequently, in this range
$b_3<0$ is necessary and sufficient for strict negativity of
all nonlinear coefficients.
\end{theorem}
\begin{proof}
It remains to cover $3\le s\le3.1971$. By
Lemma~\ref{lem:tailthree} we need only $4\le n\le32$.
Use the proof of Lemma~\ref{lem:sharp-finite} through degree
$31$, with the initial interval $[0,0.15]$ for $\tau$.
There is a useful extra constraint. Since
$T\ge d_*^2/(1-d_*)$, the positive root of
$z^2+Tz-T=0$ gives
\[
 d_*\le \frac{2}{1+\sqrt{1+4/T}}
       =\frac{2}{1+\sqrt{1+4r/(s(1-r))}} .
\]
Take the minimum of this bound, $1$ and $\sqrt p$ in the upper
estimate for $p_l$ of that lemma, where $p$ is the second
power sum. The new expression increases with $s$ and decreases
with $r$. Evaluate it with the upper endpoint of $s$ and the
lower endpoint of $r$. If that endpoint is zero, use one.
The additional absolute margin $10^{-12}$ covers the error
in the evaluation. Indeed all terms are nonnegative, $1-r$
is an exact subtraction when $r\ge1/2$ by Sterbenz's lemma,
and for $r<1/2$ the difference is bounded below by $1/2$.
The positive operations and square root propagate a relative
error less than $30\cdot2^{-53}$ in an expression at most one.
The denominator estimate for $\tau$ is unchanged as
$0.36787s>1$. With the other conventions of the earlier test
and a depth limit of $41$, \texttt{lower.cpp} gives
\[
\begin{array}{c|r@{\qquad}c|r}
 s\text{ interval}&\text{count}&s\text{ interval}&\text{count}\\\hline
 {[3,3.02]}&303315 &[3.08,3.10]&79638\\
 {[3.02,3.04]}&212591 &[3.10,3.13]&84328\\
 {[3.04,3.06]}&159765 &[3.13,3.16]&57287\\
 {[3.06,3.08]}&115296 &[3.16,3.20]&47589
\end{array}
\]
As before, shared endpoints are the same machine numbers. The
first endpoint is exact and the last exceeds $3.1971$.
These $1\,059\,809$ terminal boxes, including exclusions by
the higher moments, leave no unresolved sign. Finally
$b_2=-C\tau<0$, proving the equivalence.
\end{proof}

\begin{proposition}\label{prop:earlythree}
For $s\ge5/2$ one has $b_n<0$ for $4\le n\le8$.
\end{proposition}
\begin{proof}
Only $5/2\le s\le3$ remains. Use the preceding finite proof
through degree seven. For the initial $\tau$ interval observe
that $(s+T)e^{-s}/(1+T/e)$ is bounded by
$\max(s,e)e^{-s}$, by multiplying by $1+T/e$.
Thus $\tau\le e^{-1.5}<0.224$ throughout this range.
In the denominator of the refined estimate replace the sum
$r+0.36787s(1-r)$ by $\min(1,0.36787s)$, a lower bound
valid on either side of $s=1/0.36787$. The denominator stays
above $0.91$, so the absolute rounding margin $10^{-10}$ still
suffices. With these changes the eight calls of
\texttt{early\_degrees.cpp} give the following terminal counts:
\[
\begin{array}{c|r@{\qquad}c|r}
 s\text{ interval}&\text{count}&s\text{ interval}&\text{count}\\\hline
 {[2.50,2.55]}&36270 &[2.70,2.75]&5038\\
 {[2.55,2.60]}&15354 &[2.75,2.80]&3688\\
 {[2.60,2.65]}&9751 &[2.80,2.90]&5102\\
 {[2.65,2.70]}&6825 &[2.90,3]&3244
\end{array}
\]
The outer endpoints are exact. Every required inequality passed.
\end{proof}

\begin{proposition}[A fifth-degree obstruction]\label{prop:fifth}
Let $w_*$ be the unique root in $(0,1)$ of
\[
 P(w)=125w^{23}-150w^{17}+15w^{11}+40w^9-6
\]
and put $s_5=1-12\log w_*$. Then
$2.43857<s_5<2.43858$. For every $1<s<s_5$ some finite list
of that excess has $b_5>0$.
\end{proposition}
\begin{proof}
Put $a=s-1$. Take one deficit $1-\epsilon$ and $r$ other
deficits each $(a+\epsilon)/r$. Fix $r>a+1$ and let
$\epsilon\downarrow0$. For fixed $j\ge1$, the factor from the
first deficit in $a_j$ is
$\epsilon\prod_{k=2}^j(1-(1-\epsilon)/k)\sim\epsilon/j$,
while its contribution to $h_j$ is $1/\epsilon+O(1)$.
Thus $a_j\to0$ and
\[
 \lim_{r\to\infty}\lim_{\epsilon\downarrow0}a_j h_j
   =\frac1j\lim_{r\to\infty}\prod_{k=1}^j
                  \left(1-\frac{a}{rk}\right)^r
   = e^{-aH_j}/j=:u_j .
\]
Since the denominator series tends coefficientwise to one,
these are also the limiting coefficients of $U=G/F$.
Lagrange inversion gives
\begin{align*}
 \lim_{r\to\infty}\lim_{\epsilon\downarrow0} C^{-4}b_5
   &=\tfrac15[x^4]\exp\left(-5\sum_{j=1}^4u_jx^j\right)\\
   &=-u_4+5u_1u_3+\tfrac52 u_2^2
       -\tfrac{25}2u_1^2u_2+\tfrac{125}{24}u_1^4\\
   &=\frac{e^{-25a/12}}{24}P(e^{-a/12}).
\end{align*}
In the last line use $12H_j=12,18,22,25$, respectively.

To verify uniqueness, $P'(w)=5w^8R(w^2)$ with
$R(z)=575z^7-510z^4+33z+72$. On $[0,2/3]$ substitute
$z=2t/(3(1+t))$, and on $[2/3,1]$ substitute
$z=(2/3+t)/(1+t)$. In each case the coefficients of
$3^7(1+t)^7R(z)$ in ascending order are positive. This can
be checked by adding the coefficients of
\[
 575(A+Bt)^7-510(A+Bt)^4(3+3t)^3
 +33(A+Bt)(3+3t)^6+72(3+3t)^7
\]
for $(A,B)=(0,2),(2,3)$ separately. Thus $P$ increases from
$-6$ to $24$. The bounds on $s_5$ follow by substituting
$w=\exp(-(s-1)/12)$ at the two stated endpoints, for instance
by the alternating Taylor bounds of degrees $15,16$.
For $s<s_5$ in the stipulated range the limit is positive.
Choose $r$ sufficiently large, then $\epsilon>0$ sufficiently
small. This preserves the strict sign for an admissible finite
list because $C>0$.
\end{proof}

\subsection{The exact obstruction through degree fourteen and an improved uniform threshold}

The fifth coefficient requires a strict inequality up to a boundary
at which the limiting coefficient vanishes. We first resolve this
issue. Then we treat the unrestricted degree using a second moment
that depends on the deficits.

\begin{lemma}\label{lem:corner-five}
Suppose $s_5\le s\le 5/2$. Write $d=\max_i\delta_i$, remove
one occurrence of $d$ and denote the remaining deficits by $y_i$.
If $1-d\le 1/50$ and $\sum_i y_i^2\le 1/50$, then $b_5<0$.
\end{lemma}
\begin{proof}
Set $\epsilon=1-d$, $S=s-d$, $P=\sum_i y_i^2$ and give $y_i$
probability $y_i^2/P$ under a measure $\mu$. Here $P>0$ since
$s>1$. For $1\le k\le4$ define
\[
 g_k=\int\sum_{l\ge0}\frac{y^l}{(l+2)k^{l+2}}\,d\mu,\qquad
 f_k=\int\sum_{l\ge0}\frac{y^l}{k^{l+3}}\,d\mu.
\]
Expanding each logarithm and geometric series gives
\begin{align*}
 -\sum_i\log(1-y_i/k)
 &=S/k+\sum_{l\ge0}\frac{\sum_i y_i^{l+2}}{(l+2)k^{l+2}}
   = S/k+Pg_k,\\
 \sum_i\frac{y_i}{k(k-y_i)}
 &=S/k^2+\sum_{l\ge0}\frac{\sum_i y_i^{l+2}}{k^{l+3}}
   =S/k^2+Pf_k.
\end{align*}
Separate the exceptional factor at $k=1$ before division. Define
\begin{align*}
 C_j&=\exp\left(-\sum_{k=1}^j(S/k+Pg_k)\right)
                 \prod_{k=2}^j(1-d/k),\\
 L_j&=\sum_{k=1}^j(S/k^2+Pf_k)
                    +\sum_{k=2}^j d/(k(k-d)),\\
 a_j&=\epsilon C_j,\qquad a_jh_j=C_j(d+\epsilon L_j),\\
 U_j&=C_j(d+\epsilon L_j)-\sum_{i=1}^{j-1}U_i\epsilon C_{j-i}.
\end{align*}
The recursion is coefficient division in $FU=G$. By the expansion
in Proposition~\ref{prop:fifth} we must prove positivity of
\[
 R=-C^{-4}b_5
 =U_4-5U_1U_3-\tfrac52 U_2^2+\tfrac{25}2 U_1^2U_2
                                    -\tfrac{125}{24}U_1^4.
\]
Keep $s,\mu$ fixed and let $\epsilon,P$ vary independently in
these formulas. The extension to both axes is regular. Intermediate
values need not be attained by lists.

Here are the derivative tests, with their full interval prescription.
Let $m=\int y\,d\mu$, $b=m/k$, $\eta=0.142$ and
$T_b=b(\eta/k)/(1-\eta/k)$. As $y\le\sqrt{0.02}<\eta$,
$\int y^l\,d\mu\le m\eta^{l-1}$ for $l\ge2$. Hence
\[
 g_k\in k^{-2}\bigl(\tfrac12+b/3+[0,T_b]/4\bigr),\qquad
 f_k\in k^{-3}\bigl(1+b+[0,T_b]\bigr).
\]
In particular the remainders enclose all higher moments simultaneously.
In \texttt{corner.cpp} every expression carries its value and its
derivative, using $(AB)'=A'B+AB'$, $(A/B)'=(A'-(A/B)B')/B$
and $(\exp A)'=A'\exp A$. In the first test take
$(\epsilon',P')=(1,0)$ and in the second take $(0,1)$.
The intervals for $s,\epsilon$ are $[2.43857,2.5]$ and
$[0,0.020001]$ in both tests.
\[
\begin{array}{c|c|c|r}
\text{test}&P&m&\text{positive terminal boxes}\\\hline
 R_\epsilon>0&0&0&1\,172\\
 R_P>0 &[0,0.020001]&[0,0.142]&2\,184\,736
\end{array}
\]
At $P=0$ the first derivative is independent of $\mu$.
Starting from each row, accept a strictly positive lower endpoint,
otherwise bisect the largest weighted radius in $(s,\epsilon,P,m)$
with weights $(1,2,1,1/4)$, taking the first in a tie. No branch
requires depth above 34. The arithmetic and exponential enclosure
are those of Lemma~\ref{lem:sharp-finite}. All rounded outer
endpoints have slack. Indeed $\sqrt{0.02}<0.1415$, and the polynomial
of Proposition~\ref{prop:fifth} at $w=\exp(-1.438571/12)$ is
greater than $7\cdot10^{-6}$ by the same Taylor bounds. Hence
$s_5>2.438571$.

At the origin $C_j=e^{-(s-1)H_j}/j$ and $U_j=C_j$.
Proposition~\ref{prop:fifth} gives $R(0,0)\ge0$ throughout
$s\ge s_5$. The fundamental theorem of calculus now yields
\[
 R(\epsilon,P)-R(0,0)
  =\int_0^\epsilon R_\epsilon(v,0)\,dv+
    \int_0^P R_P(\epsilon,v)\,dv>0 ,
\]
since every admissible finite list has $\epsilon>0$. This proves
strictness even at $s=s_5$.
\end{proof}

\begin{lemma}\label{lem:tail28}
If $14/5\le s\le3$, then $b_n<0$ for every $n\ge25$.
\end{lemma}
\begin{proof}
We use the contour and notation of Lemmas~\ref{lem:sharp-tail}
and~\ref{lem:tailthree}. Put $Y=1.5$, $u=e^Y$ and denote upper
or lower constants by $L=0.547$, $h_0=0.283$ and $\ell_0=4.60$.

\emph{Step 1. Input bounds.}
The same tangent and harmonic estimates give
\begin{align*}
 &\ell>\ell_0,\qquad \ell K<L,\qquad K<0.119,\qquad
         a_1<0.061,\qquad \tau<0.171,\\
 &F_*<1.091,\qquad h\le G(1)<h_0,\qquad
 \sum_{j\ge1}ja_j<0.186,\qquad \sum_{j\ge1}ja_jh_j<0.675.
\end{align*}
Indeed $\ell\ge s\zeta(2)$,
$\ell K\le\zeta(2)s e^{-0.577s}/\Gamma(s)$ and $\tau\le se^{-s}$.
The gamma function increases here by log-convexity and
$\psi(2)>0$. For clarity, $k-\delta_i\ge k(1-\delta_i)$
gives $h_j\le h_1\sum_{k=1}^j k^{-2}$. As
$a_j/a_1\le e^{-s(H_j-1)}$, this gives
$a_jh_j\le s e^{-sH_j}\sum_{k=1}^j k^{-2}$.
For the four series use $s_0=2.8$ in the majorants
of Lemma~\ref{lem:sharp-tail}. Sum through $1000$ and add
\[
 e^{-0.577s_0}\frac{1000^{1+j-s_0}}{s_0-1-j}
\]
for weight of degree $j=0,1$, multiplied by $s_0\zeta(2)$ for
the two series containing $h_k$.

For $0<v<y\le Y$ and $P=B,H$ the logarithm of
$P(y+v)/P(y-v)$ divided by $2v$ is at least
\[
 \beta(y)=1.8/y-0.75-\frac{1}{2y}
                      \log\frac{\ell_0}{\ell_0-2y}>0 .
\]
Indeed the loss from the linear factor of $H$ is
$\operatorname{arctanh}(v/(\ell-y))/v$, increasing in $v$
by its series. Its bound at $v=y$ increases with $y$, and
$\beta(Y)>0$. Thus the paired minima for $B,H_+$ are at angle
$\pi$. Since $\int H_- e^{-t}\,dt\le e^{-\ell-1}<0.0037$,
the negative-part cost in the circle bound is less than
$0.0037u(1+(1-e^{Y-\ell_0})^{-1})<0.0076u$. We obtain
\[
 \Re F>0.726,\qquad \Re G\ge-u(\tau+0.0076),\qquad
 \Re U>-1.11,\qquad 0<W(y)\le1.72\pi\ell K y^{s-1}.
\]
The bound for $W$ applies on $0<y\le Y$. Here and below we use
$\Re U=(\Re G+\Im F\Im U)/\Re F$ with $\Im F\Im U\ge0$
by \eqref{eq:mid-stieltjes} and the beta integral.

\emph{Step 2. The outer circle.}
Let $J=Y+\Re U-h$ at the point under consideration. If
$\tau<0.07$, use $a_1\le\tau/2.8$ to deduce
\[
 J\ge Y-h_0-\frac{u(\tau+0.0076)}{1-u\tau/2.8}>0.82,
\]
and the same expression exceeds $1.08$ if $\tau<0.02$.

Otherwise use $p=\sum_i\delta_i^2$, $r=s/h_1$ and
$\rho_0=\exp(-s/2-0.194p)$. Expanding the logarithm gives
\[
 -\log(1-z/2)\le z/2+(\log 2-1/2)z^2
                  \le z/2+0.194z^2\qquad(0\le z\le1).
\]
Hence $a_2/a_1\ge\rho_0$ and $h_2/h_1\ge1+r/4$ because
$h_2-h_1\ge s/4$. In the notation of Lemma~\ref{lem:tailthree},
$m_2\ge a_1\rho_0$ for $B$ and $m_2\ge\tau\rho_0(1+r/4)$ for
$H_+$. Also $m_3/m_2<0.394$ for $B$ and $<0.44$ for
$H_+$, using $a_2/a_1\ge 2^{-s}\ge1/8$ in the error term
\[
 \frac{10}{9}e^{-2.8/3}+\frac{8e^{-3\ell_0-1}}{3(0.07)}<0.44 .
\]
Jensen's inequality in the form used there gives
\[
 v_F=u-\frac{\rho_0 u^2}{1+0.394u},\qquad
 v_G=u-\frac{\rho_0(1+r/4)u^2}{1+0.44u},\qquad
 J\ge Y-h_0-\frac{\tau v_G+0.0076u}{1-v_F\tau r/s}.
\]
We claim $J>0.63$. For $e=(p-1)_+/2$ we have $e\le T/2$
and $s(1-r)-er\ge p/2$. The pair estimate of
Lemma~\ref{lem:sharp-finite} thus gives $\tau\le se^{-s}/D_0$
where
\[
 D_0=r+0.36787s(1-r)+0.103pr+0.1353p(p-1)_+/4 .
\]
On setting $c=Y-h_0-0.63$, it suffices after multiplication to
check
\[
 se^{-s}\left(v_G+c\,v_F r/s\right)<(c-0.0076u)D_0 .
\]
Both sides are affine in $r$, so test only $r=0,1$. On rectangles
of side $0.01$ in $[2.8,3]\times[0,3]$ for $(s,p)$, take
$\rho_0$ at the upper corner and $se^{-s}$, $1/s$ and $D_0$
at the lower corner. All $12000$ strict comparisons pass.

Normalize the integral in \eqref{eq:hiintegral} by
$M=\pi\ell K/n^{s-1}$. We have $\ell D\ge\tau$ since
$\Gamma(2-\delta_i)\le1$, and $\Gamma(s)\le2$. Thus the
circle costs in units of $M$ satisfy
\[
 \frac{\pi|E_n|}{M}\le
 \begin{cases}
  2n^2 e^{Y-0.63n}/0.07,&\ell D\ge0.07,\\
  2n^2 e^{Y-0.82n}/0.02,&0.02\le\ell D<0.07,\\
  800n^3e^{Y-1.08n},&\ell D<0.02 .
 \end{cases}
\]
For the last row use the constant subtraction of
Lemma~\ref{lem:tailthree}. Indeed $t^{s-2}/\Gamma(s)<1.8$
for $0<t\le3$, so differentiating $H=(\ell-t)Kt^{s-1}V$
gives $|H'|\le1.8(3/4.6+2+0.75\cdot3)\ell D<9\ell D$.
Also $|H(Y)|\le2\ell D$. The bound for $|U|/(\ell D)$ is
therefore
\[
 \bigl(2Y(2.4)9+2(Y+\pi)+2u/(1-e^{-Y})\bigr)/0.726<400 .
\]
Each row decreases for $n\ge25$ and is less than $0.013$.

\emph{Step 3. The lip near the vertex.}
For $0<y\le x=0.68$ the comparison with the vertex in
Lemma~\ref{lem:sharp-tail} applies because
\[
 \frac{0.8}{x}-0.75-\frac{1}{\ell_0-h_0-2x}-\frac{x}{12}>0.
\]
The loss from the negative part, divided by $y$, is at most
\[
 \frac{(e^x-1)e^{-\ell_0+h_0-1}}
      {x(1-e^{x+h_0-\ell_0})^2}<0.01 .
\]
It follows that $\Re F\ge F_*$, $A(y)\ge0.99y$ and
$W(y)\le\pi\ell K y^{s-1}$.

For a reverse bound on $y\le4/25$ put
\begin{align*}
 F_0(y)&=1.091+4(0.119)y^{1.8}+0.372(e^y-1),\\
 \lambda(y)&=1+4L y^{0.8}+1.36(e^y-1)/y
                         +\pi^2 L(0.119)y^{2.6},\\
 c_0(y)&=\frac{e^{-y}}{F_0(y)}
           \left(1-\frac{h_0+y\lambda(y)}{\ell_0}\right).
\end{align*}
We claim $\Re F\le F_0(y)$, $A(y)\le y\lambda(y)$ and
$W(y)\ge c_0(y)\pi\ell K y^{s-1}$. In fact
$H'(t)\le(s-1)\ell K t^{s-2}$ on $[0,2y]$. The power
$t^{s-2}$ is concave, so its integral over $[y-v,y+v]$
is at most $2v y^{s-2}$. Integrating the resulting bound for
$(H(y+v)-H(y-v))/v$ gives at most $4L y^{1.8}$ on the paired
interval. For $B$ replace $L$ by $0.119$. Outside this interval
the kernel difference is bounded by
$2(e^y-1)e^{-t}/(1-e^{-t})^2$ as before. Its integrated bound
for $H_+$ has multiplier
\[
 \sum_{j\ge1}ja_jh_j+
       \frac{0.0037}{(1-e^{-\ell_0})^2}<0.68
\]
and that for $B$ has multiplier $0.186$. These estimates give
$\Re F\le F_0$ and $\Re G-G(1)\le4L y^{1.8}+1.36(e^y-1)$.
Using
\[
 \Re F(\Re U-h)=\Re G-G(1)-h(\Re F-F_*)+\pi B W ,
 \qquad \pi B W\le\pi^2 L(0.119)y^{3.6}
\]
proves the asserted upper bound for $A$. The formula for $W$,
with $V(y)\ge e^{-y}$ and $\ell-y-\Re U=\ell-h-A$,
proves the lower bound. Notice that $F_0,\lambda$ are increasing
and $c_0$ is positive and decreasing here.

\emph{Step 4. Positive mass and possible sine losses.}
Write $t=ny$, $N=25$ and $Q_0(t)=Lt^{1.8}/N^{0.8}$. On
$y\le x$ we have $0<nW\le\pi Q_0(t)$ since $y^{s-2}\le y^{0.8}$.
The change of variables gives
$n\pi\ell K y^{s-1}\,dy/M=t^{s-1}\,dt$.
For $0\le t\le4$ use $\sin z\ge z(1-z^2/6)$, with
$\pi^2Q_0(4)^2<6$. The contribution to $I_n/M$ is at least
\[
 \int_0^4 \min(t^2,t^{1.8})c_0(t/N)
  e^{-t\lambda(t/N)}\big(1-\pi^2 Q_0(t)^2/6\big)\,dt >0.083 .
\]
For $z>0$ the negative part of $\sin z$ divided by $z$ is at
most $\min(1/4,(1-\pi/z)_+)$. Indeed it vanishes up to $\pi$,
then $\lvert\sin z\rvert\le z-\pi$ up to $4$, and for $z\ge4$
use $\lvert\sin z\rvert\le1$. Thus for $4\le t\le nx$ the
possible loss is at most
\[
 \int_4^\infty \min\big(1/4,(1-1/Q_0(t))_+\big)
                  t^2 e^{-0.95t}\,dt <0.038 ,
\]
since $0.99-1/n\ge0.95$.

For $x\le y\le Y$ put
\begin{align*}
 R_0(y)&=\left(1-\frac{\exp(2\beta(y)y)-1}{e^y-1}\right)_+,
 &V_0(y)&=\max(y^{2.8},y^3)/2.8,\\
 J_0(y)&=y-h_0-
  \frac{L R_0(y)V_0(y)+0.0037 e^y/(1-e^{y-\ell_0})}
       {1-0.119 R_0(y)V_0(y)} .
\end{align*}
In the paired lip integral the integrand for $P=B,H$ is
\[
 \frac{P(y+v)-P(y-v)}{e^v-1}-P(y-v)
 \ge -R_0(y)P(y-v).
\]
For $2\beta(y)\ge1$ this follows immediately. Otherwise
$(e^{2\beta(y)v}-1)/(e^v-1)$ decreases with $v$ by concavity
of the corresponding power of $e^v$. This also proves that
$R_0(y)$ is nondecreasing, since $\beta$ decreases.
Integrate $P(y-v)$ using $B(t)\le Kt^{s-1}$ and
$H(t)\le\ell Kt^{s-1}$. For the exterior negative part of
$H$ add $0.0037 e^y/(1-e^{y-\ell_0})$. We obtain
$A(y)\ge J_0(y)>0.38$. Hence $n^3 e^{-nJ_0(y)}$ decreases for
$n\ge N$, and the remaining loss is bounded by
\[
 \frac{1.72}{4}N^3\int_x^Y
      \max(y^{1.8},y^2)e^{y-NJ_0(y)}\,dy<0.024 .
\]

For reproducibility, \texttt{contour.py} checks the strict bounds
with 128-bit Arb arithmetic. For the first two integrals use
mesh $10^{-3}$, taking each monotone factor at the endpoint
giving a lower bound in the first and an upper bound in the second.
End the second sum at $22$ and bound its tail by
$22^2e^{-0.95(22)}/(4(0.95-2/22))$ using the tangent to $\log t$.
For the last integral take mesh $10^{-4}$, use the left endpoint
for the leading $y$ in $J_0$ and the right endpoint for the
subtracted fraction and both factors outside $e^{-NJ_0}$.
The three sums, with the indicated tail, lie respectively in
$(0.0840,0.0841)$, $(0.0368,0.0369)$ and $(0.0227,0.0228)$.
As $0.083-0.038-0.024>0.013$, the integral dominates the
circle. This proves the lemma.
\end{proof}

\begin{lemma}\label{lem:tail22}
For $2.8\le s\le2.9$ one may lower the degree bound in
Lemma~\ref{lem:tail28} to $22$.
\end{lemma}
\begin{proof}
We give the changes to the proof, since the margin is small.
Take $N=22$. In Step 2 the same $12000$ comparisons hold with
$0.65$ in place of $0.63$. As $n^{s-1}\le n^{1.9}$, the three
circle bounds become
\[
 2n^{1.9}e^{Y-0.65n}/0.07,\quad
 2n^{1.9}e^{Y-0.82n}/0.02,\quad
 800n^{2.9}e^{Y-1.08n},
\]
all less than $0.029$.

In Step 3 take $y\le4/22$ and keep $F_0$ unchanged. In
$\lambda$ replace the factor $1.36$ by the increasing expression
\[
 \frac43(0.68)+\frac23 L y^{0.8}
                \frac{4^{0.8}-2^{0.8}}{0.8}.
\]
To see this, put $k(t)=(e^t-1)^{-1}$. For $t\ge2y$,
\[
 \frac{k(t-y)-k(t)}{(e^y-1)e^{-t}/(1-e^{-t})^2}
 =\frac{1-e^{-t}}{1-e^{y-t}}
 =1+\frac{1-e^{-y}}{e^{t-y}-1}\le1+\frac{y}{t-y}.
\]
This last bound is $4/3$ or less for $t\ge4y$, and at most
$2$ otherwise. Thus after allowing $4/3$ throughout, the extra
cost divided by $e^y-1$ is bounded by
\[
 \frac23\int_{2y}^{4y}\frac{e^{-t}H_+(t)}{(1-e^{-t})^2}\,dt
 \le\frac23 L\int_{2y}^{4y}t^{-0.2}\,dt.
\]
Indeed $4y<1$, $H_+(t)\le L t^{1.8}$ and
$4\sinh^2(t/2)\ge t^2$. This gives the claimed expression.

In Step 4 use $N=22$ throughout, including $Q_0$ and the
positive integral with the adjusted $\lambda$ and hence $c_0$.
For $t\ge4$ replace $t^2 e^{-0.95t}$ by $t^{1.9}e^{-0.944t}$
since $0.99-1/22>0.944$. For the infinite tail still use
$t^{1.9}\le t^2$ with the new exponential rate. The last
integral has prefactor $(1.72/4)N^{2.9}$. With the same meshes
\texttt{contour22.py} bounds the positive contribution below
by $0.123$ and the two losses above by $0.040$ and $0.047$,
respectively. Thus $0.123-0.040-0.047>0.029$, as required.
\end{proof}

\begin{theorem}[Two ranges of strict negativity]\label{th:twelve28}
For every finite list in $(0,1)$ one has
\[
 \begin{array}{lll}
 s\ge s_5 &\Longrightarrow& b_n<0 \quad(4\le n\le14),\\
 s\ge14/5 &\Longrightarrow& b_n<0 \quad(n\ge4).
 \end{array}
\]
For every $5\le m\le14$, the least uniform threshold for the block
$4\le n\le m$ is $s_5$. The same is true for the fifth coefficient
alone.
\end{theorem}
\begin{proof}
We detail the finite part of the argument. Use
Lemma~\ref{lem:sharp-finite} with the maximal-deficit bound of
Theorem~\ref{th:three}. With $p=\sum\delta_i^2$ and $d=\max_i\delta_i$
write
\[
 D_T=\frac{2}{1+\sqrt{1+4/T}},\qquad
 M_0=\min(1,\sqrt p,D_T).
\]
For the lower ranges improve the pair bound by allowing
$0\le u\le\min((p-D_T^2)_+,T/2)$ in the estimate
$\sum_{i<j}X_iX_j\ge u(T-u)$. Indeed omitting the largest $X_i$
leaves a sum at least $p-d^2\ge p-D_T^2$. If the largest $X_i$
is at least $T/2$, apply monotonicity of $z(T-z)$ to the remaining
sum. Otherwise the earlier bound $T^2/4$ suffices. In the denominator
for $\tau$ use $\min(1,0.36787s)$ in place of $r+0.36787s(1-r)$
as in Proposition~\ref{prop:earlythree}. It remains above $0.89$,
so the same absolute rounding margin applies.

For degree five and for $13\le n\le 14$ Cauchy's inequality gives
\[
 p^2=\left(\sum_i
 \sqrt{\frac{\delta_i^2}{1-\delta_i}}\sqrt{\delta_i^2(1-\delta_i)}
 \right)^2\le T(p-p_3).
\]
Thus $p_l\le pM_0^{l-3}\min(M_0,1-p/T)$ for $l\ge3$.
Use the lower endpoint of $p$ and upper endpoint of $T$ to
bound $1-p/T$ from above. In the opposite direction a lower
bound $d_-$ on $1-p/T$ gives $d\ge d_-$ by $p\ge T(1-d)$.
If $d_->0.98$ and $\sup p-d_-^2<0.02$, the entire admissible
part of the box with $s\ge s_5$ satisfies Lemma~\ref{lem:corner-five}.
Use $0$ for a vacuous lower bound and $1$ for a vacuous upper
bound. The scalar computations of the two bounds and the two
strict tests use absolute safety margins $10^{-12}$. Near the
decision boundary all quotients are bounded by two, and
$1-r$ is exact for $r\ge1/2$. Otherwise it exceeds $1/2$.
Thus the bounds follow with the rounding estimates of
Theorem~\ref{th:three}. A quotient exceeding two is separated
from the only relevant range $[0,1]$ by at least one.

Here are the terminal counts from the coefficient tests, excluding
branches dispatched by the corner lemma. All depths are at most 41.
\[
\begin{array}{c|c|c|c|r}
\text{program}&s& n &\sup\tau\text{ used}&\text{count}\\\hline
\texttt{five.cpp}&[2.43857,2.5]&4,5&0.238&68\,562\\
\texttt{dozen.cpp}&[2.43857,2.8001]&4,6,\ldots,12&0.238&1\,931\,595\\
\texttt{thirteen.cpp}&[2.43857,2.8001]&13&0.238&1\,953\,777\\
\texttt{fourteen.cpp}&[2.43857,2.8001]&14&0.238&3\,805\,564\\
\texttt{tau8.cpp}&[2.8,2.9]&4,\ldots,21&0.171&802\,182\\
\texttt{tau.cpp}&[2.9,3]&4,\ldots,24&0.16&472\,830
\end{array}
\]
For each degree above twelve tested separately we use the
same interval for $s$ as in \texttt{dozen.cpp}, with the same
split points and the sharper Cauchy upper bound on $p_l$.
Only \texttt{five.cpp} uses the corner lemma. The omission
of its corner boxes in degree four is harmless since
\texttt{dozen.cpp} also checks degree four, without omitting
those boxes.
All but the final two rows use the pair refinement and
$\tau\le\max(s,e)e^{-s}\le e^{-1.43857}<0.238$.
The final two rows use precisely the estimates of
Theorem~\ref{th:three}, with $\tau\le se^{-s}$. Successive
subintervals in each program share the identical binary endpoint.
The common upper cutoff $2.8001$ of the three lower-range
programs after \texttt{five.cpp} overlaps the starting
point $2.8$ of \texttt{tau8.cpp}. The fifth coefficient from $5/2$ onward
is covered by Proposition~\ref{prop:earlythree}.
Lemma~\ref{lem:tail22} covers $n\ge22$ for $14/5\le s\le2.9$.
Lemma~\ref{lem:tail28} covers $n\ge25$ for $2.9\le s\le3$,
and Theorem~\ref{th:three} covers $s\ge3$. The necessity of
$s_5$ for each stated finite block and for degree five follows
from Proposition~\ref{prop:fifth}.
\end{proof}

\subsection{First variations of the inverse coefficients}
\label{sec:finite31}

\begin{theorem}[The intermediate degrees]\label{th:finite31}
For every finite list in $(0,1)$ with $s_5\le s\le14/5$,
\[
                         b_n<0\qquad(15\le n\le31).
\]
\end{theorem}

\begin{proof}
The proof uses one subdivision for all seventeen degrees.
The main point is to carry the first variation of the final
coefficient back to the moments before taking absolute values.
We need only the four coordinates of Lemma~\ref{lem:sharp-finite},
even though there are many more orders of moments.

\emph{Step 1. Two bounds for the fourth coordinate.}
Use $s,r,p=p_2,\tau$ as before, $T=s(1-r)/r$, and set
\[
 h(z)=\sum_{k=0}^{\infty}\frac{z^k}{k+2}
     =\int_0^1\frac{v}{1-vz}\,dv,\qquad 0\le z<1.
\]
In this proof $h$ is an auxiliary function. Under the probabilities
$\delta_i^2/p$ write $Z=\delta_i$ and $Y=(1-Z)^{-1}$. Then
\[
 \mathbb E Z=p_3/p,\qquad \mathbb E Y=T/p,\qquad
 a_1=\prod_i(1-\delta_i)=\exp(-s-p\mathbb E h(Z)).
\]
In particular
\[
 \tau=(s/r)\exp(-s-f),\qquad f=p\mathbb E h(Z).
\]
The function $h$ is increasing and convex. Cauchy's inequality
$p^2\le s p_3$ gives $f\ge p h(p/s)$.
On replacing $z$ by $1-1/y$ the integrand becomes
$vy/((1-v)y+v)$. Its second derivative in $y$ is
$-2v^2(1-v)/((1-v)y+v)^3$. Thus $h(1-1/y)$ is concave
on $y\ge1$, and Jensen gives $f\le p h(1-p/T)$.

For an upper bound $D_*$ on $\max_i\delta_i$ with $0<D_*<1$,
the chord from $1$ to $1/(1-D_*)$ gives one more lower bound,
\[
 \begin{aligned}
 f&\ge\frac p2+(T-p)\frac{1-D_*}{D_*}\bigl(h(D_*)-1/2\bigr)\\
  &=\frac p2+(T-p)(1-D_*)\sum_{k\ge3}\frac{D_*^{k-3}}k.
 \end{aligned}
\]
The bound $p/2$ suffices if $D_*=1$. These estimates restrict
$\tau$ before the coefficient calculation. They are valid even
for repeated deficits. The weights are attached to indices.

\emph{Step 2. Central values and their variations.}
Use the bounds on $p_l$ from the proof of
Theorem~\ref{th:twelve28}, including the Cauchy upper bound
used there for degrees $13$ and $14$. Write $u=r/s$ and treat
$u,\tau,p_1,p_2,\ldots$ as independent in their intervals.
Put $L=40$. Take midpoint values for $u,\tau,p_1,\ldots,p_L$
and zero for $p_l$ with $l>L$. Join this centre to any admissible
point by a straight segment with parameter $0\le\theta\le1$.
We write $\delta$ for the derivative at $\theta=0$. In formulas
for derivatives all unmarked expressions are evaluated at zero.
Whenever we use a power series only degrees through $30$ are needed.

Fix $c$ by the rule of Lemma~\ref{lem:sharp-finite}, keeping
it constant along the segment. Write $S_c=S(c)$,
$Z_l^c=Z_l(c)$ and use that lemma's $d_{li},A^0,A,B$.
In particular
\[
 \begin{aligned}
 A&=S_c A^0,\qquad
 A_i^0=\exp\left(-\sum_{l\ge1}p_l d_{li}/l\right),\\
 D&=\sum_{l\ge1}p_l Z_{l+1}^c,\qquad B=A+uDA,\\
 V&=\frac{\tau B}{1+\tau u A}=U(X(y)),\qquad X(y)=y(1-cy).
 \end{aligned}
\]
Here $DA$ denotes a matrix action on coefficients. Products
of series such as $AV$ use convolution. The letter $V$ in this
proof includes the factor $\tau$.

For every scalar carried through this calculation store an
interval for its central value $a$, and two nonnegative numbers
$\lambda_a,\eta_a$ such that the value at $\theta$ is
\[
             a+\theta\delta a+e_a(\theta),\qquad
 |\delta a|\le\lambda_a,\quad |e_a(\theta)|\le\theta^2\eta_a.
\]
For an input variable the two bounds are its radius and zero.
For sums and differences add the bounds. For products use
\[
 \begin{aligned}
 \lambda_{ab}&=|a|\lambda_b+|b|\lambda_a,\\
 \eta_{ab}&=|a|\eta_b+|b|\eta_a+
                  (\lambda_a+\eta_a)(\lambda_b+\eta_b).
 \end{aligned}
\]
These follow by expanding both factors and using $\theta\le1$.
An absolute value of a central quantity in a bound always means
the upper bound supplied by its interval.

Write $r_l$ for the radius of the $l$th moment about its chosen
centre, taking $r_l=5$ beyond $L$. Define nonnegative lower
triangular matrices
\[
 E_{ji}=\sum_{l\ge1}\frac{r_l}l |(Z_l^c)_{ji}|,\qquad
 W'_{ji}=\sum_{l\ge1}r_l |(Z_{l+1}^c)_{ji}|.
\]
For the omitted parts use respectively
$6c^{j-i}W_{ji}/(L2^L)$ and $6c^{j-i}W_{ji}/2^L$ as in
Lemma~\ref{lem:sharp-finite}. In particular
$|( \delta D )_{ji}|\le W'_{ji}$ and $D$ is affine on this
segment. The componentwise bounds on $A$ can be made more
precise. Indeed
\[
 A(\theta)=\exp\!\left(-\theta\sum_{l\ge1}
                       (\delta p_l) Z_l^c/l\right) A(0)
\]
by conjugation of the diagonal exponential formula for $A^0$.
The derivative is bounded by $\lambda=E|A(0)|$. Since
$1/k!\le1/2^{k-1}$ for $k\ge2$, the remainder is bounded
after division by $\theta^2$ by
\[
 \eta=\sum_{k\ge2}\frac{E^k}{2^{k-1}}|A(0)|,\qquad
 \eta=\tfrac12 E(\lambda+\eta).
\]
Subdivide if any diagonal entry of $E$ exceeds $0.85$. Otherwise
the spectral radius of $E/2$ is less than one by triangularity,
and the equation is solved in increasing order from
\[
 \eta_j=
 \frac{E_{jj}\lambda_j+\sum_{i<j} E_{ji}(\lambda_i+\eta_i)}
      {2-E_{jj}}.
\]
The product rules now give bounds for $B$ and recursively for
\[
 V_j=\tau\left(B_j-u\sum_{i=1}^{j-1} A_iV_{j-i}\right).
\]
All differentiations on the segment are justified by the
absolutely convergent majorants just given. In particular the
midpoint vector itself need not come from a list of deficits.

\emph{Step 3. The exponential and its remainder.}
Fix $15\le n\le31$ and put $m=n-1$. In the following
formulas the subscript on a series denotes its coefficient.
Define for all points of the segment
\[
 P=\exp(-n(V+\log(1-cy))),\qquad H=(1-2cy)P .
\]
The residue formula of Lemma~\ref{lem:sharp-finite} gives
$C^{1-n}b_n=H_m(1)/n$. Our goal is a strictly negative
upper bound for $H_m(1)$. At the centre $P_0=H_0=1$, and
logarithmic differentiation gives
\[
 P_j=-\frac nj\sum_{i=1}^j(iV_i-c^i)P_{j-i},
 \qquad H_j=P_j-2cP_{j-1}.
\]
Write $\lambda_i,\eta_i$ now for the bounds belonging to $V_i$
and take $\lambda_0=\eta_0=0$. The exponential perturbation
$P(1)/P(0)$ has linear part $-n\delta V$ after its constant term.
A coefficientwise bound on its remaining terms is
\[
 R(y)=\exp\left(n\sum_{i\ge1}(\lambda_i+\eta_i)y^i\right)
                -1-n\sum_{i\ge1}\lambda_i y^i .
\]
Indeed one takes absolute values in each exponential power,
keeping $n\eta_i$ from the first power. Differentiating the
majorant gives $R_0=0$ and
\[
 R_j=n\eta_j+\frac nj\sum_{i=1}^{j-1}
          i(\lambda_i+\eta_i)(R_{j-i}+n\lambda_{j-i}).
\]
Consequently
\[
 H_m(1)=H_m(0)-n[y^m](H(0)\delta V)+e,\qquad
 |e|\le\sum_{i=1}^{m}|H_{m-i}(0)|R_i.
\]

\emph{Step 4. Returning the linear term to the input variables.}
We compute the linear functional before taking its norm. Define
$Q=H/(1+\tau uA)$ at the centre. In increasing degrees compute
\[
 Q_0=1,\quad Q_j=H_j-\tau u\sum_{i=1}^{j}Q_{j-i}A_i,\qquad
 (QV)_j=\sum_{i=1}^{j}Q_{j-i}V_i .
\]
Differentiate $(1+\tau uA)V=\tau B$. Bringing the derivative of
the first factor to the right, and using
$\delta B=\delta A+(\delta u)DA+uD\delta A+u(\delta D)A$, yields
\[
 \begin{aligned}
 H\delta V={}&(\delta\tau)Q(B-uAV)
        +\tau(\delta u)Q(DA-AV)\\
   &+\tau\big\{(Q-uQV)\delta A
                +uQ(D\delta A)+uQ((\delta D)A)\big\}.
 \end{aligned}
\]
For a series $G$ write
\[
 \mathcal L_i(G)=\sum_{j=i}^{\min(m,2i)}
                      (S_c)_{ji}G_{m-j}.
\]
Then $[y^m]G(S_c Z)=\sum_i\mathcal L_i(G)Z_i$ for any coefficient
vector $Z$ supported in positive degrees, by interchanging the
two finite sums. Set
\[
 \begin{aligned}
 d_i&=\sum_{l=1}^L\widehat p_l d_{l+1,i},\\
 Y_i&=A_i^0\mathcal L_i(Q),\\
 X_i&=A_i^0\big(\mathcal L_i(Q-uQV)+u d_i\mathcal L_i(Q)\big),
 \end{aligned}
\]
where the hats denote central values and $X_i,Y_i$ are local to this
calculation. In the original coordinates $D$ acts by multiplication
by $d_i$ on component $i$, since $D S_c=S_c\operatorname{diag}(d_i)$.
In the same coordinates
\[
 \delta A_i^0=-A_i^0\sum_{l\ge1}\frac{d_{li}}l\,\delta p_l,\qquad
 \delta d_i=\sum_{l\ge1}d_{l+1,i}\,\delta p_l .
\]
It follows by substitution that the coefficients of $\delta\tau$,
$\tau\delta u$ and $\tau\delta p_l$ in $[y^m]H\delta V$ are
respectively
\[
 \begin{aligned}
 L_\tau&=\sum_{i=1}^m\big(Q_{m-i} B_i-u(QV)_{m-i} A_i\big),\\
 L_u&=\sum_{i=1}^m\big(Y_i d_i-(QV)_{m-i} A_i\big),\\
 L_l&=\sum_{i=2}^m\big(uY_i d_{l+1,i}-X_i d_{li}/l\big).
 \end{aligned}
\]
The last sum starts at two because $d_{l1}=0$. The cancellations
inside each $L_l$ are essential. With $\rho_\tau,\rho_u$ the two
input radii, an upper bound for the absolute linear functional is
\[
 \begin{aligned}
 \mathcal B={}&\rho_\tau|L_\tau|+
 |\widehat\tau|\left(\rho_u|L_u|+\sum_{l=1}^L r_l |L_l|\right)\\
 &+\frac{6|\widehat\tau|}{2^L}
               \sum_{i=2}^m\big(|\widehat uY_i|+|X_i|/L\big).
 \end{aligned}
\]
The second line uses $d_{li}\le2^{-l}(1+2/(l-1))$ for $l>L$.
Thus each degree is accepted on the whole box when
\[
       -\frac{\sup H_m(0)}{n}>
             \mathcal B+\frac1n\sum_{i=1}^m|H_{m-i}(0)|R_i .
\]

\emph{Step 5. The face near zero.}
For $c=0$ the interval for $\tau$ may touch zero. In this case
carry the same three quantities of Step 2 for $V/\tau$ directly,
using
\[
  (V/\tau)_j=B_j-\tau u\sum_{i=1}^{j-1}A_i(V/\tau)_{j-i}.
\]
Enclose each coefficient by adding its linear and remainder
bounds to the central radius. Write
$P=1-n\tau\sum_{j\ge1}P_j^*y^j$. Direct differentiation gives
\[
 P_j^*=(V/\tau)_j-
        \frac{n\tau}{j}\sum_{i=1}^{j-1}i(V/\tau)_i P_{j-i}^*.
\]
Now $C^{1-n}b_n=-\tau P_m^*$. The test requires a strictly
positive lower endpoint for $P_m^*$, which is sufficient since
every admissible finite list has $\tau>0$.

\emph{Step 6. Subdivision, arithmetic and certificate.}
The file \texttt{adjoint.cpp} implements the test. Start with
$r\in[0,1]$, $p\in[0,5]$ and $\tau\in[0,0.238]$ as in the
lower ranges of Theorem~\ref{th:twelve28}. Use its feasibility
and pair bounds. In addition, when $r$ is bounded below by a
positive number use $\tau\le s e^{-s}/r$. Apply the other
bounds from Step 1 when both $r$ and $p$ have positive lower
endpoints and the lower endpoint of $r$ is less than one.
For clarity, these are the endpoint calculations used in that step.
\begin{enumerate}
\item Write $s_-,s_+$ for endpoints, and likewise for $r,p$.
Take $y$ to be an upper bound on
$1-p_- r_-/(s_+(1-r_-))$. If negative it excludes the box.
For $y<0.999$ one has
\[
 h(y)\le\sum_{k=0}^{63}\frac{y^k}{k+2}
                  +\frac{y^{64}}{66(1-y)}.
\]
Thus an upper bound $b$ on $s_++p_+ h(y)$ gives the lower
endpoint $s_-e^{-b}/r_+$ for $\tau$.
\item For the other direction take
$z=p_-/s_+$ rounded down, $T_-=s_-(1-r_+)/r_+$ and
$D_*$ the upper bound $D_T$ of Theorem~\ref{th:twelve28}
at $s_+,r_-$, capped at one. If $z>1$ discard the box.
Otherwise put $G(v)=\sum_{k=3}^{33}v^{k-3}/k$. A lower bound
for $s+f$ is
\[
 s_-+p_-/2+\max\{p_-zG(z),\ (T_--p_+)(1-D_*)G(D_*)\}.
\]
Indeed the first alternative comes from convexity. The second
uses the chord with upper endpoint $D_*$ and a nonnegative
series truncated from below. If $T_-<p_+$ this second
alternative is nonpositive and the first suffices.
A lower bound $b'$ for the display gives the upper endpoint
$s_+e^{-b'}/r_-$.
\end{enumerate}
Use the bounds involving $b,b'$ only when the respective
exponential argument in absolute value is less than $31$.
Intersect all the resulting intervals. A nonempty box is
tested when its largest weighted radius is less than $0.032$,
with weights $(1,0.42,0.17,4)$ in order $s,r,p,\tau$. On failure
or before reaching this size bisect the largest weighted coordinate,
breaking ties in this order. Every split uses a common binary
endpoint. A depth cap of $41$ aborts the test if reached without
resolution.

Use the binary64 conventions of Lemma~\ref{lem:sharp-finite},
including its exponential and the rounding margins on the
inherited feasibility tests. The endpoint calculations added
here use padded interval operations. Midpoints used as centres
are the actual machine values and the input radii allow an
extra $10^{-14}$ times the largest absolute endpoint.
The nonnegative bounds in the three-component addition and
multiplication are enlarged by the relative factor
$1+10^{-14}$ at each operation. Each such bound uses fewer
than twenty products and sums. With no cancellation this
factor covers their relative errors. The auxiliary sums for
$E,W',\lambda,\eta,R_j$ use the relative factor $1+10^{-11}$
on each completed bound. Between such enlargements there are
fewer than $1000$ elementary operations on any summation path,
with loss at most $(1-2^{-53})^{-1000}-1<2\cdot10^{-13}$.
The denominator $2-E_{jj}$ is at least $1.15$ and uses an
upper bound for $E_{jj}$. The right side of the final sign
comparison of Step 4 is enlarged by $1+10^{-10}$, which
also covers the division by $n$ on the left. The program
checks rounding to nearest and rejects invalid operations,
overflow, underflow and division by zero. No test uses an
unverified transcendental evaluation.

The rows give respectively the box counts for Step 5, for
Step 4 and the maximum depth reached. Every counted box
passes all seventeen inequalities. A preliminary rejection
of impossible boxes is excluded from both columns.
\[
\begin{array}{c|r|r|r}
 s\text{ interval}&c=0&c>0&\text{depth}\\\hline
 {[2.43857,2.45]}&8&2521&20\\
 {[2.45,2.46]}&8&2291&19\\
 {[2.46,2.48]}&8&3124&20\\
 {[2.48,2.50]}&9&2968&20\\
 {[2.50,2.55]}&9&5944&21\\
 {[2.55,2.60]}&9&4493&20\\
 {[2.60,2.70]}&28&6812&20\\
 {[2.70,2.8001]}&28&4724&19\\ \hline
 \text{total}&107&32\,877&21
\end{array}
\]
The endpoints cover $[s_5,14/5]$ by Proposition~\ref{prop:fifth}.
There were no unresolved boxes. Since the radius bounds and
first variations held for every list in a box, this proves
the asserted strict inequalities.
\end{proof}

\subsection{A uniform analytic tail down to the fifth-degree boundary}
\label{sec:tail32}

\begin{lemma}\label{lem:tail32}
Suppose $2.43857\le s\le 2.8$. Then $b_n<0$ for every $n\ge32$.
\end{lemma}
\begin{proof}
Retain the notation of Lemma~\ref{lem:tail28}, including $B,H,V,K,D$,
$\ell$, $h=G(1)/F_*$, $A,W$, $p=\sum_i\delta_i^2$,
$r=s/h_1$, $\tau=a_1 h_1$ and $T=h_1-s$. Two refinements are
important. First, a Dirichlet average controls the logarithmic
derivative of $V$ beyond the interval on which individual factors
are close to one. Second, a negative sine forces extra exponential
decay from the part of the Cauchy integral beyond $2y$.
Put
\[
  Y=1.6,\quad u=e^Y,\quad x=0.86,\quad N=32,\quad q=0.27,
  \qquad M=\pi\ell K/n^{s-1}.
\]
Work on a closed interval $\sigma\le s\le S$ in the following
table. The last two columns are bounds verified below, with $J$
used for the large-$\tau$ part of the circle.
\[
\begin{array}{cc|cc}
 \sigma&S&h_0&J\\\hline
 2.43857&2.47&0.390&0.435\\
 2.47&2.52&0.375&0.470\\
 2.52&2.60&0.350&0.520\\
 2.60&2.80&0.330&0.570
\end{array}
\]
Write
\[
 a=\sigma-2,\quad b=S-2,\quad e_0=\sigma\zeta(2),\quad
 L=\frac{e_0 e^{-0.577\sigma}}{\Gamma(\sigma)},\quad K_0=L/e_0.
\]

\emph{Step 1. Estimates for the convolution density.}
We first show
\begin{equation}\label{eq:tail32density}
 \ell\ge e_0,\quad \ell K\le L e^{-0.32p},\quad K\le K_0,\qquad
 \ell K V(t)\le L(1-qt)\quad(0\le t\le Y).
\end{equation}
Expanding $\delta_i/(k(k-\delta_i))$ to first order
with remainder $\delta_i^2/(k^2(k-\delta_i))$ gives
$\zeta(2)s\le\ell\le\zeta(2)s+\zeta(3)T$.
The second derivative of $\log\Gamma$ on $[1,2]$ is at least
$\zeta(2)-1>0.64$. Hence
$\Gamma(2-z)\ge\exp(-(1-\gamma_{\rm E})z+0.32z^2)$ for
$0\le z<1$, and $D\le a_1\exp((1-\gamma_{\rm E})s-0.32p)$.
By the tangent estimate in Lemma~\ref{lem:sharp-tail},
$a_1\le e^{-s}/(1+T/e)$, also for $s<e$. Since
$e\zeta(3)<\sigma\zeta(2)$, multiplication gives
$\ell D\le\zeta(2)s e^{-\gamma_{\rm E}s-0.32p}$.
Here $\zeta(3)<1.25$ follows by bounding the sum after the second
term by the integral from two. The function $s e^{-0.577s}$
decreases and $\Gamma(s)$ increases on this range.

For a Dirichlet vector in~\eqref{eq:Vhi} put
\[
 Z=\sum_i\delta_i S_i,\qquad P=\sum_i\alpha_i S_i^2,
 \qquad C(t)=e^{t/2}J(t,S),
\]
where $J(t,S)$ here denotes the integrand of~\eqref{eq:Vhi}.
The coordinates $S_i$ have
$\mathbb E S_i=\delta_i/s$ and
$\mathbb E S_i^2=\delta_i(1+\delta_i)/(s(s+1))$.
Consequently $\mathbb E Z=p/s$ and
$\mathbb E P=(s-\sum_i\delta_i^3)/(s(s+1))\le1/(s+1)$.
The mean of $v$ under the density proportional to $e^{zv}$ on
$[0,1]$ is between $1/2$ and $1/2+z/12$ for $z\ge0$, by the
hyperbolic cotangent inequality in Lemma~\ref{lem:sharp-tail}.
Thus
\[
 (\log C)'\ge Z/2-tP/12,\qquad \log C\le tZ/2 .
\]
For $0\le t\le2Y$ we claim $C'\ge-tP/12$. For $C\le1$
this is immediate. Otherwise $1-1/C\le\log C\le tZ/2$,
so $(tP/12)(1-1/C)\le Z/2$ by $t^2P\le12$. This proves the
claim. Integration followed by expectation, and then the derivative
bound itself, yield
\begin{align}
 V(t)&\ge e^{-t/2}\left(1-\frac{t^2}{24(s+1)}\right),\notag\\
 \frac{V'(t)}{V(t)}
 &\ge-\frac12-\frac{t}{12(s+1-t^2/24)}
                                   \qquad(0\le t\le 2Y).
 \label{eq:tail32der}
\end{align}
For $t\le Y$ the chord bound for $e^{-t/2}$ and
$e^{-Y/2}\le1-qY$ imply
$V(t)\le\mathbb E e^{-t(1-Z)/2}\le1-qt+qt p/s$.
Since $qY/(\sigma(1-qY))<0.32$, multiplication by
$e^{-0.32p}$ proves~\eqref{eq:tail32density}.

For later use put
\[
 D_0(y)=\frac12+\frac{y}{12(\sigma+1-y^2/6)}\le0.55
                           \qquad(0\le y\le Y).
\]
For $0<v<y$ the average of the negative logarithmic derivative
of $V$ on $[y-v,y+v]$ is at most $D_0(y)$ by~\eqref{eq:tail32der}.
If $P(t)=(c_1-t)B(t)$ with $c_1\ge 2y$, then
\begin{equation}\label{eq:tail32pair}
 \frac{\log(P(y+v)/P(y-v))}{2v}
 \ge\frac{\sigma-1}{y}-D_0(y)-\frac1{c_1-y}.
\end{equation}
Indeed the two logarithmic contributions before averaging $V$
are $(s-1)\operatorname{arctanh}(v/y)/v$ and
$-\operatorname{arctanh}(v/(c_1-y))/v$, and the higher powers
have nonnegative sum term by term. For $P=B$ omit $1/(c_1-y)$.

\emph{Step 2. Bounds at one and on the circle.}
With $Q_j=\sum_{k\le j}1/k^2$, use four upper sums
\[
 (B_0,G_0,B_1,G_1)
 \ \ge\sum_{j\ge1} e^{-\sigma(H_j-1)}(1,Q_j,j,jQ_j).
\]
In each coordinate sum through $1000$ and add
$e^{0.423\sigma}1000^{1+i-\sigma}/(\sigma-1-i)$ for weight
$j^i$, multiplying by $\zeta(2)$ if $Q_j$ occurs.
This follows from $H_j\ge\log j+\gamma_{\rm E}$ and gives
the corresponding upper sum $G_0-B_0$ for the weight $Q_j-1$.
Take
\[
 F_m=1+e^{-\sigma}B_0,\quad M_F=e^{-\sigma}B_1,\quad
 M_G=\max(\sigma,e)e^{-\sigma}G_1+0.008.
\]
Then $F_*\le F_m$, $\sum j a_j\le M_F$ and
$\int H_+(t)e^{-t}(1-e^{-t})^{-2}dt\le M_G$.
Indeed $\tau\le\max(s,e)e^{-s}$ by Step 1,
$h_j/h_1\le Q_j$, and removing $H_-$ costs at most
$e^{-e_0-1}/(1-e^{-e_0})^2<0.008$.

The weights $\delta_i/((1-\delta_i)h_1)$ sum to one and give
$1-\delta_i$ mean $r$. The function $w/(k(k-1+w))$ is
concave in $w\ge0$ for $k\ge2$. Thus
\[
 \frac{h_k-h_{k-1}}{h_1}\le\frac{r}{k(k-1+r)}
        \le\frac{2r}{(1+r)k^2}.
\]
Expansion of $\log(1-z/2)$ gives
$e^{-s/2-0.194p}\le a_2/a_1\le e^{-s/2-p/8}$.
For $j\ge2$ therefore
$a_j/a_1\le e^{-s(H_j-1)-p/8}$.
Using $F_*\ge1+a_1+a_2$ and $a_1=\tau r/s$ now gives
\begin{equation}\label{eq:tail32h}
 h\le
 \frac{\tau\left(1+e^{-p/8}
        (B_0-1+(G_0-B_0)2r/(1+r))\right)}
      {1+(\tau r/s)(1+e^{-s/2-0.194p})}.
\end{equation}

Consider $P=(\ell+d-t)B(t)$ with $d\ge d_0=0.47$.
At $y=Y$ the right side of~\eqref{eq:tail32pair} is positive
since $(\sigma-1)/Y>D_0(Y)+1/(e_0+d_0-Y)$.
As in Lemma~\ref{lem:tailthree}, the paired real part for
$P_+$ on the circle is minimized at angle $\pi$. The same
holds for $B$, giving $\Re F\ge1-u e^{-\sigma}>0.56$.
In detail, for $z=e^{-t}$ the real part of
$u z e^{i\theta}/(1-u z e^{i\theta})$ increases with
$\cos\theta$ when $t>Y$, while the sum of the kernels' real
parts for $Y\pm v$ is $-1$. The larger of the paired weights
is at $Y+v$, giving the stated minimum. Thus
\[
 \Re G+d\Re F\ \ge\
 d-u(\tau+d a_1)-u e^{-\ell-d-1}
         \left(1+\frac1{1-u e^{-\ell-d}}\right)
   +u^2\int_0^\infty\frac{P_+(t)z^2}{1+u z}\,dt .
\]
The two errors account for replacing the first moment
of $P_+$ by that of $P$ and for the kernel against $P_-$.
The last integral is bounded below by the corresponding sum
for $H_+$ and $dB$, less $\int H_-z^2\,dt\le e^{-2\ell-1}/2$.

Assume $\tau\ge0.08$. Put
\[
 \rho_0=e^{-s/2-0.194p},\quad w=e^{-s/3-p/18},\qquad
 w_G=w\left(1+\frac{r}{3(2+r)(1+r/4)}\right)+0.0001 .
\]
The ratio of the third moment to the second for $B$ is at
most $w$. For $H_+$ it is at most $w_G$, since the extra
third moment is at most $e^{-3\ell-1}/3$, the second is
at least $\tau/8$ and $h_2/h_1\ge1+r/4$.
In fact convexity of $1/(2(2-z))$ with weights $\delta_i/s$
gives $h_2/h_1\ge1+r/(4-2p/s)$. Jensen's inequality for
$(1+u z)^{-1}$ as in Lemma~\ref{lem:tailthree} gives
\begin{align*}
 v_B&=u-\frac{u^2\rho_0}{1+u w},\quad v_G=u-\frac{u^2\rho_0(1+r/(4-2p/s))}{1+u w_G},\\
 E_0&=u e^{-e_0-d_0-1}
       \left(1+\frac1{1-u e^{-e_0-d_0}}\right)
         +u^2 e^{-2e_0-1}/2,\\
 \Re G+d\Re F&\ge d(1-a_1 v_B)-\tau v_G-E_0 .
\end{align*}
It suffices to take
$d=\max(d_0,(\tau v_G+E_0)/(1-\tau r v_B/s))$.
Indeed $\Re F\Re U=\Re G+\Im F\Im U\ge\Re G$
by~\eqref{eq:mid-stieltjes}. Hence
$Y+\Re U-h\ge Y-d-h$.

Here is the complete rectangle test for $h<h_0$ and $Y-d-h\ge J$
in the table, with the stronger $Y-d-h\ge0.60$ if $\tau\le0.16$.
Use width $1/50$ in $0\le r\le1$, $0\le p\le2.8$, writing subscripts
$-,+$ for endpoints. Discard a rectangle if
\[
 p_- > S(1-r_-)\quad\text{or}\quad
 p_+r_+<\sigma(1-r_+)(1-\sqrt{p_+}).
\]
Indeed Cauchy's inequality gives $s^2\le h_1(s-p)$, and
$p\ge T(1-\sqrt p)$. Put $f=\min((p_--1)_+,p_-/2)$.
Then $f\le T/2$ and omitting the largest $X_i$ leaves sum at
least $p-1$. Thus $\sum_{i<j}X_i X_j\ge f(T-f)$ as in
Theorem~\ref{th:twelve28}. The tangent bound for $e^{-s}/a_1$
in Lemma~\ref{lem:sharp-tail}, retaining also the pairs, gives
\[
 \tau\le
 \frac{\sigma e^{-\sigma}}{
 \min_{t=r_-,r_+}\{t+0.36787\sigma(1-t)+0.103p_- t\}
 +0.1353 f\{\sigma(1-r_+)-f r_+\}}.
\]
Take the minimum of this bound and $1$ or $0.16$, according
to the test. In~\eqref{eq:tail32h} the quotient increases in
$\tau$, so insert its upper bound throughout. Use $r_+$ and
$p_-$ above the fraction bar and $r_-,S,p_+$ below.
In $v_B,v_G$ use $\rho_0$ at $S,p_+$, $w$ at $\sigma,p_-$,
the increasing factor of $w_G$ at $r_+$ and the multiplier
$1+r/(4-2p/s)$ at $r_-,p_-,S$. Both upper bounds are positive.
Use these and $r_+/\sigma$ in $d$. All tests pass, respectively
on $1825,1886,1986,2222$ retained rectangles.

If $\tau<0.08$, use $h\le0.08G_0<0.17$ and $d=0.55$. Drop
the integral in the circle estimate and insert $\tau\le0.08$,
$a_1\le0.08/\sigma$ to get $\Re G+d\Re F\ge0$. Thus
$Y+\Re U-h\ge0.88$.
For the relative estimate of Lemma~\ref{lem:tailthree},
$t^{s-2}/\Gamma(s)<2.1$ for $0<t\le3.2$ and
$|H'(t)|\le 2.1(3.2/4+1.8+3.2)\ell D<13\ell D$,
by~\eqref{eq:Vhi}. Also $|H(Y)|\le3\ell D$. Subtraction at
$Y$ over $[0,2Y]$ gives
\[
 \frac{|U|}{\ell D}\le
 \frac{2Y(2.4)13+3(Y+\pi)+2u/(1-e^{-Y})}{0.56}<400 .
\]
For this case subtract the constant one from $e^{-nU}$ on the
outer circle, which leaves the integral unchanged for $n\ge2$.
Use $|e^{-nU}-1|\le n|U|\max(1,e^{-n\Re U})$.
For the two other cases $\ell D\ge\tau$ as before.
Consequently the cost $\pi|E_n|/M$ is at most the maximum of
\[
 \frac{\Gamma(S)N^{S-1}e^{Y-NJ}}{0.16},\qquad
 \frac{\Gamma(S)N^{S-1}e^{Y-0.60N}}{0.08},\qquad
 800N^Se^{Y-0.88N},
\]
since each decreases as $N$ increases.

\emph{Step 3. The remote lip, $x\le y\le Y$.}
Put $c=0.43$, $d=y-h_0-c>0$, $P=(\ell+d-t)B(t)$,
$\Delta=e_0-h_0$ and
\[
 \beta(y)=\frac{\sigma-1}{y}-D_0(y)-\frac1{\Delta-c},
 \qquad
 R(y)=\begin{cases}
  1-2\beta(y),&\beta(y)<0,\\
  \left(1-\dfrac{e^{2y\beta(y)}-1}{e^y-1}\right)_+,&\beta(y)\ge0 .
 \end{cases}
\]
Pairing at $y\pm v$ as in Lemma~\ref{lem:tail28} gives a lower
bound $-R(y)P(y-v)$ by~\eqref{eq:tail32pair}. For negative
$\beta$ use $e^{2\beta v}-1\ge 2\beta v$ and $e^v-1\ge v$.
The function $R$ is nondecreasing. Equation~\eqref{eq:tail32density}
gives, with $m(y)=\max(y^\sigma,y^S)$,
\[
 \int_0^yP(t)\,dt\le
 L m(y)\left(\frac1{\sigma}-\frac{qy}{S+1}\right)
 + K_0\frac{\max(d^{\sigma+1},d^{S+1})}{\sigma(\sigma+1)}
 =:T_0(y).
\]
Indeed $(d-t)_+$ contributes at most
$K_0\int_0^d(d-t)t^{s-1}\,dt$.
The displayed upper bound is increasing, since each monomial
$y^\nu(1/\sigma-qy/(S+1))$ here is increasing up to $Y$.
We check on a mesh of $0.001$, taking the left endpoint
on the left and the right endpoint on the right, that
\[
 d>R(y)T_0(y)+e^{y-e_0-1}/(1-e^{y-e_0}).
\]
The final term bounds the negative part beyond $\ell+d$.
Hence $\Re G+d\Re F>0$. For $B$ the paired logarithmic
quotient is positive throughout, giving
$\Re F\ge 1-K_0m(y)/\sigma>0$.
We obtain $A(y)\ge c$. As $W=\pi B(y)(\ell-h-A)/\Re F$
is positive and $(-\sin z)_+\le z/4$ for $z>0$, the loss in
$I_n/M$ on this interval is bounded by
\[
 \frac{N^S}4\int_x^Y
  \frac{\max(y^{\sigma-1},y^{S-1})e^{y-Nc}}{1-K_0m(y)/\sigma}\,dy .
\]
We used here the decrease of $n^S e^{-nc}$ for $n\ge N$.

\emph{Step 4. Retaining the gain beyond $2y$ for $0<y\le x$.}
Since $(\sigma-1)/x-0.55>1/2$, pairing for $B$ gives
$\Re F\ge1$. As in Lemma~\ref{lem:tail28}, the upper bound is
\[
       \Re F\le F_+(y)=F_m+2(S-1)K_0 y^{\sigma-1}
                          +2M_F(e^y-1).
\]
This follows by integrating $B'(t)\le(s-1)K t^{s-2}$ over
the symmetric interval, using concavity of $t^{s-2}$ and then
the kernel difference for $t\ge2y$.

Write $P(t)=(\ell-h-t)B(t)$ and $k(v)=1/(e^v-1)$. We estimate
$\Re G-h\Re F$ by comparing with its value zero at the vertex.
On the paired interval the difference integrand is
\[
 [k(v)-k(y+v)]P(y+v)
           -[1+k(v)+k(y-v)]P(y-v).
\]
The quotient of the two positive kernel factors, second divided
by first, is $\sinh((y+v)/2)/\sinh((y-v)/2)$.
Put
\[
 \nu(y)=\left(0.55+\frac1{\Delta-y}+\frac y{12}-\frac a y\right)_+.
\]
Then
\[
 \frac{P(y+v)}{P(y-v)}
  \ge e^{-2v\nu(y)}
        \frac{\sinh((y+v)/2)}{\sinh((y-v)/2)} .
\]
To see this, subtract the bound $1/t+t/12$ for the logarithmic
derivative of $\sinh(t/2)$ from that for $\log P$. Upon averaging,
the two inverse hyperbolic tangent series in~\eqref{eq:tail32pair} now have
coefficients $s-2$ and $-1$. All terms beyond the first still
have nonnegative sum, since
$(x/(\Delta-x))^3\le a$. Thus the paired loss is at most
\[
 \int_0^y 2v\nu(y)
  \left(\frac1v+\frac1{y-v}+\frac y{12}\right)
                   L(y-v)^{s-1}\,dv
 \le 2\nu(y)L y^\sigma
    \left(\frac1{\sigma-1}+\frac{y^2}{12\sigma(\sigma+1)}\right).
\]
Here we used $1-e^{-2v\nu}\le2v\nu$ and
$k(v)\le1/v-1/2+v/12$.

For $t>2y$ we have
\[
 k(t-y)-k(t)\ge\frac{(e^y-1)e^{-t}}{(1-e^{-t})^2}.
\]
The only negative part lies beyond $\ell-h$ and its absolute
contribution is bounded above by
\[
 y\,\frac{e^x-1}{x}\frac{e^{-\Delta-1}}{(1-e^{x-\Delta})^2}
 <0.022y.
\]
On $2y\le t\le1$ we retain a positive contribution.
The inequality
$(t/(2\sinh(t/2)))^2\ge1-t^2/12$ follows by comparing
$2(\cosh t-1)/t^2$ with $1/(1-t^2/12)$ term by term.
Combining it with~\eqref{eq:tail32der}, $e^{-t/2}\ge1-t/2$,
$1/12+1/(24(\sigma+1))<0.1$, and
$\ell-h-t\ge(\ell-h)(1-t/\Delta)$ gives the lower bound
$y(\ell-h)K m_1(y)$, where
\[
 m_1(y)=\int_{\min(2y,1)}^1 t^{b-1}
  (1-t/2)(1-t/\Delta)(1-0.1t^2)\,dt .
\]
We use $\Re F(\Re U-h)=\Re G-h\Re F+\pi B W$ and divide
the positive and negative terms separately. We conclude
\begin{align}
 A(y)&\ge y\left(R_1(y)+\frac{(\ell-h)K m_1(y)}{F_+(y)}\right),\notag\\
 R_1(y)&=0.978-2\nu(y)L y^{\sigma-1}
      \left(\frac1{\sigma-1}+\frac{y^2}{12\sigma(\sigma+1)}\right)
       \ge R_1(x)>0.54 .
 \label{eq:tail32gain}
\end{align}
In particular $\Re U\ge h-0.46y$. Since
$\ell-y-\Re U=\ell-h-A(y)\le\ell-h-0.54y$ and $\Re F\ge1$,
the boundary identity for $W$ gives
\begin{equation}\label{eq:tail32W}
 0<W(y)\le\pi(\ell-h)K V(y)y^{s-1}
             \le\pi L(1-qy)y^{s-1}.
\end{equation}

\emph{Step 5. Possible negative sines.}
Set $t=ny$ and $z=\min(x,t/N)$, so $y\le z$. If
$\sin(nW(y))<0$, then $nW(y)\ge\pi$ and the first bound of
\eqref{eq:tail32W}, together with $V(y)\le1$, implies
$n(\ell-h)K y^{s-1}\ge1$. Consequently
\[
 nA(y)\ \ge\ tR_1(z)+\frac{m_1(z)}{z^a F_+(z)} .
\]
Indeed $m_1$ decreases while $F_+$ increases, and
$ny(\ell-h)K\ge y^{2-s}\ge z^{-a}$.
The second bound in~\eqref{eq:tail32W} gives
$nW(y)/\pi\le Q(t)=L t(1-qz)z^a$, since $q x(1+a)<a$.
Put $\omega(v)=\min(1/4,(1-1/v)_+)$ for $v>0$, with
$\omega(0)=0$. As in Lemma~\ref{lem:tail28},
$(-\sin v)_+\le v\omega(v/\pi)$. The total possible loss up
to $x$ in $I_n/M$ is therefore bounded by
\[
 \int_0^\infty
  \omega(Q(t))\max(t^{\sigma-1},t^{S-1})
   \exp\left(z-tR_1(z)-\frac{m_1(z)}{z^aF_+(z)}\right)\,dt .
\]
Extending the interval to infinity is harmless because the
majorant is nonnegative and integrable. The bound uses the
identity $n\pi\ell K y^{s-1}\,dy/M=t^{s-1}\,dt$.

\emph{Step 6. A reverse estimate for $0<y\le 3/N$.}
For these $y$ the comparison of Step 4 with $P=B$ has no
paired loss since $a/y\ge0.55+y/12$. Thus $\Re F\ge F_*$.
We give a bound for the increment of either $\Re F$ or $\Re G$.
For $P=B,H$ let respectively $(D',D'',M')=(K,K_0,M_F)$ or
$(\ell K,L,M_G)$. Write $r_0(y)=e^{-2y}(1-2y/e_0)$.
On $0\le t\le2y$ we have
\[
 D' r_0(y)t^{s-1}\le P(t)\le D't^{s-1},\qquad
 P'(t)\le D'(s-1)t^{s-2}.
\]
Indeed $V(t)\ge e^{-t}$ and $V$ decreases.
The paired integral at $y$ is at most
$2(s-1)D'y^{s-1}$ by the derivative bound and concavity,
as $P(y+v)\ge P(y-v)$ by~\eqref{eq:tail32pair}. Subtract
the vertex integral on this interval. Using $k(t)\ge1/t-1/2$,
we subtract at least
\[
 D' r_0(y)(1-y)(2y)^{s-1}/(s-1).
\]
The increment here is hence at most $J_1(y)D'' y^{1+a}$ with
\[
 J_1(y)=\left(2(1+b)-
               \frac{2^{a+1}}{1+b}r_0(y)(1-y)\right)_+.
\]

On $t\ge2y$, use the kernel upper bound from
Lemma~\ref{lem:tail22},
\[
 k(t-y)-k(t)\le (e^y-1)
   \frac{e^{-t}}{(1-e^{-t})^2}\left(1+\frac y{t-y}\right).
\]
In the part with multiplier one we have an upper bound
$M'$ for the full integral against $P_+$ after extracting
$e^y-1$. Remove the contribution on $[0,2y]$, which is at least
\[
 D' r_0(y)(1-y^2/3)(2y)^{s-2}/(s-2)
\]
by the hyperbolic sine bound of Step 4. The part with multiplier
$y/(t-y)$ contributes at most
\[
 D' y\int_{2y}^\infty\frac{t^{s-3}}{t-y}\,dt
 =D'y^{s-2}\int_2^\infty \frac{w^{s-3}}{w-1}\,dw
 \le D'y^{s-2} C_b ,
 \quad
 C_b=2^{b-1}\sum_{j=0}^{10}\frac{2^{-j}}{1-b+j}+2^{-9}.
\]
This follows by expanding $1/(w-1)$ in inverse powers of $w$,
using $s\le S$ and bounding the remaining geometric tail.
Define
\begin{align*}
 J_2(y)&=\left(C_b-\frac{2^a}b r_0(y)(1-y^2/3)\right)_+,\\
 L_0(D'',M';y)&=J_1(y)D''y^a+
            \bigl(M'+J_2(y)D''y^a\bigr)\frac{e^y-1}{y}.
\end{align*}
Combining both intervals bounds the increment by
$yL_0(D'',M';y)$. In particular
\[
 \Re F\le F_0(y)=F_m+y L_0(K_0,M_F;y),\qquad
 \Re G-G(1)\le y L_0(L,M_G;y).
\]
Because $\Re F\ge F_*$, we can drop $-h(\Re F-F_*)$
in bounding $\Re F(\Re U-h)$ from above. The term $\pi BW$
is at most $\pi^2 LK_0 y^{2+2a}$ by~\eqref{eq:tail32W}.
Consequently
\[
 \lambda(y)=1+L_0(L,M_G;y)+\pi^2 L K_0 y^{1+2a},
 \quad
 A(y)\le y\lambda(y),
\]
\[
 W(y)\ge\pi\ell K y^{s-1}\frac{e^{-y}}{F_0(y)}
       \left(1-\frac{h_0+y\lambda(y)}{e_0}\right).
\]
Here $F_0$ and $\lambda$ increase, and the last parenthesis
is positive throughout, as checked at the right endpoint.

\emph{Step 7. Final integrals.}
For $0<t=ny\le3$ put $v=t/N$. We have
$nW/\pi\le L t^{1+a}/N^a$.
Using $\sin w\ge w(1-w^2/6)$ for $w\ge0$, the positive part
of the integral $I_n/M$ is at least
\[
 \int_0^3 \min(t^{1+a},t^{1+b})
 \frac{e^{-t\lambda(v)-v}}{F_0(v)}
 \left(1-\frac{h_0+v\lambda(v)}{e_0}\right)
 \left(1-\frac{\pi^2 L^2 t^{2+2a}}{6N^{2a}}\right)_+dt .
\]
The following are strict lower bounds in the first numerical column
and strict upper bounds in the remaining columns.
\[
\begin{array}{c|r|rrr}
 \sigma &\text{positive}&\text{loss up to }x&
          \text{loss after }x&\text{circle}\\ \hline
 2.43857&0.058&0.033&0.007&0.006\\
 2.47&0.067&0.031&0.008&0.003\\
 2.52&0.082&0.028&0.010&0.001\\
 2.60&0.082&0.027&0.021&0.001
\end{array}
\]
For reproducibility \texttt{tail32.py} uses $128$-bit Arb
arithmetic. The lower integral has mesh $0.001$, taking the
minimum of powers at the left endpoint and the other factors
at the right. Step 3 uses right endpoints with mesh $0.001$.
Step 5 uses mesh $0.002$ through $40$, taking right endpoints
for all increasing factors, also for $z$ in the exponent, and
the left endpoint for the multiplier $t$ of $R_1(z)$. The
polynomial multiplying $t^{b-1}$ in $m_1$ is integrated
monomial by monomial. The omitted tail is at most
$40^2 e^{x-0.54(40)}/(4(0.54-2/40))$ by the tangent to
$\log t$ at $40$. Each lower bound exceeds the sum of the
corresponding three upper bounds. Equation~\eqref{eq:hiintegral}
therefore proves $b_n<0$.
\end{proof}

\subsection{The sharp threshold and stability in degree five}
\label{sec:sharp411}
\begin{theorem}[Threshold after degree three]\label{th:sharp4}
For any finite list of real parameters $0<\alpha_i<1$ with
$s=\sum_i(1-\alpha_i)\ge s_5$, one has $b_n<0$ for every $n\ge4$.
The threshold is optimal for every collection of degrees contained
in $\{4,5,\ldots\}$ and containing $5$. In particular a mean at
most $1/2$ suffices in length at least five.
\end{theorem}
\begin{proof}
At and above $14/5$, apply Theorem~\ref{th:twelve28}. On
$[s_5,14/5]$ the same theorem treats $4\le n\le14$.
Theorem~\ref{th:finite31} treats $15\le n\le31$, and
Lemma~\ref{lem:tail32} starts at the very next integer, since
$2.43857<s_5$. This includes the lower endpoint. If a uniform
threshold $v<s_5$ worked for such a collection, choose
$\max(1,v)<s<s_5$. Proposition~\ref{prop:fifth} supplies a list
of that excess with $b_5>0$, a contradiction. For the mean
assertion, $s=d(1-\overline\alpha)\ge d/2\ge5/2>s_5$.
\end{proof}

Where lengths vary, small coefficients can come from the factor
$\tau=a_1h_1$. Remove it, sort the deficits in decreasing order
and pad with zeros. Put
\[
 \mathcal K=\left\{(s,\delta):s_5\le s\le14/5,\quad
  1\ge\delta_1\ge\delta_2\ge\cdots\ge0,\quad
  \sum_i\delta_i\le s\right\},\qquad a=s-\sum_i\delta_i .
\]
Use coordinatewise convergence, including $s$. The difference $a$
records mass carried by deficits converging individually to zero.

\begin{theorem}[Limiting equality and stability]\label{th:stability11}
For fixed $n\ge4$, $\mathcal B_n=-C^{1-n}b_n/\tau$ extends
continuously to $\mathcal K$. For $n\ne5$ its minimum there is
strictly positive. For $n=5$ there are constants $c_1,c_2>0$ with
\[
 c_1\mathcal D\le\mathcal B_5\le c_2\mathcal D,\qquad
 \mathcal D=(s-s_5)+(1-\delta_1)+\sum_{i\ge2}\delta_i^2 .
\]
The sole equality $\mathcal B_n=0$ occurs in degree five at
$(s_5,1,0,0,\ldots)$, where $a=s_5-1$.
\end{theorem}
\begin{proof}
\emph{Step 1. Compactness and approximation.}
The partial sum inequalities are closed in the compact product.
Every point can be approximated at fixed $s$. Keep the first $j$
positive entries, or all if fewer, truncating each at $1-1/j$
for $j\ge2$. Split any missing mass into finitely many equal positive
pieces at most $1/j$ and sort again. At a fixed index, a positive
limiting entry eventually exceeds the inserted pieces, and an
entry whose target is zero tends to zero. Set $p_1=s$ and
$p_l=\sum_i\delta_i^l$ for $l\ge2$. The latter are continuous since
\[
 \sum_{i>j}\delta_i^l\le\delta_{j+1}\sum_{i>j}\delta_i
    \le (14/5)^2/(j+1).
\]

\emph{Step 2. Extension without singular quotients.}
Put
\[
 \mathcal P(z)=e^{-az}\prod_i(1-\delta_i z)
     =e^{-sz}\prod_i e^{\delta_i z}(1-\delta_i z).
\]
The second product depends continuously on the point of
$\mathcal K$, locally uniformly in $z$. Indeed, for $|z|\le R$
the factors in the tail differ from one by at most
$C_R\delta_i^2$ by Taylor's formula. Apply Step 1 and then
Cauchy's formula for the derivative. Thus $a_1=\mathcal P(1)$
and $\tau=-\mathcal P'(1)$ extend continuously. Define
\[
 u=\begin{cases}
 \displaystyle\left(a+\sum_i\frac{\delta_i}{1-\delta_i}\right)^{-1},
       &\delta_1<1,\\
 0,&\delta_1=1 .
 \end{cases}
\]
Below $1$ the denominator is $s+\sum_i\delta_i^2/(1-\delta_i)$
with locally uniform tail. At $1$ use
$0\le u\le(1-\delta_1)/\delta_1$. We have $a_1=\tau u$
by logarithmic differentiation and continuity.

For $j\ge1$ put
\[
 Z_j=\prod_{k=2}^j\mathcal P(1/k),\qquad
 L_j=\sum_{k=2}^j\sum_{l\ge1} p_l k^{-l-1},\qquad
 W(x)=\frac{\sum_{j\ge1}Z_j(1+u L_j)x^j}
             {1+a_1\sum_{j\ge1}Z_jx^j}.
\]
On finite lists $a_j=a_1 Z_j$ and $h_j=h_1+L_j$ by the geometric
series. Hence $W=G/(\tau F)$. Every coefficient is continuous
since $p_l\le14/5$. Lagrange inversion now gives
\[
 \mathcal B_n=[x^{n-1}]\sum_{v=1}^{n-1}
                \frac{(-n\tau)^{v-1}}{v!}\,W(x)^v .
\]
If $\tau=0$ there are at least two entries equal to one, since
a single such entry gives a simple zero of $\mathcal P$.
Then $u=a_1=0$ and $\mathcal B_n=Z_{n-1}>0$.

\emph{Step 3. Uniformity of strict inequalities.}
For $n\ge32$ the four rows of the final table of
Lemma~\ref{lem:tail32} give $I_n-\pi|E_n|\ge0.01 M$. With
$C\rho=e^h$ and $\ell K/\tau\ge1/\Gamma(s)$, the contour identity
used there yields on finite lists
\[
 \mathcal B_n\ge
   \frac{0.01e^{-nh}}{n^s}\frac{\ell K}{\tau}
   \ge \frac{0.01e^{-0.390n}}{2n^{14/5}},
\]
using log convexity of $\Gamma$ between $2$ and $3$.
For $4\le n\le31$ use the finite covers of
Theorems~\ref{th:twelve28} and~\ref{th:finite31}, including
Proposition~\ref{prop:earlythree} for degree five from $5/2$.
The normalized recurrence tests give strictly positive lower
endpoints for $\mathcal B_n$. Where a test instead bounds
$-C^{1-n}b_n$ below, divide its strict lower bound by $0.238$,
an upper bound on $\tau$. Taking the minimum of finitely many
positive bounds works for all finite lists except for the
degree-five boxes assigned to Lemma~\ref{lem:corner-five}.
For $n\ne5$ pass directly to the limit by Step 2.

\emph{Step 4. The exceptional corner.}
For finite lists with $s\le5/2$, $\epsilon=1-\delta_1\le1/50$
and $P_0=\sum_{i\ge2}\delta_i^2\le1/50$, write $R=\tau\mathcal B_5$.
The derivative boxes of Lemma~\ref{lem:corner-five} give uniform
positive lower bounds for both partial derivatives of $R$ in
$\epsilon,P_0$ along the two integration segments. They also give
finite upper bounds since all variables in those formulas range
over bounded intervals with nonsingular expressions.
Thus $R-R(0,0)$ is bounded above and below by positive constant
multiples of $\epsilon+P_0$. Furthermore
\[
 R(0,0)=-\tfrac1{24}e^{-25(s-1)/12}P(e^{-(s-1)/12}),
 \quad
 \left.\frac{d}{ds}R(0,0)\right|_{s=s_5}
 =e^{-25(s_5-1)/12}w_*P'(w_*)/288>0 ,
\]
where $P$ is the polynomial in Proposition~\ref{prop:fifth}.
The quotient by $s-s_5$ extends positively and continuously to
$[s_5,5/2]$. Finally $\tau=C_1(\delta_1+\epsilon L_1)$ in the
notation of the corner lemma, with $C_1$ bounded away from zero
and $\delta_1\ge0.98$. Division therefore gives both bounds for
$\mathcal B_5$. Outside the corner $\mathcal D$ is bounded below
by $\min(1/50,5/2-s_5)>0$ and above by a fixed constant.
Use Step 3 and the boundedness from Step 2 there. Both inequalities
extend by density since $\mathcal D$ is continuous.
\end{proof}

In particular, on any sequence in this band the normalized
fifth coefficient tends to zero exactly when $s\to s_5$,
$\delta_1\to1$ and $\delta_2\to0$. Indeed
$\delta_2^2\le\sum_{i\ge2}\delta_i^2\le(14/5)\delta_2$.
The number of positive entries must then diverge because their
sum after the first tends to $s_5-1>0$.

\subsection{A sharp boundary for the exceptional cubic sign}
\begin{proposition}[Two complementary pairs]\label{ex:real-limit}
For the list $(a,1-a,b,1-b)$ put $u=a(1-a)$, $v=b(1-b)$.
Interchange the pairs so that $0<v\le u\le1/4$, and let $t=v/u$.
The polynomial
\[
 P_t(w)=326t^2 w^3-168t(1+t)w^2+
          \big(22(1+t)^2+12t\big)w-4(1+t)
\]
has a unique root $w_t$ in $(0,1/4)$. The sign of $b_3$ is the
sign of $u-w_t$, with equality included.
\end{proposition}
\begin{proof}
Put $p=u+v$ and $q_0=uv$. The first two coefficients and harmonic
multipliers are
\[
 \begin{aligned}
 a_1&=q_0,& h_1&=p/q_0-4,\\
 a_2&=q_0(4+2p+q_0)/16,&
 h_2&=h_1+3/(2+u)+3/(2+v)-2 .
 \end{aligned}
\]
Insert these in the inverse recurrence of Example~\ref{ex:quadintro}.
The two fractions with denominators $2+u$ and $2+v$ combine against
$4+2p+q_0=(2+u)(2+v)$. Thus
\begin{align*}
 16 b_3/C^2
 &=24(p-4q_0)^2+16q_0(p-4q_0)\\
 &\quad -(4+2p+q_0)(p-6q_0)-3q_0(4+p)\\
 &=22p^2-168pq_0+326q_0^2-4p+12q_0=uP_t(u).
\end{align*}
We have $P_t(0)<0$, $P_t(1/4)=3/2-t/2+3t^2/32>0$ and
\[
 P_t''(w)=1956t^2w-336t(1+t)\le t(153t-336)<0 .
\]
Strict concavity and the endpoint values prove the claim.
\end{proof}

For example $a=b=1/20$ gives
$b_3/C^2=-2415682477/204800000000$, while four halves give
$b_3>0$. Both lists have $s=2$. At the intervening root the cubic
coefficient vanishes. Consequently the arithmetic sign rule in
rank four requires more than complement symmetry. In fact, in
every fixed length $d>4$ the sign can also vary when the restriction
on the mean is removed. Append $d-4$ parameters tending to $1$
to each of these two lists. Their factors in $a_1,a_2$ tend to
one and their summands in $h_1,h_2$ tend to zero. Continuity preserves
the two strict signs near these limits.

\section{The negative endpoint and sharp conditions for products}\label{sec:mix}

We return to the second inverse germ in \cite[Remark 1.7]{KR}.
The moment measure provides a real path from the germ at zero to this
germ. Its first negative moment also gives an obstruction to increasing
the powers in a product of normalized coordinates. Throughout this section
we use the beta products in Theorem~\ref{th:real-direct} and the original
rank-one case. In particular the argument applies to every integer tuple
in Theorem~\ref{thm:pick}. Put $H(x)=CQ(x)/x=e^{U(x)}$, so that $H(0)=1$.

\begin{proposition}[The full negative axis]\label{prop:negative-end}
Let $a=\min_j\alpha_j$, let $m$ be its multiplicity, and write
$L_a=\exp(-\pi\cot(\pi a))$. Then
\begin{equation}\label{eq:revlimit}
 \int_{(0,1)}\frac{d\mu_Q(t)}t=L_a,\qquad
 H(-R)\sim C L_a/R\quad(R\to+\infty).
\end{equation}
More precisely,
\[
 \log\frac{L_a}{-Q(-R)}
   =\frac{(m-1)\pi^2}{\sin^2(\pi a)\log R}
      +O((\log R)^{-2}).
\]
When $m=1$ the remainder is $O(R^{-\delta})$ for some $\delta>0$.
\end{proposition}
\begin{proof}
The integer-tuple endpoint is also given by the continuation formulas
of \cite[Lemma 4.1]{KR}. We derive it on the negative axis for the
real parameters, keeping track of repetitions. For $f$ the density
of $Y$, the function $g(y)=e^{ay}f(y)$ is the convolution on the
positive half-line of
\[
 g_j(y)=\frac{e^{-(\alpha_j-a)y}(1-e^{-y})^{-\alpha_j}}
                  {\Gamma(\alpha_j)\Gamma(1-\alpha_j)}.
\]
If $\alpha_j=a$, split $g_j$ into the constant
$k_a=1/(\Gamma(a)\Gamma(1-a))$ and a positive remainder. All remaining
factors are integrable near zero and decay exponentially at infinity.
A convolution of finitely many such integrable factors also decays
exponentially. Indeed, at least one variable exceeds $y/d$, where
$d$ is the number of factors, and we may bound that factor by its
supremum there and integrate the others over the full half-line.
For $j\ge1$ constant factors the convolution of $j$ copies of $1$
equals $y^{j-1}/(j-1)!$. Convolving this polynomial on the half-line
with an exponentially decreasing remainder $h$ gives
\[
 \int_0^y \frac{(y-v)^{j-1}}{(j-1)!}h(v)\,dv
 =\int_0^\infty \frac{(y-v)^{j-1}}{(j-1)!}h(v)\,dv+O(e^{-\delta y})
\]
for some $\delta>0$. Expanding all choices of constant factors gives
$g(y)=P(y)+O(e^{-\delta y})$ at infinity, with $P$ of degree $m-1$
and leading coefficient
$k_a^m\prod_{\alpha_j>a}\int_0^\infty g_j(v)\,dv\,/(m-1)!$.

Put $u=\log R$ and $K_a(v)=e^{-av}/(1+e^{-v})$. Formula
\eqref{eq:earlybeta} yields the exact cancellation
\begin{equation}\label{eq:revratio}
 -\log(-Q(-R))=
 \frac{\int_{-u}^{\infty}vK_a(v)g(u+v)\,dv}
      {\int_{-u}^{\infty}K_a(v)g(u+v)\,dv}.
\end{equation}
In both integrals we can replace $g$ by $P$ and extend the lower
limit to $-\infty$ with an exponentially small error in $u$.
On $v\ge-u/2$ use the exponential remainder. On $-u<v<-u/2$
use $K_a(v)\le e^{(1-a)v}$ and
$\int_0^{u/2}g(y)\,dy=O(1+u^m)$. The added polynomial tail has the
same type of bound. Put $I_j=\int_{\mathbb R}v^j K_a(v)\,dv$.
The substitution $w=e^v$ gives
\[
 I_0=\int_0^\infty\frac{w^{-a}}{1+w}\,dw
 =\frac{\pi}{\sin(\pi a)},\qquad
 I_1=-\partial_a I_0,\qquad I_2=\partial_a^2 I_0.
\]
All derivatives used here have integrable exponential majorants on
compact subintervals of $0<a<1$. Expanding $P(u+v)/P(u)$ in powers
of $v$ replaces the quotient in \eqref{eq:revratio} by
\[
 \frac{I_1}{I_0}+\frac{m-1}{u}
  \left(\frac{I_2}{I_0}-\frac{I_1^2}{I_0^2}\right)+O(u^{-2})
 =\pi\cot(\pi a)+\frac{(m-1)\pi^2}{u\sin^2(\pi a)}+O(u^{-2}).
\]
For $m=1$, $P$ is constant and only the exponential errors occur.
Finally $-Q(-R)=\int R(1+Rt)^{-1}\,d\mu_Q(t)$ increases to the
negative moment by monotone convergence. This gives \eqref{eq:revlimit}.
\end{proof}

\begin{corollary}[Identification of the two inverse germs]\label{cor:KR-germs}
For an integer tuple of rank at least four put $M=\max_i N_i$ and
$L=\exp(-\pi\cot(\pi/M))$. The inverse germ at zero continues along
$(-L,\rho)$ and agrees near $-L$, on its real side, with the inverse
at infinity of \cite[Remark 1.7]{KR}. In particular $-L$ is a singular
point of this continuation. If $M$ occurs $m\ge2$ times, then as
$q\downarrow-L$ through real values,
\[
 \log(-CZ(q))=
 \frac{(m-1)\pi^2 L}{\sin^2(\pi/M)(q+L)}+O(1).
\]
\end{corollary}
\begin{proof}
The smallest fraction is $1/M$ with the stated multiplicity.
Corollary~\ref{cor:earlyunivalence} and
Proposition~\ref{prop:negative-end} give a strictly increasing
bijection from $(-\infty,1)$ onto $(-L,\rho)$. Its inverse is
holomorphic on the image of $\Re x<1$ and equals $CZ$ near zero.
For $q$ real and close to $-L$ the negative real solution tends to
$-\infty$. Uniqueness on that ray identifies the local inverse from
infinity with the continued germ, after undoing the scale $C$.
The identity theorem gives agreement on the overlap component
meeting the ray. This realizes the continuation along the full open
segment proposed in \cite[p.~202]{KR} after Conjecture~1.10.
Divergence precludes holomorphic extension at $-L$.
Appendix~\ref{app:negative} constructs the branch near this endpoint
directly and specifies the sector of validity in each multiplicity
case.
For $m\ge2$ let $A=(m-1)\pi^2/\sin^2(\pi/M)$. The previous expansion
gives $q+L=LA/u+O(u^{-2})$, where $u=\log(-CZ(q))$.
Multiplying by $u$ and using $u^{-1}=O(q+L)$ proves the formula.
\end{proof}

\subsection{Real powers, dilations and signed quotients}
For $1\le j\le k$ choose any of the admissible functions $H_j$
above, with constants $C_j,L_{a_j}$ and logarithm $U_j$.
For real $\lambda_j$ and $0<r_j\le1$ put
\[
 W=\sum_j\lambda_j,\qquad
 H_{\boldsymbol\lambda}(x)=
 \exp\left(\sum_j\lambda_j U_j(r_jx)\right),\qquad
 K=\prod_j(C_jL_{a_j}/r_j)^{\lambda_j}.
\]
Let $v_j(s)=\pi^{-1}\Im U_j(r_js+i0)$ for $s>1$, taking this
to be zero if $r_js<1$. Values at the finitely many endpoints are
immaterial. A Hausdorff series here means a generating function
$\int_{[0,1]}(1-tx)^{-1}\,d\nu(t)$ of a finite positive measure.

\begin{theorem}[Sharp product criterion]\label{th:mix-cone}
For these data the following three conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $H_{\boldsymbol\lambda}$ is a Hausdorff series.
\item $0\le\sum_j\lambda_j v_j(s)\le1$ for almost every $s>1$.
\item $(1-H_{\boldsymbol\lambda}^{-1})/x$ is a Hausdorff series.
\end{enumerate}
They imply $0\le W\le1$. For nonnegative weights the sole condition
is $W\le1$. If (i) holds, the measures in (i) and (iii) have masses
at zero equal respectively to $K\,\mathbf1_{\{W=0\}}$ and
$K^{-1}\mathbf1_{\{W=1\}}$. For nonnegative weights with $W>0$,
both measures have strictly positive densities on
$(0,\max_{\lambda_j>0}r_j)$.
\end{theorem}
\begin{proof}
Write $J=H_{\boldsymbol\lambda}$ and $V=\sum_j\lambda_j U_j(r_jx)$.
A Hausdorff series has nonnegative imaginary part in the upper
half-plane, as does its product with $x$. This follows by taking
imaginary parts under the integral. In (i) this applies to $J$.
In (iii) it applies to $1-J^{-1}$, whose imaginary part is
$\Im J/|J|^2$. In either case $\Im J\ge0$. Since $V$ is the logarithm
real near $x=0$ on the real axis, continuity gives
$0\le\Im V\le\pi$ in the upper half-plane. Indeed $\sin(\Im V)\ge0$
and the connected range must be in the component containing $0$ in
its closure near that point, with the nonnegative branch when the
function is nonconstant. Taking boundary limits gives (ii).

Conversely each $\Im U_j(r_jx)$ is bounded between $0$ and $\pi$,
by the Pick property of $H_j$ and the logarithm chosen at zero.
Thus $\Im V$ is bounded harmonic with the indicated boundary values
on $(1,\infty)$ and zero elsewhere. Its Poisson integral under (ii)
satisfies
\[
 0\le\Im V(x)\le\int_1^\infty
       \frac{\Im x}{|s-x|^2}\,ds
   =\pi-\arg(x-1)<\pi-\arg x .
\]
It follows that $xJ(x)$ and $1-J(x)^{-1}$ are Pick functions,
where constants with zero imaginary part are allowed. Both vanish
at zero and extend with real values across $(-\infty,1)$.
The subtracted Herglotz formula \eqref{eq:earlyHaus} applied to
each function proves (i) and (iii). This is the Pick correspondence
of \cite{LP} in the present normalization.

By \eqref{eq:revlimit}, $J(-R)\sim K R^{-W}$. A probability
measure on $[0,1]$ gives
$(1+R)^{-1}\le J(-R)\le1$, hence $0\le W\le1$. The constant terms
in the two integral representations at $R=\infty$ are the limits of
$J(-R)$ and $(J(-R)^{-1}-1)/R$, giving the two atoms. If all weights
are nonnegative and $W\le1$, (ii) follows from $0\le v_j\le1$.
At every interior point of a cut, apart from the finitely many
thresholds, each active phase is strictly between $0$ and $1$.
Consequently the sum lies strictly between these values wherever at
least one active cut is present. The inversion formula gives the
densities at $t$ as $\Im J(1/t+i0)/(\pi t)$ and
$\Im J(1/t+i0)/(\pi|J(1/t+i0)|^2)$, respectively.
\end{proof}

For a single map, $e^{\lambda U}$ therefore has a Hausdorff
representation exactly for $0\le\lambda\le1$. The strict moment
minor argument of Corollary~\ref{cor:earlyminors} applies to both
series in Theorem~\ref{th:mix-cone} for nonnegative weights with
$0<W\le1$. In particular, $[x^j]e^{-\lambda U(x)}<0$ for every
$j\ge1$ and $0<\lambda\le1$. A further application of inversion gives
a family of inequalities indexed by real exponents.

\begin{corollary}\label{cor:mixedinversion}
Let $Y$ invert $xJ(x)$, where $J=H_{\boldsymbol\lambda}$ with
nonnegative weights and $W>0$. For $n\ge1$ and real $v$ with
$|n+v|W\le1$, the coefficient $[y^n](Y(y)/y)^v$ has the sign
of $-v$, including zero for $v=0$.
\end{corollary}
\begin{proof}
Put $w=n+v$. The Lagrange formula applied to $J(Y)^{-v}$ gives
\[
 [y^n](Y(y)/y)^v
 =-\frac vn[x^{n-1}](\log J)'J^{-w}
 =\frac{v}{w}[x^n]J^{-w}\qquad(w\ne0).
\]
When $w>0$ use (iii) with weights $w\lambda_j$.
When $w<0$ use (i) with weights $-w\lambda_j$.
The densities give strict signs. For $w=0$ the first expression is
$-v[x^n]\log J$. Each $U_j$ has strictly positive coefficients in
positive degree by the positive boundary phase and the subtracted
Herglotz formula, so this covers the remaining case.
\end{proof}

\section{A convolution principle without restrictions on the real list}\label{sec:logodds}

We now remove the restriction on the first two entries in
Theorem~\ref{th:real-direct}. The choice of variable is essential.
For example, a one-factor density behaves like $y^{-\alpha}$ at
zero and is not log-concave there. Write
\[
 u(w)=\log(1+e^w),\quad w(y)=\log(e^y-1),\quad
 P_f(w)=e^w f(u(w)),\qquad -\infty<w<\infty.
\]
The function $P_f$ is a reweighted profile. In particular, the
Jacobian of the substitution $y=u(w)$ is $e^w/(1+e^w)$.

\begin{theorem}[Multiplicative closure and the direct coordinate]\label{th:all-real}
Let $Y$ have a positive density $f$ on $(0,\infty)$ and finite mean.
Assume that $P_f$ is log-concave. Define $T=e^{-Y}$, and define
$F,G,U,Q$ from the expectation formulas of
Proposition~\ref{pr:general-law}. Then $Q(x)/x$ is a Hausdorff series
of total mass $e^{-\mathbb E Y}$, with strictly positive continuous
density on $(0,1)$. Its only possible atom is the one at zero
specified in Proposition~\ref{pr:general-law}.

If the profiles of independent summands are log-concave and
nondecreasing, the profile of the sum has both properties.
In particular, for \emph{every} finite list $0<\alpha_i<1$,
Theorem~\ref{thm:pick}, Corollaries~\ref{cor:earlyunivalence}
and~\ref{cor:earlyminors}, and the real-list statements of
Section~\ref{sec:mix} hold without a condition on $s$ or the
two smallest entries.
\end{theorem}

\begin{proof}
\emph{Step 1. The convolution in the new coordinates.}
Let $X=e^w$. In the convolution of two densities at $y=u(w)$,
put
\[
 e^v-1=X\frac{e^z}{1+e^z},\qquad 0<v<y.
\]
Then $z$ runs over the real line. Since
$e^{y-v}-1=(X-(e^v-1))/e^v$, the two arguments are
\[
 w_1=w+z-\log(1+e^z),\qquad
 w_2=w-\log(1+e^z+e^{w+z}).
\]
Differentiating the substitution gives
\[
 \frac{dv}{dz}
 =\frac{e^{w+z}}{(1+e^z)(1+e^z+e^{w+z})}
 =e^{w_1+w_2-w}.
\]
Consequently the weight in $P_f$ absorbs the entire Jacobian,
\begin{equation}\label{eq:softconv}
 P_{f_1*f_2}(w)=
 \int_{\mathbb R} P_{f_1}(w_1)P_{f_2}(w_2)\,dz .
\end{equation}
Each $w_i$ is jointly concave in $(w,z)$ and increasing in $w$.
For the concavity, the second derivative of a log-sum of exponentials
of affine functions along a line is the variance of their slopes
with weights proportional to the exponentials. For monotonicity, the
two partial derivatives in $w$ are $1$ and
$(1+e^z)/(1+e^z+e^{w+z})$. Composing an increasing concave function
with a concave argument preserves concavity. Apply this to
$\log P_{f_i}$ and add. The integrand in \eqref{eq:softconv} is thus
log-concave and nondecreasing in $w$. Its integral is finite at each
$w$, since the densities are bounded on compact subintervals of
$(0,\infty)$ and on each half of $0<v<y$ one factor is bounded
and the other integrable. Pr\'ekopa's marginal theorem
\cite[Theorem 3.3]{SW} gives log-concavity of the integral, and
pointwise comparison gives monotonicity. Iteration proves closure.

\emph{Step 2. The cut in the new coordinates.}
Let $h(w)=f(u(w))=e^{-w}P_f(w)$. Its logarithm is concave even
when $P_f$ is not assumed monotone. In particular $f$ is locally
Lipschitz on the positive half-line. At the cut point
$x=1+e^w=e^{u(w)}$, substitute $y=u(z)$ in the two integrals
preceding \eqref{eq:earlytrace}. The kernel times the differential is
\[
 \frac{1}{1-(1+e^w)/(1+e^z)}\frac{e^z}{1+e^z}\,dz
 =\frac{dz}{1-e^{w-z}}.
\]
With $v=z-w$ and $k(v)=(1-e^{-v})^{-1}$, this yields
\begin{align}
 A&=\operatorname{PV}\int_{\mathbb R}k(v)h(w+v)\,dv,\notag\\
 B&=\int_{\mathbb R}(u(w+v)-u(w))k(v)h(w+v)\,dv .
 \label{eq:softAB}
\end{align}
The principal value is unchanged because the two deleted intervals
in the new variable have lengths $\epsilon/u'(w)+O(\epsilon^2)$.
Their ratio tends to one, so the pole adds no finite correction.
Since $0<u'<1$, the product in the second line is positive and
\[
 0<B<B_0=\int_{\mathbb R}v k(v)h(w+v)\,dv .
\]
To see finiteness at $+\infty$, use $u(z)\sim z$, $u'(z)\to1$
and the finite mean. At $-\infty$, concavity and
$\int_{-\infty}^0 P_f(z)\,dz<\infty$ imply
$P_f(z)=O(e^{\epsilon z})$ for some $\epsilon>0$.
Indeed one can take any positive secant slope of $\log P_f$
between two negative points and extend the line to the left.
Such a slope must exist by integrability. Since $k(v)=O(e^v)$
there, the asserted moment is finite.

\emph{Step 3. A sharp comparison before the contraction by $u$.}
Choose $b\in(0,1)$ by $A=\pi h(w)\cot(\pi b)$. Set
$g(v)=h(w)e^{-bv}$. The two integrals of $k(v)g(v)$, without and
with the factor $v$, are $A$ in principal value and
$\pi^2 h(w)\csc^2(\pi b)$, as computed in
Lemma~\ref{lem:earlycomparison}. The integrable difference
$k(v)(h(w+v)-g(v))$ has integral zero. Its sign is the sign of
\[
 \frac{\log h(w+v)-\log h(w)}v+b ,
\]
a nonincreasing function. If the difference is nonzero, multiply
by $v-v_0$, where $v_0$ separates its two signs, and integrate.
If it vanishes, the first moments agree. Thus in both cases
\[
 B<B_0\le\pi^2h(w)\csc^2(\pi b)
       =\frac{A^2+\pi^2h(w)^2}{h(w)}.
\]
The strict inequality in the first step covers affine $\log h$
as well. Formula~\eqref{eq:earlytrace} gives the open phase interval
$(0,\pi)$. The argument of Proposition~\ref{pr:general-law} now
applies. More explicitly, the normal bound at $1$ uses the finite
mean, the term at infinity vanishes by dominated convergence, and
the subtracted representation \eqref{eq:earlyHaus} followed by
inversion gives the stated measure. The limit at negative infinity
gives the same atom as there.

\emph{Step 4. Application to the beta laws.}
The one-factor density is $c_\alpha(e^y-1)^{-\alpha}$.
Its profile is $c_\alpha e^{(1-\alpha)w}$, increasing and
log-concave for every $0<\alpha<1$. Step~1 applies in any order.
The divergence of $\mathbb E[1/T]$ excludes a mass at zero.
The two difference rules and the two corollaries now follow from
the same kernel and determinant formulas as in Section~\ref{sec:pick}.
The proof of Proposition~\ref{prop:negative-end} uses only the
explicit beta densities and the Hausdorff representation.
The remaining assertions of Section~\ref{sec:mix} then follow
without changing their proofs.
\end{proof}

\begin{corollary}[Different denominator parameters]\label{cor:betageneral}
Let $0<a_i\le1\le b_i, \ a_i<b_i$, and set
\[
 A_j=\prod_i\frac{(a_i)_j}{(b_i)_j},\qquad
 H_j=\sum_i\sum_{k=0}^{j-1}
 \left(\frac1{k+a_i}-\frac1{k+b_i}\right),\qquad
 E=\sum_i(\psi(b_i)-\psi(a_i)).
\]
Define the coordinate by
\[
 Q_0(x)=x\exp\left(-E+
 \frac{\sum_{j\ge0} A_jH_jx^j}{\sum_{j\ge0} A_jx^j}\right).
\]
Then $Q_0/x$ has a strictly positive Hausdorff density with
no endpoint atoms. Both difference rules, univalence on $\Re x<1$
and positivity of every minor in Corollary~\ref{cor:earlyminors}
hold for $Q_0$.
\end{corollary}
\begin{proof}
For $T_i$ of beta parameters $(a_i,b_i-a_i)$ the density of
$-\log T_i$, up to its positive normalizing factor, is
$e^{-a_i y}(1-e^{-y})^{b_i-a_i-1}$. Its profile is
\[
 e^{(b_i-a_i)w}(1+e^w)^{1-b_i}.
\]

Its logarithm has derivative
$1-a_i+(b_i-1)/(1+e^w)\ge0$ and second derivative
$-(b_i-1)e^w/(1+e^w)^2\le0$. The beta integral for the product
gives the moments $A_j$, and logarithmic differentiation gives
$A_j(H_j-E)$ as the derivative of the Mellin transform at $j$.
This identifies the coordinate. Theorem~\ref{th:all-real} applies,
and $a_i\le1$ implies $\mathbb E[T_i^{-1}]=\infty$, excluding
an atom at zero.
\end{proof}

\subsection{The phase of the period and its logarithmic derivative}

\begin{theorem}\label{th:periodphase}
In Corollary~\ref{cor:betageneral}, put $F(x)=\sum A_jx^j$,
$a=\min a_i$ and $s_0=\sum(b_i-a_i)$. There is a positive measure
$\omega$ on $(0,1]$ of mass $a$ with
$\omega(\{1\})=(1-s_0)_+$ such that
\begin{equation}\label{eq:logFomega}
 \log F(x)=\int_{(0,1]}\log\frac1{1-tx}\,d\omega(t),\qquad
 1+\theta\log F(x)=1-a+\int_{(0,1]}\frac{d\omega(t)}{1-tx}.
\end{equation}
In particular $xF(x)$ is universally starlike. Its Euler logarithmic
derivative has a probability measure with explicitly known endpoint
masses.
\end{theorem}
\begin{proof}
At $x=1+e^w$ set $\beta(w)=\arg F(x+i0)/\pi$ in $(0,1)$.
By the boundary integral in \eqref{eq:softAB},
\[
 \pi\cot(\pi\beta(w))
 =\operatorname{PV}\int_{\mathbb R}
 k(v)\frac{h(w+v)}{h(w)}\,dv .
\]
For $v>0$ the quotient decreases weakly in $w$ by concavity of
$\log h$. For $v<0$ it increases weakly and $k(v)$ is negative.
Subtracting the formulas for two values of $w$ cancels the pole,
so the displayed quantity is nonincreasing. Hence $\beta$ is
nondecreasing, and it is continuous by the localized boundary
formula. There is a finite measure on $(0,1]$ with
\[
 \omega([(1+e^w)^{-1},1])=\beta(w).
\]
Specifically take the image of $d\beta$ under $w\mapsto(1+e^w)^{-1}$
and add mass $\beta(-\infty)$ at one. This measure has no interior
atoms.

Both sides of the first formula in \eqref{eq:logFomega} are analytic
on the slit plane, with logarithms chosen to vanish at zero.
For the right side this follows by uniform bounds on compact subsets.
The imaginary parts in the upper half-plane are bounded by $\pi$.
At a real $x>1$ the boundary imaginary part of the integral equals
$\pi\omega((1/x,1])$ by bounded convergence. This matches that of
$\log F$, and on $x<1$ the two are zero. Uniqueness of bounded
harmonic extensions gives the equality of the imaginary parts.
The remaining real constant vanishes at zero.

For $0<c<a$ we have $(1+RT)^{-1}\le R^{-c}T^{-c}$ and the negative
moment of order $c$ is finite. Conversely, if $a_i=a$, then
$F(-R)\ge\frac12\Pr(T_i\le1/R)\ge c_0R^{-a}$ for $R\ge2$ and
some $c_0>0$, by integrating the beta density. Therefore
\[
 \lim_{R\to\infty}\frac{-\log F(-R)}{\log R}=a.
\]
In the integral for this limit the ratio
$\log(1+tR)/\log R$ is bounded uniformly for $R\ge2$ and tends to
one for each $t>0$. This proves the mass statement. Similarly the
limit of $\log F(x)/\log(1/(1-x))$ as $x\uparrow1$ equals
$\omega(\{1\})$ by dominated convergence. The gamma ratios give
$A_j\asymp j^{-s_0}$. When $s_0<1$ compare with the coefficients
of $(1-x)^{s_0-1}$, when $s_0=1$ compare with
$\log(1/(1-x))$, and when $s_0>1$ use convergence. The limit is
$(1-s_0)_+$ in all cases. Finally differentiate under the integral
and write $tx/(1-tx)=(1-tx)^{-1}-1$. The probability representation
of the Euler logarithmic derivative is the universal starlikeness
criterion of Ruscheweyh, Salinas and Sugawa
\cite[Theorems 1.1 and 1.5]{RSS}. Here universal starlikeness means
univalence with image starlike about the origin on each open disc
or half-plane contained in the slit plane and containing zero.
\end{proof}

\begin{corollary}[A sharp exponent for periods and coordinates]\label{cor:mix-full}
For each $j$ let $F_j$ be any period from
Corollary~\ref{cor:betageneral}, and put $a_j^*=\min_i a_{ji}$.
For each $k$ let $U_k$ come from any real list with unit denominators.
Take $0<r_j,t_k\le1$ and nonnegative exponents $p_j,q_k$.
The series
\[
 J(x)=\prod_jF_j(r_jx)^{p_j}
             \exp\left(\sum_k q_k U_k(t_kx)\right)
\]
is Hausdorff precisely when
\[
 \sum_jp_j a_j^*+\sum_k q_k\le1 .
\]
The same condition characterizes the Hausdorff property of
$(1-1/J)/x$. If the coordinate factors are absent, it also
characterizes universal starlikeness of $xJ(x)$.
\end{corollary}
\begin{proof}
The integral \eqref{eq:logFomega} bounds each period phase by
$\pi a_j^*$, and Theorem~\ref{th:all-real} bounds each coordinate
phase by $\pi$. Under the displayed condition $\Im\log J$ lies
between zero and $\pi$. It vanishes on $(-\infty,1)$, so the
Poisson estimate in Theorem~\ref{th:mix-cone} applies without
change. It gives both asserted Hausdorff representations.
Conversely, if either series is Hausdorff, that theorem's argument
implies $0\le\Im\log J\le\pi$ in the upper half-plane and hence
both representations. In particular $J(-R)\ge(1+R)^{-1}$.
Dividing $-\log J(-R)$ by $\log R$ and taking limits with
\eqref{eq:revlimit} and the mass calculation in
Theorem~\ref{th:periodphase} proves necessity.
When the coordinate terms are absent,
$1+\theta\log J$ has the sum of the dilated measures $p_j\omega_j$
and an atom of size $1-\sum p_j a_j^*$ at zero by
\eqref{eq:logFomega}. The criterion of \cite{RSS} proves sufficiency
for universal starlikeness, and necessity follows because a
negative coefficient at zero would give a negative limit of this
derivative along the negative ray, impossible for a Hausdorff
series.
\end{proof}

\subsection{When the original density is log-concave}

The next result separates the original density from its reweighted
profile. We give the proof for the beta factors with $b_i=1$,
as in Section~\ref{sec:real}.

\begin{theorem}[Exact threshold]\label{th:volterra}
The density $f$ of the sum $Y$ is log-concave in its original
variable if and only if $s\ge1$. In this range $(\log f)''<0$ on
$(0,\infty)$ and $e^{\alpha_1 y}f(y)$ is strictly increasing.
\end{theorem}
\begin{proof}
If $s<1$, \eqref{eq:earlyDir} gives
$(\log f)''=(1-s)y^{-2}+O(1)>0$ near zero. Suppose now $s\ge1$,
put $a=\alpha_1$, $D_0=1-a=\max\delta_i$, and let
\[
 g(y)=e^{ay}f(y),\qquad
 K(y)=\frac{\sum_i(e^{\delta_i y}-1)}{e^{D_0 y}-e^{-ay}},\qquad
 K_c(y)=e^{-cy}K(y).
\]
Here $K(0)=s$ by analytic continuation. Write $g_c=e^{-cy}g$
and use convolution on the positive half-line. The two identities
we need are
\begin{equation}\label{eq:volterra-core}
 y g_c=K_c*g_c,\qquad
 y g_c'=(s-1)g_c+K_c'*g_c.
\end{equation}
Indeed the Laplace transform of $g_c$ is $M(z+c-a)$.
The negative logarithmic derivative of this transform is
\[
 \sum_i(\psi(z+c-a+1)-\psi(z+c-a+\alpha_i))
 =\int_0^\infty e^{-zy}K_c(y)\,dy .
\]
To see this expand $(1-e^{-y})^{-1}$ as a geometric series in the
digamma difference and integrate each exponential. The identity
holds for $z$ sufficiently large. Multiplying by the transform and
using uniqueness proves the first formula. Differentiating the
convolution on the kernel side gives $K_c(0)g_c+K_c'*g_c$,
which proves the second.

\emph{Step 1. Monotonicity after the extremal tilt.}
In the numerator of $K-1$ the term with $\delta_1=D_0$ cancels,
leaving
\[
 \sum_{i>1}(e^{\delta_i y}-1)-(1-e^{-ay})>0
\]
since $\sum_{i>1}\delta_i=s-D_0\ge a$. In case $s=1$ the
linear term vanishes and the quadratic term is
$(\sum_{i>1}\delta_i^2+a^2)y^2/2$, so $K'(0)>0$.
The function $g$ is continuous at zero and its derivative is
locally integrable there by \eqref{eq:earlyDir}. Differentiating
the first convolution in \eqref{eq:volterra-core} on the $g$ side
and subtracting the contribution of the constant kernel $1$ gives
\[
 y g'(y)=(K(y)-1)g(0)+((K-1)*g')(y).
\]
For $s>1$, $g'>0$ initially by the leading power $y^{s-1}$.
For $s=1$ the second identity in \eqref{eq:volterra-core} gives
$g'(0)=K'(0)g(0)>0$. At a first zero of $g'$ the right side of
the last display is strictly positive, which is impossible.

\emph{Step 2. Each tilted kernel has at most one turning point.}
For $c\ge a$, $K_c$ decreases strictly because
$(e^{\delta y}-1)/(e^y-1)$ decreases strictly for $0<\delta<1$.
Indeed it is the fraction of the mass of $e^{ty}\,dt$ on $[0,1]$
lying in $[0,\delta]$, and its logarithmic derivative is the
difference of the two corresponding means of $t$.
For $0\le c<a$ write
\[
 K_c(y)=\frac{\int_{-a}^{D_0}e^{ty}W_c(t)\,dt}
               {\int_{-a}^{D_0}e^{ty}\,dt},\qquad
 W_c(t)=\sum_i\mathbf1_{[-c,\delta_i-c]}(t).
\]
The intervals are nested and contained in $[-a,D_0]$. At a
stationary point $y_0\ge0$, writing $k_0=K_c(y_0)$, the signed
density $e^{ty_0}(W_c(t)-k_0)$ has zero integral and zero first
moment. It is positive on an interval with endpoints $l,r$ up to
possible zero sets, and nonpositive elsewhere. It does not vanish
almost everywhere since $-a<-c$. Multiplication by $(t-l)(t-r)$
therefore gives a strictly negative integral. The constant and
linear terms integrate to zero, leaving
\[
 K_c''(y_0)=
 \frac{\int_{-a}^{D_0}t^2 e^{ty_0}(W_c(t)-k_0)\,dt}
      {\int_{-a}^{D_0}e^{ty_0}\,dt}<0 .
\]
Thus every stationary point is a strict maximum with negative
second derivative. It follows that $K_c'$ can change sign only
once, from positive to negative. This argument does not require
log-concavity of the kernel itself.

\emph{Step 3. The logarithmic slope.}
Let $r=g'/g>0$. For $s>1$ we have $r'=-(s-1)y^{-2}+O(1)<0$
near zero. For $s=1$ put $c=r(0)=K'(0)$. Then $K_c'(0)=0$ and
Step~2 yields $K_c''(0)<0$. The convolution in the second formula
of \eqref{eq:volterra-core} equals
$K_c''(0)g_c(0)y^2/2+O(y^3)$ by Taylor expansion. Hence
$r'(0)=K_c''(0)/2<0$.

If $y_0>0$ is the first zero of $r'$, choose $c=r(y_0)$.
Then $g_c'(y_0)=0$ and $g_c'(y)/g_c(y)=r(y)-c$ is strictly
positive and decreasing on $(0,y_0)$. At $y_0$ the second
formula in \eqref{eq:volterra-core} reads
\[
 \int_0^{y_0}K_c'(t)g_c(y_0-t)\,dt=-(s-1)g_c(y_0)\le0.
\]
Thus $K_c'$ is negative at the right endpoint, with at most one
earlier change from positive to negative. The function
$g_c'(y_0-t)/g_c(y_0-t)$ increases strictly from zero on this
interval. Multiplying the integrand by this function gives a
strictly negative integral. Indeed, in the sign-changing case
subtract its value at the change of sign and use the last display
for the constant term. If the kernel is negative throughout,
the conclusion is immediate. Integrability at $t=y_0$ follows
from local integrability of $g_c'$. Differentiating the second
formula in \eqref{eq:volterra-core} now gives
\[
 y_0g_c''(y_0)=K_c'(y_0)g_c(0)+
     \int_0^{y_0}K_c'(t)g_c'(y_0-t)\,dt<0 .
\]
At a zero of $g_c'$ this implies $r'(y_0)<0$, a contradiction.
The logarithms of $g$ and $f$ have the same second derivative,
which finishes the proof.
\end{proof}

\section{Inverse singularities for one and two real parameters}\label{sec:gaussreal}

In this section $X(q)=CZ(q)$ is the inverse of $Q$ in the $x$-scale.
The factors $C$ are positive, so passing from $X$ to $Z$ never
changes a sign. We use the standard coefficient transfer principle
\cite[Chapter VI]{FS}. We recall the precise application. Suppose a
germ is analytic in its circle of convergence except for finitely
many points on the circle, extends across the remaining boundary
and admits an expansion in a slit neighborhood at each exceptional
point $q_0$. A term $A(1-q/q_0)^\lambda$ with
$\lambda\notin\mathbb Z_{\ge0}$ contributes
\[
 A q_0^{-n}
 \frac{\Gamma(n-\lambda)}{\Gamma(-\lambda)\Gamma(n+1)}
 \sim \frac{A q_0^{-n} n^{-\lambda-1}}{\Gamma(-\lambda)}.
\]
The equality follows by expanding the binomial series. Analytic
terms at a given point contribute no singular term there. An error
$O(|1-q/q_0|^{\lambda+\eta})$, $\eta>0$, contributes
$O(|q_0|^{-n}n^{-1-\lambda-\eta})$ by the transfer bound on an
indented contour. In the applications below the expansions are
convergent in two local variables with positive exponents, so one
can retain any finite number of singular terms before estimating
the remainder.

\subsection{One parameter}

\begin{theorem}\label{th:one-inverse}
For one real parameter $0<\alpha<1$, the signs of all coefficients
are $(-1)^{n-1}$ if and only if $\alpha\le1/2$. For $\alpha>1/2$
the radius is one, the only dominant singularity is $1$, and
\[
 b_n\sim-\frac{\alpha^{1/\alpha}}{C\Gamma(-1/\alpha)}
                  n^{-1-1/\alpha}<0\qquad(n\to\infty).
\]
\end{theorem}
\begin{proof}
Write $\theta_q=q\,d/dq$. From the one-parameter differential identity
in Theorem~\ref{th:real-direct}, the inverse satisfies
$\theta_q X=X(1-X)^{1-\alpha}$. Put $W(q)=\log(1-X(-q))$.
The chain rule gives
\[
 \theta_q W=e^{(1-\alpha)W}-e^{-\alpha W}
 =W+\sum_{k\ge2}\frac{(1-\alpha)^k-(-\alpha)^k}{k!}W^k.
\]
If $\alpha\le1/2$, all displayed nonlinear coefficients are
nonnegative. Since $W'(0)=C$, induction gives $[q^n]W\ge0$.
Indeed at degree $n\ge2$ one divides the nonlinear coefficient,
which uses only preceding terms, by $n-1$. The term $W^n/n!$
in $e^W-1$ contributes $C^n/n!>0$. This proves strict alternation.

Now take $\alpha>1/2$. The trace of $Q$ starts at $1$ at $x=1$.
Indeed $F=(1-x)^{-\alpha}$ diverges, whereas
$\mathbb E[Y K_x(T)]$ stays bounded as $x\uparrow1$ along the
real line. On the upper cut we have
\[
 \frac{d\log Q}{d\log x}
   =(x-1)^{\alpha-1}e^{i\pi(1-\alpha)} .
\]
Its real and imaginary parts are positive. The argument increases
from zero to $\pi$ by the beta integral in the proof of
Theorem~\ref{th:real-direct}. At infinity $Q$ tends uniformly
to $-L_\alpha$ on the closed upper side. In fact the integral of
the logarithmic derivative along a semicircle of radius $R$
is $O(R^{\alpha-1})$, and the value on the negative ray is given
by Proposition~\ref{prop:negative-end}. Thus the real segment and
the upper trace form a simple closed curve, with the open trace
outside the closed unit disc. The branch is continuous at $1$
by local integration of the derivative. The argument principle
on the half-plane, mapped to a disc, shows that the upper half
of the unit disc has exactly one preimage in that half-plane.
Indeed the boundary has winding number one there, as is seen
near the open real segment. Reflection across the real segment
gives the desired inverse throughout the disc and across its
circle away from $1$, since $L_\alpha>1$.
Finally
\[
 -\log Q(x)=\int_x^1(1-t)^{\alpha-1}\frac{dt}{t}
 =\frac{(1-x)^\alpha}{\alpha}(1+O(1-x)).
\]
The last factor is analytic and nonzero at one. Raising to the
power $1/\alpha$ and applying analytic inversion gives
$1-X(q)=\alpha^{1/\alpha}(1-q)^{1/\alpha}(1+O(|1-q|))$
in a slit neighborhood. Since $1<1/\alpha<2$, the singularity
is genuine and $\Gamma(-1/\alpha)>0$. Transfer proves the formula.
\end{proof}

\subsection{Two parameters and the circular side of the image}

Let $0<a\le b<1$ and use $a,b$ as the two numerator parameters
with unit denominators. Set
\[
 \tau=|1-a-b|,\qquad \delta=b-a,\qquad
 P=Q(1-),\qquad L=L_a .
\]
The circular triangle for the quotient of Gauss solutions is
classical. For example, Lehner \cite{Lehner} studies Fourier
coefficients in a discrete triangle-group setting with angles
$0,\pi/2,\pi/k$. We give the geometry and the continuation
argument here because the angles in the present family need
not generate a discrete group.

We have $\tau+\delta<1$. The two limits in the $q$-plane are $P$
and $-L$. To avoid confusion with the higher-rank convention,
$P$ denotes the limit even when $F(1)$ diverges.

\begin{theorem}[Endpoint test for the Gauss inverse]\label{th:two-inverse}
The map $Q$ is univalent on $\mathbb C\setminus[1,\infty)$.
The inverse has radius at least $\min(P,L)$. The following cases give the exact answer.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\delta>0$ and either $\delta\ge\tau$ or $\tau>\delta$ with integral $1/\tau$, the radius is $L$ and,
for an explicit $k_->0$ given below,
\[
 b_n\sim \frac{(-1)^{n-1}L^{-n}n^{1/\delta-1}}
                   {C k_-\Gamma(1/\delta)} .
\]
When $\delta\ne\tau$, $-L$ is the only dominant singularity.
\item If $\tau>\delta$ and $1/\tau$ is not an integer, the
radius is $P$, the only dominant singularity is $P$, and
\[
 b_n\sim -\frac{k_+P^{-n}n^{-1-1/\tau}}{C\Gamma(-1/\tau)}
\]
for the positive constant $k_+$ given below.
\item If $\delta=0$ and either $\tau=0$ or $1/\tau$ is a positive integer, the radius is $L$. Proposition~\ref{pr:gauss-cusp} below gives the leading term.
\end{enumerate}
The case $\tau=\delta=0$ is the pair of halves. Its radius is
one and all signs alternate.
\end{theorem}

\begin{proof}
\emph{Step 1. Exact transformations.}
Subscripts indicate the two parameters. Put
$D_{a,b}=\theta\log Q_{a,b}$. The logarithmic and regular solutions
of the Gauss equation give
\begin{equation}\label{eq:gauss-D}
 D_{a,b}(x)=\frac{(1-x)^{-a-b}}{F_{a,b}(x)^2}.
\end{equation}
Indeed the Wronskian of $F$ and $F\log x+G$ divided by $F^2$
is $(\log Q)'$. The logarithmic derivative of that Wronskian
is $-1/x+(a+b)/(1-x)$ by the differential equation, and
its leading term is $1/x$.

Euler reflection in Theorem~\ref{th:real-direct} changes $a,b$
to $1-b,1-a$ and leaves $D_{a,b}$ invariant. For the second
transformation put $v=x/(x-1)$. Integration against the beta
density with parameters $b,1-b$ and the substitution $t\mapsto1-t$
give
\[
 F_{a,b}(x)=(1-x)^{-a}F_{a,1-b}(v).
\]
Here $1-xt=(1-x)(1-v(1-t))$. Since $1-v=1/(1-x)$ and
$\theta\log v=1/(1-x)$, formula~\eqref{eq:gauss-D} yields
\[
 D_{a,b}(x)=\frac{D_{a,1-b}(v)}{1-x},\qquad
 Q_{a,b}(x)=-\kappa Q_{a,1-b}(v),\quad
 \kappa=C_{a,1-b}/C_{a,b}.
\]
The last constant follows by comparing linear coefficients at zero.
This swaps $\tau,\delta$. An explicit positive limit is
\[
 P=\min\{1,\exp(-\pi(\cot(\pi a)+\cot(\pi b)))\}.
\]
Indeed if $a+b\ge1$ the period diverges, while the numerator
$\mathbb E[Y K_x(T)]$ in \eqref{eq:earlybeta} stays bounded
as $x\uparrow1$, so $P=1$. If $a+b<1$, Euler reflection gives
$P=C_{1-b,1-a}/C_{a,b}$ since the reflected limit is one.
Take logarithms and apply the digamma reflection formula.
The sign of the cotangent sum is the sign of $\sin(\pi(a+b))$.
On the negative axis $v\uparrow1$
as $x\to-\infty$, so $L=\kappa P_{a,1-b}$.

\emph{Step 2. A local expansion at either end.}
At the positive end choose the original or reflected pair
$a',b'$ with $a'+b'=1-\tau$. If $\tau>0$, set
\[
 A=F_{a',b'}(1)
 =\frac{\Gamma(\tau)}{\Gamma(1-a')\Gamma(1-b')},
 \qquad k_+=(\tau A^2)^{1/\tau}.
\]
The value follows by the beta integral at one. With $z=1-x$ the
Gauss equation has indicial equation $r(r-\tau)=0$. In detail
it reads
\[
 z(1-z)f''+(1-\tau-(2-\tau)z)f'-a'b'f=0.
\]
Substituting $z^r\sum d_jz^j$ gives
$(j+r)(j+r-\tau)d_j=(j-1+r+a')(j-1+r+b')d_{j-1}$.
The two solutions with $r=0,\tau$ have convergent series for
$|z|<1$ by this ratio, and are independent. Thus
$F_{a',b'}=A_0(z)+z^\tau A_1(z)$ with $A_0(0)=A$.
Integrate \eqref{eq:gauss-D} term by term, using the reflected
pair if needed. Each monomial in the analytic factor multiplying
$z^{\tau-1}$ acquires a divisor $j+(l+1)\tau$ for $j,l\ge0$.
These divisors are bounded below by $\tau$, and hence
\[
 \log(P/Q(x))=z^\tau H(z,z^\tau),\qquad
 H(0,0)=1/(\tau A^2)
\]
with $H$ holomorphic near $(0,0)$. For $\xi=\log(P/q)$ substitute
$z=\xi^{1/\tau}B$ into this identity. The equation
$B^\tau H(\xi^{1/\tau}B,\xi B^\tau)=1$ has a nonzero derivative
in $B$ at $(\xi^{1/\tau},\xi,B)=(0,0,k_+)$. The implicit function
theorem gives
\begin{equation}\label{eq:Gauss-pos}
 1-X(q)=\xi^{1/\tau}B(\xi^{1/\tau},\xi),\qquad B(0,0)=k_+ .
\end{equation}
This agrees with the positive real branch. When $\tau=0$ the
regular solution in $z$ is nonzero at zero, and reduction of
order integrates $z^{-1}$ times a regular factor nonzero at zero.
Thus the second solution has a logarithmic term. Its coefficient
in $F$ is nonzero since $A_j\asymp 1/j$. Formula~\eqref{eq:gauss-D}
then has bound $O(|z|^{-1}|\log |z||^{-2})$, giving a finite
continuous limit of $\log Q$ even on approach along the cut.

At the negative end define $k_-$ by the rule for $k_+$ with the
pair $a,1-b$ and exponent $\delta>0$. By the second transformation,
writing $X_*$ for the inverse for this pair, one has
\[
 X(q)=1-\frac1{1-X_*(-q/\kappa)}
      \sim -k_-^{-1}(1+q/L)^{-1/\delta}.
\]
The full convergent expansion follows from \eqref{eq:Gauss-pos}
and the reciprocal of its nonvanishing factor. The same transformation
gives continuity of $Q$ at infinity in the closed upper half-plane
also when $\delta=0$.

\emph{Step 3. The image in logarithmic coordinates.}
Set $\mathcal L(x)=\log Q(x)$ with $0<\Im\mathcal L<\pi$ in the upper
half-plane. In the notation of Theorem~\ref{th:periodphase}, the
continuous argument of $D_{a,b}$ on the upper cut is
$\pi(a+b-2\beta(w))$. Its limits at the two ends are
$\pi(1-\tau)$ and $\pi\delta$, respectively, by the atom at one
and the total mass in that theorem. The argument decreases
strictly between these limits. Indeed equality at two distinct
values of $w$ in the principal value comparison would force
$h(w_1+v)/h(w_1)=h(w_2+v)/h(w_2)$ for every $v$. The increments
of $\log h$ of length $w_2-w_1$ would be constant. A concave
function with this property is affine, since its one-sided slopes
are monotone and periodic. For affine $\log h$ the phase would
be constant, contradicting $\delta<1-\tau$.

The bounded harmonic argument of $D_{a,b}$ given by
$-(a+b)\arg(1-x)-2\arg F(x)$ is zero on $x<1$ and has the above
values on the cut. Poisson extension puts it strictly between zero
and $\pi$ throughout the upper half-plane. Thus
$z\mapsto\mathcal L(e^z)$ has derivative of positive imaginary part
in the convex strip $0<\Im z<\pi$. The difference quotient at any
two points is the integral of this derivative along their segment
with unit parameter interval and is nonzero. Exponentiation is
injective in the image strip, so $Q$ is univalent in the upper
half-plane. Its Pick property, real monotonicity and reflection
give the full slit-plane assertion.

Along the upper cut $\mathcal L=-B/F$ with $B>0$ by
\eqref{eq:earlytrace}. Consequently
\[
 \frac{d}{d\log x}\frac1{\mathcal L}
 =-\frac{D_{a,b}}{\mathcal L^2}
 =-\frac{(x-1)^{-a-b}e^{i\pi(a+b)}}{B^2}.
\]
The image under $1/\mathcal L$ lies on a straight line.
The original image is a circular arc, since a straight side would
have constant tangent argument. It joins $\log P$ to $\log L+i\pi$
with strictly increasing height, by the argument of $D_{a,b}$.
The other two sides are the horizontal rays extending to the left
from those points. This is a Jordan boundary on the sphere, since
the two rays meet at infinity. Continuity at the ends was checked
in Step~2, and $\mathcal L(x)=\log x-\ell+O(x)$ at zero.
The image is exactly the region to the left of the arc within
the strip. Indeed it contains points arbitrarily far to the left
at fixed interior height, and by compactness of the closed source
half-plane on the sphere its boundary can only lie on the three
sides. No interior image can also be a boundary trace, by continuity
of the inverse on its open image.

Write $c+id$ for the circle center and $R$ for its radius in this
paragraph. The tangent turns clockwise. Rotating its unit vector
through $-\pi/2$ points toward the center. The endpoint tangents give
\[
 \log P=c-R\sin(\pi\tau),\quad
 \log L=c-R\sin(\pi\delta),\qquad
 d=R\cos(\pi\tau),\quad \pi-d=R\cos(\pi\delta).
\]
At any interior height $v$ the arc is
$c-\sqrt{R^2-(v-d)^2}+iv$, since the tangent has positive vertical
component. Also $\log P\le\log L$ exactly when $\tau\ge\delta$,
by the sine difference formula and $\tau+\delta<1$.

\emph{Step 4. A first-singularity argument.}
Let $M=P$ in case (ii) and $M=L$ otherwise. In both choices
$\log M\le c$. Suppose that the radius $r$ of $X$ is less than
$M$, and put $t=\log r<c$. Consider the function $X(e^z)$ on
$\Re z<t$ and a possible singularity on $\Re z=t$. By conjugation
and periodicity it suffices to consider $0\le\Im z\le\pi$.

Write $s(v)=c-\sqrt{R^2-(v-d)^2}$. In the region $0<v<\pi$,
$\Re z<\min(t,s(v))$ the function equals the inverse of
$\mathcal L$ constructed in Step~3, by connectedness and equality
far to the left. Thus a point $t+iv$ strictly left of the arc is
regular. At an interior point of the arc the inverse has real
boundary values $x>1$ and extends by the Schwarz reflection
principle. These boundary values are continuous because the map
of the closed half-plane to the closed region is a continuous
bijection on the sphere.

For $s(v)<\Re z<t$ reflect in the circle by
\[
 S(z)=c+id+\frac{R^2}{\overline z-c+id}.
\]
Such a point is inside the circle, and
\[
 \Re z-\Re S(z)=(c-\Re z)
       \left(\frac{R^2}{|z-c-id|^2}-1\right)>0 .
\]
Hence $\overline{X(e^{S(z)})}$ is holomorphic throughout this
region, even if the reflected point leaves the strip. It agrees
with $X(e^z)$ near the arc by reflection. To see this, near an
interior arc point strictly left of $t$ the reflected argument is
still in the strip to the left of the arc. The identity theorem
therefore gives agreement on the region in question. Equivalently
one can continue along each horizontal segment starting on the
arc. At every point $z=t+iv$ strictly to the right of the arc,
the same strict decrease of the real part gives continuation
across the line.

For the lower horizontal edge, $t<\log P$ gives the ordinary
positive real inverse. If $t=\log P<\log M$ we are in the case of integral $1/\tau$,
where \eqref{eq:Gauss-pos} is regular. If $t>\log P$, use the
same reflection formula from the open strip above it. The strict
inequality for the reflected real part persists at $v=0$.
Agreement on the upper part of a neighborhood suffices by
analytic uniqueness. On the upper horizontal edge $t<\log L$
gives the ordinary negative real inverse. This exhausts the
circle. All continuations are local continuations of a single
power series, so compactness would enlarge its disc, a contradiction.
Thus the radius is at least $M$.

When $\log M<c$, the same proof at $t=\log M$ gives continuation
through every nonendpoint. A regular endpoint in
\eqref{eq:Gauss-pos} causes no obstruction. The slit expansions at
the remaining endpoints agree with the germ on the real approach,
hence throughout the interior overlap near each endpoint.

\emph{Step 5. Singularities and coefficients.}
If $\delta>0$ and $M=L$, the negative-end expansion is unbounded
at $-L$. If $\tau=\delta>0$, the positive-end expansion has
bounded value and contributes, when singular, order
$P^{-n}n^{-1-1/\tau}$. This is strictly smaller than the
contribution of $-L$. The transfer formula proves (i), including
the case $\tau>\delta>0$ with integral $1/\tau$.
If $M=P$ in case (ii), \eqref{eq:Gauss-pos} is singular and
$\log(P/q)=(1-q/P)(1+O(1-q/P))$ gives the claimed coefficient
asymptotic. In the remaining case $\delta=0$ and $M=L$,
$X(q)\to-\infty$ as $q\downarrow-L$ along the real interval,
by Proposition~\ref{prop:negative-end}. Thus the lower bound on
the radius is attained also in (iii). When $\tau=\delta=0$ use
the integer-tuple sign theorem for the pair of halves.
\end{proof}

\subsection{The remaining equal-parameter cusp}

\begin{proposition}\label{pr:gauss-cusp}
In case (iii) of Theorem~\ref{th:two-inverse}, set
\[
 h_0=\frac1{\Gamma(a)\Gamma(1-a)},\quad A=h_0^{-2},
 \qquad B_0=\lim_{z\downarrow0}
 \left(\frac{F_{a,1-a}(1-z)}{h_0}+\log z\right).
\]
Then
\[
 b_n\sim (-1)^{n-1}
 \frac{e^{-B_0}A^{1/4}}{2C\sqrt\pi}
 L^{-n} n^{-3/4}\exp(2\sqrt{An}).
\]
In particular the signs eventually alternate. This includes
the pair of halves, where the signs in every degree were determined
in Section~\ref{sec:low}.
\end{proposition}
\begin{proof}
For the reflected argument of the second transformation in Step~1
the pair is $a,1-a$ since $a=b$. Let $H(z)$ be the regular solution
at $z=0$ normalized by $H(0)=1$. The repeated-root expansion in
Step~2 gives
\[
 F_{a,1-a}(1-z)=h_0 H(z)(-\log z+B(z))
\]
for an analytic $B$ with $B(0)=B_0$. The leading coefficient follows
also from $[x^j]F_{a,1-a}(x)=h_0/j+O(j^{-2})$.
The Wronskian of $H$ and this solution, in that order with
respect to $z$, is $-h_0/(z(1-z))$ by the differential equation
and its leading term. Therefore the derivative of
$H/(h_0 F_{a,1-a}(1-z))$ is
$1/(z(1-z)F_{a,1-a}(1-z)^2)$. Both the quotient and
$\log(P_{a,1-a}/Q_{a,1-a}(1-z))$ vanish as $z\downarrow0$,
and their derivatives agree by \eqref{eq:gauss-D}.
Putting $q=-Le^{-\xi}$ and using the transformation gives
\[
 \xi=\frac{A}{-\log z+B(z)},\qquad
 z e^{-B(z)}=e^{-A/\xi},\qquad X(q)=1-\frac1z .
\]
The middle equation admits analytic inversion at zero in its
right-hand variable. Consequently
\begin{equation}\label{eq:gauss-cusp-exp}
 -X(-Le^{-\xi})=e^{-B_0}e^{A/\xi}+O(1)
 \quad\text{uniformly when }\Re(1/\xi)>K
\end{equation}
for some fixed large $K$. The formula extends from the real
approach throughout this disc by analyticity and the radius result.

We justify control of the rest of the coefficient circle. In the
geometry of Step~3, $c=\log L$, $\pi-d=R$, and $-R<d\le R$.
Here $\tau>0$ implies $|d|<R$. The special case $\tau=0$
has $d=R$, so a second tangency occurs at height zero. We will
bound the function itself near that tangency.
Let $M(t)=\max_{|q|\le Le^{-t}} |X(q)|$. By conjugation take a
maximizer with logarithm $c-t+iv$, $0\le v\le\pi$.
It cannot be strictly right of the circular arc. Otherwise
Step~4, now applied inside the known disc, would give the same
modulus at a point of smaller radius, contradicting the maximum
modulus principle. At a point on or to the left of the arc,
$t^2+(v-d)^2\ge R^2$. Thus for small $t$,
$\pi-v=O(t^2)$ or, solely when $\tau=0$, $v=O(t^2)$.
In the first case \eqref{eq:gauss-cusp-exp} gives
$M(t)\le C_0 e^{A/t}$. In the second case the inverse is bounded
on the closed initial region near the finite endpoint corresponding
to $x=1$, by the continuous boundary inverse of Step~4.
Increasing $C_0$ gives the same bound for every $t>0$ by monotonicity.

Now write $v=\pi-\theta$ and take $\epsilon>0$ small enough that
$|\theta|\le\epsilon\sqrt t$ implies
$\Re(1/(t-i\theta))>K$ for small $t$.
If $\tau>0$ and $\epsilon\sqrt t\le\theta\le\pi$, then
\[
 t^2+(v-d)^2=t^2+(R-\theta)^2\le R^2(1-c_1\sqrt t)
\]
for a constant $c_1>0$, since $|d|<R$. The reflection formula
and the bound for $M$ give
$|X|\le C_0\exp(A/t-Ac_1/\sqrt t)$ on this interval.
If $\tau=0$ the same estimate holds when
$\epsilon\sqrt t\le\theta\le\pi-\epsilon\sqrt t$.
On the remaining interval $v\le\epsilon\sqrt t$ in this case
one uses the same local inversion at the positive cusp directly
for the pair of halves, without the transformation $X=1-1/z$.
It gives $1-X=O(\exp(-A\Re(1/(t-iv))))$, bounded uniformly.
These estimates also hold on the conjugate halves.

Apply Cauchy's formula to $-X(-q)$ at radius $Le^{-t}$ with
$t=\sqrt{A/n}$. The outer estimates just proved are negligible
relative to $L^{-n}t^{3/2}e^{2A/t}$. For
$t\le|\theta|\le\epsilon\sqrt t$, use
$\Re(1/(t-i\theta))\le1/(2t)$ in \eqref{eq:gauss-cusp-exp}.
For $|\theta|\le t$ put $\theta=t^{3/2}w$. The principal
exponent after removal of $2A/t$ is
\[
 \frac{A}{t-i\theta}+nt-in\theta-\frac{2A}{t}
 =-\frac{Aw^2}{1-i\sqrt t\,w}.
\]
Its real part is at most $-Aw^2/2$ in this range and it
tends pointwise to $-Aw^2$. Dominated convergence gives the
factor $t^{3/2}\sqrt{\pi/A}/(2\pi)$ after including Cauchy's
normalization. Since $[q^n](-X(-q))=(-1)^{n-1}C b_n$, substitution
of $t$ proves the formula.
\end{proof}

\subsection{Numerical cross-checks}
The supplementary program \texttt{check\_structure.py} uses exact
rational series for the two difference tests, the one-parameter
signs and the Gauss transformations. For independent comparisons
with Theorem~\ref{th:two-inverse} and Proposition~\ref{pr:gauss-cusp}
it reverts the direct series at 2048-bit ball precision through
degree 128. The tests include a regular positive endpoint with
$\tau=1/2$, $\delta=1/6$, and the three equal pairs with parameter
$1/4$, $1/3$ or $1/2$. These finite comparisons are supplementary.
Sections~\ref{sec:logodds} and~\ref{sec:gaussreal} require no
numerical hypothesis.

\appendix
\section{An independent exterior contour in ranks five to nine}\label{app:arc}

Here we replace the exterior part of the contour of Section~\ref{sec:mid} by a polygon. The new bound uses the differential equation directly. Its proof specifies the initial data, Taylor recurrence and remainder at every step. In this appendix $d=\Phi$ and $D$ retains its meaning in \eqref{eq:introdata}.

\subsection{Geometry and margins}
Let $Y(x)=F(x)$, $W(x)=Y(x)\log x+G(x)$ and
\[
 L(x)=\log|Q(x)/\rho|=\Re\bigl(W(x)/Y(x)\bigr)-h.
\]
Continue $\log x$ through the upper half-plane and use conjugation on the lower path. The nonvanishing in Section~\ref{sec:pick} justifies division by $Y$ away from the cut. At the endpoint on the cut the interval computation checks that the ball for $Y$ excludes zero.

Use the successive vertices
\[
 P=26/25,\qquad A=3/2+i/2,\qquad B=5i/2,\qquad E=-5/2.
\]
The path $PABE$ and its conjugate close the two sides of the cut from 1 to $P$ around the origin. The three lengths in the upper half-plane are
\[
 |A-P|=\sqrt{0.46^2+0.5^2}<0.68,\quad
 |B-A|=5/2,\qquad |E-B|=5\sqrt2/2.
\]
Their sum is less than 7. After dropping both segments incident to $P$ the remaining total length is less than $12.1$.

Table~\ref{tab:poly} lists the lower margins obtained by the recurrence below. The four rightmost columns are strict lower bounds in units of $10^{-6}$. On $PA$ the parameter is $x=P+u(A-P)$, $0\le u\le1$.
\begin{table}[htbp]
\centering
\caption{Minimum margins on the exterior polygon over all tuples in each rank.}\label{tab:poly}
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$d$&Tuples&Steps per tuple&$L(P+i0)$&$dL/du$&$\inf_{AB} L$&$\inf_{BE} L$\\
\midrule
5&14&149&53581&309856&231493&109831\\
6&40&96&42614&353424&328920&290623\\
7&40&96&40611&371618&364190&392948\\
8&106&96&39628&369383&375560&451143\\
9&106&96&39415&368356&378555&483571\\
\bottomrule
\end{tabular}
\end{table}

In particular $L(P+i0)>0.039$ and $dL/du>0.306$. Since $0.306=0.45\cdot0.68$, integration gives
\[
 L(P+u(A-P))>0.039+0.306u\ge0.039+0.45|x-P|.
\]
On $AB$ and $BE$ we have $L>0.1$. We may either use the total length bound or integrate the linear decay on the two segments incident to $P$. With $r=|x-P|$ this gives
\begin{align*}
 \left|\int_{\rm ext}(\rho/Q(x))^n\,dx\right|
 &< 14e^{-0.039n},\\
 \left|\int_{\rm ext}(\rho/Q(x))^n\,dx\right|
 &<2e^{-0.039n}\int_0^\infty e^{-0.45nr}\,dr+12.1e^{-0.1n}\\
 &=\frac{2e^{-0.039n}}{0.45n}+12.1e^{-0.1n}.
\end{align*}
The first estimate is already stronger than the one used for the degree threshold in Section~\ref{sec:mid}.

\subsection{Initial data and truncation}
Initialize at $z_0=(1+i)/2$, with $\theta=x\,d/dx$. To compute $\theta^jF,\theta^jG$ for $0\le j<d$, generate $a_m,h_m$ up to $N=512$ by
\[
 a_{m+1}=a_m\prod_\alpha\frac{m+\alpha}{m+1},\qquad
 h_{m+1}=h_m+\sum_\alpha\left(\frac1{m+\alpha}-\frac1{m+1}\right).
\]
The series for the $j$th Euler derivative multiplies the term of degree $m$ by $m^j$, with $0^0=1$. We have $0<a_m\le1$, $0\le h_m\le\ell$. For $r=0.71>|z_0|$ and $m\ge N+1$ the successive quotients of $m^{d-1}r^m$ are bounded by $r((N+2)/(N+1))^{d-1}<1$. The error for every derivative of either series is therefore at most
\[
 (1+\ell)\frac{(N+1)^{d-1}r^{N+1}}
 {1-r((N+2)/(N+1))^{d-1}} .
\]
To obtain $W$ use
$\theta^jW=(\log x)\theta^j F+j\theta^{j-1}F+\theta^jG$, omitting the middle term at $j=0$. The identity follows from $\theta\log x=1$ and $\theta^2\log x=0$.

We need an upper bound on $h$ because it is subtracted in $L$. By log-convexity,
$\Gamma(m+\alpha)\le \Gamma(m)^{1-\alpha}\Gamma(m+1)^\alpha$ for $m\ge1$, so $a_m\le Dm^{-d/2}$. Bounding the numerator from above and the denominator from below gives, for $\nu=d/2-1$,
\[
 h\le \frac{\sum_{m=0}^N a_mh_m+\ell D/(\nu N^\nu)}
              {\sum_{m=0}^N a_m}.
\]
The numerator tail is bounded by $\ell D\int_N^\infty t^{-d/2}\,dt$. Only the upper endpoint of the resulting enclosure enters the program.

\subsection{Propagation of the two solution vectors}
For $f=Y,W$ the equation is
\[
 \theta^d f=x\prod_{\alpha}(\theta+\alpha)f .
\]
For $Y$ it is the coefficient recurrence. To check the logarithmic solution put $\mathcal P(t)=\prod_\alpha(t+\alpha)$, $\mathcal D=\theta^d-x\mathcal P(\theta)$. The identity
$\mathcal D(F\log x)=(d\theta^{d-1}-x\mathcal P'(\theta))F$
follows by differentiating the logarithm. In degree $m\ge1$ its coefficient is
\[
 m^d a_m\left(\frac d m-\frac{\mathcal P'(m-1)}{\mathcal P(m-1)}\right)
 =-m^da_m(h_m-h_{m-1}).
\]
This cancels the coefficient of $\mathcal DG$. In degree zero both vanish as $d>1$.

Write $\mathcal P(t)=t^d+\sum_{j<d}\gamma_jt^j$. If $V_j=\theta^j f$, the first-order system is
\begin{equation}\label{eq:polysys}
 xV'_j=V_{j+1}\quad (0\le j<d-1),\qquad
 (1-x)V'_{d-1}=\sum_{j<d}\gamma_j V_j .
\end{equation}
Indeed the original equation gives $(1-x)\theta^df=x\sum\gamma_j\theta^jf$ and we have cancelled $x$ in the last row.

We first continue to $A$ and then use separate copies of the two vectors to travel to $P$ and along $ABE$. At a Taylor centre $b$, take
\[
 R=\tfrac12\min(|b|,|1-b|),\qquad
 M_b=\max\left(\frac1{|b|-R},\frac{\sum_j\gamma_j}{|1-b|-R}\right).
\]
Using lower endpoints for distances when choosing $R$ keeps both poles outside the disc. The row sums in \eqref{eq:polysys} bound the matrix norm by $M_b$. In the expansion $V_j(b+\xi)=\sum_{k\ge0}v_{j,k}\xi^k$, multiplication of the differentiated series by $b+\xi$ contributes $b(k+1)v_{j,k+1}+kv_{j,k}$ in degree $k$. The last row uses $1-b-\xi$ and changes the sign of the second term. Thus
\begin{align*}
 v_{j,k+1}&=\frac{v_{j+1,k}-kv_{j,k}}{(k+1)b}\quad(j<d-1),\\
 v_{d-1,k+1}&=\frac{\sum_j\gamma_jv_{j,k}+kv_{d-1,k}}{(k+1)(1-b)} .
\end{align*}
Every step $\delta$ is tested for $\eta=|\delta|/R<0.18$. Gronwall's inequality along each radius gives
$\sup_{|\xi|\le R}\|V(b+\xi)\|_\infty\le\|V(b)\|_\infty e^{M_bR}$. Cauchy's coefficient bound then gives the error after degree 50, uniformly for $|\xi|\le|\delta|$,
\[
 \|V(b)\|_\infty e^{M_bR}\sum_{k\ge51}\eta^k
 =\|V(b)\|_\infty e^{M_bR}\frac{\eta^{51}}{1-\eta}.
\]
Evaluate the Taylor polynomial at $\delta$ to propagate the vector, and over $\delta[0,1]$ to certify the entire segment. On $PA$ use the enclosure for
\[
 \frac{dL}{du}=\Re\left(
 (A-P)\frac{(\theta W)Y-W(\theta Y)}{xY^2}\right).
\]
The computation travels from $A$ to $P$, whereas the displayed derivative is taken in the direction $P$ to $A$. On the other two segments the code encloses $L$ directly. The file \texttt{arc.py} evaluates these bounds at 208-bit working precision. Step proposals and tentative decimal roundings are checked against rigorous endpoints before acceptance.

\section{Continuation at the negative endpoint and a pole test}
\label{app:negative}

We give a local calculation for the branch identified in
Corollary~\ref{cor:KR-germs}. The expansion types for arithmetic
tuples are discussed in \cite[Lemmas 4.1 and 4.7, Remark 4.8]{KR}.
Here we derive the relevant constants, allow arbitrary real parameters
and test meromorphic continuation after a finite change of variable.
This also clarifies which domains the expansion at infinity controls.

Take a list of length $d\ge2$ with unit denominators and real
numerators in $(0,1)$. Write its distinct entries as
$a_1<\cdots<a_j$ with multiplicities $m_1,\ldots,m_j$.
In this appendix $a_i$ denotes a distinct parameter, in place of
the series coefficient used earlier. Set $a=a_1$, $m=m_1$,
$L=\exp(-\pi\cot(\pi a))$, and use $X(q)=CZ(q)$. Near $q=-L$
let
\[
 \xi=\log\frac{-L}{q}=-\log\left(1-\frac{q+L}{L}\right).
\]
Its derivative at $-L$ is $1/L$, so it is a local coordinate there.

\begin{theorem}[The inverse on the branch from the real axis]
\label{th:neg-branch}
If $m=1$, put $\Delta=a_2-a$ and $b=m_2-1$.
For every $\epsilon>0$ the inverse extends to a sufficiently small
sector $0<|q+L|<r_\epsilon$, $|\arg(q+L)|<\pi-\epsilon$.
With a positive constant $c_*$ computed in the proof,
\begin{equation}\label{eq:neg-local-simple}
 -X(q)\sim
 \left(\frac{c_*}{\Delta^b\,\xi}\right)^{1/\Delta}
 \left(\log\frac1\xi\right)^{b/\Delta}.
\end{equation}
The powers are chosen positive on the real approach. For an integer
$e\ge1$, $X(-L+w^e)$ on the branch with $w>0$ is meromorphic at
$w=0$ if and only if
\begin{equation}\label{eq:neg-pole}
 m_i=1\ \text{for all }i,\qquad n=e/\Delta\in\mathbb N,\qquad
 n(a_i-a)\in\mathbb Z\quad\text{for every }i .
\end{equation}
Its pole then has order $n$.

If $m\ge2$, define $A=(m-1)\pi^2\csc^2(\pi a)$. For some real
constant $B_*$, the corresponding continuation exists for
$|\arg(q+L)|<\pi/2-\epsilon$ and $0<|q+L|<r_\epsilon$, with
\begin{equation}\label{eq:neg-local-multi}
 -X(q)=\exp(A/\xi+B_*+O(|\xi|)).
\end{equation}
There is no meromorphic extension after any finite power substitution
at this endpoint.
\end{theorem}

\begin{proof}
\emph{Step 1. Two convergent expansions in a logarithmic variable.}
Write $x=-e^u$, $t=e^{-u}$, with $u$ large and real initially, and
put
\[
 V(u)=(u-\ell)F(-e^u)+G(-e^u),\qquad
 \log(-Q(-e^u))=V(u)/F(-e^u).
\]
Both $F(-e^u)$ and $V(u)$ solve the differential equation obtained
from $\theta_x^d-x\prod_\alpha(\theta_x+\alpha)$.
For the second solution, replace the ordinary series by
\[
 (-x)^z\sum_{k\ge0}x^k\prod_\alpha
 \frac{(\alpha+z)_k}{(1+z)_k}.
\]
Applying the operator cancels consecutive terms, leaving
$z^d(-x)^z$. Differentiation at $z=0$ gives
$F(x)\log(-x)+G(x)$ and annihilates the right side since $d\ge2$.
Subtracting $\ell F$ preserves the equation.

In the variable $t$ the equation becomes
\[
 \big(P(\theta_t)+t\theta_t^d\big)y=0,\qquad
 P(\lambda)=\prod_i(\lambda-a_i)^{m_i}.
\]
For $\lambda$ near $a_i$ define $c_0(\lambda)=1$ and
\[
 c_k(\lambda)=-\frac{(\lambda+k-1)^d}{P(\lambda+k)}
                       c_{k-1}(\lambda),\qquad k\ge1.
\]
The denominators are nonzero since the $a_i$ lie in an interval of
length less than one. The ratios tend to $-1$ uniformly on a small
closed disc about $a_i$. Thus $\sum c_k(\lambda)t^k$ and every
needed $\lambda$-derivative converge locally uniformly for $|t|<1$,
by the ratio bound and Cauchy's formula on a slightly larger disc.
The equation applied to $t^\lambda\sum c_k(\lambda)t^k$ leaves
$P(\lambda)t^\lambda$. The derivatives of orders $0$ through
$m_i-1$ at $a_i$ give $m_i$ solutions. Their leading terms are
$t^{a_i}(\log t)^l$, $0\le l<m_i$. Ordering the powers by $a_i$,
then the logarithms by decreasing degree, proves linear independence
on the real ray. They form a basis of the order-$d$ equation.
In particular each solution has an expansion
\begin{equation}\label{eq:neg-local-basis}
 \sum_i e^{-a_i u}\sum_{k\ge0} e^{-ku} P_{i,k}(u),
 \qquad \deg P_{i,k}\le m_i-1 ,
\end{equation}
convergent on the logarithmic covering $\Re u>0$. The terms with
$k\ge1$ for a given $i$ are bounded, for $\Re u\ge1$, by
$O(e^{-(a_i+1)\Re u}(1+|u|^{m_i-1}))$.

\emph{Step 2. Determining all the leading polynomials.}
Let $T$ be the product of the beta variables. Write
\[
 M(z)=\mathbb E[T^z]=
 \prod_\alpha\frac{\Gamma(\alpha+z)}
                   {\Gamma(\alpha)\Gamma(1+z)},\qquad
 K(z)=\frac{\pi}{\sin\pi z},\qquad
 B(z)=\frac{K'(z)}{K(z)}=-\pi\cot\pi z .
\]
For $0<\sigma<a$, denote integration on the upward vertical
line $\Re z=\sigma$, divided by $2\pi i$, by $\int_{(\sigma)}$.
The Mellin transform of $1/(1+y)$ is $K(z)$ on $0<\Re z<1$
by the beta integral. Mellin inversion here is Fourier inversion
of $e^{\sigma v}/(1+e^v)$ with $v=\log y$. Both the function and
its transform are integrable. Inserting $y=e^uT$ gives
\begin{align*}
 F(-e^u)&=\int_{(\sigma)} K(z)M(-z)e^{-zu}\,dz,\\
 V(u)&=\int_{(\sigma)} K(z)
      \big(uM(-z)+M'(-z)\big)e^{-zu}\,dz
      =\int_{(\sigma)} B(z)K(z)M(-z)e^{-zu}\,dz .
\end{align*}
Indeed \eqref{eq:earlybeta} expresses $V$ as the expectation
with the additional multiplier $u+\log T$.
The interchange uses $\mathbb E[T^{-\sigma}(1+|\log T|)]<\infty$.
For the last equality the expression multiplying $K(z)$ is
$-\partial_z(M(-z)e^{-zu})$. Integration by parts has zero
boundary term because $K$ decreases exponentially on the line.

Shift both contours to $a_j<\sigma'<1$. The gamma ratio estimate
on vertical strips gives $M(-z)=O((1+|\Im z|)^{-s})$ at large
height, and $B$ is bounded there. The shifted integrals are
$O(e^{-\sigma' u})$ for real $u\to+\infty$. The poles crossed are
precisely $a_i$. Define $\lambda_{i,l}$ by
\[
 K(z)M(-z)=\sum_{l=1}^{m_i}\lambda_{i,l}(a_i-z)^{-l}+O(1)
 \quad(z\to a_i).
\]
Their top coefficients are nonzero. Explicitly,
\[
 \lambda_{i,m_i}=
 \frac{K(a_i)\prod_{\alpha\ne a_i}\Gamma(\alpha-a_i)}
      {\Gamma(1-a_i)^d\prod_{\alpha}\Gamma(\alpha)} .
\]
The shift to the right gives the negative residues. Expanding
$e^{-zu}=e^{-a_i u}\exp((a_i-z)u)$ therefore identifies
the $k=0$ polynomials in \eqref{eq:neg-local-basis} as
\[
 P_i(u)=\sum_{l=1}^{m_i}\frac{\lambda_{i,l}u^{l-1}}{(l-1)!}
 \quad\text{for }F,\qquad
 R_i(u)=\sum_{l=0}^{m_i-1}
 \frac{(-1)^l B^{(l)}(a_i)}{l!}P_i^{(l)}(u)
 \quad\text{for }V .
\]
To justify the identification, a difference between the two real
asymptotic expansions would have a first nonzero exponential times a
polynomial. After division by that exponential the difference cannot
decay to zero. We now use the convergent series from Step~1 for complex
$u$, so no contour shift at unbounded imaginary part is required.

\emph{Step 3. Simple minimum.}
Here $P_1=\lambda_{1,1}>0$, $R_1=B(a)P_1$ and $\log L=B(a)$.
The first nonzero polynomial in $B(a)F-V$ occurs at $a_2$.
Its leading coefficient is
$(B(a)-B(a_2))\lambda_{2,m_2}/b!$. The factor $B(a)-B(a_2)$
is negative because $B'(z)=\pi^2\csc^2(\pi z)$ on $(0,1)$.
The factor $\lambda_{2,m_2}$ is negative as well, since exactly
one gamma argument in its numerator lies in $(-1,0)$. Hence
\begin{align*}
 B(a)-V(u)/F(-e^u)
   &=c_* e^{-\Delta u}u^b(1+E(u)),\\
 c_*&=\frac{(B(a)-B(a_2))\lambda_{2,m_2}}{b!\lambda_{1,1}}>0,
 \qquad E(u)=O(1/u).
\end{align*}
These estimates are uniform in any fixed horizontal strip at the
right, since the next exponent gap is positive. The same holds
for the first derivative of $E$ by Cauchy's estimate on a wider
strip.

To invert, set $v=\log(1/\xi)$ and
$u_0=(v+b\log(v/\Delta)+\log c_*)/\Delta$.
Use the principal logarithms near the positive real axis and
continue them in the indicated sector. There $\Re v$ tends to
infinity and $\Im v$ is bounded. The desired equation is
\[
 u=\frac{v+\log c_*+b\log u+\log(1+E(u))}{\Delta}.
\]
At $u_0$ the right side minus $u_0$ is
$O(\log|v|/|v|)$, since $u_0/(v/\Delta)=1+O(\log|v|/|v|)$.
On $|u-u_0|\le1$ its derivative is $O(1/|v|)$. For sufficiently
large $\Re v$ this map takes the disc into itself and is a
contraction with ratio at most $1/2$. Iteration from $u_0$
gives a locally uniform holomorphic limit
$u=u_0+O(\log|v|/|v|)$. It agrees on the positive ray with the
real inverse by uniqueness, and exponentiation gives
\eqref{eq:neg-local-simple}. The change from $\xi$ to $q+L$ is
conformal with positive derivative, so a small reduction of the
opening before choosing $r_\epsilon$ suffices.

\emph{Step 4. The exact pole criterion.}
If \eqref{eq:neg-pole} holds, put $v=t^{1/n}$. Dividing the
expansions for $F,V$ by $t^a$ gives analytic series in $v$, with
nonzero constant denominator. As $b=0$, the series for $q+L$ begins
with $Lc_*v^e$. An analytic $e$th root, chosen positive on the
ray, gives $w=v(Lc_*+O(v))^{1/e}$ with nonzero derivative.
Inverting and using $X=-v^{-n}$ gives a pole of order $n$.

Conversely, meromorphic continuation in $w$ must give a pole of
some order $n$ by divergence on the ray. Then
$t=-1/X(-L+w^e)$ has a zero of order $n$, and $t^{1/n}$ is
a local analytic coordinate in $w$. Hence $q+L$ and $\xi$
are analytic functions of $t^{1/n}$ with order $e$.
Comparison with Step~3 forces $e/n=\Delta$ and $b=0$.
To check every later exponent, suppose $i$ is the first index
where $m_i>1$ or $n(a_i-a)$ is not integral. In the identity
\[
 t^{-a}(B(a)F-V)=\xi\, t^{-a} F
\]
the earlier contributions on both sides are ordinary series in
$t^{1/n}$. At the exponent $a_i-a$ the right side receives no
term from index $i$, since $\xi$ has positive order. On the left
the polynomial from index $i$ has degree $m_i-1$ with nonzero
leading coefficient
$(B(a)-B(a_i))\lambda_{i,m_i}/(m_i-1)!$.
If the exponent is off the grid it cannot cancel, and if it is
on the grid its positive logarithmic degree cannot cancel.
Both conclusions follow by comparing the first nonzero power and
then the highest logarithmic degree on the real ray. This proves
necessity.

\emph{Step 5. Repeated minimum.}
Write $l=m-1\ge1$ and
$P_1(u)=\gamma u^l(1+\eta/u+O(u^{-2}))$.
On any closed sector $|\arg u|\le\pi/2-\epsilon$ the terms with
larger exponents are exponentially small relative to $e^{-au}$
times any fixed negative power of $u$. The denominator after
division by $e^{-au}$ is asymptotic to $\gamma u^l$ there.
Using $P_1'/P_1=l/u-\eta/u^2+O(u^{-3})$ and
$P_1''/P_1=l(l-1)/u^2+O(u^{-3})$ gives
\begin{align*}
 B(a)-V(u)/F(-e^u)
 &=\frac{A}{u}+\frac{D_*}{u^2}+O(u^{-3}),\\
 A&=lB'(a),\qquad
 D_*=-\eta B'(a)-\tfrac12 l(l-1)B''(a).
\end{align*}
Put $v=1/u$. For $\xi$ approaching zero in a slightly smaller
sector about the positive ray, the circle
$|v-\xi/A|=K_0|\xi|^2$ stays inside the first sector for small
$|\xi|$. Choose $K_0>2|D_*|/A^3+1$.
On this circle the modulus $AK_0|\xi|^2$ of $Av-\xi$
dominates the modulus of $D_*v^2+O(v^3)$. Rouch\'e's theorem
gives a unique simple solution inside. It varies holomorphically
by the implicit function theorem and uniqueness, and agrees with
the real solution. Substitution gives
\[
 v=\xi/A-D_*\xi^2/A^3+O(\xi^3),\qquad
 u=A/\xi+D_*/A+O(\xi).
\]
This proves \eqref{eq:neg-local-multi} with $B_*=D_*/A$.
Growth on the positive ray exceeds every power even after a
finite power substitution, proving the last assertion.
\end{proof}

\begin{corollary}[A divisibility test for arithmetic tuples]
\label{cor:neg-arith}
Suppose the smallest parameter is simple. For an arithmetic tuple
of rank at least two let $k=1/(a_2-a_1)$. There is a pole on the
original branch at $-L$ precisely under the following conditions.
The entries $N_i$ are pairwise distinct, $k$ is an integer, and
either every $N_i$ divides $k$, or every $2k/N_i$ is an odd
integer. The pole order is then $k$.
\end{corollary}

\begin{proof}
A reduced fraction has a unique denominator, so multiplicities
are all one precisely when the entries are distinct.
By \eqref{eq:neg-pole} at $e=1$, the residues of $k\alpha$
modulo one must be equal for every parameter $\alpha$. As the
fractions occur with their complements, that common residue equals
its negative and hence is either zero or $1/2$. Taking the
fractions $1/N_i$ proves necessity. Conversely if every $N_i$
divides $k$ the residues are all zero. If $2k/N_i$ is an odd
integer, $N_i$ is even and every reduced numerator is odd, so each
residue is $1/2$. Either case gives the criterion.
\end{proof}

For example, the rank-four list $(5)$ has $a_1=1/5$, $a_2=2/5$
and a pole of order five. The tuple $(2,2,3)$ has minimum $1/3$
and second distinct parameter $1/2$ of multiplicity two.
Its leading divergence contains a logarithm and does not become
a pole under a finite power substitution. Four copies of $2$
give the repeated minimum and $A=3\pi^2$.

The proof identifies the branch through the real segment and
proves a left slit with arbitrarily small excluded angle in the
simple-minimum case. For a repeated minimum the above sector estimate
alone does not yield that stronger angular assertion suggested in
\cite[p.~202]{KR}. Nor does regularity on the first circle apart
from $\rho$ decide the existence of a more distant natural boundary,
a question raised in \cite[p.~201]{KR}.

\section{Products with unequal denominators and the sharp boundary exponent}
\label{app:uniform-beta}

The distinction between a period and its coordinate in
Corollary~\ref{cor:mix-full} becomes important at numerator one.
For the beta products of Corollary~\ref{cor:betageneral} write
\[
 H(x)=e^E Q_0(x)/x,\qquad
 a=\min_i a_i,\qquad m=\#\{i:a_i=a\}.
\]
Thus $H(0)=1$. With $Y=-\log T$ as in
Theorem~\ref{th:all-real}, $E=\mathbb E Y$.

\begin{theorem}\label{th:mix-extended}
The logarithmic decay exponent of the coordinate is
\begin{equation}\label{eq:beta-decay}
 \lim_{R\to\infty}\frac{-\log H(-R)}{\log R}
 =\nu(H):=\begin{cases}
 1,&a<1,\\
 m/(m+1),&a=1 .
 \end{cases}
\end{equation}
Consider any product of periods $F_j$ and normalized coordinates
$H_k$ from these beta laws with nonnegative exponents,
\[
 J(x)=\prod_j F_j(r_j x)^{p_j}\prod_k H_k(t_k x)^{q_k},
 \qquad 0<r_j,t_k\le1.
\]
For either $J$ or $(1-1/J)/x$ to be a Hausdorff series it is necessary
that
\begin{equation}\label{eq:weighted-budget}
 \sum_j p_j\min_i a_{ji}+\sum_k q_k\nu(H_k)\le1 .
\end{equation}
Theorem~\ref{th:sharpglobal} below completes the converse for all
these products. Here we first prove sufficiency if each coordinate
factor has $a<1$ or comes from a single pair $(a_1,b_1)=(1,2)$.
In particular, for the uniform beta variable, $H^\lambda$ with
$\lambda\ge0$ is Hausdorff precisely for $\lambda\le2$.
\end{theorem}

\begin{proof}
\emph{Step 1. The decay exponent.}
Let $f$ denote the density of $Y$. The density of $-\log T_i$
multiplied by $e^{ay}$ is
\[
 c_i e^{-(a_i-a)y}(1-e^{-y})^{b_i-a_i-1},
 \qquad c_i=1/\mathrm{B}(a_i,b_i-a_i).
\]
For $a_i=a$ it is a constant $c_i$ plus an absolutely integrable
remainder with exponential decay at infinity. All other factors
are integrable and decay exponentially. The convolution proof of
Proposition~\ref{prop:negative-end} applies with absolute values
in the estimates for the remainders. Thus
\[
 g(y)=e^{ay}f(y)=P(y)+O(e^{-\delta y})
 \quad(y\to\infty)
\]
for a polynomial of degree $m-1$ with leading coefficient
$\gamma>0$ and some $\delta>0$. If $a<1$ the same quotient
calculation in \eqref{eq:revratio} gives convergence of
$-Q_0(-R)$ to $\exp(-\pi\cot(\pi a))>0$. This yields the
first line of \eqref{eq:beta-decay}.

If $a=1$, put $u=\log R$ and
\[
 I_l(u)=\int_0^\infty\frac{y^l g(y)}{1+e^{y-u}}\,dy,\qquad l=0,1.
\]
Multiplying numerator and denominator in the logarithmic ratio
by $R$ gives $-\log H(-R)=I_1(u)/I_0(u)-E$.
For $y\ge0$,
\[
 \left|\frac1{1+e^{y-u}}-\mathbf1_{\{y<u\}}\right|
 \le e^{-|y-u|}.
\]
The part of the error integral on $[0,1]$ is $O(e^{-u})$
by local integrability. On $[1,\infty)$ use
$y^l g(y)=O(1+y^{m+l-1})$ and translate by $u$.
The error is $O(1+u^{m+l-1})$, since all polynomial moments
of $e^{-|y-u|}$ in $y-u$ are finite. Consequently
\[
 I_l(u)=\int_0^u y^l g(y)\,dy+O(1+u^{m+l-1})
       =\frac{\gamma}{m+l}u^{m+l}+O(1+u^{m+l-1}).
\]
The second line of \eqref{eq:beta-decay} follows by division.

\emph{Step 2. An exact phase bound at $(1,2)$.}
For $T$ uniform on $(0,1)$, $\mathbb E Y=1$.
Integrating the geometric series with and without the factor
$\log T$ gives
\[
 F(x)=-\frac{\log(1-x)}{x},\qquad
 \log H(x)=1+\frac{\operatorname{Li}_2(x)}{\log(1-x)} ,
 \qquad \operatorname{Li}_2(x)=\sum_{j\ge1}x^j/j^2
 \quad (|x|<1).
\]
The singularities at zero are removable. On the slit plane use
the continuation given by $\operatorname{Li}_2'(x)=-\log(1-x)/x$.
At $x=1+e^u$ on the upper side of the cut put
\[
 A(u)=\operatorname{Li}_2(1+e^u+i0)+(u-i\pi)\log(1+e^u).
\]
The cut value of $\log(1-x)$ is $u-i\pi$. Differentiation cancels
the two terms containing $(u-i\pi)e^u/(1+e^u)$. Hence
$A'(u)=\log(1+e^u)$ and $A(-\infty)=\pi^2/6$ by continuity at
one and the sum of the inverse squares. In particular $A$ is real,
positive and increasing. Dividing the formula for $A$ by $u-i\pi$
yields
\[
 \frac1\pi\Im\log H(1+e^u+i0)=\frac{A(u)}{u^2+\pi^2}.
\]
For $u\le0$ use $\log(1+e^u)\le e^u$ to get
$A(u)\le\pi^2/6+1$. For $u\ge0$ use
$\log(1+e^u)=u+\log(1+e^{-u})\le u+e^{-u}$ to get
$A(u)\le\pi^2/6+2+u^2/2$. Since $\pi^2/6+2<\pi^2/2$,
the phase is strictly below $\pi/2$. Also $A(u)=u^2/2+O(1)$
as $u\to+\infty$, so the bound is sharp. The imaginary part of
$\log H$ is bounded on the upper half-plane by its Hausdorff
representation from Corollary~\ref{cor:betageneral}. Poisson
extension therefore gives the same upper bound throughout.

\emph{Step 3. The product.}
For every factor take the logarithm vanishing at zero.
As in Theorem~\ref{th:mix-cone}, either Hausdorff property implies
$0\le\Im\log J\le\pi$ in the upper half-plane and then both
representations by the Poisson estimate. That proof uses only
boundedness of the phase and vanishing boundary phase on $x<1$.
In particular $(1+R)^{-1}\le J(-R)\le1$.
Dilation does not affect the logarithmic exponent since
$\log(rR)/\log R\to1$ for fixed $r>0$. Apply
Theorem~\ref{th:periodphase} and \eqref{eq:beta-decay} to
$-\log J(-R)/\log R$ to obtain \eqref{eq:weighted-budget}.
Conversely each period phase is at most $\pi\min_i a_{ji}$.
A coordinate with $a<1$ has phase at most $\pi$ by
Corollary~\ref{cor:betageneral}, and Step~2 gives the bound $\pi/2$
for the uniform variable. In the stated range all phases are thus
bounded by $\pi$ times their weights in \eqref{eq:weighted-budget}.
Adding proves sufficiency. For the single uniform factor the
condition becomes $\lambda/2\le1$.
\end{proof}

\subsection{The entire one-factor boundary family}
\label{sec:onebeta}

\begin{proposition}\label{pr:onebeta}
The sufficiency statement in Theorem~\ref{th:mix-extended} holds
also when any of the uniform factors are replaced by single
beta laws of parameters $(a_1,b_1)=(1,1+\beta)$ with $\beta>0$.
The sharp exponent for a single such factor is two.
\end{proposition}

\begin{proof}
For a single such law $T$ has density $\beta(1-t)^{\beta-1}$
on $0<t<1$. Put $D(x)=\mathbb E[\log T/(1-xT)]$,
$E=\psi(1+\beta)-\psi(1)$, and define $Y(x)=\log x+D(x)/F(x)$
in the upper half-plane. The only extra assertion needed for
Step~3 of Theorem~\ref{th:mix-extended} is the upper bound $\pi/2$
for the imaginary part of $Y$ on the upper cut, since there
$\Im\log H=\Im Y$.

\emph{Step 1. A differential identity on the cut.}
Writing $A_j=\mathbb E T^j$ we have
$(j+\beta)A_j=jA_{j-1}$ for $j\ge1$. Differentiation in the
real moment index gives
$(j+\beta)[x^j]D-j[x^{j-1}]D=A_{j-1}-A_j$.
For $\mathcal D=(1-x)\theta_x+\beta-x$ it follows that
\[
 \mathcal D F=\beta,\qquad
 \mathcal D D=1-\beta E-(1-x)F.
\]
The constants follow from $A_0=1$ and $D(0)=-E$. Taking the
derivative of the quotient and adding the logarithm gives
\[
 (1-x)\theta_xY=\frac{\beta(c+\log x-Y)}{F},
 \qquad c=1/\beta-E=\psi(1)-\psi(\beta).
\]
At $x=1+e^u$ put $P=1-1/x$ and $\varepsilon=1/x$.
The upper boundary values, with principal values at the simple
pole, satisfy
\begin{align*}
 \frac{xF}{\beta P^{\beta-1}}&=R+i\pi,\qquad
 R=\operatorname{PV}\int_0^{1/P}\frac{v^{\beta-1}}{v-1}\,dv,\\
 Y&=-\frac{J}{R+i\pi},\qquad
 J=P^{1-\beta}\int_0^1(1-t)^{\beta-1}
               \frac{\log(t/\varepsilon)}{t-\varepsilon}\,dt .
\end{align*}
Indeed use $v=(1-t)/P$ for $F$. For $YF$ the numerator
$\log(xt)$ vanishes at $t=\varepsilon$, cancelling the pole.
The cut values may be differentiated locally by the differential
equations, whose coefficients are regular there.
Since $1/P=1+e^{-u}$, differentiating the upper limit gives
$R'=-P^{1-\beta}$. Also $dY/du=P Y_x x$.
The displayed differential identity gives
\[
 Y'=\frac{R'(c+\log x-Y)}{R+i\pi},\qquad
 -J'=\big((R+i\pi)Y\big)'=R'(c+\log x).
\]
Consequently
\[
 K=R^2+\pi^2-2J,\qquad
 K'=2R'(R+c+\log x),\qquad
 (R+c+\log x)'=P-P^{1-\beta}<0 .
\]

\emph{Step 2. The endpoint constants.}
Define
\[
 c_0=\int_0^1\frac{(1-t)^{\beta-1}-1}{t}\,dt,\qquad
 c_1=\int_0^1\frac{(1-t)^{\beta-1}-1}{t}\log t\,dt .
\]
Subtract $1/z$ from
$\Gamma(z)\Gamma(\beta)/\Gamma(z+\beta)$, and expand at $z=0$.
Indeed the logarithm of $z$ times this beta integral is
$cz+(\psi'(1)-\psi'(\beta))z^2/2+O(z^3)$.
By exponentiation and differentiation under the integral,
\[
 c_0=c,\qquad 2c_1=c^2+\pi^2/6-\psi'(\beta).
\]
In $R$ integrate $1/(v-1)$ explicitly, leaving the regular
integrand $(v^{\beta-1}-1)/(v-1)$. Its integral up to one
is $-c$. Thus $R=-u-c+O(e^{-u})$ as $u\to\infty$,
so $R+c+\log x$ decreases to zero and $K$ is strictly decreasing.

For $\beta=1$, the displayed expression for $J$ coincides
with $A(u)$ in the preceding proof. There
\[
 J_1=u^2/2+\pi^2/3+o(1)
\]
because $\int_0^\infty\log(1+e^{-t})\,dt
=\sum_{j\ge1}(-1)^{j-1}/j^2=\pi^2/12$.
For the difference $P^{\beta-1}J-J_1$, put
$g(t)=(1-t)^{\beta-1}-1$. In its integral one may replace
$(t-\varepsilon)^{-1}$ by $t^{-1}$ with error $o(1)$.
On $0<t<2\varepsilon$ use $g(t)=O(t)$ and
$t=\varepsilon v$, so the error is $O(\varepsilon)$ by
integrability of $\log v/(v-1)$ on $(0,2)$.
On $2\varepsilon<t<1/2$ the error is bounded by a constant
times $\varepsilon\int_{2\varepsilon}^{1/2}\log(t/\varepsilon)\,dt/t$,
which is $O(\varepsilon\log^2\varepsilon)$.
On $1/2<t<1$ it is $O(\varepsilon|\log\varepsilon|)$ by
integrability of $g$. We obtain
\[
 J=J_1+c\log x+c_1+o(1)
   =u^2/2+cu+\pi^2/3+c_1+o(1),
\]
where multiplication by $P^{1-\beta}=1+O(\varepsilon)$ has no
effect on the displayed terms.

\emph{Step 3. The phase.}
Substitution yields
\[
 K(+\infty)=c^2+\pi^2/3-2c_1
           =\pi^2/6+\psi'(\beta)>0,
\]
using $\psi'(\beta)=\sum_{j\ge0}(j+\beta)^{-2}$. By monotonicity,
$K>0$ everywhere, so
\[
 0<\frac{\Im Y}{\pi}=\frac{J}{R^2+\pi^2}<\frac12 .
\]
The expansions just computed show that the limit is $1/2$.
Poisson extension and the product argument in
Theorem~\ref{th:mix-extended} complete the proof.
\end{proof}

\subsection{Two boundary factors with arbitrary denominators}
\label{sec:twobeta}

\begin{theorem}\label{th:twobeta}
Let $T=T_bT_c$, where $T_b$ and $T_c$ are independent with
densities $b(1-t)^{b-1}$ and $c(1-t)^{c-1}$ on $(0,1)$,
respectively, for arbitrary $b,c>0$. Thus the denominator
parameters of Corollary~\ref{cor:betageneral} are $1+b,1+c$.
On the upper cut the normalized coordinate satisfies
\[
  0<\Im\log H(x+i0)<\frac{2\pi}{3}\quad (x>1),\qquad
  \lim_{x\to+\infty}\Im\log H(x+i0)=\frac{2\pi}{3}.
\]
For either $H^\lambda$ or $(1-H^{-\lambda})/x$ to be a Hausdorff
series, with $\lambda\ge0$, it is necessary and sufficient that
$\lambda\le3/2$. The budget~\eqref{eq:weighted-budget} is sufficient
in full generality whenever each coordinate with $a=1$ has at most
two factors. There is no restriction on the number of factors in
the other coordinates or in the periods.
\end{theorem}

The proof uses a second probability space. On it the two
independent variables have densities on the whole real line.
Their sum gives three truncated moments which control the two
boundary values of the differential equation. We first record
the comparison for these moments.

\begin{lemma}\label{lem:two-clip}
Let $X$ have a continuous positive log-concave density on
$\mathbb R$ with finite third absolute moment. Set $Z=X_+$,
$h=\mathbb E Z$, $v=\operatorname{Var}Z$, $M_k=\mathbb E Z^k$.
Then
\[
  M_3\le\frac{3 M_2^2}{2h}.
\]
When $v\le h^2$, we also have
\[
  M_3\le h^3+3hv+2v^{3/2}.
\]
\end{lemma}
\begin{proof}
The survival function $S(t)=\Pr(X>t)$ is log-concave by
Pr\'ekopa's theorem, applied to the density translated by $t$
and integrated on the positive half-line. On $t>0$ compare $S$
to $A e^{-kt}$ with $k=2h/M_2$, $A=hk$. Their integrals are
both $h$ and their first moments are both $M_2/2$, using
$M_j=j\int_0^\infty t^{j-1}S(t)\,dt$. The set where
$S>A e^{-kt}$ is an interval by log-concavity. Unless the
functions agree almost everywhere, the difference has both
signs and must change sign twice. Indeed one sign change at
$d$ would make the integral of the difference times $t-d$
strictly of one sign. Denote the two changes by $d_1,d_2$.
The difference times $(t-d_1)(t-d_2)$ is nonpositive.
Only the quadratic term survives upon integration, so
$M_3/3\le 2A/k^3=M_2^2/(2h)$.

For the other inequality take $a=h-\sqrt v\ge0$ and let
$Z_*=a+\sqrt v\,L$, where $L$ is exponential of mean one.
This variable has the same first two moments as $Z$. The signed
measure $\mathcal L(Z)-\mathcal L(Z_*)$ is positive on $[0,a)$,
including any atom at zero, and on $t>a$ its density is positive
on at most one interval by log-concavity of the density of $X$.
When $a=0$ the atom at zero is still positive. There are thus
at most three changes of sign, beginning with the positive part.
There must be three unless the measure vanishes. Otherwise a
polynomial of degree at most two, with one root at each change
and a suitable overall sign, would have strictly positive integral
against it. In this argument a first change at zero is allowed,
since a root there kills the atom and leaves the strict sign on
an interval. Multiplying by the monic cubic with the three changes
as roots gives a nonpositive integral. The terms of degree less
than three cancel, and
\[
 M_3\le \mathbb E Z_*^3
 =a^3+3a^2\sqrt v+6av+6v^{3/2}
 =h^3+3hv+2v^{3/2}.
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:twobeta}]
\emph{Step 1. Two forms of the density.}
Write $B=b+c$, $x=e^u>1$, $s=1-e^{-u}$, and put
\[
 g(u)=\int_0^u(1-e^{-w})^{b-1}(1-e^{-(u-w)})^{c-1}\,dw.
\]
Then $bc\,e^{-u}g(u)$ is the density of $-\log T$. On writing
$z=(1-e^{-w})/s$, the second parenthesis becomes
$s(1-z)/(1-sz)$ and $dw=s\,dz/(1-sz)$. Thus
\[
 g(u)=s^{B-1}h(u),\qquad
 h(u)=\int_0^1 z^{b-1}(1-z)^{c-1}(1-sz)^{-c}\,dz .
\]
Let $\sigma(w)=1/(1+e^{-w})$, and define independent real
variables $V_b,V_c$ by $\Pr(V_d\le w)=\sigma(w)^d$ for
$d=b,c$. For $W=V_b+V_c$, the substitution $z=\sigma(w)$
and then integration of indicators give
\begin{align*}
 h(u)&=\int_{\mathbb R}\sigma(w)^b\sigma(u-w)^c\,dw\\
     &=\mathbb E\int_{\mathbb R}{\bf1}_{V_b\le w\le u-V_c}\,dw
      =\mathbb E(u-W)_+ .
\end{align*}
The densities $d\,\sigma^d(1-\sigma)$ are log-concave, since
both $\log\sigma$ and $\log(1-\sigma)$ have negative second
derivative. The density of $W$ is positive and log-concave by
convolution. Both tails decay exponentially. Put
\[
 D=\mathbb E(W-u)_+,\qquad \delta=\Pr(W>u),
\]
so $D'=-\delta$. In the remainder of this proof a prime on
a function of $u$ denotes differentiation in $u$.

\emph{Step 2. Boundary values and the differential equation.}
Set $F(x)=\mathbb E(1-xT)^{-1}$ and
$F_1(x)=\mathbb E[\log T/(1-xT)]$. Use the upper values and put
\[
 A=\Re\frac{xF(x)}{bc},\qquad
 N=-\frac{x}{bc}\big(F(x)\log x+F_1(x)\big),
 \qquad R=A/g,\quad J=N/g .
\]
The quantity $N$ is real because $\log(xT)$ vanishes at the
pole. In the variable $w=-\log T$ we obtain
\begin{align*}
 \frac{xF(x)}{bc}&=A+i\pi g(u),\qquad
 A=\operatorname{PV}\int_0^\infty\frac{g(w)}{e^{w-u}-1}\,dw,\\
 N&=\int_0^\infty\frac{(w-u)g(w)}{e^{w-u}-1}\,dw>0.
\end{align*}
Consequently $\log x+F_1/F=-J/(R+i\pi)$ and
\begin{equation}\label{eq:twocut}
 \frac{\Im\log H(x+i0)}{\pi}=\frac{J}{R^2+\pi^2}.
\end{equation}
We must show $K=2(R^2+\pi^2)-3J>0$.

Let $\theta=x\,d/dx$, and define
\[
 \mathcal L=(\theta+b-1)(\theta+c-1)-x\theta^2,\qquad
 C=2\psi(1)-\psi(b)-\psi(c),\qquad y=u+C .
\]
For $\Re z>0$ put
$G(z)=\mathrm B(z,b)\mathrm B(z,c)$, the Laplace transform
of $g$. For $|x|<1$ consider
$\sum_{j\ge0}G(j+1+t)x^{j+1+t}$ with $t$ near zero.
The identity $(z+b)(z+c)G(z+1)=z^2G(z)$ cancels all
but the initial term under $\mathcal L$, leaving
$(t+b)(t+c)G(1+t)x^{1+t}$. At $t=0$ this is $x$.
Its derivative is $x(\log x+C)$ by the digamma recurrence.
The series and its derivative at zero are $xF/(bc)$ and
$x(F\log x+F_1)/(bc)$. Continuation gives
\[
 \mathcal Lg=0,\qquad \mathcal L A=x,\qquad \mathcal L N=-xy .
\]
Here $\theta=d/du$ on the cut, whose interior points are ordinary
points of the equation. After division by $1-x$ the first
derivative coefficient is $(2-B)s'/s$. Since
$s^{2-B}g^2=s^B h^2$, the equation for a quotient gives
\begin{equation}\label{eq:twodifferential}
 (s^B h^2R')'=-h,\qquad (s^B h^2J')'=y h.
\end{equation}
Indeed the right sides before simplification are
$s^{2-B}g\,x/(1-x)$ and $-s^{2-B}g\,xy/(1-x)$.

\emph{Step 3. Determining both integration constants.}
Set
\[
 V=2\psi'(1)+\psi'(b)+\psi'(c),\quad
 U=2\psi'(1)-\psi'(b)-\psi'(c),\quad
 M=2\psi''(1)-\psi''(b)-\psi''(c).
\]
In particular $U+V=2\pi^2/3$. The beta integral gives
\[
 \mathbb E e^{-zV_d}
     =\frac{\Gamma(d-z)\Gamma(1+z)}{\Gamma(d)}
\]
near $z=0$. The first three derivatives of the logarithm of
$\mathbb E e^{-zW}$ are therefore $C,V,M$ at zero. In particular
$y=\mathbb E(u-W)$, $h=y+D$. With $M_j=\mathbb E(u-W)_+^j$
we have $M_1=h$, $M_2'=2h$, $M_3'=3M_2$ and
\begin{align*}
 h&=y+O(e^{-\epsilon u}),\\
 M_2&=y^2+V+O(e^{-\epsilon u}),\\
 M_3&=y^3+3Vy+M+O(e^{-\epsilon u})
 \qquad (u\to\infty).
\end{align*}
The errors follow by integrating the positive tail of $W$,
and $\epsilon>0$ may decrease from line to line. In particular
$g(u)=u+C+O(e^{-\epsilon u})$, with the same exponential error
after one derivative, since $h'=1-\delta$.

The expansion of $\log(z^2G(z))$ is
$Cz+Uz^2/2+Mz^3/6+O(z^4)$, by writing
$z\Gamma(z)=\Gamma(1+z)$. For $g_0(w)=g(w)-w-C$ this gives
\begin{align*}
 \int_0^\infty g_0(w)\,dw&=(C^2+U)/2,\\
 -\int_0^\infty w g_0(w)\,dw&=(C^3+3CU+M)/6 .
\end{align*}
Indeed the transform of $g_0$ is $G(z)-z^{-2}-Cz^{-1}$
and is regular at zero. Integrating to $u$ instead of infinity
in the two remainder integrals costs an exponentially small error.
Consequently
\begin{align*}
 \int_0^u g(w)\,dw&=y^2/2+U/2+O(e^{-\epsilon u}),\\
 \int_0^u(u-w)g(w)\,dw&=y^3/6+Uy/2+M/6+O(e^{-\epsilon u}).
\end{align*}
To recover the two boundary integrals use
\[
 \frac1{e^t-1}=-{\bf1}_{t<0}+\ell(t),\qquad
 \ell(t)=\frac{\operatorname{sgn}t}{e^{|t|}-1}.
\]
The odd kernel $\ell$ has first moment
$2\int_0^\infty t/(e^t-1)\,dt=2\zeta(2)=\pi^2/3$.
Thus its integrals against $y+t$ and $t(y+t)$ on the real line
are $\pi^2/3$ and $\pi^2y/3$, with principal value in the first
case. These are the corrections up to exponentially small errors.
In detail, on $|t|\le u/2$ replace $g(u+t)$ by $y+t$.
The constant error at $t=0$ cancels against $\ell$ on this
symmetric interval. The remaining error is bounded by
$O(|t|e^{-\epsilon u/2})$ by the derivative bound. Outside
this interval the exponential decay of $\ell$, local integrability
of $g$ and its linear growth suffice, also with one factor of $t$.
We conclude
\begin{align}
 R&=-y/2+V/(2y)+O(e^{-\epsilon u}),\notag\\
 J&=y^2/6+U/2+\pi^2/3+M/(6y)+O(e^{-\epsilon u}),\notag\\
 \lim_{u\to\infty}K&=-V+\pi^2-3U/2=V/2 .
 \label{eq:twolimits}
\end{align}

By~\eqref{eq:twodifferential}, for constants $c_1,c_2$,
\[
 s^B h^2R'=-M_2/2+c_1,\qquad
 s^B h^2J'=y M_2/2-M_3/6+c_2.
\]
The second primitive follows by differentiating and cancelling
$M_2/2$ against $M_3'/6$. On inserting the expansions of $M_j$,
\[
 R'=-1/2+(c_1-V/2)y^{-2}+O(e^{-\epsilon u}),\quad
 J'=y/3+(c_2-M/6)y^{-2}+O(e^{-\epsilon u}).
\]
Integrating and comparing the $1/y$ coefficients with
\eqref{eq:twolimits} shows that both constants vanish.

\emph{Step 4. The differential inequality.}
All quantities below are functions of $u>0$. Put
\[
 v=M_2-h^2,\qquad t=\sqrt v/h,\qquad
 q=\frac{M_2}{2h^2}=\frac{1+t^2}{2},\qquad \tau=s^{-B}-1 .
\]
We have $v>0$, $v'=2h\delta$, and $t$ is nonincreasing.
In fact
\[
 (t^2)'=\frac2{h^3}(h^2-M_2 h')\le0
\]
by Cauchy--Schwarz, since $h'=\Pr(u-W>0)$. Also $t\to0$.
Introduce the functions
\[
 L=R+y/2-\frac{v}{2h},\qquad G_*=4L-D,\qquad
 H_*=\frac{M_3}{M_2}-h-\frac{2v}{h}.
\]
Using $h'=1-\delta$ and the two primitives, we obtain
\begin{align*}
 R'&=-q(1+\tau),\qquad
 J'=q(1+\tau)\left(y-\frac{M_3}{3M_2}\right),\\
 L'&=-q(1+\tau)+1/2-\delta+\tfrac12t^2(1-\delta)
     =-q\tau-(q+1/2)\delta,\\
 G_*'&=-4q\tau-(4q+1)\delta,\\
 K'&=q(1+\tau)\left(\frac{M_3}{M_2}-3y-4R\right)
     =q(1+\tau)(H_*-G_*).
\end{align*}
As $L,D\to0$ at infinity, the third identity implies
\begin{equation}\label{eq:twodrift}
 G_*(u)\ge 2T_0(u)+3D(u),\qquad
 T_0(u)=\int_u^\infty\tau(w)\,dw.
\end{equation}
Here $q\ge1/2$ and $\int_u^\infty\delta(w)\,dw=D(u)$.

If $t\ge1$, the first bound in Lemma~\ref{lem:two-clip},
applied to $X=u-W$, gives
\[
 H_*\le\frac{3M_2}{2h}-h-\frac{2v}{h}
       =\tfrac12h(1-t^2)\le0.
\]
Thus $K'<0$ there. If $t\le1$, use the second bound instead.
After multiplying by $M_2$, the numerator in the estimate for
$H_*$ becomes
\[
 h^3+3hv+2v^{3/2}-(h+2v/h)(h^2+v)
 =2v^{3/2}(1-t).
\]
We have proved
\begin{equation}\label{eq:twoKprime}
 K'\le(1+\tau)\big(h f(t)-qG_*\big),\qquad
 f(t)=t^3(1-t),\quad 0<t\le1.
\end{equation}

\emph{Step 5. A comparison function with the same limit.}
On the final interval where $t\le1$ put
\[
 P=\tfrac12v(1-t)^2-\tfrac25G_*(h-\sqrt v).
\]
Since $\tau$ and $\delta$ decay exponentially, $G_*$ decays
exponentially as well by its derivative and its limit zero. By
\eqref{eq:twolimits}, $P$ and $K$ thus have common limit $V/2$.
To differentiate the first term, its partial derivatives with
respect to $v,h$ are $(1-t)(1-2t)/2$ and $h f(t)$, respectively.
Also $(\sqrt v)'=\delta/t$. It follows that
\begin{align*}
 P'&=h\delta(1-t)(1-2t)+(1-\delta)h f(t)\\
   &\quad+\tfrac25(4q\tau+(4q+1)\delta)h(1-t)
           -\tfrac25G_*(1-\delta-\delta/t).
\end{align*}
Consequently~\eqref{eq:twoKprime} gives
\begin{align*}
 P'-K'
 &\ge h(1-t)\tau\left(\tfrac85 q-t^3\right)\\
 &\quad+h(1-t)\delta\left(1-2t-t^3+\tfrac25(4q+1)\right)\\
 &\quad+G_*\left(q(1+\tau)-\tfrac25(1-\delta-\delta/t)\right).
\end{align*}
Each of the first two parentheses is nonnegative, as
$q=(1+t^2)/2\ge t$ and
\[
 1-2t-t^3+\tfrac25(4q+1)
   =\tfrac15(1-t)(5t^2+t+11).
\]
The last parenthesis is at least $1/10$ since $q\ge1/2$.
The choice $2/5$ makes the middle polynomial vanish at $t=1$
while leaving strict room in the last inequality. As $t$ is
nonincreasing, we may integrate on the entire interval from
any $u$ with $t(u)\le1$ to infinity. The common limit yields
\begin{equation}\label{eq:twoP}
 K(u)-P(u)\ge\frac1{10}\int_u^\infty G_*(w)\,dw>0.
\end{equation}

\emph{Step 6. Positivity even where the comparison function is
negative.}
It suffices to check that $K$ is strictly positive whenever
$K'\ge0$. Indeed, if $K(u_0)\le0$ then the positive limit at
infinity ensures a minimum on $[u_0,\infty)$ at a finite point.
At such a point the derivative is nonnegative, even for a minimum
at the left endpoint.

At any point with $K'\ge0$ we have already proved that $t<1$.
By~\eqref{eq:twoKprime}, $qG_*\le h t^3(1-t)$.
Since $q\ge t$, we have $G_*\le h t^2(1-t)$. Consequently
\[
 P=h(1-t)\left(\tfrac12 h t^2(1-t)-\tfrac25G_*\right)
 \ge\tfrac1{10} h^2t^2(1-t)^2>0.
\]
This proves $K>0$ by~\eqref{eq:twoP} and the minimum argument.

Equation~\eqref{eq:twocut} gives the claimed upper bound.
The expansions in~\eqref{eq:twolimits} give the boundary limit,
since $J\sim y^2/6$ and $R^2\sim y^2/4$. The bounded harmonic
extension argument of Theorem~\ref{th:mix-extended} transfers
the bound to the upper half-plane. Adding the phases of the
factors as in that theorem proves sufficiency of the budget, and
its necessity already follows from the negative ray.
\end{proof}

\subsection{The direction of approach for every number of factors}
\label{sec:allunitphase}
\begin{proposition}\label{pr:allunitphase}
For $m\ge1$ independent beta factors with parameters $(1,d_i)$,
$d_i>0$, define
\[
 C=\sum_{i=1}^m(\psi(1)-\psi(d_i)),\qquad
 V=m\pi^2/6+\sum_{i=1}^m\psi'(d_i),\qquad y=\log x+C.
\]
For each fixed tuple we have, as $x\to+\infty$,
\[
 \frac{\Im\log H(x+i0)}{\pi}
   =\frac{m}{m+1}\left(1-\frac{V}{y^2}+O(y^{-3})\right).
\]
In particular the phase is strictly below the proposed sharp bound
on some final interval, since $V>0$.
\end{proposition}
\begin{proof}
Write $u=\log x$, $U=m\pi^2/6-\sum_i\psi'(d_i)$. Define
$g$ as the convolution on the positive half-line of
$(1-e^{-w})^{d_i-1}$. The formulas for $A,N$ in Step 2 of the
preceding proof remain valid with $bc$ replaced by $\prod_i d_i$.
The desired ratio is $Ng/(A^2+\pi^2g^2)$.

For $k\ge0$ set $p_k(y)=y^k/k!$ and for $k<0$ put $p_k=0$.
The Laplace transform of $g$ is
\[
 \prod_i\mathrm B(z,d_i)=z^{-m}e^{Cz}
       \left(1+Uz^2/2+O(z^3)\right).
\]
The polynomial at infinity of $g$, and those of its first and
second integrals from zero, are read from the principal parts
after division by $1,z,z^2$, respectively. To justify this, write
each factor in the convolution as $1+r_i$. Both $r_i(w)$ and
$w r_i'(w)$ are $O(w^{\min(d_i-1,0)})$ near zero and decay
exponentially at infinity. A convolution of any nonempty subset
of the $r_i$ thus decays exponentially together with its first
derivative. Indeed write the variables as $w t_i$ on the fixed
simplex $\sum_i t_i=1$ with Jacobian $w^{k-1}$ for $k$ factors.
Differentiation introduces $t_i r_i'(w t_i)$, and for $w\ge1$
the integrand and derivative are bounded by a polynomial in $w$
times $e^{-\epsilon w}\prod_i t_i^{\min(d_i-1,0)}$, an integrable
weight. Convolution with copies of $1$ amounts to integration,
producing polynomials plus exponentially small remainders with
the same derivative control. A polynomial term $p_k(u)$ has
transform $z^{-k-1}$, while the remainder is regular at zero.
This proves the asserted rule, including the translation by $C$.

Use again the odd kernel $\ell$ of Step 3. Against $g(u+t)$ its
leading correction is $\pi^2 g'(u)/3$, and against $t g(u+t)$
it is $\pi^2g(u)/3$. Indeed expand the polynomial part at $u$,
use parity and the first moment of $\ell$, and bound the exponential
remainder as in that step. The next polynomial contributions use
at least three derivatives in the first integral and two in the
second, since all positive absolute moments of $\ell$ are finite.
Combining the principal parts and these corrections gives
\begin{align*}
 g&=p_{m-1}+(U/2)p_{m-3}+O(y^{m-4}),\\
 A&=-p_m+(\pi^2/3-U/2)p_{m-2}+O(y^{m-3}),\\
 N&=p_{m+1}+(\pi^2/3+U/2)p_{m-1}+O(y^{m-2}),
\end{align*}
where the argument is $y$. After factoring out $p_{m+1}p_{m-1}$
and $p_m^2$ respectively, the coefficients of $y^{-2}$ in the
numerator and denominator are
\begin{align*}
 a&=\tfrac U2\big((m-1)(m-2)+m(m+1)\big)
                         +\tfrac{\pi^2}3m(m+1),\\
 b&=(U-2\pi^2/3)m(m-1)+\pi^2m^2.
\end{align*}
Their difference is $U-m\pi^2/3=-V$, and
$p_{m+1}p_{m-1}/p_m^2=m/(m+1)$. This gives the expansion.
\end{proof}

At the other endpoint the phase tends to zero for every tuple.
In fact set $\rho=\sum_i d_i>0$. The simplex substitution used
above gives $g(u)=u^{\rho-1}a(u)$ near zero, where $a$ is analytic
and $a(0)>0$. This follows by factoring out
$(ut_i)^{d_i-1}$, since $((1-e^{-z})/z)^{d_i-1}$ is analytic
and nonzero near zero and the remaining simplex weight is
integrable. The numerator integral $N$ has a finite positive limit
by dominated convergence, as $t/(e^t-1)$ extends through zero
and decreases exponentially up to a polynomial factor at infinity.
If $\rho<1$ the ratio is at most $N/(\pi^2g)$, which tends to zero.
If $\rho=1$, subtraction of $g(u)$ on a fixed small interval
$(0,\eta)$ in the integral for $A$ gives
$A=g(u)\log((\eta-u)/u)+O(1)$, since
$(e^t-1)^{-1}-1/t$ is bounded near zero and $g$ is Lipschitz.
If $\rho>1$, the part on $(0,2u)$ tends to zero. For the pole
term subtract $g(u)$, whose principal value contribution is zero
there, and put $w=uz$ to bound the rest by
\[
 O(u^{\rho-1})\int_0^2
     \left(1+\left|\frac{z^{\rho-1}-1}{z-1}\right|\right)\,dz .
\]
The regular part is $O(u^\rho)$. On $w\ge2u$ dominated
convergence, using $g(w)/(e^{w/2}-1)$, gives
$A\to\int_0^\infty g(w)/(e^w-1)\,dw>0$.
Thus the ratio tends to zero in the last two cases as well.

\subsection{The sharp phase bound at every length}
\label{sec:sharpglobal}

The monotonicity of the period phase from
Theorem~\ref{th:periodphase} also controls the coordinate.
We apply the same integral operator to the real part of the
period and to its jump. Logarithmic differentiation of the beta
product determines its multiplier.

\begin{theorem}\label{th:sharpglobal}
Let $m\ge1$ and $d_1,\ldots,d_m>0$.
Take $T$ to be the product of independent variables with
densities $d_i(1-t)^{d_i-1}$ on $(0,1)$. Then
\begin{equation}\label{eq:sharpglobal}
 0<\frac{\Im\log H(x+i0)}{\pi}<\frac{m}{m+1}\qquad (x>1).
\end{equation}
The upper bound is sharp. For $\lambda\ge0$ either of
$H^\lambda$ and $(1-H^{-\lambda})/x$ is a Hausdorff series
precisely when $\lambda\le1+1/m$. Both then have the property.
In Theorem~\ref{th:mix-extended}, condition
\eqref{eq:weighted-budget} is necessary and sufficient for the
entire class of products stated there, without any further
condition on the coordinate factors.
\end{theorem}

\begin{proof}
\emph{Step 1. The sign needed from the period.}
Extend the function $g$ in Proposition~\ref{pr:allunitphase}
by zero on $u<0$. For all real $u\ne0$ set
\[
 A(u)=\operatorname{PV}\int_{\mathbb R}
               \frac{g(v)}{e^{v-u}-1}\,dv,\qquad
 N(u)=\int_{\mathbb R}\frac{(v-u)g(v)}{e^{v-u}-1}\,dv .
\]
For $u>0$, writing $x=e^u$ and $F(x)=\mathbb E(1-xT)^{-1}$,
the boundary formulas give
\[
 \frac{x F(x+i0)}{\prod_i d_i}=A(u)+i\pi g(u),\qquad
 \frac{\Im\log H(x+i0)}{\pi}
       =\frac{N(u)g(u)}{A(u)^2+\pi^2g(u)^2}.
\]
For $u<0$ we have $A(u)>0$ directly. For $u>0$,
\[
 R(u)=\frac{A(u)}{g(u)}
      =\pi\cot\big(\arg F(e^u+i0)\big)
\]
is nonincreasing. Indeed, in the proof of
Theorem~\ref{th:periodphase} the period argument is nondecreasing
in $\log(x-1)$, which increases with $u$. We shall use only this
weak monotonicity. The strict sign will follow from $u<0$.

\emph{Step 2. A real integral operator and its multiplier.}
For $d\ge0$ define
\begin{equation}\label{eq:bdop}
 (\mathcal B_d f)(u)=
 \int_0^\infty
 \frac{e^{-t}f(u+t)-e^{-dt}f(u-t)}{1-e^{-t}}\,dt ,
 \qquad \mathcal B=\sum_{i=1}^m\mathcal B_{d_i}.
\end{equation}
The terms at zero are always taken together. Splitting the
principal value defining $A$ at $v=u$ gives
$A=\mathcal B_0g$. Write
$\widehat f(z)=\int_{\mathbb R}e^{-zu}f(u)\,du$
for the bilateral Laplace transform. In the strip
$0<\Re z<1$ the multiplier of $\mathcal B_d$ is
\begin{align}
 b_d(z)
 &=\int_0^\infty
       \frac{e^{-(1-z)t}-e^{-(d+z)t}}{1-e^{-t}}\,dt
   =\psi(d+z)-\psi(1-z).
 \label{eq:bdmult}
\end{align}
The last identity follows by geometric expansion and the
difference series for the digamma function. In particular the
reflection formula and differentiation give
\[
 h(z)=b_0(z)=-\pi\cot(\pi z),\qquad
 h'(z)=h(z)^2+\pi^2 .
\]
We give the analytic details for the two functions $f=g,A$
before using the multiplier.

\emph{Step 3. Justification at the singular point and at infinity.}
Fix $0<\sigma<1$ and use
$\|f\|_\sigma=\int_{\mathbb R}e^{-\sigma u}|f(u)|\,du$.
Let $(S_t f)(u)=f(u+t)$, so that
$\|S_t f\|_\sigma=e^{\sigma t}\|f\|_\sigma$.
By the endpoint estimates of Proposition~\ref{pr:allunitphase}
and the paragraph following it,
$g$ and $g'$ grow at most polynomially at positive infinity,
and for $0<u\le1$,
\[
 |g(u)|\le C u^{\rho-1},\qquad
 |g'(u)|\le C u^{\rho-2},\qquad \rho=\sum_i d_i>0 .
\]
In particular $\|g\|_\sigma<\infty$. For
$0<a<\min(1,\rho)$ and $0<t<1/4$ we have
\begin{equation}\label{eq:shiftg}
 \|S_{\pm t}g-g\|_\sigma=O(t^a).
\end{equation}
Indeed, $|u|\le2t$ contributes $O(t^\rho)$ by integration,
$2t<u<1$ contributes at most
$C t\int_{2t}^1 u^{\rho-2}\,du$ by the mean value theorem,
and $u\ge1$ contributes $O(t)$ with the exponential weight.
Both functions vanish on $u<-2t$.

For any $f$ with finite weighted norm and a bound of the form
\eqref{eq:shiftg} with a positive exponent, the integral
\eqref{eq:bdop} converges in weighted $L^1$. For $t<1$, add and
subtract $f$ in both translations to obtain a bound
$O(t^{a-1}+1)$ for the norm of the integrand. For $t\ge1$
the bound is $O(e^{-(1-\sigma)t}+e^{-(d+\sigma)t})$.
Hence Fubini's theorem gives
$\widehat{\mathcal B_d f}(z)=b_d(z)\widehat f(z)$ on
$\Re z=\sigma$. In particular $\|A\|_\sigma<\infty$.
To apply the operator once more, for $0<r<1/4$ apply
$S_{\pm r}-1$ to the integrand defining $\mathcal B_0 g$.
For $0<t<r$ use the preceding $O(t^{a-1}+1)$ estimate and
boundedness of $S_{\pm r}$. For $r<t<1$ commute the translation
with $S_{\pm t}$ and use \eqref{eq:shiftg}, giving
$O(r^a/t)$. For $t\ge1$ the same commutation gives the
integrable exponential estimate multiplied by $O(r^a)$.
Integration yields
\[
 \|S_{\pm r}A-A\|_\sigma=O(r^a(1+|\log r|))=O(r^{a/2}).
\]
Thus the multiplier formula applies also to $A$, including
when $\rho\le1$.

These integral representatives are continuous for $u>0$.
For detail, on a compact subinterval of $u>0$ choose a smooth
cutoff in $t$ supported close enough to zero that both translated
arguments stay positive there. For the local part of
$\mathcal B_0g$ the difference quotient is smooth, by the
smoothness of $g$ on the open positive half-line from the
simplex formula. In the complementary part set $v=u\pm t$
and differentiate the cut-off kernel, which is smooth away
from zero with the same integrable bounds at infinity.
This shows that $A$ is locally smooth on $u>0$.
Repeating the split for $\mathcal B_d A$ gives continuity,
using the local integrability of $A$ even across zero.
The cancelled kernel of $N$ gives continuity there as well.
Consequently identities of these functions obtained by transform
uniqueness hold pointwise on $u>0$.

\emph{Step 4. The cancellation identity.}
Put
\[
 G(z)=\widehat g(z)=\prod_{i=1}^m \mathrm B(z,d_i),\qquad
 b(z)=\sum_{i=1}^m b_{d_i}(z).
\]
The beta integrals and \eqref{eq:bdmult} give
\[
 \frac{G'(z)}{G(z)}=\sum_i(\psi(z)-\psi(z+d_i)),
 \qquad b(z)=m h(z)-\frac{G'(z)}{G(z)}.
\]
Also $\widehat A=hG$ and $\widehat N=h'G$. For the latter
formula, splitting at $v=u$ gives the multiplier
\[
 \int_0^\infty
 \frac{t(e^{-(1-z)t}+e^{-zt})}{1-e^{-t}}\,dt=h'(z),
\]
with absolute convergence in the strip.
All transforms may be differentiated inside the strip since
the preceding norm estimates apply on every vertical line there.
Writing $\widehat{uf}=-\widehat f'$ we obtain
\begin{align*}
 \widehat{\mathcal B g}
   &=m hG-G'=\widehat{m A+u g},\\
 \widehat{\mathcal B A}
   &=m h^2G-hG'\\
   &=m(h'-\pi^2)G-(hG)'+h'G
     =\widehat{(m+1)N-m\pi^2g+u A}.
\end{align*}
By Fourier uniqueness on a vertical line the two identities
hold in the original variable. Multiply the first by $A(u)$
and subtract $g(u)$ times the second. The two terms containing
$u$ cancel:
\begin{equation}\label{eq:phasecomm}
 A\,\mathcal B g-g\,\mathcal B A
     =m(A^2+\pi^2g^2)-(m+1)Ng .
\end{equation}
This is a pointwise equality on $u>0$ and makes no
integrability assumption on products at zero.

\emph{Step 5. Sign of the left side.}
Fix $u>0$ and put
$\Delta_u(v)=A(u)g(v)-g(u)A(v)$ for $v\ne0$.
When $v>0$, its sign is that of $R(u)-R(v)$, since
$g(u)g(v)>0$. For $v<0$ we have
$\Delta_u(v)=-g(u)A(v)<0$.
It follows for $t>0$ that
\[
 \Delta_u(u+t)\ge0,\qquad
 \Delta_u(u-t)\le0\quad(t\ne u),
\]
with the second inequality strict for every $t>u$.
Inserting \eqref{eq:bdop} into the left side of
\eqref{eq:phasecomm} gives
\[
 \sum_{i=1}^m\int_0^\infty
 \frac{e^{-t}\Delta_u(u+t)-e^{-d_i t}\Delta_u(u-t)}
      {1-e^{-t}}\,dt>0 .
\]
The integrands are bounded at $t=0$ since $\Delta_u(u)=0$,
and locally integrable where $t=u$ by Step 3. This proves
\eqref{eq:sharpglobal}, with positivity of the phase following
from $N(u)g(u)>0$.

The limiting equality is Proposition~\ref{pr:allunitphase}.
As in Step 3 of Theorem~\ref{th:mix-extended}, bounded harmonic
extension gives the upper phase bound throughout the upper
half-plane. For a coordinate with $\min_i a_i=1$, every $a_i$
is one, so the present result covers all such factors with weight
$m/(m+1)$. The remaining coordinates already have the bound
with weight one, and the periods have the bounds of
Theorem~\ref{th:periodphase}. Adding phases proves sufficiency
in \eqref{eq:weighted-budget}. Necessity follows from the negative
ray as before. Taking one coordinate gives the assertion about
$\lambda$.
\end{proof}

\section{Integral mixtures and mixed differences}\label{sec:mixtures15}

A probability transform is a function
\[
 M(z)=\int_{[0,1]}(1-zt)^{-1}\,d\mu(t),\qquad \mu([0,1])=1,\quad \mu\ge0.
\]
Write $\Omega=\mathbb C\setminus[1,\infty)$. All logarithms of
transforms vanish at zero.

\begin{lemma}[Finite support under logarithmic averaging]\label{lem:mixture15}
Let $(S,\sigma)$ be a probability space and $M_s$ probability
transforms, measurable in $s$ at each $z\in\Omega$. Then
\[
 M(z)=\exp\int_S\log M_s(z)\,d\sigma(s)
\]
is a probability transform. Its measure has finite support if and
only if almost all the $M_s$ coincide with the same finite-support
transform.
\end{lemma}
\begin{proof}
\emph{Step 1. Analyticity and positivity.}
On each compact subset of $\Omega$ the values of every $M_s$ lie
in a common compact subset of $\mathbb C\setminus(-\infty,0]$.
Indeed the set of all such integrals against probability measures
on $[0,1]$ is compact by weak compactness and continuity of the
kernel. For nonreal $z$ the imaginary part has the sign of $\Im z$
unless the measure is concentrated at zero, when the value is one.
For real $z<1$ the integrand is positive. Thus the logarithms are
locally uniformly bounded. Morera's theorem and Fubini's theorem give
analyticity of their average. In the upper half-plane each argument
is in $[0,\pi)$, hence so is its average. Thus $M$ is Pick, positive
on $(-\infty,1)$ and normalized at zero. Theorem~1 of \cite{LP} applies.

\emph{Step 2. Rigidity.}
If the measure of $M$ has finite support, $M$ is rational with
real coefficients. Except at finitely many zeros and poles, the
limiting argument on the real line from above is zero or $\pi$.
For a measurable set $E$ of mass $b\in(0,1)$, let $v_E$ be the
conditional average of $\Im\log M_s$ over $E$. With $v=\Im\log M$,
\[
 0\le b v_E\le v,\qquad 0\le b(\pi-v_E)\le\pi-v.
\]
Consequently $v_E$ has the same boundary values as $v$ away
from that finite set. Both are bounded harmonic functions, so
the Poisson formula gives $v_E=v$. The two analytic logarithms
differ by a real constant, zero by continuity at the origin. Thus
\[
 \int_E\log M_s(z)\,d\sigma(s)=\sigma(E)\log M(z).
\]
This holds also for masses zero and one. Taking real and imaginary
parts gives equality of the integrands almost everywhere for each
fixed $z$. Intersect the full measure sets for $z=-1/k$,
$k=1,2,\ldots$, and apply the identity theorem at zero.
The converse follows by substitution.
\end{proof}

\begin{theorem}[A sharp integral condition]\label{th:integral15}
Let $\lambda$ be a positive measure on a parameter space. At each
parameter $s$ take $D_s(z)$ equal either to a period $F(r_s z)$
or to a normalized coordinate $H(r_s z)$ of
Theorem~\ref{th:mix-extended}, with $0<r_s\le1$. Assume measurability
of these values and of the weights
\[
 w_s=\begin{cases}
 \min_i a_i &\text{for a period},\\
 \nu(H)&\text{for a coordinate}.
 \end{cases}
 \qquad B=\int w_s\,d\lambda(s)<\infty .
\]
Then $J=\exp\int\log D_s\,d\lambda(s)$ is well defined on $\Omega$.
Either $J$ or $(1-1/J)/z$ is a Hausdorff series exactly when
$B\le1$, and then both are. For $0<B<1$ the measure of $J$
has infinite support. At $B=1$ its support is infinite unless
$D_s^{1/w_s}$ is almost everywhere the same finite-support
probability transform.
\end{theorem}
\begin{proof}
By Theorem~\ref{th:sharpglobal} the functions $M_s=D_s^{1/w_s}$
are probability transforms. Thus $\log D_s=w_s\log M_s$ and
the uniform bound above proves local absolute convergence.
For $B\le1$ use $w_s\,d\lambda(s)$ and add mass $1-B$ at the
constant transform one. Lemma~\ref{lem:mixture15} applies to $J$.
The function $1-J^{-1}$ is Pick and vanishes at zero. In its
Herglotz representation the measure is supported on $[1,\infty)$.
Subtracting the value at zero and dividing by $z$ gives a
nonnegative constant plus an integral of $u^{-2}(1-z/u)^{-1}$
against that measure. No $D_s$ is constant, since its decay
exponent is positive. The support claims follow from the lemma.

Conversely, every probability transform satisfies
$(1+R)^{-1}\le M_s(-R)\le1$ for $R>1$. Consequently
\[
 0\le\frac{-\log D_s(-R)}{\log R}
 \le w_s\frac{\log(1+R)}{\log R}.
\]
The middle term tends to $w_s$ by \eqref{eq:beta-decay} for
coordinates and \eqref{eq:logFomega} for periods. In the latter
formula $\log(1+r_stR)/\log R$ tends to one for $t>0$ and is
bounded by two for $R\ge2$. Dominated convergence gives
$-\log J(-R)/\log R\to B$. If $J$ is a probability transform,
the same lower bound gives $B\le1$. If instead
$L=(1-1/J)/z$ is a Hausdorff series, then
$1/J(-R)=1+RL(-R)\le1+RL(0)$, again giving $B\le1$.
\end{proof}

\subsection{A representing law for periods}
For periods alone the Markov--Krein identity \cite{MK15} gives an
explicit construction. Integrate the dilated measures in
\eqref{eq:logFomega} against $\lambda$ and add mass $1-B$ at
zero for $B\le1$. The result is a probability measure $\tau$.
Measurability follows first for moments by extracting Taylor
coefficients of $\log D_s$ and using the known masses, then for
continuous functions by polynomial approximation. Fubini gives
\[
 J(z)=\exp\int_{[0,1]}\log(1-zt)^{-1}\,d\tau(t).
\]
If $\tau=\sum_{i=1}^k b_i\delta_{t_i}$, $b_i>0$, take $(U_i)$
of Dirichlet parameters $(b_i)$ and put $Y=\sum_i t_iU_i$.
For $k=1$ put $U_1=1$. Otherwise the simplex density is
$\prod_i u_i^{b_i-1}/\prod_i\Gamma(b_i)$ in the first $k-1$
coordinates. Increasing each exponent by $n_i$ and comparing
beta integrals gives $\mathbb E\prod_iU_i^{n_i}=\prod_i(b_i)_{n_i}/n!$
for $\sum_i n_i=n$. Hence
\[
 \mathbb E Y^n
 =\sum_{\sum n_i=n}\prod_i\frac{(b_i)_{n_i}t_i^{n_i}}{n_i!}
 =[z^n]\prod_i(1-t_iz)^{-b_i}=[z^n]J(z).
\]
For general $\tau$, move the mass on mesh intervals of width
$1/N$ to their left endpoints, retaining any atom at one.
The logarithmic integrals then converge uniformly on compact
subsets, so every moment converges. Compactness gives subsequential
weak limits, and polynomial approximation makes them identical.

\begin{corollary}[Opposite ordering of exponents]\label{cor:mixed15}
Let $\mu$ represent $J$ in Theorem~\ref{th:integral15} for $B\le1$.
For $0\le u_1<\cdots<u_l$ and $0\le v_1<\cdots<v_l$, put
$A(u,v)=\int t^u(1-t)^v\,d\mu(t)$, with $0^0=1$. Then
\[
 (-1)^{l(l-1)/2}\det[A(u_i,v_j)]_{i,j=1}^l\ge0 .
\]
The inequality is strict whenever the support in $(0,1)$ has
at least $l$ points. Strictness for all orders and lists is
equivalent to infinite support. For integers $m,d\ge0$,
$A(m,d)=\sum_{j=0}^d(-1)^j\binom dj[z^{m+j}]J(z)$.
\end{corollary}
\begin{proof}
The binomial expansion gives the last identity. Expanding the
determinant and symmetrizing as in Corollary~\ref{cor:earlyminors}
gives the Andr\'eief formula \cite{Andre15}
\[
 \det[A(u_i,v_j)]=\frac{1}{l!}\int
 \det[t_j^{u_i}]\det[(1-t_j)^{v_i}]\prod_j d\mu(t_j).
\]
For $0<t_1<\cdots<t_l<1$ the first determinant is positive.
Indeed a nonzero combination of $l$ powers has at most $l-1$
distinct positive zeros. Divide by the smallest power present
and differentiate. A nonconstant combination yields one fewer
term, so Rolle's theorem proves the bound inductively.
Thus the determinant never vanishes. Its sign is constant on
the simplex and positive at $t_j=\epsilon^{l+1-j}$ for small
$\epsilon>0$, since strict rearrangement gives the diagonal term
the unique least exponent. The second determinant acquires the
sign of column reversal. Continuity gives the weak sign also at
the endpoints. The integrand is symmetric, and ordered disjoint
neighborhoods of $l$ interior support points have positive product
measure. If the support has $k$ points, the matrix is a sum of
$k$ rank-one matrices and its determinants vanish for $l>k$.
\end{proof}

\section{The scope of three antecedents}\label{sec:antecedents16}

\paragraph{Half-plane univalence.}
The measure in Theorem~\ref{thm:pick} has mass $1/C$.
Consequently $C Q(x)$ is $x$ times the Hausdorff transform of a
probability measure. The half-plane part of
Corollary~\ref{cor:earlyunivalence} thus also follows from the theorem
of Wirths quoted in \cite[Section 1.4]{RSS}. In this application the
work lies in establishing the required positive representation.
The real derivative is positive by direct integration of $(1-xt)^{-2}$.

\paragraph{The Gauss subfamily.}
Take the two numerator-denominator pairs $(a,1),(b,c)$ in
Corollary~\ref{cor:betageneral}, with $0<a<1$, $0<b\le1$,
$c\ge1$ and $b<c$. Then
\[
 A_j=\frac{(a)_j(b)_j}{j!(c)_j},
 \qquad xF(x)=x\,{}_2F_1(a,b;c;x).
\]
Universal starlikeness in this case is already included in
\cite[Theorem 1.8]{RSS}. Theorem~\ref{th:periodphase} keeps track of
the full beta product and determines the endpoint masses. In
particular the mass of $\omega$ at $1$ in this specialization is
$(a+b-c)_+$, by substituting $s_0=1-a+c-b$.

\paragraph{Testing the kernel hypothesis in the density criterion.}
For the original density in Theorem~\ref{th:volterra} write
$M(z)=\mathbb E e^{-zY}$. Its canonical kernel is
\[
 h(y)=\sum_i\frac{e^{-\alpha_i y}-e^{-y}}{1-e^{-y}},
 \qquad
 -(\log M)'(z)=\int_0^\infty e^{-zy}h(y)\,dy.
\]
This is the digamma computation in \eqref{eq:volterra-core} with
the original tilt. Integrating from $0$ to $z\ge0$ gives
\[
 -\log M(z)=\int_0^\infty (1-e^{-zy})h(y)\,\frac{dy}{y}.
\]
The kernel is positive, bounded at zero with limit $s$, and
exponentially decreasing at infinity. The formula therefore gives
an infinitely divisible law and the convolution identity $yf=h*f$.
In this notation Yamazato's criterion, as given by
Hansen~\cite[Theorem 3]{Hansen16}, gives log-concavity of $f$
exactly for $h(0+)\ge1$ under the hypothesis that $h$ is log-concave.

If all $\alpha_i=\alpha$ and $\delta=1-\alpha$, then
$h(y)=d e^{-\alpha y}(1-e^{-\delta y})/(1-e^{-y})$. Hence
\[
 (\log h)''(y)=\frac{1}{4\sinh^2(y/2)}
          -\frac{\delta^2}{4\sinh^2(\delta y/2)}<0 .
\]
Indeed $t/\sinh(ty/2)$ decreases for $t>0$, since
$r\cosh r-\sinh r$ starts at zero and has derivative $r\sinh r>0$.
The weak threshold on this diagonal is thus covered by the criterion.

The heterogeneous case requires further input. Take
$(\alpha_1,\alpha_2)=(1/3,2/3)$ and put $t=e^{-y/3}$. Directly,
\[
 h(y)=\frac{t+t^2-2t^3}{1-t^3},
 \qquad \log h(y)=-y/3+t+O(t^2).
\]
After extraction of $\log t$ the expansion is analytic in $t$
near zero. Applying $-(t/3)d/dt$ twice therefore gives
$(\log h)''(y)=t/9+O(t^2)>0$ for large $y$. Multiplication by an
exponential leaves this curvature unchanged. Here $s=1$ and
Theorem~\ref{th:volterra} gives strict negative log-curvature for
$f$ even though the cited kernel hypothesis fails.

\section{Signed mixtures with a fixed total exponent}\label{sec:robust16}
How far can one transfer exponent between factors while preserving
the moment conclusions? Use the canonical representation of
\cite[\S3.5, (32)]{LP}. We seek a simultaneous bound for all
signed redistributions of a specified size.

Let $(S,\sigma)$ be a probability space with separable
$L^1(\sigma)$. Let $M_s$ be probability transforms with jointly
measurable canonical densities $0\le w(s,t)\le1$, so that
\[
 \log M_s(z)=\int_0^1\frac{z}{1-tz}w(s,t)\,dt .
\]
One can take the normalized transforms $D_s^{1/w_s}$ from
Theorem~\ref{th:integral15} on a countable parameter space.
For real $g\in L^1$ put
\[
 F_g(z)=\exp\int_S g(s)\log M_s(z)\,d\sigma(s),\qquad
 W_g(t)=\int_S g(s)w(s,t)\,d\sigma(s).
\]
Set $D(t)=\operatorname*{ess\,sup}_s w(s,t)-
\operatorname*{ess\,inf}_s w(s,t)$. These extrema are measurable
since their rational level tests use measures of measurable sections.

\begin{theorem}[Exact radius of signed redistribution]\label{th:signed16}
Suppose $0\le W_g\le1$ almost everywhere. The largest radius $r$
such that $F_{g+h}$ is a probability transform for every real
$h$ satisfying $\int h\,d\sigma=0$ and $\|h\|_1\le r$ equals
\[
 r_*=\operatorname*{ess\,inf}_{t:D(t)>0}
       \frac{2\min(W_g(t),1-W_g(t))}{D(t)} ,
\]
with infinite essential infimum over a null set.
Every finite endpoint is included. If $D>0$ on a set of positive
Lebesgue measure and $\|h\|_1<r_*$, the mixed minor inequalities
of Corollary~\ref{cor:mixed15} are strict in every order for each
such mean-zero perturbation.
\end{theorem}
\begin{proof}
\emph{Step 1. Criterion.} The kernel is uniformly bounded for
$t\in[0,1]$ and $z$ in a compact subset of $\Omega$. Thus Fubini
gives the logarithm with density $W_g$. If $F_g$ is a probability
transform, (32) of \cite{LP} supplies a density in $[0,1]$. Its
moments agree with those of $W_g$ by expansion at zero, so the
two coincide almost everywhere by polynomial approximation.
Conversely, if $0\le W_g\le1$ then for $\Im z>0$,
\[
 0\le\Im\log F_g(z)
 =\int_0^1\frac{\Im z}{|1-tz|^2}W_g(t)\,dt
 \le\Im(-\log(1-z))<\pi .
\]
Thus $F_g$ is Pick, positive on the real axis below one and
normalized at zero. Theorem~1 of \cite{LP} applies.

\emph{Step 2. The norm at one point.} The positive and negative
parts of $h$ have equal mass at most $r/2$. Hence
$|W_h(t)|\le rD(t)/2$. If $D(t)>0$, take sets where $w(s,t)$
lies within $\epsilon$ of its essential maximum and minimum.
They have positive measure and are disjoint for $2\epsilon<D(t)$.
Use $r/2$ times the difference of their normalized indicators.
Then $W_h(t)\ge r(D(t)-2\epsilon)/2$. Reversing the signs gives
the opposite extremum.

\emph{Step 3. Exceptional sets.} The upper estimate proves
sufficiency, including equality. For necessity, suppose that all
the allowed perturbations work. Take a countable dense subset
of the closed radius-$r$ ball of the mean-zero space. Outside one
null set we have $0\le W_g(t)+W_h(t)\le1$ for this entire subset.
Since $|W_h(t)-W_k(t)|\le\|h-k\|_1$, the inequalities extend
to the whole ball at each remaining $t$. Taking the two extrema
from Step 2 gives $rD(t)/2\le\min(W_g(t),1-W_g(t))$. This step
avoids interchanging a point-dependent perturbation with an
almost-everywhere assertion.

\emph{Step 4. Strictness.} Below the radius the density lies
strictly between zero and one almost everywhere on $\{D>0\}$.
A finite-support transform is rational and real on the real axis
off its poles. Its boundary argument is zero or $\pi$ almost
everywhere. In the canonical formula put $u=1/z$, so that
$z/(1-tz)=1/(u-t)$. For $u=x-i\epsilon$ the imaginary part is
$\epsilon/((x-t)^2+\epsilon^2)$, whose integral against the
density tends to $\pi W_{g+h}(x)$ at each interior Lebesgue
point. The intermediate values exclude finite support. The
determinant argument of Corollary~\ref{cor:mixed15} now applies.
\end{proof}

For example give two factors equal mass and take
$M_1=(1-z)^{-a}$ and $M_2=(1-z)^{-b}$ with $0<a<b\le1$.
The canonical densities are $a,b$. For $g=1$ the radius is
$\min(a+b,2-a-b)/(b-a)$. Indeed $h=(u,-u)$ has norm $|u|$
and changes the exponent to $(a+b+(a-b)u)/2$. Requiring this
number to stay in $[0,1]$ for both signs of $u$ gives the same
endpoint.

\section{Simultaneous constraints on signed mixtures}
\label{sec:radius17}
The signed radius in Theorem~\ref{th:signed16} measures changes
preserving total mass. We now allow an arbitrary family of linear
constraints and remove the separability assumption. We use the
canonical representation of Liu and Pego \cite[\S3.5, (32)]{LP}
and the Hahn--Banach theorem.

Let $(S,\mathcal A,\sigma)$ be any probability space. Keep the
notation $M_s,w,F_g,W_g$ above, with a version of $w$ measurable
for the product of $\mathcal A$ and the Lebesgue sigma algebra.
Use real $L^1,L^\infty$ over $\sigma$. For a linear subspace
$E\subset L^1$, let $E^\perp$ be its annihilator in $L^\infty$ and put
\[
 \delta_E(t)=\inf_{v\in E^\perp}\|w(\cdot,t)-v\|_\infty .
\]
\begin{theorem}[Constrained radius]\label{th:radius17}
Suppose that $0\le W_g\le1$ almost everywhere. The largest radius for
which $F_{g+h}$ is a probability transform for all $h\in E$ with
$\|h\|_1\le r$ is
\[
 r_E=\operatorname*{ess\,inf}_{\delta_E(t)>0}
       \frac{\min\{W_g(t),1-W_g(t)\}}{\delta_E(t)} .
\]
The radius is infinite if $\delta_E=0$ almost everywhere, and every
finite endpoint is allowed. If $\{\delta_E>0\}$ has positive measure,
the strict mixed minor conclusions of Corollary~\ref{cor:mixed15}
hold for $\|h\|_1<r_E$, $h\in E$.
More generally, for perturbations in $rK$ with $K$ any nonempty
bounded symmetric subset of $L^1$, replace $\delta_E(t)$ by
$\delta_K(t)=\sup_{h\in K}|W_h(t)|$ and use $h\in rK$, $0\le r<r_K$,
in the strict assertion.
\end{theorem}
\begin{proof}
\emph{Step 1. A single countable family of tests.}
Every product-measurable set lies in the sigma algebra generated
by countably many rectangles. Indeed this property holds for
rectangles and is preserved by complements and countable unions.
Apply it to $\{w>q\}$ for rational $q$. The first sides of all the
resulting rectangles generate a countably generated sigma algebra
$\mathcal A_0$ on $S$. Every section $w(\cdot,t)$ is measurable for
$\mathcal A_0$. For the conditional expectation $P$ onto $\mathcal A_0$,
\[
 W_h(t)=\int (Ph)(s)w(s,t)\,d\sigma(s),\qquad
 |W_h(t)-W_k(t)|\le\|Ph-Pk\|_1 .
\]
The equality follows first for indicators in $\mathcal A_0$, then by
bounded approximation. Rational simple functions on the countable
generating algebra are dense in $L^1(\mathcal A_0)$ by monotone
approximation and truncation. Its subset $P(K)$ is separable.
Choose $h_j\in K$ whose images are dense in $P(K)$. We do not
require $Ph_j\in K$. The displayed estimate yields
$\delta_K(t)=\sup_j|W_{h_j}(t)|$ at every $t$, proving measurability.

\emph{Step 2. The common exceptional set.}
For $r>0$ the assertion for all $h\in rK$ implies, by Step~1 of
Theorem~\ref{th:signed16}, that
$0\le W_g\pm rW_{h_j}\le1$ off one null set for all $j$.
That step uses only the canonical formula, Fubini and the Pick
criterion. Taking the supremum gives
\[
 r\delta_K(t)\le\min\{W_g(t),1-W_g(t)\}
 \quad\text{almost everywhere}.
\]
Conversely this inequality controls every allowed perturbation and
hence suffices by the same criterion. The case $r=0$ is immediate.
This proves the formula for $K$, including endpoints and zero sets.
Below the radius the perturbed density lies strictly between zero and
one on a set of positive measure whenever $\delta_K$ is positive
there. The boundary argument in Step~4 of Theorem~\ref{th:signed16}
then excludes finite support.

\emph{Step 3. The subspace norm.}
For $K$ the closed unit ball in $E$ the supremum is the norm of
$h\mapsto W_h(t)$ on $E$. Subtracting any $v\in E^\perp$ from the
representing density preserves this functional. This gives
$\delta_K(t)\le\delta_E(t)$. Conversely extend that functional to
$L^1$ without increasing its norm. By $L^1$ duality the extension has
a representative $u\in L^\infty$ of norm $\delta_K(t)$. Since
$w(\cdot,t)-u\in E^\perp$, the reverse inequality holds. No measurable
choice of extensions is needed. Finally, if $\|h\|_1<r_E$ then
$h\in rK$ for some $r<r_E$, giving the stated strictness.
\end{proof}

For $E=\bigcap_{j=1}^m\ker(h\mapsto\int h v_j\,d\sigma)$ with
bounded $v_j$, the annihilator equals their span. Indeed
a functional killing $E$ factors through the image of the map to
$\mathbb R^m$ given by these integrals. Extending the resulting linear
form to $\mathbb R^m$ gives the required linear combination.
For $v_1=1$ alone the midpoint of the essential range gives
error $D(t)/2$, recovering Theorem~\ref{th:signed16}.

For an explicit increase take uniform mass on $S=\{-1,0,1\}$,
$g=1$, and $w(s,t)$ equal to $0,1/4,1$ respectively. Then $W_g=5/12$.
With mass fixed the radius is $5/6$. Fixing also the first moment
forces $h=(a,-2a,a)$. Now $\|h\|_1=4|a|/3$ and $W_h=a/6$,
so the norm is $1/8$ and the radius is $10/3$. At $a=-5/2$
the density first reaches zero. A larger ball contains a perturbation
with negative density.

\section*{Code and reproducibility}

The version-specific computational supplement, including all twelve
English manuscripts (PDF and LaTeX source), executable scripts, input
data and recorded outputs, is archived on Zenodo at
\doi{10.5281/zenodo.25705791}. The complete source-to-file correspondence for this
article is listed under \texttt{P01} in
\texttt{ScriptMap.csv}. Extract the earlier computational programs from
\path{Archive/Five_Papers_R14_Programs_EN.zip} and enter
\path{I_Mirror_Maps_EN}.
Selected files in that directory are
\path{reproducibility/radius.py},
\path{reproducibility/verify_large_rank.py},
\path{additions/verify_real.py}.
Additional entry points are \path{Verification/R19/verify19.py}.
Run with assertions enabled, following the corresponding README files.
The recorded computations have the ranges and roles specified in the
text. They do not certify every proof or settle unrestricted conjectures.

Theorem~\ref{th:radius17} uses no numerical input. The three-atom
example gives a direct check of the dual norm.

The accompanying archive preserves the original calculations in
the directory for this paper in \texttt{Five\_Papers\_R14\_Programs\_EN.zip}.
The directory \texttt{Verification} contains separate checks for the
present edition. Finite tests cover only their printed ranges.
The proof for arbitrary mixtures uses integration and approximation. Its validity does not depend on numerical fitting.

The radius formula uses no finite search.

\section*{Provenance}
This manuscript is part of a series on periods, congruences and
arithmetic obstructions. OpenAI ChatGPT and Codex assisted with
mathematical drafting, literature comparisons, computational
checks and the reorganization of the proofs. The accompanying
review records which checks were performed. No formal verification
or independent review of every proof is claimed.

\end{document}